\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{e562506e510b8ce7aab603872ae92de9731323a5c122f0439b327d46c1381fc9}
\newcommand{\revB}{25547bd750b4a9208b04820e667b51a9bbeacd1fa31cd2c23ed0c4ae0bca49fa}
\newcommand{\revC}{528e112eedc0c1d5776a617f6b7eca005fa512c896c40999fa26242e33328b3e}
\newcommand{\revD}{0c8c7d3679c8eff7a2ea66a7492484befe7a52cea002fda9ce96a716a80c475c}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Ri}{[0,\infty]}
\newcommand{\Fp}[1]{\mathbb F_{#1}}
\newcommand{\GF}[2]{\mathbb F_{#1^{#2}}}
\newcommand{\pr}[1]{p_{#1}}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\ind}[1]{\mathbf 1[#1]}
\newcommand{\nset}[1]{[#1]}
\newcommand{\ofr}[1]{\max\{#1,0\}}
\newcommand{\cn}[1]{\mathsf{#1}}
\newcommand{\tru}{\mathsf{true}}
\newcommand{\fls}{\mathsf{false}}
\newcommand{\unit}[1]{e_{#1}}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\range}{range}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\imag}{Im}
\DeclareMathOperator{\Perm}{Perm}
\DeclareMathOperator{\egirth}{egirth}

\DeclareMathOperator{\take}{take}
\newcommand{\ct}[1]{#1^{\mathsf H}}
\newcommand{\tp}[1]{#1^{\mathsf T}}
\newcommand{\psd}{\succeq}
\newcommand{\hf}[2]{h_{#1}(#2)}

\DeclareMathOperator{\tail}{tail}
\DeclareMathOperator{\head}{head}
\DeclareMathOperator{\Ends}{ends}
\DeclareMathOperator{\cp}{cap}
\DeclareMathOperator{\src}{src}
\DeclareMathOperator{\snk}{snk}
\DeclareMathOperator{\edge}{edge}
\DeclareMathOperator{\fwd}{fwd}
\DeclareMathOperator{\vect}{vec}
\DeclareMathOperator{\snd}{snd}
\DeclareMathOperator{\rcv}{rcv}
\DeclareMathOperator{\load}{load}
\DeclareMathOperator{\netout}{out}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\flow}{flow}
\newcommand{\Kn}[3]{K_{#1}(#2,#3)}
\newcommand{\aug}[1]{#1^{+}}
\newcommand{\augends}{\Ends^{+}}
\newcommand{\lcc}[2]{\mathcal C_{#1}(#2)}
\newcommand{\ug}[1]{G(#1)}
\newcommand{\FB}[2]{\mathrm{FB}(#1,#2)}
\newcommand{\imsum}[2]{#1(#2)}
\DeclareMathOperator{\gn}{gn}
\newcommand{\SC}[4]{\mathrm{SC}_{#1}(#2;#3,#4)}
\newcommand{\Kt}[2]{K^{\mathrm{sch}}(#1,#2)}

\newcommand{\NBH}{N_{\mathrm{BH}}}
\DeclareMathOperator{\addn}{add_9}
\DeclareMathOperator{\muln}{mul_9}
\DeclareMathOperator{\dotn}{dot_9}
\DeclareMathOperator{\idx}{idx}
\DeclareMathOperator{\vtx}{vertex}
\DeclareMathOperator{\Endp}{endpoints}
\newcommand{\pts}{\mathsf{points}}
\newcommand{\incs}{\mathsf{incidences}}
\newcommand{\dels}{\mathsf{deleted}}
\newcommand{\nses}{\mathsf{nonSessions}}
\newcommand{\topo}{\mathsf{order}}

\newcommand{\LU}[2]{\Gamma_{#1,#2}}
\DeclareMathOperator{\col}{col}
\newcommand{\fcol}[1]{\chi(#1)}
\DeclareMathOperator{\br}{br}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\early}{early}
\DeclareMathOperator{\late}{late}
\DeclareMathOperator{\nb}{nb}
\newcommand{\Nk}[1]{N_{#1}}
\newcommand{\Ncore}[1]{N_{#1}^{\mathrm{core}}}
\newcommand{\hub}{\star}
\newcommand{\Dem}{\mathcal D}
\newcommand{\CBE}{\mathcal E}
\newcommand{\PIdx}{\mathcal I}
\newcommand{\Msg}{\mathcal M}
\newcommand{\Pol}[2]{\mathcal P(#1,#2)}
\DeclareMathOperator{\ps}{ps}

\newcommand{\Dr}[1]{\mathrm{DR}(#1)}
\newcommand{\Dart}{\mathrm{Dart}}
\DeclareMathOperator{\rk}{rk}

\newcommand{\Sp}[3]{\mathrm{SP}_{#1,#2}(#3)}
\newcommand{\Crd}[2]{\mathcal C^{\mathrm{rd}}_{#1}(#2)}

\newcommand{\Free}[1]{\mathbf F(#1)}
\DeclareMathOperator{\Ball}{Ball}
\DeclareMathOperator{\act}{act}
\DeclareMathOperator{\grp}{grp}

\title{Girth bounds and characteristic-dependent linear coding capacity in undirected
multiple-unicast networks}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Girth bounds and characteristic-dependent linear coding capacity}

\hypersetup{
  pdftitle={Girth bounds and characteristic-dependent linear coding capacity in undirected multiple-unicast networks},
  pdfauthor={Yifeng Li},
  pdfsubject={We study causal linear network codes on undirected multiple-unicast networks in which the two directions of an edge share its capacity. Each transmission carries one field symbol, a fixed linear combination of the message symbols, and the load of an edge counts its uses in both directions. If adding one edge between the two terminals of every session gives a multigraph in which every cycle has at least g edges, then every linear code over a field of characteristic zero that delivers m message symbols has total load at least (g-1)m. We prove a weighted version, equivalent to a bound by fractional covers of the cycles, by matrix-valued circulations and determinant inequalities. For the network of Braverman and He the linear coding capacity is at most 147/157 over every field of characteristic zero and equal to 1 over every field of characteristic three. For every prime p we construct connected simple unit-capacity networks N\_k with distinct leaf terminals and log|V(N\_k)| = Theta(k log k) whose linear coding capacity over every field of characteristic p is 1, while their linear coding capacity over every field of characteristic zero and their fractional multicommodity flow rate are at most (3+21/k)/(k+3); the same holds for the networks of maximum degree at most three obtained from N\_k by a reduction of the degree. Rate 1 is attained by one finite code in the model of total load, and the linear coding capacity equals the supremum of the rates of linear codes in rounds. For every prime p there are also connected simple unit-capacity networks X\_k of maximum degree at most three with distinct leaf terminals and 6k log k <= log|V(X\_k)| = O(k log k) that have a scalar linear solution over F\_p and over every field of characteristic p, while their linear coding capacity over every field of characteristic zero and their fractional multicommodity flow rate are at most (3+21/k)/(k+3). With a smaller field the first construction gives networks with linear coding capacity 1 in characteristic p and log|V|/(k log k) tending to 4 whose linear coding capacity in characteristic zero and fractional flow rate are at most B\_k = (3+88/log k)/(k+3), where B\_k log|V|/log log|V| tends to 12. For every nonempty finite set of primes and every delta > 0 there is one network of maximum degree at most three with a scalar linear solution over every field whose characteristic lies in the set, and with linear coding capacity over every field of characteristic zero and fractional flow rate at most delta. The results are formalised in Lean 4.},
  pdfkeywords={network coding, linear network coding, multiple unicast, undirected networks, characteristic of a field, girth, multicommodity flow, non-commutative rank, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We study causal linear network codes on undirected multiple-unicast networks in which the two
directions of an edge share its capacity. Each transmission carries one field symbol, a fixed linear
combination of the message symbols, and the load of an edge counts its uses in both directions. If
adding one edge between the two terminals of every session gives a multigraph in which every cycle
has at least $g$ edges, then every linear code over a field of characteristic zero that delivers $m$
message symbols has total load at least $(g-1)m$. We prove a weighted version, equivalent to a bound
by fractional covers of the cycles, by matrix-valued circulations and determinant inequalities. For
the network of Braverman and He the linear coding capacity is at most $147/157$ over every field of
characteristic zero and equal to $1$ over every field of characteristic three. For every prime $p$
we construct connected simple unit-capacity networks $\Nk k$ with distinct leaf terminals and
$\log\card{V(\Nk k)}=\Theta(k\log k)$ whose linear coding capacity over every field of
characteristic $p$ is $1$, while their linear coding capacity over every field of characteristic
zero and their fractional multicommodity flow rate are at most $(3+21/k)/(k+3)$; the same holds for
the networks of maximum degree at most three obtained from $\Nk k$ by a reduction of the degree.
Rate $1$ is attained by one finite code in the model of total load, and the linear coding capacity
equals the supremum of the rates of linear codes in rounds. For every prime $p$ there are also
connected simple unit-capacity networks $X_k$ of maximum degree at most three with distinct leaf
terminals and $6k\log k\le\log\card{V(X_k)}=O(k\log k)$ that have a scalar linear solution over
$\Fp p$ and over every field of characteristic $p$, while their linear coding capacity over every
field of characteristic zero and their fractional multicommodity flow rate are at most
$(3+21/k)/(k+3)$. With a smaller field the first construction gives networks with linear coding
capacity $1$ in characteristic $p$ and $\log\card V/(k\log k)\to4$ whose linear coding capacity in
characteristic zero and fractional flow rate are at most $B_k=(3+88/\log k)/(k+3)$, where
$B_k\log\card V/\log\log\card V\to12$. For every nonempty finite set of primes and every
$\delta>0$ there is one network of maximum degree at most three with a scalar linear solution over
every field whose characteristic lies in the set, and with linear coding capacity over every field
of characteristic zero and fractional flow rate at most $\delta$. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Multiple unicast in undirected networks}

In the multiple-unicast problem on an undirected network every session asks for the messages of one
source to be delivered to one sink, the edges have capacities, and an edge may be used in both
directions with the two directions sharing its capacity. Li and Li conjectured that in undirected
networks with fractional routing network coding does not increase the achievable throughput, and
formulated the conjecture for rate vectors: a rate vector is feasible with network coding if and
only if it is feasible with routing alone \cite[Section~3.2, p.~5, and Proposition~3.1,
p.~6]{LiLi2004}, and stated it in equivalent forms by distances and by bandwidth
\cite[Propositions~3.2 to 3.4, p.~6]{LiLi2004}. Harvey, Kleinberg and Lehman formulated
independently the conjecture that for an $r$-pairs communication problem in an undirected graph
the maximum rate of a network coding solution equals the maximum rate of a fractional multicommodity
flow
\cite[Conjecture~1, p.~12]{HarveyKleinbergLehman2004}, in a time-expanded model with other
conventions on the capacity of the two directions and on storage
\cite[Section~4, pp.~5--6]{HarveyKleinbergLehman2004}.

Braverman and He state that the conjecture is false in the model with capacity shared by the two
directions, by a causal $\Fp9$-linear code \cite[Theorem~1.1, p.~2, and Section~4]{BravermanHe2026}.
Their network has $182$ vertices and $157$ sessions and is a subgraph of the point and line
incidence graph of the projective plane $\mathrm{PG}(2,9)$, and they bound the rate of every
fractional multicommodity flow on it by $147/157$ \cite[Section~4]{BravermanHe2026}.
Zhang, Li and Li give a connected simple network with unit capacities shared by the two directions,
maximum degree three and distinct leaf terminals, carrying an exact causal binary linear code whose
rate exceeds the routing rate \cite[Theorem~III.1, p.~4]{ZhangLiLi2026}; Li, Li and Liu give a
finite network with unit capacities on which the supremum of the common rates of binary linear codes
is $1$ while the routing rate is at most $1-33/338432$ \cite[Theorem~3.2, p.~7]{LiLiLiu2026}.
In December 2026, Zhang, Li and Li give a counterexample on $15$ vertices with $34$ unit-capacity edges and
$11$ sessions, a counterexample with three sessions and six distinct terminals
\cite{ZhangLiLi2026small}, and planar counterexamples, together with the statement that over every
finite field three is the smallest treewidth of a supply graph with a coding gain for
fixed-schedule linear codes \cite[abstract]{ZhangLiLi2026planar}.

The size of a possible gap was studied before these works. Braverman, Garg and Schvartzman show that a
graph with a gap $1+\varepsilon$ between the network coding rate and the multicommodity flow rate
yields an infinite family of graphs with a gap that grows as a power of the logarithm of their size:
their proof yields a family with gap $\Omega((\log(\mathrm{size}))^{c})$ for some $c>0$ that depends
on the initial gap \cite[Theorem~1.1, p.~3, and p.~11]{BravermanGargSchvartzman2017}. They record
the upper bound $O(\log\card G)$ on the gap \cite[equation~(3), p.~3]{BravermanGargSchvartzman2017}.
Braverman and He combine their network with this amplification to obtain a gap $\Omega(\log^\epsilon n)$
for some $\epsilon>0$ \cite[Corollary~1.2, p.~2]{BravermanHe2026}. Zhang, Li and Li construct, for
every $\beta\in(0,1)$, connected simple bipartite networks of maximum degree three with unit
capacities shared by the two directions and pairwise distinct leaf terminals, in which every cycle
has at least $n_j^\beta$ edges and whose routing rate is $O((\log n_j)^{-c})$, and over every finite
field the supremum of the common rates of field-linear codes on them is one, with integer-coefficient
protocols chosen independently of the field \cite[Theorem~VII.2, p.~14]{ZhangLiLi2026}; they ask
whether the logarithmic upper bound on the coding advantage can be attained
\cite[Section~VIII, p.~15]{ZhangLiLi2026}. Cao states that for every $r\ge r_0$ some instance with
$r$ sessions, whose $2r$ terminals are distinct leaves, has linear coding capacity $1$ over
$\Fp{4096}$, unrestricted coding capacity $1$ and fractional routing rate at most $A/\log r$, in a
model of schedules of rounds fixed in advance \cite[Section~2 and Theorem~2.1, p.~3]{Cao2026}; that
the worst-case ratio is of order $\log r$ \cite[Corollary~2.2, p.~3]{Cao2026}; and that his final
graph is connected with a number of edges linear in the number of sessions
\cite[Section~8]{Cao2026}. He asks whether the same advantage holds with maximum degree bounded
independently of $r$ \cite[Section~9, p.~15]{Cao2026}. His paper says nothing on characteristic
zero.

Over directed acyclic networks the linear coding capacity depends on the characteristic of the
field. Connelly and Zeger give, for every $m\ge2$, a network whose linear capacity is $1$ over every
finite field whose characteristic divides $m$ and at most $1-1/(2m+3)$ over every other finite
field, the network $N_2(m,1)$ of \cite[Lemma~4.7, p.~17]{ConnellyZeger2017}; they show that for two
finite fields of different characteristic there are networks whose linear coding capacities over the
two fields differ, in either direction \cite[Corollary~3.2, p.~22]{ConnellyZeger2019}, and that the linear rate regions over two
finite fields of the same characteristic are equal \cite[Theorem~3.4, p.~23]{ConnellyZeger2019}.
Das and Rai show that for every positive rational $b/n$ and every finite or co-finite set of primes
there is a directed multiple-unicast network that has a fractional linear solution of rate $b/n$ over a finite field exactly when the
characteristic of the field lies in the set \cite[Theorem~8, p.~12]{DasRai2017}; their statement
concerns the exact attainment of the rate $b/n$.

This paper is about linear codes over fields of characteristic zero on undirected networks, and about
the difference between characteristic zero and positive characteristic. We work in the following
model (\cref{sec:defs}). A network $N$ is a finite multigraph with capacities $\cp(e)\in\N$ and a
finite set $S$ of sessions, each with a source $\src(i)$ and a sink $\snk(i)$
(\cref{def:network}). A linear code over a field $F$ for messages indexed by a finite set $J$, the
message $j$ belonging to the session $o(j)$, is a list of transmissions (\cref{def:code}). Each
transmission uses an edge in one of its two directions and has a coding vector $a\in F^J$, a linear
combination of the unit vectors of the messages held at the sender and of the coding vectors of the
transmissions that the sender has received earlier in the list; for message symbols
$x=(x_j)_{j\in J}$ that vary independently, it carries the single field symbol $\sum_ja_jx_j$. At the
end every sink can form the unit vectors of its messages. The coding vectors and the order and
directions of the transmissions are fixed in advance; they describe the code and cost no
communication. The load $\load_C(e)$ of an edge is the number of transmissions on it, in both
directions together. The network achieves the rate $(k,n)$ over $F$ if a linear code for $k$
messages per session has $\load_C(e)\le\cp(e)\,n$ for every edge, and the linear coding capacity
$\lcc FN\in\Ri$ is the supremum of $k/n$ over the achievable pairs $(k,n)$ with $n>0$. There are no
time slots: the capacity of an edge bounds the total number of symbols it carries over the whole
code. In this model the value $1$ of $\lcc FN$ is attained when $N$ achieves a rate $(n,n)$ with
$n>0$. For the scalar instances of Zhang, Li and Li no block of finitely many rounds reaches the
common rate $1$, although the supremum is $1$ \cite[Proposition~V.3, p.~11]{ZhangLiLi2026}. In this
model the network of Braverman and He achieves the rate $(1,1)$ over $\Fp9$ (\cref{thm:bh}); Braverman
and He obtain rate $1$ by pipelining independent executions of their code
\cite[Section~4]{BravermanHe2026}.

In every network the fractional multicommodity flow rate is at most the linear coding capacity over
every field (\cref{prop:flow-capacity}). For linear codes organised in rounds, in which every edge
carries in each round at most its capacity in both directions together and a transmission uses only
what arrived in earlier rounds, the supremum of $k/T$ over the codes that deliver $k$ symbols per
session in $T\ge1$ rounds equals $\lcc FN$ for every network and every field; and there is a network
with unit capacities and one session that achieves the rate $(1,1)$ over every field, while no such
code with $T\ge1$ rounds delivers $T$ or more symbols (\cref{prop:round}). Nunley passes in the same way, by
starting copies of a schedule periodically, from a finite schedule with at most $C$ transmissions
per undirected edge to a schedule that respects unit capacities in every time step
\cite[Section~10, p.~8]{Nunley2026}.

The models of these works differ. Li and Li state the conjecture for rate vectors of independent
unicasts with fractional routing, and they relate fractional routing to the transfer of vectors
\cite[p.~2 and Section~3.2]{LiLi2004}. Harvey, Kleinberg and Lehman use a time-expanded graph with
latency one in which each of the two directions of an edge has the full capacity of the edge, a node
transmits a function of what it received in the previous step, and messages are sent and decoded in
real time; they name super-sources, super-sinks and memory edges as relaxations of this model
\cite[Section~4, Definition~1, pp.~5--6]{HarveyKleinbergLehman2004}. Braverman and He allow arbitrary
causal protocols, with repeated uses of an edge, and normalise the throughput by the entropies of the
messages and of the two directions of each edge \cite[Section~2]{BravermanHe2026}. Zhang, Li and Li,
and Li, Li and Liu, use rounds in which an edge carries at most one symbol shared by its two
directions, with fixed schedules \cite[Section~II]{ZhangLiLi2026}, \cite[Section~3.2]{LiLiLiu2026}.

The augmented multigraph $\aug N$ is $N$ with one further edge between the two terminals of every
session (\cref{def:network}); its cycles include loops and pairs of parallel arcs.

\subsection{Main results}

\Cref{thm:girth} bounds the total load of every linear code in characteristic zero from below in
terms of the girth of the augmented multigraph.

\begin{theorem}[Girth bound]\label{thm:girth}
Let $N$ be a network, $F$ a field of characteristic zero, $J$ a finite set with decidable equality,
$o\colon J\to S$ a map and $C$ a linear code for $o$ over $F$. Let $g\in\N$ be such that every cycle of
$\aug N$ has at least $g$ arcs. Then
\[
(g\tm1)\,\card J\le\sum_{e\in E}\load_C(e).
\]
\end{theorem}

The capacities of $N$ play no part in \cref{thm:girth}, and the load counts every transmission,
including those that carry nothing a receiver needs. The inequalities of \cref{thm:girth} and of
\cref{cor:cycle-packing}(a) below can hold with equality.

\begin{proposition}[A path]\label{prop:path-sharp}
For every $g\in\N$ with $g\ge2$ there is a network $N$ with $\card V=g$, $\card E=g-1$ and
$\card S=1$ that is simple, has $\cp(e)=1$ for every edge $e$ and has leaf terminals, such that every
cycle of $\aug N$ has at least $g$ arcs, some cycle of $\aug N$ has exactly $g$ arcs, and for every
field $K$ there is a linear code $C$ over $K$ for the owner map $S\times\nset1\to S$,
$(i,a)\mapsto i$, with the following properties:
\begin{enumerate}[label=(\alph*)]
\item $\load_C(e)=1$ for every edge $e$, and $(g\tm1)\,\card{(S\times\nset1)}=\sum_{e\in E}\load_C(e)$;
\item if $w(a)=1/g$ for every arc $a$ of $\aug N$, then $\sum_{k=0}^nw(c_k)\ge1$ for every cycle
$(c,v)$ of $\aug N$ with $n+1$ arcs, and
\[
\card{(S\times\nset1)}=\sum_{e\in E}w(e)\load_C(e)+\sum_{i\in S}w(i)\,\card{\{j\in S\times\nset1 : j_1=i\}}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $V=\nset g$, $E=\nset{g-1}$, let the edge $e$ have the ends $(e,e+1)$ and capacity $1$, and let
the single session go from $0$ to $g-1$. This network is simple, and its terminals are leaves. Every
vertex lies on exactly two arcs of $\aug N$, and the $g$ arcs form one cycle; a cycle of $\aug N$
that contains a vertex contains both arcs at it, so it contains every arc and has at least $g$ arcs.
Let $C$ send the unit vector of the single message along the edges $0,1,\dots,g-2$ in this order,
from $e$ to $e+1$. Every transmitted vector is known at its sender, the sink receives the unit
vector, and $\load_C(e)=1$, so the sum of the loads is $g-1$. With $w=1/g$ every cycle has weight
$(n+1)/g\ge1$, and the right side of (b) is $(g-1)/g+1/g=1$.
\end{proof}

\Cref{thm:weighted} weights the arcs of $\aug N$.

\begin{theorem}[Weighted girth bound]\label{thm:weighted}
Let $N$ be a network, $F$ a field of characteristic zero, $J$ a finite set with decidable equality,
$o\colon J\to S$ a map and $C$ a linear code for $o$ over $F$. Let $l,\gamma\colon E\sqcup S\to\R$
satisfy $l(a)>0$ and $\gamma(a)>0$ for every arc $a$, and suppose that for every cycle $(c,v)$ of
$\aug N$ with $n+1$ arcs and every $i\in\nset{n+1}$,
\[
\gamma(c_i)\le\sum_{k=0}^{n}l(c_k).
\]
Then
\[
\card J\le\sum_{e\in E}\frac{l(e)\,\load_C(e)}{\gamma(e)}+\sum_{i\in S}\frac{l(i)\,\card{\{j\in J : o(j)=i\}}}{\gamma(i)}.
\]
\end{theorem}

With one weight per arc, \cref{thm:weighted} becomes a bound by fractional covers of the cycles of
$\aug N$.

\begin{corollary}[Fractional cycle covers]\label{cor:cycle-packing}
Let $N$ be a network, $F$ a field, $J$ a finite set with decidable equality, $o\colon J\to S$ a map
and $C$ a list of transmissions with coding vectors in $F^J$. Call $w\colon E\sqcup S\to\R$ a
cover if $w(a)\ge0$ for every arc $a$ and $\sum_{k=0}^nw(c_k)\ge1$ for every cycle $(c,v)$
of $\aug N$ with $n+1$ arcs.
\begin{enumerate}[label=(\alph*)]
\item If $F$ has characteristic zero and $C$ is a linear code for $o$ over $F$, then for every cover
$w$
\[
\card J\le\sum_{e\in E}w(e)\load_C(e)+\sum_{i\in S}w(i)\,\card{\{j\in J : o(j)=i\}}.
\]
\item The inequality of (a) holds for every cover $w$ if and only if the inequality of
\cref{thm:weighted} holds for all $l,\gamma\colon E\sqcup S\to\R$ that are positive and satisfy the
cycle condition of \cref{thm:weighted}.
\end{enumerate}
\end{corollary}

The capacity forms of the two bounds are stated at the end of \cref{sec:rank-proofs}. The network
$\NBH$ of \cref{def:bh} in \cref{app:bh} is the network of Braverman and He
\cite[Section~4 and Appendix~A]{BravermanHe2026}: its graph is obtained from the point and line
incidence graph of $\mathrm{PG}(2,9)$, which has $182$ vertices, by removing a list of incidences, and
part of the removed incidences become the sessions, each between its point and its line.

\begin{theorem}[The network of Braverman and He]\label{thm:bh}
The network $\NBH$ achieves the rate $(1,1)$ over $\Fp9$. Let $K$ be a field of characteristic $3$
and $L$ a field of characteristic zero.
\begin{enumerate}[label=(\alph*)]
\item $\lcc L\NBH\le147/157$.
\item $\NBH$ achieves the rate $(2,2)$ over $K$, so $1\le\lcc K\NBH$, and
$\lcc L\NBH\le147/157<1\le\lcc K\NBH$.
\item $\flow(\NBH)\le147/157$.
\item For every field $F$ and all $k,n\in\N$ such that $\NBH$ achieves the rate $(k,n)$ over $F$, we
have $k\le n$. Hence $\lcc F\NBH\le1$ for every field $F$, and $\lcc K\NBH=1$.
\end{enumerate}
\end{theorem}

Every cycle of $\aug\NBH$ has at least $6$ arcs and some cycle has exactly $6$, and $\NBH$ has $735$
edges of capacity $1$ and $157$ sessions (\cref{lem:bh-girth}); the capacity form of \cref{thm:girth}
with $g=6$ at the end of \cref{sec:rank-proofs} gives the bound $735/(5\cdot157)=147/157$ of
\cref{thm:bh}(a).

For every prime $p$, \cref{thm:sep} separates characteristic $p$ from characteristic zero on a
family of networks that depends on $p$. The logarithm is the natural one.

\needspace{14\baselineskip}
\begin{theorem}[Separation for one prime]\label{thm:sep}
For every prime $p$ there are networks $N_k$, $k\in\N$, real numbers $\varepsilon_k$, $k\in\N$, with
$\varepsilon_k\to0$, and real numbers $c_1>0$ and $c_2$ such that for every $k\ge2$:
\begin{enumerate}[label=(\arabic*)]
\item $N_k$ is simple, $\ug{N_k}$ is connected, $\cp(e)=1$ for every edge $e$ of $N_k$, and $N_k$
has leaf terminals;
\item $c_1\,k\log k\le\log\card{V(N_k)}\le c_2\,k\log k$;
\item for every field $K$ of characteristic $p$, $\lcc K{N_k}=1$, and there is $n\in\N$ with $n>0$
such that $N_k$ achieves the rate $(n,n)$ over $K$;
\item for every field $K$ of characteristic zero, $\lcc K{N_k}\le\ofr{(3+\varepsilon_k)/(k+3)}$;
\item $\flow(N_k)\le\ofr{(3+\varepsilon_k)/(k+3)}$.
\end{enumerate}
\end{theorem}

For the networks of the proof, the bounds (4) and (5) hold with $(3+21/k)/(k+3)$, which is less than
$1$ if and only if $k\ge5$, and with $(18+\eta(k))\log\log\card{V(N_k)}/\log\card{V(N_k)}$ for some
$\eta(k)\to0$ (\cref{cor:sep-vertices}).
For $k\ge2$ the reduction of \cref{def:degree-reduction} turns the network $\Nk k$ of the proof into
a simple network $\Dr{\Nk k}$ in which every vertex lies on at most three edges, and the bounds (4)
and (5) with $(3+21/k)/(k+3)$ hold for $\Dr{\Nk k}$ as well (\cref{cor:sep-degree}).

With a smaller field the construction gives, for every prime $p$, networks $N'_k$ that have the
properties (1) and (3) of \cref{thm:sep} and satisfy the bounds (4) and (5) with
$B_k=(3+88/\log k)/(k+3)$ in place of $(3+\varepsilon_k)/(k+3)$, and for which
$\log\card{V(N'_k)}/(k\log k)\to4$ and
$B_k\log\card{V(N'_k)}/\log\log\card{V(N'_k)}\to12$ (\cref{thm:log-ratio}).

We say that a network $N$ has a \emph{scalar linear solution} over a field $F$ if it achieves the rate
$(1,1)$ over $F$; with unit capacities this is a linear code with one message per session that uses
every edge at most once. \Cref{thm:scalar} turns linear codes with several symbols per session into
scalar linear solutions of a network in which every vertex lies on at most three edges.

\needspace{14\baselineskip}
\begin{theorem}[Scalar solutions in maximum degree three]\label{thm:scalar}
Let $N$ be a network with $\cp(e)=1$ and $\tail e\ne\head e$ for every edge $e$, and let $k,n\in\N$
with $k\ge1$ and $n\ge1$. There is a network $X$ such that:
\begin{enumerate}[label=(\arabic*)]
\item $X$ is simple, $\cp(x)=1$ for every edge $x$ of $X$, $X$ has leaf terminals, and for every
vertex $v$ of $X$ at most three edges $x$ of $X$ have $\tail x=v$ or $\head x=v$;
\item $\card{S(X)}=k\card S$ and $\card{V(X)}\le11\bigl(\card V+n\card E+2k\card S\bigr)^4$;
\item if every vertex of $N$ is an end of some edge, then $\card V\le\card{V(X)}$;
\item if $\ug N$ is connected and $S\ne\emptyset$, then $\ug X$ is connected;
\item for every field $K$, if $N$ achieves the rate $(k,n)$ over $K$, then $X$ achieves the rate
$(1,1)$ over $K$;
\item $k\,\lcc KX\le n\,\lcc KN$ for every field $K$, and $k\flow(X)\le n\flow(N)$, in $\Ri$.
\end{enumerate}
\end{theorem}

In the proof, $X$ is obtained from $N$ by replacing every edge by $n$ paths of length two and every
session by $k$ sessions with private leaves, followed by the reduction of
\cref{def:degree-reduction} (\cref{sec:scalar}). \Cref{thm:scalar} applies to every loop-free
network with unit capacities and every linear code with $k$ symbols per session and at most $n$ uses of every edge; the network $X$ depends neither on the
field nor on the code, and the inequalities (6) bound all codes on $X$ over all fields and all
fractional flows on $X$. For $k=n=1$ it says that for every such $N$ there is a simple network $X$ with
unit capacities and leaf terminals, in which every vertex lies on at most three edges, with
$\card{S(X)}=\card S$ and $\card{V(X)}\le11(\card V+\card E+2\card S)^4$, such that $X$ has a scalar
linear solution over every field over which $N$ has one, $\lcc KX\le\lcc KN$ for every field $K$, and
$\flow(X)\le\flow(N)$.

\Cref{thm:sep-scalar} gives the separation for one prime on networks of maximum degree three with scalar
linear solutions over the prime field.

\needspace{16\baselineskip}
\begin{theorem}[Separation for one prime by scalar solutions in maximum degree three]\label{thm:sep-scalar}
For every prime $p$ there are networks $X_k$, $k\in\N$, such that for every $k\ge2$:
\begin{enumerate}[label=(\arabic*)]
\item $X_k$ is simple, $\ug{X_k}$ is connected, $\cp(x)=1$ for every edge $x$ of $X_k$, and $X_k$
has leaf terminals;
\item for every vertex $v$ of $X_k$ at most three edges $x$ of $X_k$ have $\tail x=v$ or $\head x=v$;
\item $6\,k\log k\le\log\card{V(X_k)}\le\bigl(186+48\log p/\log2\bigr)\,k\log k$;
\item $X_k$ achieves the rate $(1,1)$ over $\Fp p=\Z/p$;
\item for every field $K$ of characteristic $p$, $\lcc K{X_k}=1$ and $X_k$ achieves the rate $(1,1)$
over $K$;
\item for every field $K$ of characteristic zero, $\lcc K{X_k}\le\ofr{(3+1152/k)/(k+3)}$;
\item $\flow(X_k)\le\ofr{(3+1152/k)/(k+3)}$.
\end{enumerate}
\end{theorem}

In the proof of \cref{thm:sep-scalar}, $X_k$ is obtained from the network $\Nk k$ of the proof of
\cref{thm:sep} by the construction of \cref{thm:scalar} with $2e$ in place of both $k$ and
$n$, where $e$ is the exponent of \cref{lem:parameters} (\cref{sec:scalar-sep}). For these networks
the bounds (6) and (7) hold with $(3+21/k)/(k+3)$ (\cref{prop:scalar-nk}(e)).

\Cref{thm:finite-primes} separates every prescribed nonempty finite set of primes at once from
characteristic zero on a single network.

\begin{theorem}[Separation for finite sets of primes]\label{thm:finite-primes}
For every nonempty finite set $P$ of primes and every real $\delta>0$ there is a network $N$ that is
simple, has $\cp(e)=1$ for every edge $e$ and has leaf terminals, such that for every field $K$:
\begin{enumerate}[label=(\alph*)]
\item if $K$ has characteristic $p$ for some $p\in P$, then $\lcc KN=1$ and $N$ achieves the rate
$(m,m)$ over $K$ for some $m\in\N$ with $m>0$;
\item if $K$ has characteristic zero, then $\lcc KN\le\delta$.
\end{enumerate}
\end{theorem}

Let $\pr i$ be the $i$-th prime, counted from $\pr0=2$. For $P=\{\pr0,\dots,\pr{n-1}\}$ and
$\delta=(2^n)^{-1}$, \cref{thm:finite-primes} reads: for every $n\in\N$ with $n\ge1$ there is a simple
network $N$ with $\cp(e)=1$ for every edge $e$ and with leaf terminals such that
\[
\begin{aligned}
&\lcc KN=1\text{ and $N$ achieves a rate $(m,m)$ with $m>0$ over $K$}
&&\text{if $K$ has characteristic $\pr i$ for some $i<n$},\\
&\lcc KN\le(2^n)^{-1}&&\text{if $K$ has characteristic zero}.
\end{aligned}
\]

In a range of their parameters some of these statements hold trivially: for $g\le1$ the left side
of \cref{thm:girth} is $0$, so its inequality holds for every list of transmissions with coding
vectors in $F^J$, for any set $F$; if $\gamma(i)\le l(i)$ for every session $i$, the inequality of
\cref{thm:weighted} holds for all positive $l,\gamma$ and every such list without the cycle
condition; and part (b) of \cref{thm:finite-primes} for $\delta\ge1$, as well as parts (6) and (7) of
\cref{thm:sep-scalar} for $2\le k\le33$, where $(3+1152/k)/(k+3)\ge1$, hold for every network with
leaf terminals, unit capacities and at least one session, with any field in place of a field of
characteristic zero.

In maximum degree three, with scalar linear solutions, the first $n$ primes are separated from
characteristic zero by one network.

\begin{theorem}[The first $n$ primes by scalar solutions in maximum degree three]\label{thm:first-primes-scalar}
For every $n\in\N$ with $n\ge1$ there is a network $X$ that is simple, has $\cp(x)=1$ for every edge
$x$ and has leaf terminals, in which for every vertex $v$ at most three edges $x$ have $\tail x=v$ or
$\head x=v$, and with $\flow(X)\le(2^n)^{-1}$, such that for every field $K$:
\begin{enumerate}[label=(\alph*)]
\item if $K$ has characteristic $\pr i$ for some $i<n$, then $\lcc KX=1$ and $X$ achieves the rate
$(1,1)$ over $K$;
\item if $K$ has characteristic zero, then $\lcc KX\le(2^n)^{-1}$.
\end{enumerate}
\end{theorem}

\needspace{12\baselineskip}
\begin{corollary}[Finite sets of primes by scalar solutions in maximum degree three]\label{cor:primes-scalar}
For every finite set $P$ of primes and every real $\delta>0$ there is a network $X$ that is simple, has
$\cp(x)=1$ for every edge $x$ and has leaf terminals, in which for every vertex $v$ at most three edges
$x$ have $\tail x=v$ or $\head x=v$, and with $\flow(X)\le\delta$, such that for every field $K$:
\begin{enumerate}[label=(\alph*)]
\item if $K$ has characteristic $p$ for some $p\in P$, then $\lcc KX=1$ and $X$ achieves the rate
$(1,1)$ over $K$;
\item if $K$ has characteristic zero, then $\lcc KX\le\delta$.
\end{enumerate}
\end{corollary}

\begin{proof}
Apply \cref{thm:first-primes-scalar} with $n\ge1$ so large that $P\subseteq\{\pr0,\dots,\pr{n-1}\}$ and
$2^{-n}\le\delta$.
\end{proof}

\subsection{Earlier work and what is new}

\paragraph{The girth bounds.} For sessions with distinct endpoints, Liu, Li and Li prove that with
unit edge prices every finite zero-error protocol for independent messages satisfies
$\sum_eH(T_e)\ge\sum_iH(M_i)+\sum_{i:s_it_i\notin E}H(M_i)$, where $T_e$ is the joint transcript of
both directions of the edge $e$ and $M_i$ the message of the session $i$ \cite[Sections~III.A and
V.A, and Lemma~8, p.~14, inequality~(5)]{LiuLiLi2026}; their rates charge each transmission the
logarithm of the size of its alphabet \cite[Section~III.B]{LiuLiLi2026}. Their inequality counts
every message once, and a second time if its endpoints are not adjacent. \Cref{thm:girth} assumes
linear codes in characteristic zero and a lower bound $g$ on the lengths of the cycles of the
augmented multigraph, and concludes that the total load is at least $g-1$ times the number of
messages.

\paragraph{The network of Braverman and He.} Braverman and He derive the bound $147/157$ for
fractional multicommodity flow from the distance at least $5$ between the terminals of every session
\cite[Section~4]{BravermanHe2026}; their paper contains no statement about fields of characteristic
zero. Callens reports an exact rational multicommodity flow of value $147/157$ on this network
\cite[Sections~5 and 6]{Callens2026}. \Cref{thm:bh} gives the bound $147/157$ on the linear coding
capacity over every field of characteristic zero and the value $1$ over every field of
characteristic $3$.

\paragraph{Characteristic zero and routing.} Two earlier works state linear codes that are not
tied to one characteristic. The scalar instance of Zhang, Li and Li is chosen with integer
coefficients and without choosing a field \cite[Theorem~III.8]{ZhangLiLi2026}, integers being read
in a field through $\Z\to F$ \cite[Section~II-A]{ZhangLiLi2026}, and they state the region of rates
of field-linear codes over every field, finite or infinite \cite[Proposition~V.3]{ZhangLiLi2026}.
Nunley gives integer linear schedules for all-pairs exchange on graphs of bounded degree that beat
fractional routing by a factor $\Omega_\epsilon((\log N)^{1/2-\epsilon})$ and a separate construction
for a matching \cite[Theorem~1, p.~1]{Nunley2026}; the latter is turned into a simple bipartite graph
of maximum degree three with distinct leaf terminals and large girth \cite[``Leaf terminals and
girth'', p.~8]{Nunley2026}, and he states that the construction serves all permutations in
characteristic zero \cite[p.~13]{Nunley2026}. On the leaf-terminal graphs the comparison is between
the common rates of periodic schedules and of fractional routing \cite[Section~10, p.~8]{Nunley2026};
a value of the linear coding capacity of these networks is not stated there. Poole gives a Lean
certificate that for every $\epsilon>0$ some directed acyclic network of maximum degree three has a
scalar linear code of rate one over a finite field and no multicommodity flow of rate $\epsilon$
\cite{Poole2026}. The bounds in characteristic zero of
\cref{thm:bh,thm:sep,thm:sep-scalar,thm:finite-primes,thm:first-primes-scalar,thm:log-ratio} are
proved from lower bounds on the lengths of the cycles of augmented multigraphs
(\cref{thm:girth,thm:grouped}), applied to these networks or to networks from which they are built. The girth condition of \cref{thm:girth,thm:weighted} is a condition on $\aug N$: it counts
the edges added between the terminals of the sessions, so it is not a condition on the girth of $N$
alone. \Cref{thm:girth} bounds the total load by a common lower bound $g$ on the lengths of the cycles
of the augmented multigraph; it does not charge each session its own distance as in the form of the
conjecture of Li and Li in which $\sum_ec(e)\ge\sum_id_iy_i$ with the rates $y_i$ and the hop distances $d_i$
\cite[Proposition~3.3, p.~6]{LiLi2004}.

\paragraph{Certificates.} Batch \texttt{B0082} of \cite{clarelab2026math} states and proves in Lean,
for linear locally verifiable certificates (a subspace of admissible views at every vertex; every
input has an accepted certificate with correct outputs, and every accepted assignment has correct
outputs), the weighted girth bound of \cref{thm:weighted} in characteristic zero (\texttt{R0184}),
and for every prime $p$ networks with unit capacities, leaf terminals and maximum degree at most
$\bigl(p^{\ce{\log_p5}}\bigr)^2$ on which a field of characteristic $p$ certifies one symbol per
session and per edge, while in characteristic zero the certificate rate and the fractional flow rate
are at most $C_p/\log\card V$ (\texttt{R0185}). A certificate is a globally consistent assignment
that the vertices check; a linear code computes every transmission from what its sender has received
before.

\paragraph{The separation for one prime.} The networks $N_k$ of \cref{thm:sep} are built from the
graphs $D(k,q)$ of Lazebnik and Ustimenko in the coordinates of the graph $\Lambda_{k,q}$ of Xu,
Cheng and Tang \cite[p.~2, equation~(1)]{XuChengTang2022}, who attribute its isomorphism with
$D(k,q)$ to Cheng, Chen and Tang \cite{ChengChenTang2014}. Lazebnik, Ustimenko and Woldar state that
for odd $k$ the girth of $D(k,q)$ is at least $k+5$
\cite[Proposition~2.1\,(iii)]{LazebnikUstimenkoWoldar1995}, with the proof in
\cite[Theorem~3.3]{LazebnikUstimenko1995}; \cref{thm:lu-girth} proves the bound
$2\fl{(k+1)/2}+4$ for $k\ge2$ in these coordinates. In characteristic $2$ and for odd $k\ge3$, the
graph $\LU{\Fp q}k$ of \cref{def:lu}, with its left vertices as the lines and its right vertices as
the points of Network v0.1 \cite[Section~1, p.~2]{NetworkV01}, is the graph used there, and the
numbers $s$, $q$ and $D$ of \cref{lem:parameters} are those chosen there.

Network v0.1 constructs connected simple bipartite networks of maximum degree three with unit
capacities, distinct terminal leaves and physical girth at least $n^\beta$ that have a binary linear
code of rate $1$ and fractional routing rate smaller by the factor
$\Omega_{\epsilon,\beta}(\log n/(\log\log n)^{1/2+\epsilon})$, using the bound on Fourier circuits of
\cite{OpenAI2026fourier}, and by the factor $\Omega_\beta(\log n/\log\log n)$ without it
\cite[Theorem~1, p.~1, and Section~7, p.~8]{NetworkV01}. Its mixed basis with the inverse of bounded
degree \cite[Section~2]{NetworkV01}, interpolation through hubs \cite[Section~3 and
Appendix~A]{NetworkV01} and the expansion into binary circuits with copying trees and leaf terminals
\cite[Section~7]{NetworkV01} are antecedents of the code of \cref{sec:achievability} and of
\cref{def:degree-reduction}. The networks $N_k$ use two triangular demand regions where Network v0.1
deletes one rectangular block, an explicit inverse of the Gram matrix and one construction for every
prime $p$, and \cref{thm:sep} bounds their linear coding capacity in characteristic zero; Network
v0.1 states nothing on characteristic zero. On networks of maximum degree three,
\cref{thm:sep-scalar} gives, for every prime $p$ and networks with a scalar linear solution over
$\Fp p$, the upper bound of order $1/k$ for linear coding in characteristic zero.

\paragraph{The separation for several primes.} \Cref{thm:finite-primes} separates every prescribed
nonempty finite set of primes from characteristic zero at once; it says nothing on the other positive
characteristics. \Cref{thm:first-primes-scalar,cor:primes-scalar} give such networks of maximum
degree three with scalar linear solutions, on which the fractional flow rate is also at most
$(2^n)^{-1}$, respectively $\delta$. The results of Connelly and Zeger and of Das and Rai quoted
above concern directed networks and finite fields. The flow bound that \cref{thm:finite-primes}
amplifies is a bound on non-commutative rank (\cref{def:flowbound}). Like the graph tensor of
Braverman, Garg and Schvartzman, the amplification of \cref{sec:amplification} uses many copies of a
network, replaces edges by sessions of another network and controls unwanted paths by a bipartite
graph of high girth \cite[Section~1, pp.~3--5, and Section~3]{BravermanGargSchvartzman2017}; what it
carries through is the bound on non-commutative rank (\cref{thm:flow-recursion}).

\subsection{Outline of the proof}

\paragraph{Codes as circulations and determinants.} \Cref{sec:circulation} propagates the decoding
equations of a linear code backwards along its list: causality and decoding are linear relations
among the coding vectors, and inverting them along the order of the list gives a family $M$ of
$J\times J$ matrices on the arcs of $\aug N$ whose divergence vanishes at every vertex, with
$\rank M(e)\le\load_C(e)$ on every edge $e$ and $M(i)$ the projection onto the coordinates of the
messages of the session $i$ (\cref{thm:code-circulation}); in characteristic zero the circulation is
moved to the complex numbers (\cref{lem:complex}). \Cref{sec:rank} bounds such a circulation by two
determinant estimates. Call a family of pairs $(R_a,L_a)$ of positive semidefinite matrices feasible
if $\abs{\ct x\,l(a)M(a)\,y}^2\le\hf{R_a}x\,\hf{L_a}y$ for every arc $a$ and all $x,y$
(\cref{def:feasible}), and let $R=\sum_aR_a$ and $L=\sum_aL_a$. If $\sum_{a\in A_0}l(a)M(a)$ is a
diagonal matrix $\diag(d)$ with $d_j>0$, as it is for the set $A_0$ of sessions, then every feasible
family has
\[
\re\det R\cdot\re\det L\ge\Bigl(\prod_jd_j\Bigr)^2.
\]
In the other direction, write $R=G\ct G$ and $L=H\ct H$ and normalise
$B(a)=G^{-1}M(a)(\ct H)^{-1}$. The cycle condition, through a potential on the vertices
(\cref{prop:potential}), bounds every normalised matrix $l(a)B(a)$ by $l(a)/\gamma(a)$, so $(R_a,L_a)$
may be replaced by $l(a)/\gamma(a)$ times the projections onto the ranges of $B(a)$ and
$\ct{B(a)}$, carried back by $G$ and $H$. Their traces are at most $\rank M(a)$, and the inequality
between the arithmetic and the geometric mean of the eigenvalues gives a feasible family with
\[
\re\det R'\cdot\re\det L'\le q^2\,\re\det R\cdot\re\det L,\qquad
q=\Bigl(\frac1{\card J}\sum_a\frac{l(a)}{\gamma(a)}\rank M(a)\Bigr)^{\card J}.
\]
If $q<1$, iteration contradicts the lower bound; so
$\card J\le\sum_al(a)\rank M(a)/\gamma(a)$ (\cref{thm:rank-inequality}), which gives
\cref{thm:weighted,thm:girth}. Positive semidefiniteness is where characteristic zero enters.

\paragraph{Interpolation in characteristic $p$.} The network $\Nk k$ of \cref{sec:construction} starts
from a graph $\LU Fk$ of large girth (\cref{thm:lu-girth}) over the field $F$ with $s^2$ elements,
$s$ a power of $p$ close to $k^3$, and turns a large set of its edges, chosen by the colours of
their ends, into sessions; every cycle of the augmented multigraph of the contracted network
$\Ncore k$ still has at least $k+4$ arcs (\cref{prop:core-girth}(d)), so \cref{thm:girth} bounds the
linear coding capacity in characteristic zero (\cref{sec:separation}). In characteristic $p$,
\cref{sec:achievability} gives every base vertex a polynomial map on which the two ends of every
base edge agree. Its coordinates come from a matrix $T(c)$ of twisted monomials $(z^s)^u(c-z)^v$
with triangular shifts $c$, and the Gram identity $\tp{T(c)}\,T(c)=K$ does not depend on $c$: the
sum over $z\in F^d$ can be taken one coordinate at a time from the last, since each shift depends
only on earlier coordinates, and $\sum_{z\in F}(z^s)^u(c-z)^v$ does not depend on $c$ when $s$ is a
power of $p$ and $\card F=s^2$ (\cref{lem:power-sums,prop:gram}). So $P\,\tp{T(c)}$, with $P$ the
explicit inverse of $K$, inverts every $T(c)$. The bivariate extension $\mathcal X$ vanishes on the
square of colours $a,b$ with $A\le a,b<A+D$ (\cref{prop:extension}(b)). Because of this zero corner,
the values of $\mathcal X$ at the interpolation nodes of the rows and columns of these colours are
values of middle vertices at early colours or zero, so one interpolation puts these rows and columns
into the span $H$ that the hub receives, and a second one, whose nodes then all carry values in $H$,
puts every middle row and column into $H$ (\cref{prop:vertex-functions}(e)). \Cref{thm:scalar-code}
orders these steps into a causal schedule with one transmission per edge. \Cref{sec:smallfield}
repeats the construction with a smaller field and proves \cref{thm:log-ratio}.

\paragraph{Maximum degree three.} \Cref{sec:degree} replaces every vertex that is not a terminal by a
gadget of ports, paths and links, and if the terminals are leaves every vertex of the reduced network
lies on at most three edges (\cref{def:degree-reduction,prop:dr-structure}). A causal and
decoding edge schedule (\cref{lem:edge-schedule}), such as the code of \cref{thm:scalar-code}, passes to the
reduced network: every edge of a gadget carries zero, a copy of an incoming vector or a partial sum
of incoming vectors, that is, a linear form in what its sender has received, and a strict timing
inequality makes the copies and partial sums causal (\cref{prop:dr-code}). Contracting the gadgets
maps codes and flows of the reduced network to codes and flows of the original one
(\cref{prop:contraction}), so for capacities at least $1$ the reduction increases neither the linear
coding capacity over any field nor the fractional flow rate (\cref{cor:degree-reduction}); this is
what carries the bounds in characteristic zero to maximum degree three (\cref{cor:sep-degree}).
\Cref{sec:scalar} first splits every edge into $n$ paths of length two and every session into $k$
sessions with private leaves, so that a linear code with at most $n$ uses of every edge becomes an
edge schedule with one transmission per edge (\cref{prop:split-code}); codes and flows contract back
with the factors $n$ and $k$ (\cref{prop:split-upper}). This proves
\cref{thm:scalar,thm:sep-scalar,thm:first-primes-scalar}. \Cref{sec:models} forwards unit vectors
along the walks of a fractional flow, which gives \cref{prop:flow-capacity} and with it every bound
on the flow rate from the bound on the linear coding capacity over $\Q$, and pipelines copies of a
linear code into rounds (\cref{prop:round}).

\paragraph{Several primes.} \Cref{sec:grouped} replaces the rank of the session matrices by the
non-commutative rank of a family (\cref{def:ncrank}) and allows the arcs of several copies of a
multigraph to be grouped; the grouped inequality (\cref{thm:grouped}) keeps the determinant
contraction and gives the flow bound (\cref{def:flowbound}), which bounds the linear coding capacity
in characteristic zero (\cref{prop:flowbound-capacity}). \Cref{sec:amplification} shows that the
flow bound contracts when the segments of a subdivided outer network are replaced by sessions of
copies of an inner network glued along a labelling by a finite group of large girth
(\cref{thm:flow-recursion}), iterates this step from a base network for each prime
(\cref{thm:base-network,thm:amplification}), glues one network for each prime of $P$ into a single
network along a gluing graph of large girth (\cref{thm:join-flow,prop:join-code}) and proves
\cref{thm:finite-primes}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0073}{\texttt{B0073}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revB/batches/B0079}{\texttt{B0079}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}),
\href{https://github.com/clareLab/math/tree/\revC/batches/B0083}{\texttt{B0083}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revD/batches/B0126}{\texttt{B0126}} (commit
\href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:girth,thm:weighted,thm:sep} are the results \texttt{R0154}, \texttt{R0155} and
\texttt{R0157} of \texttt{B0073} and \cref{thm:bh} contains the result \texttt{R0156} of \texttt{B0073},
the form of \cref{thm:finite-primes} for the first $n$ primes is the result \texttt{R0178} of
\texttt{B0079}, \cref{cor:sep-degree} contains, for the networks of its proof, the result
\texttt{R0187} of \texttt{B0083}, and
\cref{thm:sep-scalar}, \cref{thm:scalar}, \cref{thm:first-primes-scalar}, \cref{prop:round} and
\cref{thm:log-ratio} are, in this order, the results \texttt{R0301} to \texttt{R0305} of
\texttt{B0126}, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0017/lean}{\texttt{papers/P0017/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0017/lean-primes}{\texttt{papers/P0017/lean-primes}},
\href{https://github.com/yifen9/math/tree/main/papers/P0017/lean-degree}{\texttt{papers/P0017/lean-degree}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0017/lean-scalar}{\texttt{papers/P0017/lean-scalar}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement; a
definition that the development encodes in the hypotheses of its theorems is listed with those
theorems, and the networks $\Nk k$ are formalised with the bijection $\lambda$ that
\cref{def:network-k} fixes.

\section{Networks and linear codes}\label{sec:defs}

This section fixes the model of undirected networks and linear codes in which all results are
stated, and the multicommodity flows with which linear codes are compared. The network $\NBH$ of
Braverman and He is defined in \cref{app:bh}.

\subsection{Conventions}

We write $\N=\{0,1,2,\dots\}$, and for $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$. Subtraction of
natural numbers is truncated: for $a,b\in\N$ we write $a\tm b=\max(a-b,0)$, and a difference of
natural numbers in a statement in $\N$ is truncated in this way. Division of natural numbers in a
statement in $\N$ is division with remainder, $\fl{a/b}$ for $b>0$, and $a/0=0$. In a field,
including $\R$, we use $0^{-1}=0$. The extended half-line $\Ri$ carries its usual order and the
operations of the extended nonnegative reals, in particular $0\cdot\infty=0$, $0/0=0$ and
$a/0=\infty$ for $a>0$; suprema in $\Ri$ of empty sets are $0$. A real number $r\ge0$ is also read as
an element of $\Ri$, and for every $r\in\R$ the element $\ofr r$ of $\Ri$ is the positive part of $r$.
For a finite set $X$, $\card X$ is its number of elements. For a statement $\Phi$, $\ind\Phi$ is $1$
if $\Phi$ holds and $0$ otherwise.

For a set $J$ and a field $F$, $F^J$ is the $F$-vector space of all maps $J\to F$, and for
$j\in J$, $\unit j\in F^J$ is the map with $\unit j(j)=1$ and $\unit j(j')=0$ for $j'\ne j$. A
list is a finite sequence $\langle t_0,\dots,t_{T-1}\rangle$; $l_1\,l_2$ is the concatenation of
the lists $l_1$ and $l_2$, and $t\in l$ means that $t$ is an entry of $l$. A field $K$ has
characteristic $p$, for a prime $p$, if for every $n\in\N$ the element $n\cdot1$ of $K$ is $0$
exactly when $p$ divides $n$, and characteristic zero if the map $\N\to K$, $n\mapsto n\cdot1$, is
injective. For $i\in\N$, $\pr i$ is the $i$-th prime in increasing order, counted from $0$, so that
$\pr0=2$ and $\pr1=3$. For a prime $p$ and $n\ge1$, $\GF pn$ is the splitting field of $X^{p^n}-X$
over $\Fp p=\Z/p$; it has $p^n$ elements, and we write $\Fp9$ for $\GF32$.

The vertex, edge and session sets of networks, the index sets $J$ of messages, and the vector spaces
$X$, $Y$ of \cref{def:flowbound} are sets of one fixed universe of sets. Fields are sets of a second
fixed universe, which may be chosen arbitrarily; a statement about every field, or about every field
of a given characteristic, ranges over the fields of this universe, and the theorems of this paper
hold for every choice of it.

A matrix is an array of entries indexed by the pairs of elements of two sets. Every matrix product
that sums over an index set, and every rank, trace and determinant below, concerns finite index
sets. For a complex matrix $Z$, $\ct Z$ is its conjugate transpose and $\tp Z$ its transpose. For
$x,y\in\C^n$ we write $\ct xy=\sum_i\overline{x_i}\,y_i$ and $\nrm x^2=\ct xx$. A square complex
matrix $R$ is positive semidefinite, $R\psd0$, if $\ct R=R$ and $\ct xRx$ is a nonnegative real
number for every $x$.

\subsection{Networks}

\begin{definition}[Network]\label{def:network}
A \emph{network} $N$ consists of finite sets $V$ of \emph{vertices}, $E$ of \emph{edges} and $S$ of
\emph{sessions}, each with decidable equality, a map $\Ends\colon E\to V\times V$, a map
$\cp\colon E\to\N$ of \emph{capacities}, and maps $\src,\snk\colon S\to V$. We write
$\Ends(e)=(\tail e,\head e)$. When several networks occur we write $V(N)$, $E(N)$, $S(N)$,
$\Ends_N$, $\cp_N$, $\src_N$ and $\snk_N$. The session $i$ is a demand of $\snk(i)$ for messages
held at $\src(i)$; $\src(i)$ and $\snk(i)$ are the \emph{terminals} of $i$.
\begin{enumerate}[label=(\alph*)]
\item $N$ is \emph{simple} if $\tail e\ne\head e$ for every edge $e$, and $e=f$ for all edges $e,f$
with $\Ends(e)=\Ends(f)$ or $\Ends(e)=(\head f,\tail f)$.
\item The \emph{underlying graph} $\ug N$ is the simple graph on $V$ in which $u$ and $w$ are
adjacent if $u\ne w$ and some edge $e$ has $\Ends(e)=(u,w)$ or $\Ends(e)=(w,u)$. It is
\emph{connected} if $V$ is nonempty and any two vertices are joined by a walk in $\ug N$.
\item A vertex $v$ is a \emph{leaf} if exactly one edge $e$ has $\tail e=v$ or $\head e=v$.
\item $N$ has \emph{leaf terminals} if $\src$ and $\snk$ are injective, $\src(i)\ne\snk(j)$ for all
sessions $i,j$, and $\src(i)$ and $\snk(i)$ are leaves for every session $i$.
\end{enumerate}
The \emph{augmented multigraph} $\aug N$ has the vertex set $V$, the arc set $E\sqcup S$ and the map
$\augends\colon E\sqcup S\to V\times V$ with $\augends(e)=\Ends(e)$ for $e\in E$ and
$\augends(i)=(\src(i),\snk(i))$ for $i\in S$. For arbitrary sets $V'$, $A$ and a map
$\varepsilon\colon A\to V'\times V'$, a \emph{cycle} of $\varepsilon$ with $n+1$ arcs, $n\in\N$, is a
pair of injective maps $c\colon\nset{n+1}\to A$ and $v\colon\nset{n+1}\to V'$ such that
\[
\varepsilon(c_i)=(v_i,v_{i+1})\quad\text{or}\quad\varepsilon(c_i)=(v_{i+1},v_i)\qquad\text{for every }i\in\nset{n+1},
\]
with $i+1$ taken modulo $n+1$. For $g\in\N$, \emph{every cycle of $\varepsilon$ has at least $g$
arcs} if $g\le n+1$ for every cycle $(c,v)$ of $\varepsilon$ with $n+1$ arcs. A cycle of $\aug N$
is a cycle of $\augends$.

\emph{Graph networks.} A \emph{graph network} $N$ consists of a finite set $V$ with decidable
equality, a simple graph $G$ on $V$, a finite set $S$ of sessions with decidable equality, and maps
$\src,\snk\colon S\to V$, the \emph{source} and the \emph{sink}. For a simple graph $H$, a
\emph{cycle} of $H$ of length $L$ is a sequence of vertices $c_0,\dots,c_L$ with $L\ge3$, $c_L=c_0$,
$c_0,\dots,c_{L-1}$ distinct and $c_i$ adjacent to $c_{i+1}$ for $i<L$; $\egirth(H)$ is the least
length of a cycle of $H$, in $\N\cup\{\infty\}$, and $\infty$ if $H$ has no cycle.
\end{definition}

Edges are undirected: the order of $\Ends(e)$ is a reference orientation, and an edge can be used in
both directions (\cref{def:code}). Loops, that is edges $e$ with $\tail e=\head e$, and distinct
edges with the same ends are allowed. A loop at $v$ counts as one edge in the definition of a leaf. The underlying graph
discards loops and identifies parallel edges, while the augmented multigraph keeps both: a cycle of
$\aug N$ with one arc is an edge or a session whose two ends coincide, and a cycle with two arcs consists of two distinct arcs joining the
same two distinct vertices. A graph network has neither loops nor parallel edges.

Ring homomorphisms preserve the identity, and equality on index sets is decided classically where needed.

\subsection{Linear codes}

\begin{definition}[Linear code, load, rate, scheduled code]\label{def:code}
Let $N$ be a network, $F$ a field and $J$ a set with decidable equality. A \emph{transmission} is a
triple $t=(\edge t,\fwd t,\vect t)$ of an edge $\edge t\in E$, a direction
$\fwd t\in\{\tru,\fls\}$ and a \emph{coding vector} $\vect t\in F^J$. Its \emph{sender} and
\emph{receiver} are
\[
\snd t=\begin{cases}\tail(\edge t)&\text{if }\fwd t=\tru,\\ \head(\edge t)&\text{if }\fwd t=\fls,\end{cases}
\qquad
\rcv t=\begin{cases}\head(\edge t)&\text{if }\fwd t=\tru,\\ \tail(\edge t)&\text{if }\fwd t=\fls.\end{cases}
\]
For a map $o\colon J\to S$, called the \emph{owner} map, a list $l$ of transmissions and a vertex
$v$, the \emph{knowledge} of $v$ after $l$ is the subspace
\[
\Kn olv=\spn_F\bigl(\{\unit j : j\in J,\ \src(o(j))=v\}\cup\{\vect t : t\in l,\ \rcv t=v\}\bigr)
\subseteq F^J.
\]
A list $C$ of transmissions is a \emph{linear code} for $o$ if
\begin{enumerate}[label=(\alph*)]
\item for all lists $l_1,l_2$ of transmissions and every transmission $t$ with
$C=l_1\,\langle t\rangle\,l_2$, $\vect t\in\Kn o{l_1}{\snd t}$, and
\item $\unit j\in\Kn oC{\snk(o(j))}$ for every $j\in J$.
\end{enumerate}
For a list $C$ of transmissions and an edge $e$, the \emph{load} $\load_C(e)$ is the number of
entries $t$ of $C$, counted with multiplicity, with $\edge t=e$.

\emph{Rate.} For $k,n\in\N$, the network $N$ \emph{achieves the rate $(k,n)$ over $F$} if there is
a linear code $C$ for the owner map $S\times\nset k\to S$, $(i,a)\mapsto i$, with $J=S\times\nset k$,
such that $\load_C(e)\le\cp(e)\,n$ for every edge $e$. The \emph{linear coding capacity} of $N$ over
$F$ is
\[
\lcc FN=\sup\Bigl\{\frac kn : k,n\in\N,\ n>0,\ N\text{ achieves the rate }(k,n)\text{ over }F\Bigr\}\in\Ri.
\]

\emph{Scheduled codes.} Let $N$ be a graph network with graph $G$ and $h\in\N$. For a set $I$, maps
$\rho\colon I\to V$, $\tau\colon I\to\N$ and $\kappa\colon I\to F^{S\times\nset h}$, a vertex $v$
and $n\in\N$ let
\[
\Kt vn=\spn_F\bigl(\{\unit{(i,a)} : (i,a)\in S\times\nset h,\ \src(i)=v\}\cup\{\kappa(t) : t\in I,\ \rho(t)=v,\ \tau(t)<n\}\bigr),
\]
where $\rho$, $\tau$ and $\kappa$ are understood from the context. For $b\in\N$, a \emph{scheduled
code} of $N$ over $F$ with \emph{total usage at most $b$ per edge} and $h$ messages per session, briefly an element of
$\SC FNbh$, consists of a finite set $I$ and maps $\sigma,\rho\colon I\to V$ (sender and receiver),
$\tau\colon I\to\N$ (time) and $\kappa\colon I\to F^{S\times\nset h}$ (coefficients) such that
\begin{enumerate}[label=(\alph*)]
\item $\sigma(t)$ and $\rho(t)$ are adjacent in $G$ for every $t\in I$,
\item $\kappa(t)\in\Kt{\sigma(t)}{\tau(t)}$ for every $t\in I$,
\item for every session $i$ and every $a\in\nset h$ there is $n\in\N$ with
$\unit{(i,a)}\in\Kt{\snk(i)}n$, and
\item for all $u,w\in V$ at most $b$ elements $t\in I$ satisfy $\{\sigma(t),\rho(t)\}=\{u,w\}$.
\end{enumerate}
\end{definition}

The index $j\in J$ stands for one message symbol, a coordinate of $F^J$, of the session $o(j)$; the
unit vector $\unit j$ is known at the source of that session. In the operational reading $J$ is
finite, and for message symbols $x\in F^J$ the transmission $t$ carries the single field symbol
$\sum_{j\in J}\vect t(j)\,x_j$. Condition (a) of a linear code is
causality: every transmitted vector is a linear combination of the unit vectors of the messages held
at its sender and of the vectors received there earlier in the list. Condition (b) is decoding.
Decoding by arbitrary functions of the received symbols gives nothing more: if $J$ is finite,
$c_i\in F^J$ for $i$ in a set $I$, $j\in J$, and some map $g\colon F^I\to F$ satisfies
$g\bigl((\sum_{l\in J}c_i(l)x_l)_{i\in I}\bigr)=x_j$ for every $x\in F^J$, then
$\unit j\in\spn_F\{c_i:i\in I\}$.
The load counts the transmissions on $e$ in both directions together, so a code of rate $(k,n)$ delivers
$k$ symbols of every session while each edge carries at most $\cp(e)\,n$ symbols over the whole
code. When we say that the value $1$ of $\lcc FN$ is \emph{attained}, we mean that $N$ achieves a
rate $(n,n)$ over $F$ for some $n>0$. In a scheduled code every transmission has a time, and the
usage bounds the number of all transmissions between two vertices, whatever their times.

\subsection{Multicommodity flows}

\begin{definition}[Fractional multicommodity flow]\label{def:flow}
Let $N$ be a network. For $f\colon E\times\{\tru,\fls\}\to\R$ and $v\in V$ let
\[
\netout(f,v)=\sum_{e\in E}\bigl(f(e,\tru)-f(e,\fls)\bigr)\bigl(\ind{\tail e=v}-\ind{\head e=v}\bigr).
\]
For $r\in\R$, a \emph{multicommodity flow of rate $r$} is a family $(f_i)_{i\in S}$ of maps
$f_i\colon E\times\{\tru,\fls\}\to\R$ such that $f_i(e,b)\ge0$ for all $i,e,b$,
$\sum_{i\in S}\bigl(f_i(e,\tru)+f_i(e,\fls)\bigr)\le\cp(e)$ for every edge $e$, and
\[
\netout(f_i,v)=r\,\ind{v=\src(i)}-r\,\ind{v=\snk(i)}\qquad\text{for all }i\in S\text{ and }v\in V.
\]
The \emph{fractional multicommodity flow rate} of $N$ is
\[
\flow(N)=\sup\{r : r\in\R,\ r\ge0,\ \text{there is a multicommodity flow of rate }r\}\in\Ri.
\]
\end{definition}

Here $f_i(e,\tru)$ is the flow of session $i$ on $e$ from $\tail e$ to $\head e$ and $f_i(e,\fls)$
the flow in the opposite direction; both directions share the capacity of $e$.

If $V$ is empty, then $E$ and $S$ are empty. If $\src(i)=\snk(i)$ for every session $i$, in particular
if $S$ is empty, then $N$ achieves every rate $(k,n)$ over every field $F$, $\lcc FN=\infty$ and
$\flow(N)=\infty$. Every network achieves the rate
$(0,n)$ over every field, for every $n\in\N$; and $N$ achieves a rate $(k,0)$ over a field $F$ if
and only if $k=0$ or $\src(i)=\snk(i)$ for every session $i$.

\section{Leaf cuts, changes of field and contraction}\label{sec:codetools}

This section collects three operations on linear codes that the later sections use. When $N$ has
leaf terminals, all capacities are $1$ and there is a session, every rate $(k,n)$ that $N$ achieves
satisfies $k\le n$, which gives the value $1$ of the linear coding capacity in
\cref{sec:separation,sec:amplification}, and the fractional flow rate is at most $1$
(\cref{prop:leaf-cut}). Codes move between fields along ring homomorphisms and by restriction of
scalars (\cref{prop:change-field}), which carries the code of \cref{sec:achievability} to every field
of characteristic $p$. Contracting edges and identifying vertices maps codes to codes and flows to
flows (\cref{prop:contraction}), which relates the networks $\Nk k$ to their cores in
\cref{sec:construction} and a network to its reduction to maximum degree three in \cref{sec:degree}.

Throughout, $N$ is a network with vertex, edge and session sets $V$, $E$, $S$. For a list $L$ and a map $h$
from its entries to lists, $\bigl(h(x)\bigr)_{x\in L}$ denotes the concatenation of the lists $h(x)$
in the order of the entries $x$ of $L$. For $k\in\N$, the owner map on $S\times\nset k$ is
$(i,a)\mapsto i$, and knowledge in $F^{S\times\nset k}$ is taken for this owner map. In every network,
if every entry of a list $l$ is an entry of a list $l'$, then $\Kn olv\subseteq\Kn o{l'}v$ for every
owner map $o$ and every vertex $v$, since every generator of the first space is a generator of the second.

\subsection{Leaf cuts}

\begin{proposition}[Leaf cut]\label{prop:leaf-cut}
Let $\cp(e)=1$ for every edge $e$ of $N$, let $i\in S$ be a session and $K$ a field. In (a), (b),
(c) and (e), assume that $N$ has leaf terminals.
\begin{enumerate}[label=(\alph*)]
\item If $N$ achieves the rate $(k,n)$ over $K$, then $k\le n$.
\item $\lcc KN\le1$.
\item If $n>0$ and $N$ achieves the rate $(n,n)$ over $K$, then $\lcc KN=1$.
\item Assume, in place of leaf terminals, that $\src(j)\ne\snk(j')$ for all sessions $j,j'$ and that
$\snk(i)$ is a leaf. If $N$ achieves the rate $(k,n)$ over $K$, then $k\le n$; and $\lcc KN\le1$.
\item $\flow(N)\le1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(d) Let $C$ be a linear code with $\load_C(e)\le n$ for every edge $e$, and $e_0$ the one edge at the
leaf $\snk(i)$. As no session has source $\snk(i)$, $\Kn{}C{\snk(i)}$ lies in the span of the coding vectors
of the at most $\load_C(e_0)\le n$ entries of $C$ on $e_0$, and by decoding it contains the $k$
linearly independent vectors $\unit{(i,a)}$; so $k\le n$, and $\lcc KN\le1$. Leaf terminals give the
hypotheses of (d), hence (a) and (b), and (c) follows from (b) since $n/n=1$ is a value of the supremum.

(e) Let $(f_j)_{j\in S}$ be a multicommodity flow of rate $r$ and $e_0$ the one edge at the leaf
$\src(i)$. As $\src(i)\ne\snk(i)$, $r=\netout(f_i,\src(i))$ is $f_i(e_0,\tru)-f_i(e_0,\fls)$ times
a factor in $\{-1,0,1\}$, so by nonnegativity and the capacity condition
$r\le f_i(e_0,\tru)+f_i(e_0,\fls)\le\cp(e_0)=1$.
\end{proof}

\subsection{Changes of field}

\begin{proposition}[Change of field]\label{prop:change-field}
Let $F$, $F'$ be fields and $k,m,n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\sigma\colon F\to F'$ is a ring homomorphism and $N$ achieves the rate $(k,n)$ over $F$,
then $N$ achieves the rate $(k,n)$ over $F'$.
\item If $F$ is an $F'$-algebra with a basis $b=(b_0,\dots,b_{m-1})$ over $F'$ and $N$ achieves the
rate $(k,n)$ over $F$, then $N$ achieves the rate $(km,nm)$ over $F'$.
\item Let $p$ be a prime, $F$ a field that is a $\Z/p$-algebra with a basis of $m$ elements over
$\Z/p$, and suppose that $N$ achieves the rate $(1,1)$ over $F$. Then $N$ achieves the rate $(m,m)$
over every field $K$ of characteristic $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
All three parts come from one construction, in which $m\in\N$ is arbitrary. Let $k'\in\N$ and let
$\Phi_0,\dots,\Phi_{m-1}\colon F^{S\times\nset k}\to F'^{S\times\nset{k'}}$ be maps. For a transmission
$t$ over $F$ let $\mathrm{ex}_\Phi(t)$ be the list of the transmissions
$(\edge t,\fwd t,\Phi_\alpha(\vect t))$ for $\alpha=0,1,\dots,m-1$, and for a list $C$ let
$C^\Phi=\bigl(\mathrm{ex}_\Phi(t)\bigr)_{t\in C}$. For every $\alpha\in\nset m$ assume
\begin{enumerate}[label=(\roman*)]
\item $\Phi_\alpha(x+y)=\Phi_\alpha(x)+\Phi_\alpha(y)$ and $\Phi_\alpha(0)=0$ for all
$x,y\in F^{S\times\nset k}$;
\item $\Phi_\alpha(cx)\in\spn_{F'}\{\Phi_\beta(x):\beta\in\nset m\}$ for all $c\in F$ and
$x\in F^{S\times\nset k}$;
\item $\Phi_\alpha(\unit{(i,a)})\in\spn_{F'}\{\unit{(i,a')}:a'\in\nset{k'}\}$ for all $i\in S$ and
$a\in\nset k$;
\end{enumerate}
and assume moreover
\begin{enumerate}[label=(\roman*),start=4]
\item $\unit{(i,a')}\in\spn_{F'}\{\Phi_\beta(\unit{(i,a)}):(a,\beta)\in\nset k\times\nset m\}$ for
all $i\in S$ and $a'\in\nset{k'}$.
\end{enumerate}
We show that if $N$ achieves the rate $(k,n)$ over $F$, then it achieves $(k',nm)$ over $F'$.

Let $C$ be a linear code over $F$ for $S\times\nset k$ with $\load_C(e)\le\cp(e)\,n$. For every list
$l$, vertex $v$ and $\alpha$, $\Phi_\alpha$ maps $\Kn{}lv$ into $\Kn{}{l^\Phi}v$: the set of $x$
with $\Phi_\beta(x)\in\Kn{}{l^\Phi}v$ for all $\beta$ is an $F$-subspace by (i) and (ii), and it
contains the source generators by (iii) and every received $\vect t$, since
$(\edge t,\fwd t,\Phi_\alpha(\vect t))$ is an entry of $l^\Phi$ with the receiver of $t$. For
causality, an induction on $C$ shows that the part of $C^\Phi$ before an entry of
$\mathrm{ex}_\Phi(t)$, where $C=a_1\langle t\rangle a_2$, contains $a_1^\Phi$; that entry has the
sender of $t$, so causality of $C$, the mapping property and monotonicity of knowledge give
causality of $C^\Phi$. Decoding follows from the mapping property and (iv), and since
$\mathrm{ex}_\Phi(t)$ consists of $m$ transmissions on $\edge t$ and load is additive under
concatenation, $\load_{C^\Phi}(e)=m\load_C(e)\le\cp(e)\,nm$.

(a) Take $m=1$, $k'=k$ and $\Phi_0(x)=\sigma\circ x$: (i) and (ii) hold since $\sigma$ is a ring
homomorphism, with $\Phi_0(cx)=\sigma(c)\Phi_0(x)$, and (iii), (iv) since
$\Phi_0(\unit{(i,a)})=\unit{(i,a)}$.

(b) For $z\in F$ let $z_\alpha\in F'$ be its coordinate at $b_\alpha$, let
$\varphi\colon\nset k\times\nset m\to\nset{km}$ be the bijection $(a,\beta)\mapsto\beta+ma$, and take
$k'=km$ and $\Phi_\alpha=R_\alpha$, where
\[
R_\alpha(x)\bigl(i,\varphi(a,\beta)\bigr)=\bigl(x(i,a)\,b_\beta\bigr)_\alpha
\qquad(x\in F^{S\times\nset k}).
\]
Condition (i) holds since multiplication by $b_\beta$ and the coordinates are additive. Expanding
$y=\sum_\beta y_\beta b_\beta$ gives $(cy)_\alpha=\sum_\beta y_\beta\,(c\,b_\beta)_\alpha$, where
$\bigl((c\,b_\beta)_\alpha\bigr)_{\alpha,\beta}$ is the matrix of multiplication by $c$ in the basis $b$; hence
$R_\alpha(cx)=\sum_\beta(c\,b_\beta)_\alpha\,R_\beta(x)$, which is (ii); and $(b_\beta)_\alpha=1$ for
$\beta=\alpha$ and $0$ otherwise gives $R_\alpha(\unit{(i,a)})=\unit{(i,\varphi(a,\alpha))}$, which
is (iii) and, as $\varphi$ is onto, (iv).

(c) By (b) with $F'=\Z/p$ and $k=n=1$, $N$ achieves the rate $(m,m)$ over $\Z/p$, and (a) along the
ring homomorphism $\Z/p\to K$ gives it over $K$.
\end{proof}

\subsection{Contraction}

\begin{proposition}[Contraction of codes and flows]\label{prop:contraction}
Let $N$, $N'$ be networks, $F$ a field, $J$ a set, $\bot$ an element that is not an edge of $N'$,
$\phi\colon E(N)\to E(N')\sqcup\{\bot\}$ and $\psi\colon V(N)\to V(N')$. For a transmission $t$ of
$N$ with coding vector in $F^J$, let $\phi_*(t)$ be the one-entry list
$\langle(e',\fwd t,\vect t)\rangle$ if $\phi(\edge t)=e'\in E(N')$ and the empty list if
$\phi(\edge t)=\bot$, and for a list $C$ let $C^\phi=(\phi_*(t))_{t\in C}$. Let $o\colon J\to S(N)$
and $o'\colon J\to S(N')$, where knowledge for $o'$ is computed in $N'$, and consider the conditions
\begin{enumerate}[label=(H\arabic*)]
\item $\Ends_{N'}(e')=(\psi(\tail e),\psi(\head e))$ whenever $\phi(e)=e'$;
\item $\psi(\tail e)=\psi(\head e)$ whenever $\phi(e)=\bot$;
\item $\src_{N'}(o'(j))=\psi(\src_N(o(j)))$ for every $j\in J$;
\item $\snk_{N'}(o'(j))=\psi(\snk_N(o(j)))$ for every $j\in J$.
\end{enumerate}
\begin{enumerate}[label=(\alph*)]
\item Assume (H1), (H2), (H3), and let $C$ be a list of transmissions of $N$ such that
$\vect t\in\Kn o{l_1}{\snd t}$ whenever $C=l_1\langle t\rangle l_2$. Then for every $n\in\N$, all
lists $l_1,l_2$ with $l_1$ of length $n$ and $C=l_1l_2$, and every $w\in V(N)$:
$\Kn o{l_1}w\subseteq\Kn{o'}{l_1^\phi}{\psi(w)}$.
\item Under (H1) to (H4), if $C$ is a linear code for $o$, then $C^\phi$ is a linear code for $o'$.
\item If $\iota\colon E(N')\to E(N)$ satisfies $\phi(e)=e'\Leftrightarrow e=\iota(e')$ for all
$e,e'$, then $\load_{C^\phi}(e')=\load_C(\iota(e'))$ for every list $C$ and every $e'\in E(N')$.
\item Let $\iota\colon E(N')\to E(N)$ be an injection and $\kappa\colon S(N)\to S(N')$ a bijection
such that
\begin{enumerate}[label=(F\arabic*)]
\item $\Ends_{N'}(e')=\bigl(\psi(\tail\iota(e')),\psi(\head\iota(e'))\bigr)$ for every $e'\in E(N')$;
\item $\psi(\tail e)=\psi(\head e)$ for every $e\in E(N)$ that is not in the image of $\iota$;
\item $\cp_N(\iota(e'))\le\cp_{N'}(e')$ for every $e'\in E(N')$;
\item $\src_{N'}(\kappa(i))=\psi(\src_N(i))$ and $\snk_{N'}(\kappa(i))=\psi(\snk_N(i))$ for every
$i\in S(N)$.
\end{enumerate}
If $r\in\R$ and $(f_i)_{i\in S(N)}$ is a multicommodity flow of rate $r$ in $N$, then the maps
$f'_{i'}(e',b)=f_{\kappa^{-1}(i')}(\iota(e'),b)$, $i'\in S(N')$, form a multicommodity flow of rate $r$
in $N'$.
\end{enumerate}
\end{proposition}

\begin{proof}
If $t'$ is an entry of $\phi_*(t)$, then $\phi(\edge t)=\edge t'$, $\fwd t'=\fwd t$ and
$\vect t'=\vect t$, and under (H1) the ends of $\edge t'$ are the images under $\psi$ of the ends of
$\edge t$, so $\rcv t'=\psi(\rcv t)$ and $\snd t'=\psi(\snd t)$ by the definition of sender and
receiver (\cref{def:code}). Under (H2), if $\phi(\edge t)=\bot$, then $\psi(\snd t)=\psi(\rcv t)$,
since $\snd t$ and $\rcv t$ are the two ends of $\edge t$.

(a) Strong induction on $n$. Let $C=l_1l_2$ with $l_1$ of length $n$. It suffices to show that every
generator of $\Kn o{l_1}w$ lies in $\Kn{o'}{l_1^\phi}{\psi(w)}$. A generator $\unit j$ with
$\src(o(j))=w$ is a generator on the right, since $\src(o'(j))=\psi(w)$ by (H3). Let $t$ be an entry
of $l_1$ with $\rcv t=w$, and write $l_1=a\langle t\rangle b$. If $\phi(\edge t)=e'$, then
$(e',\fwd t,\vect t)$ is an entry of $l_1^\phi$ with receiver $\psi(w)$, so $\vect t$ is a generator
on the right. If $\phi(\edge t)=\bot$, then $C=a\,\langle t\rangle(b\,l_2)$, so
$\vect t\in\Kn oa{\snd t}$ by the hypothesis on $C$. Since $a$ is shorter than $l_1$, the induction
hypothesis gives $\Kn oa{\snd t}\subseteq\Kn{o'}{a^\phi}{\psi(\snd t)}$, and
$\psi(\snd t)=\psi(\rcv t)=\psi(w)$. Every entry of $a^\phi$ is an entry of $l_1^\phi$, so
$\vect t\in\Kn{o'}{l_1^\phi}{\psi(w)}$ by the monotonicity of knowledge.

(b) Since $\phi_*(a)$ has at most one entry, an induction on $C$ shows that every entry $t'$ of
$C^\phi$ comes from an entry $a$ with $C=a_1\langle a\rangle a_2$ and is preceded in $C^\phi$ by
exactly $a_1^\phi$. As $\snd t'=\psi(\snd a)$ and $\vect t'=\vect a$, causality of $C$ and (a) give
causality of $C^\phi$. For decoding, (a) with $l_1=C$ carries $\unit j\in\Kn oC{\snk(o(j))}$ into
$\Kn{o'}{C^\phi}{\psi(\snk(o(j)))}=\Kn{o'}{C^\phi}{\snk(o'(j))}$ by (H4).

(c) Load is additive under concatenation, so by induction on $C$ it suffices to take $C=\langle
t\rangle$; then both sides equal $1$ if $\phi(\edge t)=e'$ and $0$ otherwise, the right side by the
hypothesis on $\iota$.

(d) Nonnegativity is inherited, and reindexing the sum over $S(N')$ by $\kappa$ and (F3) give the
capacity condition. For $v'\in V(N')$, $i'\in S(N')$ and $i=\kappa^{-1}(i')$, sum the conservation equations of $f_i$
over the vertices $w$ with $\psi(w)=v'$. Since $\sum_w\ind{\psi(w)=v'}\ind{a=w}z=\ind{\psi(a)=v'}z$,
the left side becomes $\sum_{e\in E(N)}\bigl(f_i(e,\tru)-f_i(e,\fls)\bigr)
\bigl(\ind{\psi(\tail e)=v'}-\ind{\psi(\head e)=v'}\bigr)$; the edges outside the image of $\iota$
contribute $0$ by (F2), and as $\iota$ is injective the others give $\netout(f'_{i'},v')$ by (F1). The
right side becomes $r\,\ind{v'=\src_{N'}(i')}-r\,\ind{v'=\snk_{N'}(i')}$ by (F4).
\end{proof}

Liu, Li and Li state that a coding advantage passes from a minor of a graph to the graph, and that
finitely many forbidden minors determine the graphs on which fractional routing is always optimal
\cite[abstract]{LiuLiLi2026minor}; \cref{prop:contraction} instead concerns networks with capacities
and sessions, and passes codes and flows from a network to a contraction of it.

\section{Flows below linear codes and round codes}\label{sec:models}

This section relates the linear coding capacity to two other models. In every network the fractional
multicommodity flow rate is at most the linear coding capacity over every field
(\cref{prop:flow-capacity}). If the transmissions are grouped into rounds, so that every edge carries
at most its capacity in every round and a transmission uses only what arrived in earlier rounds, then
the supremum of the rates is again the linear coding capacity, and on a path with one session it is
not attained (\cref{prop:round}). Codes are assembled from lists that are valid after what precedes
them (\cref{def:valid-after,lem:validity}), and a code with one transmission per edge at prescribed
stages is a linear code when it is causal and decoding (\cref{lem:edge-schedule}).

\subsection{Lists of transmissions}\label{sec:models-lists}

For a list $l$ and $m\in\N$, $\take_ml$ is the list of the first $\min(m,\card l)$ entries of $l$,
where $\card l$ is the length of $l$. For $k\in\N$, knowledge $\Kn{}lv$ in $F^{S\times\nset k}$,
written without an index, is taken for the owner map $S\times\nset k\to S$, $(i,a)\mapsto i$.

\begin{definition}[Occurrence numbers, block embeddings and relabelling]\label{def:occurrence}
\begin{enumerate}[label=(\alph*)]
\item Let $C=\langle t_0,\dots,t_{L-1}\rangle$ be a list of transmissions of a network. The
\emph{occurrence number} of $\ell\in\nset L$ is
$\cn{occ}_C(\ell)=\load_{\take_\ell C}(\edge t_\ell)$, the number of entries before $t_\ell$ on the edge
of $t_\ell$.
\item For $m,n\in\N$ let $\beta_{m,n}\colon\nset m\times\nset n\to\nset{mn}$ be the bijection
$(x,y)\mapsto y+nx$. For a field $F$, a set $S$, $B,k\in\N$ and $b\in\nset B$, the \emph{block
embedding} $\iota_b\colon F^{S\times\nset k}\to F^{S\times\nset{Bk}}$ is the $F$-linear map with
$\iota_b(x)\bigl(i,\beta_{B,k}(b',a)\bigr)=x(i,a)$ if $b'=b$ and $0$ if $b'\ne b$.
\item For a bijection $\sigma\colon J\to J'$ and a transmission $t$ with $\vect t\in F^J$ let
$t^\sigma=(\edge t,\fwd t,\vect t\circ\sigma^{-1})$, and for a list $C$ of such transmissions let
$C^\sigma=(t^\sigma)_{t\in C}$.
\end{enumerate}
\end{definition}

\begin{lemma}[Loads, occurrence numbers, relabelling and block repetition]\label{lem:lists}
Let $N$ be a network, $F$ a field, $e\in E$, and let $C=\langle t_0,\dots,t_{L-1}\rangle$ be a list of
transmissions of $N$ over $F$.
\begin{enumerate}[label=(\alph*)]
\item For a map $g$ from a set $X$ to lists of transmissions and a list
$\langle a_1,\dots,a_r\rangle$ of elements of $X$,
$\load_{g(a_1)\cdots g(a_r)}(e)=\sum_{s=1}^r\load_{g(a_s)}(e)$.
\item $\load_C(e)=\sum_{\ell\in\nset L}\ind{\edge t_\ell=e}$.
\item For a map $g$ from a set $X$ to transmissions, a finite set $Y\subseteq X$ and the list $l$ of
the $g(a)$, $a\in Y$, each once, $\load_l(e)=\card{\{a\in Y:\edge g(a)=e\}}$.
\item For $\ell\in\nset L$, $\cn{occ}_C(\ell)<\load_C(\edge t_\ell)$ and
$\load_{\take_{\ell+1}C}(e)=\load_{\take_\ell C}(e)+\ind{\edge t_\ell=e}$; and
$\load_{\take_mC}(e)\le\load_{\take_{m'}C}(e)$ for $m\le m'$.
\item If $\ell<\ell'$ in $\nset L$ and $\edge t_\ell=\edge t_{\ell'}$, then
$\cn{occ}_C(\ell)<\cn{occ}_C(\ell')$. Hence, if $\edge t_\ell=\edge t_{\ell'}$ and
$\cn{occ}_C(\ell)=\cn{occ}_C(\ell')$, then $\ell=\ell'$.
\item For a list $l=\langle x_0,x_1,\dots\rangle$ over any set, $m\in\N$ and an entry $x$ of
$\take_ml$, there is $i<\card l$ with $i<m$ and $x_i=x$.
\item Let $\sigma\colon J\to J'$ be a bijection, and let $o\colon J\to S$ and $o'\colon J'\to S$ satisfy
$o'(\sigma(j))=o(j)$ for every $j\in J$. Then $\unit j\circ\sigma^{-1}=\unit{\sigma(j)}$ for $j\in J$; if
$x\in\Kn olv$ for a list $l$ and a vertex $v$, then $x\circ\sigma^{-1}\in\Kn{o'}{l^\sigma}v$; if a list
$C'$ is a linear code for $o$, then $C'^\sigma$ is a linear code for $o'$; and
$\load_{l^\sigma}(e)=\load_l(e)$ for every list $l$.
\item Let $B,k,n\in\N$. Then $\iota_b(\unit{(i,a)})=\unit{(i,\beta_{B,k}(b,a))}$ for $b\in\nset B$,
$i\in S$ and $a\in\nset k$; and if $N$ achieves the rate $(k,n)$ over $F$, then $N$ achieves the rate
$(Bk,nB)$ over $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a), (b) and (d) follow from the additivity of the load under concatenation, by induction on
the list for (a) and (b) and by splitting $C$ at the entry $t_\ell$ for (d); (c) is (b) for the list
$l$, and (f) is the definition of $\take_ml$. In (e),
$\cn{occ}_C(\ell)+1=\load_{\take_{\ell+1}C}(\edge t_\ell)\le\load_{\take_{\ell'}C}(\edge t_\ell)
=\cn{occ}_C(\ell')$ by (d). In (g), the linear map $x\mapsto x\circ\sigma^{-1}$ sends $\unit j$ to
$\unit{\sigma(j)}$ and the vector of $t$ to that of $t^\sigma$, so it maps the generators of
$\Kn olv$ to generators of $\Kn{o'}{l^\sigma}v$; causality and decoding follow, and edges are kept. In
(h), the first claim is the definition of $\iota_b$, and the second is the construction of the proof
of \cref{prop:change-field} with $m=B$, $F'=F$, $k'=Bk$ and $\Phi_b=\iota_b$: conditions (i) and (ii)
there hold by linearity, and (iii) and (iv) by the first claim, since $\beta_{B,k}$ is a bijection.
\end{proof}

By (d) and (e), the entries of $C$ on one edge $e$ have distinct occurrence numbers smaller than
$\load_C(e)$, which increase in the order of $C$.

For lists $l$, $l'$ we write $l\subseteq l'$ if every entry of $l$ is an entry of $l'$, and for a map
$\Psi$ and a list $C=\langle t_0,\dots,t_{T-1}\rangle$ we write
$\Psi(C)=\langle\Psi(t_0),\dots,\Psi(t_{T-1})\rangle$; for a map $f$ from a set to lists,
$f(x_0)\cdots f(x_{m-1})$ is the concatenation of the lists $f(x_\alpha)$.

\begin{definition}[Validity after a list]\label{def:valid-after}
Let $N$ be a network, $F$ a field, $J$ a set with decidable equality, $o\colon J\to S$ and $l$, $l'$
lists of transmissions of $N$ over $F$ with coding vectors in $F^J$. The list $l'$ is \emph{valid
after} $l$ if $\vect t\in\Kn o{l\,l_1}{\snd t}$ for all lists $l_1,l_2$ and every transmission $t$
with $l'=l_1\,\langle t\rangle\,l_2$.
\end{definition}

\begin{lemma}[Validity calculus]\label{lem:validity}
Let $N$, $F$, $J$ and $o$ be as in \cref{def:valid-after}, and let $l,l',l''$ be lists of
transmissions.
\begin{enumerate}[label=(\alph*)]
\item If $l\subseteq l'$, then $\Kn olv\subseteq\Kn o{l'}v$ for every vertex $v$.
\item $\unit j\in\Kn ol{\src(o(j))}$ for every $j\in J$.
\item If $t\in l$, then $\vect t\in\Kn ol{\rcv t}$.
\item Let $J'$ be a set, $\Phi\colon F^J\to F^{J'}$ linear, $v$ a vertex and $K\subseteq F^{J'}$ a
subspace such that $\Phi(\unit j)\in K$ for every $j$ with $\src(o(j))=v$ and $\Phi(\vect t)\in K$ for
every $t\in l$ with $\rcv t=v$. Then $\Phi(x)\in K$ for every $x\in\Kn olv$.
\item The empty list is valid after $l$.
\item If $l'$ is valid after $l$ and $l''$ is valid after $l\,l'$, then $l'\,l''$ is valid after $l$.
\item If $\vect t\in\Kn ol{\snd t}$ for every $t\in l'$, then $l'$ is valid after $l$.
\item If $l\subseteq l_0$ and $l'$ is valid after $l$, then $l'$ is valid after $l_0$.
\item Let $f$ map a set $\alpha$ to lists of transmissions and let $\langle x_0,\dots,x_{m-1}\rangle$ be
a list of elements of $\alpha$. If for all lists $A$, $B$ and every $x$ with
$\langle x_0,\dots,x_{m-1}\rangle=A\,\langle x\rangle\,B$ the list $f(x)$ is valid after $l$ followed by
the concatenation of the $f(y)$, $y$ in $A$, then $f(x_0)\cdots f(x_{m-1})$ is valid after $l$.
\item Let $N'$ be a network, $J'$ a set, $o'\colon J'\to S(N')$, $l$ a list of transmissions of $N'$
with coding vectors in $F^{J'}$, $C$ a list of elements of a set $\alpha$ and $\Psi$ a map from $\alpha$
to transmissions of $N'$. If $\vect\Psi(t)\in\Kn{o'}{l\,\Psi(l_1)}{\snd\Psi(t)}$ for all
$l_1,l_2,t$ with $C=l_1\,\langle t\rangle\,l_2$, then $\Psi(C)$ is valid after $l$.
\item If $C$ is valid after the empty list and $\unit j\in\Kn oC{\snk(o(j))}$ for every $j\in J$, then
$C$ is a linear code for $o$.
\item If the edges $\edge t$ of the entries $t$ of a list $C$ are pairwise distinct, that is, the list
of these edges has no repeated entry, then $\load_C(e)\le1$ for every edge $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) to (d) hold because $\Kn olv$ is the span of the generators of \cref{def:code}, and
$\Phi^{-1}(K)$ is a subspace containing them; (e), (g) and (h) follow from \cref{def:valid-after} and
(a). In (f), a decomposition of $l'\,l''$ at an entry of $l''$ has $l_1=l'\,a$ with
$l''=a\,\langle t\rangle\,l_2$, and one at an entry of $l'$ is a decomposition of $l'$. Part (i) is an
induction on $m$ with (e) and (f), (j) holds because every decomposition of $\Psi(C)$ is the image of a
decomposition of $C$, (k) restates conditions (a) and (b) of a linear code, and in (l) the load is the
number of occurrences of $e$ in the list of edges.
\end{proof}

\subsection{Fractional flows below linear codes}\label{sec:models-flow}

A flow of one commodity is a sum of weighted walks and a remainder. Rounding the weights down to
multiples of $1/D$ gives a code that forwards every message along one walk.

\begin{definition}[Heads of darts, walks and forwarding blocks]\label{def:walk}
Let $N$ be a network and $\Dart(N)=E\times\{\tru,\fls\}$ the set of its darts, with
$\tail(e,\tru)=\tail e$ and $\tail(e,\fls)=\head e$. The
\emph{head} of a dart is $\head(e,\tru)=\head e$ and $\head(e,\fls)=\tail e$. A \emph{walk} from $u$
to $w$, for $u,w\in V$, is a list $W=\langle d_0,\dots,d_{m-1}\rangle$ of darts with $\tail d_0=u$,
$\tail d_{\alpha+1}=\head d_\alpha$ for $\alpha+1<m$, and $\head d_{m-1}=w$; the empty list is a walk
from $u$ to $w$ if and only if $u=w$. For a list $W$ of darts and a dart $d$, $c_W(d)\in\N$ is the
number of entries of $W$ equal to $d$. For a field $F$, a set $J$ and $j\in J$, the
\emph{forwarding block} $\cn{fw}_F(W,j)$ of $W=\langle(e_0,b_0),\dots,(e_{m-1},b_{m-1})\rangle$ is the
list of transmissions $\langle(e_0,b_0,\unit j),\dots,(e_{m-1},b_{m-1},\unit j)\rangle$.
\end{definition}

A walk may repeat darts and vertices. The sender of a transmission $t$ is $\tail(\edge t,\fwd t)$
and its receiver is $\head(\edge t,\fwd t)$.

\begin{lemma}[Walks and the decomposition of a commodity]\label{lem:walk-decomposition}
Let $N$ be a network, $f,g\colon\Dart(N)\to\R$ and $s,t\in V$. For a dart $d$ let
$\mathbf 1_d\colon\Dart(N)\to\R$ be $1$ at $d$ and $0$ elsewhere.
\begin{enumerate}[label=(\alph*)]
\item For a dart $d$ and a list $W$ of darts, $\langle d\rangle\,W$ is a walk from $s$ to $t$ if and
only if $\tail d=s$ and $W$ is a walk from $\head d$ to $t$; $\langle d\rangle$ is a walk from
$\tail d$ to $\head d$; and if $W$ is a walk from $s$ to $u$ and $W'$ a walk from $u$ to $t$, then
$W\,W'$ is a walk from $s$ to $t$.
\item $\netout(f+g,v)=\netout(f,v)+\netout(g,v)$ and $\netout(f-cg,v)=\netout(f,v)-c\,\netout(g,v)$
for $c\in\R$ and $v\in V$.
\item $\netout(\mathbf 1_d,v)=\ind{\tail d=v}-\ind{\head d=v}$ for every dart $d$ and $v\in V$.
\item If $W$ is a walk from $s$ to $t$, then $\netout(c_W,v)=\ind{s=v}-\ind{t=v}$ for every $v\in V$.
\item Let $g\ge0$ and $r>0$ with $\netout(g,v)=r\,\ind{s=v}-r\,\ind{t=v}$ for every $v\in V$. Then
there is a walk $W$ from $s$ to $t$ with $g(d)>0$ for every entry $d$ of $W$.
\item Let $g\ge0$ and $r\ge0$ with $\netout(g,v)=r\,\ind{s=v}-r\,\ind{t=v}$ for every $v\in V$. Then
there is a finite list $\langle(W_1,w_1),\dots,(W_m,w_m)\rangle$ of walks $W_\alpha$ from $s$ to $t$
with real weights $w_\alpha\ge0$ such that $\sum_\alpha w_\alpha=r$ and
$\sum_\alpha w_\alpha\,c_{W_\alpha}(d)\le g(d)$ for every dart $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) to (c) are immediate from the definitions, and (d) is an induction on $W$ with
$c_{\langle d\rangle W}=c_W+\mathbf 1_d$, (b) and (c), in which the sum telescopes.

(e) Suppose there is no such walk, and let $R$ be the set of the vertices that are reached from $s$ by
a walk all of whose darts $d$ have $g(d)>0$. Then $s\in R$ and $t\notin R$, and by (a) $g(d)=0$ for
every dart $d$ with $\tail d\in R$ and $\head d\notin R$. Summing the equations over $R$ gives
$\sum_{v\in R}\netout(g,v)=r$. In this sum the edge $e$ contributes
$\bigl(g(e,\tru)-g(e,\fls)\bigr)\bigl(\ind{\tail e\in R}-\ind{\head e\in R}\bigr)$, which is $0$ if
both ends or neither end lie in $R$, $-g(e,\fls)$ if only $\tail e$ does, and $-g(e,\tru)$ if only
$\head e$ does. So $r\le0$, a contradiction.

(f) Strong induction on the number of darts $d$ with $g(d)>0$. If $s=t$, the empty walk with weight
$r$ suffices, and if $r=0$ the empty list. Otherwise let $W$ be the walk of (e), which is not empty,
let $d_0$ be an entry of $W$ at which $g(d)/c_W(d)$ is least, and put $w_0=g(d_0)/c_W(d_0)>0$ and
$w=\min(r,w_0)$. Then $g'=g-w\,c_W\ge0$, and by (b) and (d) $g'$ satisfies the equations with $r-w$ in
place of $r$. If $r\le w_0$, the list $\langle(W,r)\rangle$ suffices. Otherwise $g'(d_0)=0$ and
$g'\le g$, so $g'$ is positive on fewer darts, and $(W,w)$ followed by a list for $g'$ and $r-w$
suffices.
\end{proof}

\begin{lemma}[Forwarding along walks]\label{lem:forwarding}
Let $N$ be a network and $F$ a field.
\begin{enumerate}[label=(\alph*)]
\item Let $J$ be a set, $o\colon J\to S$, $j\in J$, $W$ a walk from $s$ to $t$ and $l$ a list of
transmissions with coding vectors in $F^J$ such that $\unit j\in\Kn ols$. Then $\cn{fw}_F(W,j)$ is
valid after $l$ in the sense of \cref{def:valid-after}, and $\unit j\in\Kn o{l\,\cn{fw}_F(W,j)}t$.
\item $\load_{\cn{fw}_F(W,j)}(e)=c_W(e,\tru)+c_W(e,\fls)$ for every list $W$ of darts, every element $j$
of a set $J$ and every edge $e$.
\item Let $k,n\in\N$, and for every $j=(i,a)\in S\times\nset k$ let $W_j$ be a walk from $\src(i)$ to
$\snk(i)$, such that $\sum_{j\in S\times\nset k}\bigl(c_{W_j}(e,\tru)+c_{W_j}(e,\fls)\bigr)\le\cp(e)\,n$
for every edge $e$. Then $N$ achieves the rate $(k,n)$ over $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $W$: the first transmission is sent from $s$, where $\unit j$ is known, and makes
$\unit j$ known at the head of its dart, from which the rest of $W$ continues
(\cref{lem:validity}(c),(e),(f),(g)). Part (b) is an induction on $W$. (c) Let $C$ be the
concatenation of the blocks $\cn{fw}_F(W_j,j)$ over an enumeration of $S\times\nset k$. As $\unit j$ is
known at $\src(i)$ after every list, each block is valid after the blocks before it by (a), so $C$ is
valid after the empty list (\cref{lem:validity}(b),(i)). By (a) and the monotonicity of knowledge,
$\unit j\in\Kn{}C{\snk(i)}$ for $j=(i,a)$, so $C$ is a linear code (\cref{lem:validity}(k)), and its
load is bounded by (b), \cref{lem:lists}(a) and the hypothesis.
\end{proof}

\begin{proposition}[Fractional flow below linear coding]\label{prop:flow-capacity}
For every network $N$ and every field $F$, $\flow(N)\le\lcc FN$.
\end{proposition}

\begin{proof}
Let $r\ge0$ and let $(f_i)_{i\in S}$ be a multicommodity flow of rate $r$. It suffices to show
$r\le\lcc FN$. For every session $i$ let $P_i$ be a list of weighted walks for $g=f_i$, $s=\src(i)$ and
$t=\snk(i)$ as in \cref{lem:walk-decomposition}(f), and let $M=\sum_{i\in S}\card{P_i}$.

Let $D\in\N$ and $K=\fl{Dr}\tm M$. We show that $N$ achieves the rate $(K,D)$ over $F$. Let $Q_i$ be the
concatenation, over the entries $(W,w)$ of $P_i$, of $\fl{Dw}$ copies of $W$. Since
$Dr=\sum_{(W,w)\in P_i}Dw\le\sum_{(W,w)\in P_i}\fl{Dw}+\card{P_i}$, we have
$\fl{Dr}\le\card{Q_i}+\card{P_i}\le\card{Q_i}+M$, so $K\le\card{Q_i}$. Assign to the symbol
$(i,a)\in S\times\nset K$ the entry $a$ of $Q_i$, counted from $0$, which is a walk from $\src(i)$ to
$\snk(i)$. The walks of session $i$ use a dart $d$ at most
\[
\sum_{(W,w)\in P_i}\fl{Dw}\,c_W(d)\le D\sum_{(W,w)\in P_i}w\,c_W(d)\le D\,f_i(d)
\]
times, so all walks together use the two darts of an edge $e$ at most
$D\sum_{i\in S}\bigl(f_i(e,\tru)+f_i(e,\fls)\bigr)\le\cp(e)\,D$ times, and
\cref{lem:forwarding}(c) gives the rate $(K,D)$.

Now let $\varepsilon>0$ be real and take $D\in\N$ with $D>(M+1)/\varepsilon$. Then $K+M\ge\fl{Dr}>Dr-1$,
so $r-\varepsilon<r-(M+1)/D<K/D\le\lcc FN$. As $\varepsilon$ was arbitrary, $r\le\lcc FN$.
\end{proof}

By \cref{prop:flow-capacity}, every upper bound on $\lcc KN$ over a field $K$ of characteristic zero
is an upper bound on $\flow(N)$.

\subsection{Round codes}\label{sec:models-rounds}

\begin{definition}[Round codes]\label{def:round}
Let $N$ be a network, $F$ a field and $k,T\in\N$. The network $N$ \emph{achieves $k$ symbols in $T$
rounds over $F$} if there are lists $R_0,R_1,\dots$ of transmissions with coding vectors in
$F^{S\times\nset k}$ such that
\begin{enumerate}[label=(\alph*)]
\item $\load_{R_\tau}(e)\le\cp(e)$ for every $\tau<T$ and every edge $e$,
\item $\vect t\in\Kn{}{R_0R_1\cdots R_{\tau-1}}{\snd t}$ for every $\tau<T$ and every entry $t$ of
$R_\tau$, and
\item $\unit{(i,a)}\in\Kn{}{R_0R_1\cdots R_{T-1}}{\snk(i)}$ for every $(i,a)\in S\times\nset k$.
\end{enumerate}
The \emph{round capacity} of $N$ over $F$ is
\[
\Crd FN=\sup\Bigl\{\frac kT:k,T\in\N,\ T>0,\ N\text{ achieves $k$ symbols in $T$ rounds over }F\Bigr\}
\in\Ri.
\]
\end{definition}

In every round an edge carries at most its capacity in both directions together, and a transmission
is a linear combination of the messages of its sender and of what the sender received in earlier
rounds.

\begin{proposition}[Round codes]\label{prop:round}
\begin{enumerate}[label=(\alph*)]
\item For every network $N$ and every field $F$, $\Crd FN=\lcc FN$.
\item There is a network $P$ with $\cp(e)=1$ for every edge $e$ and $\card{S(P)}=1$ such that for
every field $F$: $\lcc FP=1$, $P$ achieves the rate $(1,1)$ over $F$, and for all $k,T\in\N$ with
$T>0$, if $P$ achieves $k$ symbols in $T$ rounds over $F$, then $k<T$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Step 1: $\Crd FN\le\lcc FN$. Let $R_0,R_1,\dots$ be as in \cref{def:round} for $k$ and $T$, and let
$C=R_0R_1\cdots R_{T-1}$. The entries of $C$ before an entry of $R_\tau$ include all entries of
$R_0,\dots,R_{\tau-1}$, so (b) of \cref{def:round} and the monotonicity of knowledge give causality of
$C$; decoding is (c), and $\load_C(e)=\sum_{\tau<T}\load_{R_\tau}(e)\le\cp(e)\,T$. So $N$ achieves the
rate $(k,T)$ over $F$, and every value $k/T$ of the first supremum is a value of the second.

Step 2: the pipeline. Let $n>0$, and let $C=\langle t_0,\dots,t_{L-1}\rangle$ be a linear code for
$S\times\nset k$ with $\load_C(e)\le\cp(e)\,n$ for every edge $e$. Let $B\in\N$. For $b\in\nset B$ and
$\ell\in\nset L$ let
\[
\rho_b(\ell)=(\ell+b)\,n+\fl{\cn{occ}_C(\ell)/\cp(\edge t_\ell)},\qquad
\pi(b,\ell)=\bigl(\edge t_\ell,\fwd t_\ell,\iota_b(\vect t_\ell)\bigr),
\]
with $\iota_b\colon F^{S\times\nset k}\to F^{S\times\nset{Bk}}$ from \cref{def:occurrence}, and for
$\tau\in\N$ let $R_\tau$ be a list of the $\pi(b,\ell)$ with $\rho_b(\ell)=\tau$, one entry for each such
pair $(b,\ell)$. Thus copy $b$ of the code starts $bn$ rounds after copy $0$, and entry $\ell$ of a copy has a
window of $n$ rounds. By \cref{lem:lists}(d), $\cn{occ}_C(\ell)<\load_C(\edge t_\ell)\le\cp(\edge t_\ell)\,n$,
so $\cp(\edge t_\ell)>0$ and $\fl{\cn{occ}_C(\ell)/\cp(\edge t_\ell)}<n$. Hence
\[
\rho_b(\ell')<(\ell'+b+1)\,n\le\rho_b(\ell)\quad\text{for }\ell'<\ell,\qquad
\rho_b(\ell)<(L+B)\,n .
\]

Step 3: the load of a round. We show $\load_{R_\tau}(e)\le\cp(e)$ for every $\tau$ and $e$. By
\cref{lem:lists}(c) the load is the number of pairs $(b,\ell)$ with $\rho_b(\ell)=\tau$ and
$\edge t_\ell=e$. For such a pair $\fl{\cn{occ}_C(\ell)/\cp(e)}=\tau\bmod n$, since this quotient is
smaller than $n$ and congruent to $\tau$ modulo $n$, so $\cn{occ}_C(\ell)$ is one of the $\cp(e)$ integers $x$ with
$(\tau\bmod n)\,\cp(e)\le x<(\tau\bmod n+1)\,\cp(e)$. The number $\cn{occ}_C(\ell)$ determines the pair:
it determines $\ell$ by \cref{lem:lists}(e), and then $(\ell+b)\,n$, and so $b$, is determined by
$\tau$.

Step 4: causality and decoding. Let $b\in\nset B$, $\tau\in\N$, and let $l$ be a list each of whose
entries is some $t_{\ell'}$ with $\rho_b(\ell')<\tau$. Then $\iota_b$ maps $\Kn{}lv$ into
$\Kn{}{R_0\cdots R_{\tau-1}}v$ for every vertex $v$: by \cref{lem:lists}(h) it sends the unit vector
$\unit{(i,a)}$ with $\src(i)=v$ to a unit vector of the same session, and it sends the vector of an entry
$t_{\ell'}$ received at $v$ to the vector of $\pi(b,\ell')$, which is an entry of $R_{\rho_b(\ell')}$
received at $v$. For an entry $\pi(b,\ell)$ of $R_\tau$ take $l=\take_\ell C$, which is allowed
since $\rho_b(\ell')<\rho_b(\ell)=\tau$ for $\ell'<\ell$: causality of $C$ gives (b) of \cref{def:round}, since $\pi(b,\ell)$ has the
sender of $t_\ell$. For decoding take $l=C$ and $\tau=(L+B)\,n$, which exceeds every $\rho_b(\ell)$: every unit vector of
$F^{S\times\nset{Bk}}$ is $\iota_b(\unit{(i,a)})$ for some $b$, $i$ and $a$, and
$\unit{(i,a)}\in\Kn{}C{\snk(i)}$. So $N$ achieves $Bk$ symbols in $(L+B)\,n$ rounds over $F$.

Step 5: the limit. For every $B>0$, Step 4 gives
\[
\frac B{B+L}\cdot\frac kn=\frac{Bk}{(L+B)\,n}\le\Crd FN ,
\]
and $B\to\infty$ gives $k/n\le\Crd FN$. As $k/n$ was any value of the supremum defining $\lcc FN$,
$\lcc FN\le\Crd FN$.

(b) Let $P$ be the path with $V=\nset3$, $E=\nset2$, $\Ends(e)=(e,e+1)$, all capacities $1$ and one
session $i$ with $\src(i)=0$ and $\snk(i)=2$. The walk $\langle(0,\tru),(1,\tru)\rangle$ and
\cref{lem:forwarding}(c) give the rate $(1,1)$ over $F$, and since $P$ has leaf terminals,
$\lcc FP=1$ by \cref{prop:leaf-cut}(c). Now let $P$ achieve $k$ symbols in $T>0$ rounds
$R_0,\dots,R_{T-1}$, and let $\Sigma$ be the set of the coding vectors of the transmissions on edge $1$
in the rounds $R_1,\dots,R_{T-1}$. Each of these rounds has at most one transmission on edge $1$, so
$\card\Sigma\le T-1$. No session has its source at the vertex $2$, and every transmission received at $2$ is
sent from the vertex $1$ on edge $1$. If it belongs to the round $R_0$, its vector lies in the knowledge
of $1$ after the empty list, which is $\{0\}$. Hence $\Kn{}{R_0\cdots R_{T-1}}2\subseteq\spn\Sigma$.
By decoding, $\spn\Sigma$ contains the $k$ linearly independent vectors $\unit{(i,a)}$, $a\in\nset k$, so
$k\le\card\Sigma\le T-1$.
\end{proof}

So $\Crd FP=1$, while $k/T<1$ whenever $P$ achieves $k$ symbols in $T>0$ rounds over $F$: the
supremum is not attained, because a round cannot forward what arrives in the same round.

\subsection{Edge schedules}

A code in which every edge carries one transmission at a prescribed stage is described by three maps
on the edges.

\begin{lemma}[Edge schedules]\label{lem:edge-schedule}
Let $N$ be a network, $F$ a field, $J$ a set with decidable equality and $o\colon J\to S$. An
\emph{edge schedule} is a triple of maps $\cn{dir}\colon E\to\{\tru,\fls\}$, $w\colon E\to F^J$ and
$\cn{st}\colon E\to\N$. The transmission of $e\in E$ is $(e,\cn{dir}(e),w(e))$, and $\snd e$ and $\rcv
e$ denote its sender and receiver (\cref{def:code}); thus $\snd e=\tail(e,\cn{dir}(e))$
(\cref{def:walk}). For $v\in V$ and $\mu\in\N$ let
\[
K_v(\mu)=\spn_F\bigl(\{\unit j:j\in J,\ \src(o(j))=v\}\cup\{w(e):e\in E,\ \cn{st}(e)<\mu,\ \rcv e=v\}\bigr).
\]
The \emph{list} of the edge schedule consists of the transmissions of all edges, obtained by sorting a
fixed list that contains every edge exactly once by merge sort with respect to $\cn{st}$. The edge
schedule is \emph{causal} if $w(e)\in K_{\snd e}(\cn{st}(e))$ for every $e\in E$, and \emph{decoding} if
for every $j\in J$ some $e\in E$ has $\rcv e=\snk(o(j))$ and $w(e)=\unit j$. It has \emph{$m$ messages
per session} if $J=S\times\nset m$ and $o(i,a)=i$.
\begin{enumerate}[label=(\alph*)]
\item $\rcv e=\tail(e,\lnot\cn{dir}(e))$ for every $e\in E$, and $K_v(\mu)\subseteq K_v(\nu)$ for
$\mu\le\nu$.
\item If $e\in E$, $\rcv e=v$ and $\cn{st}(e)<\mu$, then $w(e)\in K_v(\mu)$.
\item $\unit j\in K_{\src(o(j))}(\mu)$ for every $j\in J$ and $\mu\in\N$.
\item If the edge schedule is causal and decoding, then its list is a linear code for $o$.
\item Every edge has load $1$ in the list.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is the definition of the receiver together with the inclusion of the generators, and (b) and
(c) name generators. For (d), merge sort returns the edges sorted by stage, so every edge of smaller
stage than an entry $t$ precedes $t$ in the list, and every generator of $K_{\snd t}(\cn{st}(\edge t))$
lies in the knowledge of $\snd t$ after the entries before $t$; this gives causality, and the edge with
$w(e)=\unit j$ is an entry with receiver $\snk(o(j))$, which gives decoding. For (e), every edge occurs
exactly once in the list.
\end{proof}

Decoding of an edge schedule asks that the unit vector $\unit j$ itself is transmitted to
$\snk(o(j))$; for a causal edge schedule it implies, by (d), condition (b) of a linear code for its
list, which asks only that $\unit j$ lies in the knowledge of $\snk(o(j))$ after the list.

\section{The circulation of a linear code}\label{sec:circulation}

Over every field, causality and decoding are linear relations among the coding vectors of a linear
code; solving them backwards along the list yields matrices on the arcs of $\aug N$ whose divergence
vanishes at every vertex; over $\C$ the matrix of an edge has rank at most its load and the matrix of
a session projects onto the coordinates of its messages (\cref{thm:code-circulation}). In characteristic
zero the circulation is moved to $\C$ (\cref{lem:complex}), where \cref{sec:rank} bounds it by
positivity; the same circulation enters the flow bound of \cref{sec:grouped}.

Throughout the section $N$ is a network, $J$ is a set with decidable equality and $o\colon J\to S$
is an owner map, and $\take_kl$ is the prefix of a list $l$ as in \cref{sec:models}. For a list
$C=\langle t_0,\dots,t_{T-1}\rangle$ of transmissions we write $C_i=t_i$ for $i\in\nset T$. For a ring $R$ and sets $I$, $I'$,
$R^{I\times I'}$ is the set of matrices with rows indexed by $I$ and columns indexed by $I'$, and for
$p\colon I\to R$, $\diag(p)\in R^{I\times I}$ is the diagonal matrix with diagonal entries $p(i)$.

\subsection{The flow family}

\begin{definition}[Divergence, circulation]\label{def:circulation}
Let $V'$ be a set with decidable equality, $A$ a finite set and $\varepsilon\colon A\to V'\times V'$,
and write $\varepsilon(a)=(\varepsilon(a)_1,\varepsilon(a)_2)$. An arc $a$ \emph{joins} $u$ and $w$
if $\varepsilon(a)=(u,w)$ or $\varepsilon(a)=(w,u)$. For an abelian group $M$ and $m\colon A\to M$,
the \emph{divergence} of $m$ at $v\in V'$ is
\[
\Div m(v)=\sum_{a\in A,\ \varepsilon(a)_2=v}m(a)-\sum_{a\in A,\ \varepsilon(a)_1=v}m(a),
\]
and $m$ is a \emph{circulation} of $\varepsilon$ if $\Div m(v)=0$ for every $v\in V'$. A circulation
on $\aug N$ is a circulation of $\augends$.
\end{definition}

\begin{theorem}[The circulation of a linear code]\label{thm:code-circulation}
Let $R$ be a commutative ring and $T\in\N$. For $\varphi\colon\nset T\to\{\tru,\fls\}$, the
\emph{orientation sign} of $\varphi$ is $\sigma^R_\varphi\colon\nset T\to R$, $\sigma^R_\varphi(i)=1$
if $\varphi(i)=\tru$ and $\sigma^R_\varphi(i)=-1$ if $\varphi(i)=\fls$. For finite $J$,
$\eta\colon\nset T\to E$, $\sigma\colon\nset T\to R$ and $Y,X\in R^{\nset T\times J}$, the
\emph{flow family} $m_{\eta,\sigma}(Y,X)\colon E\sqcup S\to R^{J\times J}$ is
\begin{gather*}
m_{\eta,\sigma}(Y,X)(e)=-\tp Y\,\diag\bigl(i\mapsto\ind{\eta(i)=e}\,\sigma(i)\bigr)\,X\quad(e\in E),\\
m_{\eta,\sigma}(Y,X)(s)=\diag\bigl(j\mapsto\ind{o(j)=s}\bigr)\quad(s\in S);
\end{gather*}
the matrix of a session $s$ is the projection onto the coordinates $j$ with $o(j)=s$. For a field
$F$ and a list $C$ of transmissions with coding vectors in $F^J$, of length $T$, the \emph{code
matrix} $X_C\in F^{\nset T\times J}$ has the entries $(X_C)_{ij}=(\vect C_i)(j)$, and
$\eta_C(i)=\edge C_i$, $\varphi_C(i)=\fwd C_i$.
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a field, $J$ finite and $C$ a linear code for $o$ with coding vectors in $F^J$, of
length $T$. There is $Y\in F^{\nset T\times J}$ such that $m_{\eta_C,\sigma^F_{\varphi_C}}(Y,X_C)$ is a
circulation on $\aug N$ with values in $F^{J\times J}$.
\item Let $J$ be finite, $\eta\colon\nset T\to E$, $\sigma\colon\nset T\to\C$ and
$Y,X\in\C^{\nset T\times J}$. Then
\begin{gather*}
\rank m_{\eta,\sigma}(Y,X)(e)\le\card{\{i\in\nset T : \eta(i)=e\}}\quad(e\in E),\\
\rank m_{\eta,\sigma}(Y,X)(s)=\card{\{j\in J : o(j)=s\}}\quad(s\in S).
\end{gather*}
Moreover, for arbitrary sets $F$ and $J$ (the definitions of a transmission and of the load in
\cref{def:code} use no structure of $F$ or $J$), every list $C$ of transmissions with coding vectors
in $F^J$, of length $T$, and every edge $e$, $\load_C(e)=\card{\{i\in\nset T : \edge C_i=e\}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Step 1: prefixes. The list $C$ is the concatenation of $\take_iC$, the one-entry list
$\langle C_i\rangle$ and the list of the entries after $C_i$, so causality (condition (a) of
\cref{def:code}) gives $\vect C_i\in\Kn o{\take_iC}{\snd C_i}$ for every $i\in\nset T$.

Step 2: coefficients. Let $k\in\N$ and $v\in V$. Every $x\in\Kn o{\take_kC}v$ can be written as
\[
x=\beta+\sum_{i\in\nset T}\alpha(i)\,\vect C_i
\]
with $\beta\in F^J$ and $\alpha\in F^{\nset T}$ such that $\src(o(j))=v$ whenever $\beta(j)\ne0$, and
$i<k$ and $\rcv C_i=v$ whenever $\alpha(i)\ne0$. Indeed, these vectors form a subspace, since the
support of a sum lies in the union of the supports, and it contains the generators of
$\Kn o{\take_kC}v$: $\unit j$ with $\src(o(j))=v$, and the vector of $C_m$ for $m<\min(k,T)$ with
$\rcv C_m=v$.

Step 3: the relations. By Step 1, Step 2 applies to $x=\vect C_i$ with $k=i$ and $v=\snd C_i$ and gives
$\beta_i$ and $\alpha_i$. Decoding (condition (b) of \cref{def:code}) gives
$\unit j\in\Kn oC{\snk(o(j))}$ and $\take_TC=C$, so Step 2 applies with $k=T$ and $v=\snk(o(j))$ and
gives $\beta'_j$ and $\delta_j$. Let $B$, $A$, $B'$, $D$ be the matrices
with rows $\beta_i$, $\alpha_i$, $\beta'_j$, $\delta_j$, write $X=X_C$, $\eta=\eta_C$,
$\sigma=\sigma^F_{\varphi_C}$, $\snd(i)=\snd C_i$ and $\rcv(i)=\rcv C_i$. Comparing entries,
\[
X=B+AX\qquad\text{and}\qquad 1=B'+DX,
\]
and the supports satisfy:
\begin{enumerate}[label=(\roman*)]
\item $i'<i$ and $\rcv(i')=\snd(i)$ whenever $A_{ii'}\ne0$,
\item $\src(o(j))=\snd(i)$ whenever $B_{ij}\ne0$,
\item $\src(o(j'))=\snk(o(j))$ whenever $B'_{jj'}\ne0$, and
\item $\rcv(i)=\snk(o(j))$ whenever $D_{ji}\ne0$.
\end{enumerate}

Step 4: inversion. By (i), $A$ is strictly lower triangular, so $1-\tp A$ is invertible: if
$z=\tp Az$ and $z_i\ne0$ with $i$ largest, then $z_i=\sum_{i'>i}A_{i'i}z_{i'}=0$. Let
$Y=(1-\tp A)^{-1}\tp D$. Then $Y=\tp D+\tp AY$, and transposing,
\begin{equation*}
\tp Y=D+\tp YA.\tag{$\ast$}
\end{equation*}

Step 5: a vertex identity. If $I$ and $I'$ are finite sets, $M\in F^{I\times I'}$, $p\colon I\to F$
and $q\colon I'\to F$ satisfy $p(i)=q(i')$ whenever $M_{ii'}\ne0$, then $\diag(p)\,M=M\diag(q)$, as
one checks entry by entry. For $w\in V$ let
\begin{gather*}
S_w=\diag\bigl(i\mapsto\ind{\snd(i)=w}\bigr),\quad R_w=\diag\bigl(i\mapsto\ind{\rcv(i)=w}\bigr),\\
K_w=\diag\bigl(j\mapsto\ind{\snk(o(j))=w}\bigr),\quad P_w=\diag\bigl(j\mapsto\ind{\src(o(j))=w}\bigr).
\end{gather*}
By this and (i) to (iv), $S_wA=AR_w$, $K_wD=DR_w$, $S_wB=BP_w$ and $K_wB'=B'P_w$. Substituting
$X=B+AX$ gives $\tp YS_wX=\tp YBP_w+\tp YAR_wX$; substituting ($\ast$) and $DX=1-B'$ gives
$\tp YR_wX=K_w-K_wB'+\tp YAR_wX$. Subtracting and using $K_wB'=B'P_w$,
\begin{equation*}
\tp YS_wX-\tp YR_wX=\tp YBP_w-K_w+B'P_w\qquad\text{for every }w\in V.\tag{$\ast\ast$}
\end{equation*}
Every $i$ has one sender and one receiver and every $j$ one owner, so
$\sum_wS_w=\sum_wR_w=1$ and $\sum_wK_w=\sum_wP_w=1$, and the sum of ($\ast\ast$) over $w$ is
$0=\tp YB-1+B'$, that is,
\begin{equation*}
\tp YB+B'=1.\tag{$\dagger$}
\end{equation*}

Step 6: the divergence. Write $m=m_{\eta,\sigma}(Y,X)$. For a predicate $\Gamma$ on $V\times V$,
summing entry by entry the diagonal factors $\diag\bigl(i\mapsto\ind{\eta(i)=e}\,\sigma(i)\bigr)$ over
the edges $e$ with $\Gamma(\Ends e)$, and the matrices of the sessions $s$ with $\Gamma(\src(s),\snk(s))$,
gives
\[
\sum_{a\in E\sqcup S,\ \Gamma(\augends(a))}m(a)
=-\tp Y\diag\bigl(i\mapsto\ind{\Gamma(\Ends\eta(i))}\,\sigma(i)\bigr)X
+\diag\bigl(j\mapsto\ind{\Gamma(\src(o(j)),\snk(o(j)))}\bigr).
\]
Fix $v\in V$ and apply this to the predicates ``the second entry is $v$'' and ``the first entry is
$v$''. With $\Delta^r_v=\diag\bigl(i\mapsto\ind{(\Ends\eta(i))_r=v}\,\sigma(i)\bigr)$ for $r=1,2$,
\[
\Div m(v)=-\tp Y(\Delta^2_v-\Delta^1_v)X+K_v-P_v.
\]
By the definition of sender and receiver (\cref{def:code}), $\sigma(i)=1$ and
$\Ends\eta(i)=(\snd(i),\rcv(i))$ if $\varphi_C(i)=\tru$, and $\sigma(i)=-1$ and
$\Ends\eta(i)=(\rcv(i),\snd(i))$ otherwise; in both cases $\Delta^1_v-\Delta^2_v=S_v-R_v$. By
($\ast\ast$) and ($\dagger$),
\[
\Div m(v)=\tp YS_vX-\tp YR_vX+K_v-P_v=(\tp YB+B')P_v-P_v=0.
\]

(b) The edge matrix $(-\tp Y)\,\Delta\,X$, $\Delta=\diag(i\mapsto\ind{\eta(i)=e}\,\sigma(i))$, has
rank at most $\rank\Delta$, the number of $i$ with $\eta(i)=e$ and $\sigma(i)\ne0$; the session
matrix is diagonal with entry $1$ exactly at the $j$ with $o(j)=s$ and $0$ elsewhere. The identity
for the load follows by induction on $C$: prepending a transmission $t$ adds $\ind{\edge t=e}$ to
both sides.
\end{proof}

\subsection{Reduction to the complex numbers}

\begin{lemma}[Reduction to $\C$]\label{lem:complex}
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a field of characteristic zero and $s\subseteq K$ a finite set. Let $\Q[s]$ be
the $\Q$-subalgebra of $K$ generated by $s$. There is a ring homomorphism $\Q[s]\to\C$.
\item Let $J$ be finite, let $R$ and $R'$ be commutative rings, $f\colon R\to R'$ a ring
homomorphism, $T\in\N$, $\eta\colon\nset T\to E$, $\varphi\colon\nset T\to\{\tru,\fls\}$ and
$Y,X\in R^{\nset T\times J}$. For every $a\in E\sqcup S$, the matrix obtained by applying $f$ to
every entry of $m_{\eta,\sigma^R_\varphi}(Y,X)(a)$ is $m_{\eta,\sigma^{R'}_\varphi}(f(Y),f(X))(a)$,
where $f(Y)$ and $f(X)$ are obtained by applying $f$ to every entry.
\item Let $J$ be finite, $K$ a field of characteristic zero, $T\in\N$, $\eta\colon\nset T\to E$,
$\varphi\colon\nset T\to\{\tru,\fls\}$ and $Y,X\in K^{\nset T\times J}$. If
$m_{\eta,\sigma^K_\varphi}(Y,X)$ is a circulation on $\aug N$, there are
$Y',X'\in\C^{\nset T\times J}$ such that $m_{\eta,\sigma^\C_\varphi}(Y',X')$ is a circulation on
$\aug N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The algebra $\Q[s]$ is a finitely generated $\Q$-algebra and a nonzero subring of $K$; let
$\mathfrak m$ be a maximal ideal. The field $\Q[s]/\mathfrak m$ is a finitely generated
$\Q$-algebra, hence finite-dimensional over $\Q$ by Zariski's lemma, hence algebraic over $\Q$, and
it embeds into the algebraically closed field $\C$. Compose with the quotient map.

(b) Entrywise application of $f$ commutes with sums, products, transposes and negation, maps
$\sigma^R_\varphi(i)$ to $\sigma^{R'}_\varphi(i)$ and fixes the entries $0$ and $1$.

(c) An additive map commutes with divergence, so it maps circulations to circulations, and an
injective one also reflects them. Let $s$ be the finite set of entries of $Y$ and $X$, read $Y$, $X$ over
$\Q[s]$ as $Y_s$, $X_s$, and let $\phi\colon\Q[s]\to\C$ be given by (a). By (b) the injective
inclusion $\Q[s]\to K$ maps $m_{\eta,\sigma^{\Q[s]}_\varphi}(Y_s,X_s)$ to the circulation
$m_{\eta,\sigma^K_\varphi}(Y,X)$, so it is a circulation, and $\phi$ maps it to the circulation
$m_{\eta,\sigma^\C_\varphi}(Y',X')$ with $Y'=\phi(Y_s)$, $X'=\phi(X_s)$.
\end{proof}

\section{Potentials, determinant contraction and the girth bounds}\label{sec:rank}

This section proves \cref{thm:weighted,thm:girth}. A cycle condition gives, for every arc $e$ with
$l(e)<\gamma(e)$, a potential that bounds every scalar circulation on $e$ by the other arcs
(\cref{prop:potential}), and a contraction of determinants over feasible triples turns these scalar
bounds into the rank inequality \cref{thm:rank-inequality} for the matrix circulation of a code
(\cref{sec:circulation}). The potentials and the matrix preliminaries are used again in
\cref{sec:grouped}.

Throughout the section $V$ and $A$ are sets, $\varepsilon\colon A\to V\times V$, and for an arc $a$
we write $\varepsilon(a)=(\varepsilon(a)_1,\varepsilon(a)_2)$; an arc $a$ \emph{joins} $u$ and $w$ if
$\varepsilon(a)=(u,w)$ or $\varepsilon(a)=(w,u)$, also when $V$ and $A$ are infinite. Cycles of
$\varepsilon$ are those of \cref{def:network}, and divergence and circulations of $\varepsilon$ are
those of \cref{def:circulation}. For
$l,\gamma\colon A\to\R$ we say that $(l,\gamma)$ satisfies the \emph{cycle condition} for
$\varepsilon$ if
\[
\gamma(c_i)\le\sum_{k\in\nset{n+1}}l(c_k)
\qquad\text{for every }n\in\N,\text{ every cycle }(c,v)\text{ of }\varepsilon\text{ with }n+1\text{ arcs and every }i\in\nset{n+1}.
\]

\subsection{Potentials from the cycle condition}\label{sec:rank-potentials}

\begin{proposition}[Potentials]\label{prop:potential}
\begin{enumerate}[label=(\alph*)]
\item Let $l,\gamma\colon A\to\R$ with $l(a)>0$ for every $a\in A$, such that $(l,\gamma)$ satisfies
the cycle condition for $\varepsilon$, and let $e\in A$ with $l(e)<\gamma(e)$. Then there is
$\pi\colon V\to\R$ with
\[
\pi(\varepsilon(e)_1)-\pi(\varepsilon(e)_2)=\gamma(e)-l(e)
\qquad\text{and}\qquad
\abs{\pi(\varepsilon(a)_2)-\pi(\varepsilon(a)_1)}\le l(a)\ \text{ for every }a\in A,\ a\ne e.
\]
\item Let $V$ and $A$ be finite with decidable equality, $M$ a real normed space, $m\colon A\to M$ a
circulation of $\varepsilon$, $l\colon A\to\R$, $\pi\colon V\to\R$ and $e\in A$ such that
$\abs{\pi(\varepsilon(a)_2)-\pi(\varepsilon(a)_1)}\le l(a)$ for every $a\ne e$ and
$\pi(\varepsilon(e)_1)-\pi(\varepsilon(e)_2)\ge0$. Then
\[
\bigl(\pi(\varepsilon(e)_1)-\pi(\varepsilon(e)_2)\bigr)\nrm{m(e)}\le\sum_{a\in A,\ a\ne e}l(a)\,\nrm{m(a)}.
\]
\item Let $V$ and $A$ be finite with decidable equality, $M$ a real normed space and
$l,\gamma\colon A\to\R$ with $l(a)>0$ for every $a$, such that $(l,\gamma)$ satisfies the cycle
condition for $\varepsilon$. For every circulation $m\colon A\to M$ of $\varepsilon$ and every
$e\in A$,
\[
\gamma(e)\,\nrm{m(e)}\le\sum_{a\in A}l(a)\,\nrm{m(a)}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $x=\varepsilon(e)_1$, $y=\varepsilon(e)_2$ and $c_0=\gamma(e)-l(e)>0$. A \emph{path} $s$ from
$y$ to $z$ is a list $\langle(a_0,w_0),\dots,(a_{r-1},w_{r-1})\rangle$ in $A\times V$ with $a_k\ne e$ such
that, with $w_{-1}=y$, the arc $a_k$ joins $w_{k-1}$ and $w_k$, the vertices $w_{-1},\dots,w_{r-1}$
are distinct and $w_{r-1}=z$; its length $l(s)$ is the sum of the $l(a_k)$. Let $\pi(z)$ be the
infimum of $c_0$ and the lengths of the paths from $y$ to $z$: the distance from $y$ in the
multigraph with $e$ deleted, truncated at $c_0$. Since $l>0$, $0\le\pi\le c_0$, and the empty path
gives $\pi(y)=0$. A path from $y$ to $x$ closed by $e$ is a cycle through $e$ (its arcs are
distinct, since none is $e$ and each joins one pair of consecutive vertices; the empty path gives
the loop $e$), so the cycle condition gives $\gamma(e)\le l(s)+l(e)$, that is $l(s)\ge c_0$; hence $\pi(x)=c_0$, which is the first
claim. Let $a\ne e$ join $u$ and $w$; it suffices to show $\pi(w)\le\pi(u)+l(a)$, since $a$ joins
its ends in both orders. The bound $\pi(w)\le c_0+l(a)$ is clear. For a path $s$ from $y$ to $u$:
if $w$ lies on $s$, the initial segment of $s$ ending at $w$ is a path of length at most $l(s)$;
otherwise $s\,\langle(a,w)\rangle$ is a path of length $l(s)+l(a)$. In both cases
$\pi(w)\le l(s)+l(a)$. So $\pi(w)-l(a)$ is a lower bound of the set whose infimum is $\pi(u)$.

(b) Summation by parts (grouping by heads and tails) gives
$\sum_{a\in A}\bigl(\pi(\varepsilon(a)_2)-\pi(\varepsilon(a)_1)\bigr)m(a)=\sum_{v\in V}\pi(v)\Div m(v)=0$.
Move the term of $e$ to the other side; its coefficient is nonnegative, so the triangle inequality
and the hypothesis give the claim.

(c) If $\gamma(e)\le l(e)$ the claim is clear. Otherwise combine the potential of (a) with (b) and
add $l(e)\nrm{m(e)}$ to both sides.
\end{proof}

\subsection{Feasible triples and determinant contraction}\label{sec:rank-feasible}

In this subsection $n$ is a finite set with decidable equality, all matrices are complex matrices
indexed by $n\times n$ unless stated otherwise, $m=\card n$, $1$ is the identity matrix and
$\unit j\in\C^n$ is the $j$-th unit vector. For real numbers we use the convention $r/0=0$, so that
$(r/m)^m=1$ when $m=0$.

\begin{definition}[Hermitian form, feasible triple]\label{def:feasible}
For $R\in\C^{n\times n}$ and $x\in\C^n$ let $\hf Rx=\re(\ct xRx)$. A triple $(X,R,L)$ of matrices in
$\C^{n\times n}$ is \emph{feasible} if $R\psd0$, $L\psd0$ and
\[
\abs{\ct xXy}^2\le\hf Rx\,\hf Ly\qquad\text{for all }x,y\in\C^n.
\]
\end{definition}

\begin{lemma}[Matrix preliminaries]\label{lem:feasible-pairs}
\begin{enumerate}[label=(\alph*)]
\item (Congruence.) For all matrices $G,H,M,R,X$, finite families $(R_a)_{a\in s}$, $c\in\R$ and
$x,y\in\C^n$: $\ct x(My)=\ct{(\ct Mx)}y$, $\hf{GR\ct G}x=\hf R{\ct Gx}$, $\hf{G\ct G}x=\hf1{\ct Gx}$,
$\hf{\sum_{a\in s}R_a}x=\sum_{a\in s}\hf{R_a}x$ and $\hf{cR}x=c\,\hf Rx$; if $R\psd0$, then
$\hf Rx\ge0$. For every real $c\ge0$ the triple $(cX,\,cX\ct X,\,c\cdot1)$ is feasible, and if
$(X,R,L)$ is feasible, then $(GX\ct H,\,GR\ct G,\,HL\ct H)$ is feasible.
\item (Cauchy--Schwarz.) For $x,y\in\C^n$, $\hf1x=\nrm x^2\ge0$ and $\abs{\ct xy}^2\le\hf1x\,\hf1y$.
If $(X,R,L)$ is feasible, then $\abs{\ct xXy}\le\sqrt{\hf Rx}\sqrt{\hf Ly}$ for all $x,y$. If $I$ is
a set, $s\subseteq I$ is finite and $X,R,L\colon I\to\C^{n\times n}$ are such that $(X_a,R_a,L_a)$ is
feasible for every $a\in I$, then for all $x,y\in\C^n$
\[
\sum_{a\in s}\abs{\ct xX_ay}\le\sqrt{\hf{\textstyle\sum_{a\in s}R_a}x}\,\sqrt{\hf{\textstyle\sum_{a\in s}L_a}y}.
\]
\item (Determinant and trace.) If $R\psd0$ and $\det R\ne0$, there is $G$ with $R=G\ct G$ and
$\det G\ne0$; $\det(GY\ct G)=\det Y\cdot\det(G\ct G)$ for all $G,Y$; if $Y\psd0$, then
$\imag\det Y=0$, $\re\det Y\ge0$ and $\re\det Y\le\bigl(\re\tr Y/m\bigr)^m$; if $X\psd0$ and
$\hf Xx\le\hf1x$ for every $x\in\C^n$, then $\re\det X\le1$.
\item (Range projections.) Let $n'$ be a finite set and $B\in\C^{n\times n'}$. There is
$P\in\C^{n\times n}$ with $P\psd0$, $P^2=P$, $PB=B$, $\re\tr P=\rank B$ and $P=BK$ for some
$K\in\C^{n'\times n}$. If $P\psd0$ and $P^2=P$, then $\hf1{Pu}=\hf Pu$ for every $u\in\C^n$. Let
$s\ge0$ and let $X$ satisfy $\abs{\ct uXw}\le s\sqrt{\hf1u}\sqrt{\hf1w}$ for all $u,w\in\C^n$; if
$P\psd0$ and $P'\psd0$ with $P^2=P$, $P'^2=P'$, $PX=X$ and $XP'=X$, then $(X,sP,sP')$ is feasible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first identity is $\ct x(My)=\ct{(\ct Mx)}y$; with the real-linearity of $R\mapsto\hf Rx$ it
carries a congruence by $G$ and $H$ to the vectors $\ct Gx$ and $\ct Hy$, which gives the
feasibility of $(GX\ct H,GR\ct G,HL\ct H)$ from that of $(X,R,L)$, and that of
$(cX,cX\ct X,c\cdot1)$ from the Cauchy--Schwarz inequality $\abs{\ct xXy}^2\le\hf1{\ct Xx}\hf1y$.
(b) The Cauchy--Schwarz inequality in $\C^n$, square roots in the definition of feasibility, and the
Cauchy--Schwarz inequality in $\R^s$ after each term is bounded by the second claim. (c) Write a
positive semidefinite matrix as $U\diag(\lambda)\ct U$ with $U$ unitary and $\lambda_i\ge0$ (spectral
theorem): $G=U\diag(\sqrt{\lambda_i})$ gives the factorisation, the multiplicativity of the
determinant gives the identity, the inequality of arithmetic and geometric means gives the bound by
the trace, and under the last hypothesis every $\lambda_i\le1$. (d) With $B\ct B=U\diag(\lambda)\ct U$,
$P=U\diag(\ind{\lambda_i\ne0})\ct U$ is the orthogonal projection onto the range of $B\ct B$; then
$PB=B$ because $(1-P)B\ct B(1-P)=0$, $P=BK$ for $K=\ct B\,U\diag(\lambda_i^{-1}\ind{\lambda_i\ne0})\ct U$,
and $\re\tr P=\rank(B\ct B)=\rank B$. The second claim is $\ct u(Pu)=\ct{(Pu)}(Pu)$, and the third
follows from $\ct uXw=\ct{(Pu)}X(P'w)$, the hypothesis at $Pu$ and $P'w$, and the second.
\end{proof}

\begin{theorem}[Rank inequality]\label{thm:rank-inequality}
Let $V$ and $A$ be finite with decidable equality and let $l,\gamma\colon A\to\R$ with $l(a)>0$ and
$\gamma(a)>0$ for every $a$, such that $(l,\gamma)$ satisfies the cycle condition for
$\varepsilon$. Let $M\colon A\to\C^{n\times n}$ be a circulation of $\varepsilon$, $A_0\subseteq A$
and $d\colon n\to\R$ with $d_j>0$ for every $j$ and $\sum_{a\in A_0}l(a)M(a)=\diag(d)$. Then
\[
\card n\le\sum_{a\in A}\frac{l(a)}{\gamma(a)}\rank M(a).
\]
\end{theorem}

\begin{proof}
For $F\colon A\to\C^{n\times n}\times\C^{n\times n}$ let $R_F=\sum_aF(a)_1$ and $L_F=\sum_aF(a)_2$;
call $F$ feasible if $(l(a)M(a),F(a)_1,F(a)_2)$ is feasible for every $a$, and put
$\operatorname{val}(F)=\re\det R_F\cdot\re\det L_F$. Let $D=\diag(d)$, $\kappa=(\prod_jd_j)^2>0$,
\[
W=\sum_{a\in A}\frac{l(a)}{\gamma(a)}\rank M(a)\ge0\qquad\text{and}\qquad q=(W/m)^m.
\]
All references to (a) to (d) are to \cref{lem:feasible-pairs}. We use one normalisation: if $R=G\ct G$
and $L=H\ct H$ with $\det G\ne0\ne\det H$, $c\in\R$, and
$\abs{\ct xXy}\le c\sqrt{\hf Rx}\sqrt{\hf Ly}$ for all $x,y$, then
\begin{equation*}
\abs{\ct u\bigl(G^{-1}X(\ct H)^{-1}\bigr)w}\le c\sqrt{\hf1u}\sqrt{\hf1w}\qquad\text{for all }u,w\in\C^n.\tag{N}
\end{equation*}
Indeed, for $x=\ct{(G^{-1})}u$ and $y=(\ct H)^{-1}w$ we have $\ct Gx=u$ and $\ct Hy=w$, so (a) gives
$\ct xXy=\ct u\,G^{-1}X(\ct H)^{-1}w$, $\hf Rx=\hf1u$ and $\hf Ly=\hf1w$.

Step 1 (determinant lower bound): $\kappa\le\operatorname{val}(F)$ for every feasible $F$. Let $R=R_F$
and $L=L_F$; they are positive semidefinite as sums of such matrices. First,
\begin{equation*}
\abs{\ct xDy}\le\sqrt{\hf Rx}\sqrt{\hf Ly}\qquad\text{for all }x,y,\tag{$\ast$}
\end{equation*}
since $\ct xDy=\sum_{a\in A_0}\ct x(l(a)M(a))y$, (b) over $A_0$ bounds its modulus, and adding the
terms of $A\setminus A_0$ does not decrease the two forms (a). Next, $\det R\ne0$: otherwise $Rx=0$
for some $x\ne0$, so $\hf Rx=0$, and ($\ast$) with $y=\unit j$ gives $\abs{\overline{x_j}\,d_j}\le0$,
so $x_j=0$ for every $j$. Likewise $\det L\ne0$, with $x=\unit j$. By (c), $R=G\ct G$ and $L=H\ct H$
with $G$, $H$ invertible. Let $Z=G^{-1}D(\ct H)^{-1}$. By ($\ast$) and (N) with $c=1$,
$\abs{\ct uZw}\le\sqrt{\hf1u}\sqrt{\hf1w}$; for $w=\ct Zu$ this reads
$\hf{Z\ct Z}u=\hf1w\le\sqrt{\hf1u}\sqrt{\hf1w}$, so $\hf{Z\ct Z}u\le\hf1u$ for every $u$, and (c)
gives $\re\det(Z\ct Z)\le1$. Since $D=GZ\ct H$,
\[
\Bigl(\prod_jd_j\Bigr)^2=\det(D\ct D)=\det(Z\ct Z)\,\det R\,\det L .
\]
The three factors on the right are real and nonnegative by (c), so
$\kappa=\re\det(Z\ct Z)\,\re\det R\,\re\det L\le\re\det R\,\re\det L$.

Step 2 (per-arc bound): for every feasible $F$, every $a\in A$ and all $x,y$,
\[
\abs{\ct x\bigl(l(a)M(a)\bigr)y}\le\frac{l(a)}{\gamma(a)}\sqrt{\hf{R_F}x}\,\sqrt{\hf{L_F}y}.
\]
The map $Z\mapsto\ct xZy$ is additive, so it commutes with the sums that define the divergence and
$b\mapsto\ct xM(b)y$ is a circulation of $\varepsilon$ with values in $\C$. \Cref{prop:potential}(c)
gives $\gamma(a)\abs{\ct xM(a)y}\le\sum_bl(b)\abs{\ct xM(b)y}=\sum_b\abs{\ct x(l(b)M(b))y}$, and (b)
with $s=A$ bounds the right side by $Q=\sqrt{\hf{R_F}x}\sqrt{\hf{L_F}y}$. Multiplying by
$l(a)/\gamma(a)>0$ gives the claim.

Step 3 (contraction step): for every feasible $F$ with $\det R_F\ne0$ and $\det L_F\ne0$ there is a
feasible $F'$ with $\operatorname{val}(F')\le q^2\operatorname{val}(F)$. By (c), $R_F=G\ct G$ and
$L_F=H\ct H$ with $G$, $H$ invertible. Let $s_a=l(a)/\gamma(a)\ge0$ and
$B(a)=G^{-1}M(a)(\ct H)^{-1}$. By Step 2 and (N) with $c=s_a$,
$\abs{\ct u(l(a)B(a))w}\le s_a\sqrt{\hf1u}\sqrt{\hf1w}$ for all $u,w$. By (d) applied to $B(a)$ and to
$\ct{B(a)}$ there are $P_a\psd0$ and $P'_a\psd0$ with $P_a^2=P_a$, $P_a'^2=P'_a$, $P_aB(a)=B(a)$,
$B(a)P'_a=B(a)$ (the conjugate transpose of $P'_a\ct{B(a)}=\ct{B(a)}$), and
$\re\tr P_a=\re\tr P'_a=\rank B(a)\le\rank M(a)$. By (d), $(l(a)B(a),s_aP_a,s_aP'_a)$ is feasible,
and since $G(l(a)B(a))\ct H=l(a)M(a)$, (a) shows that
$F'(a)=\bigl(G(s_aP_a)\ct G,\ H(s_aP'_a)\ct H\bigr)$ is feasible. Let $(Q,K)$ be $(P,G)$ or
$(P',H)$ and $Y=\sum_as_aQ_a\psd0$, so that $\sum_aK(s_aQ_a)\ct K=KY\ct K$ and
$0\le\re\tr Y\le\sum_as_a\rank M(a)=W$. By (c),
\[
\re\det(KY\ct K)=\re\det Y\cdot\re\det(K\ct K)\le\bigl(\re\tr Y/m\bigr)^m\re\det(K\ct K)\le q\,\re\det(K\ct K).
\]
With $K\ct K=R_F$ for $K=G$ and $K\ct K=L_F$ for $K=H$, the two determinants of $F'$ are at most
$q\re\det R_F$ and $q\re\det L_F$; all these numbers are nonnegative, so the bounds multiply.

Step 4 (conclusion). Suppose $W<m$. Then $m>0$ and $0\le W/m<1$, so $0\le q<1$. The family
$F_0(a)=\bigl(l(a)M(a)\ct{M(a)},\ l(a)\cdot1\bigr)$ is feasible by (a) with $c=l(a)$. By induction on
$k$ there is a feasible $F_k$ with $\operatorname{val}(F_k)\le q^{2k}\operatorname{val}(F_0)$: given
$F_k$, Step 1 gives $\operatorname{val}(F_k)\ge\kappa>0$, so neither determinant of $F_k$ vanishes,
and Step 3 gives $F_{k+1}$. Since $\operatorname{val}(F_0)\ge\kappa>0$ and $q^2<1$, some $k$ has
$q^{2k}\operatorname{val}(F_0)<\kappa$, and then $\kappa\le\operatorname{val}(F_k)<\kappa$ by Step 1,
a contradiction. Hence $m\le W$.
\end{proof}

\subsection{Proof of the girth bounds}\label{sec:rank-proofs}

\begin{proof}[Proof of \cref{thm:weighted}]
Let $T$ be the length of $C$. By \cref{thm:code-circulation} and \cref{lem:complex} there are
$Y',X'\in\C^{\nset T\times J}$ such that $M=m_{\eta_C,\sigma^\C_{\varphi_C}}(Y',X')$ is a circulation
on $\aug N$. Apply \cref{thm:rank-inequality} with $A=E\sqcup S$, $\varepsilon=\augends$, $n=J$ and
$A_0=S$: since $M(s)=\diag(j\mapsto\ind{o(j)=s})$, $\sum_{s\in S}l(s)M(s)=\diag(j\mapsto l(o(j)))$ with
positive entries, and the hypothesis on cycles is the cycle condition for $\augends$. The rank bounds
$\rank M(e)\le\load_C(e)$ and $\rank M(s)=\card{\{j : o(j)=s\}}$ of \cref{thm:code-circulation} give
the claim, since $l(e)/\gamma(e)>0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:girth}]
For $g<2$ the left side is $0$. For $g\ge2$ apply \cref{thm:weighted} with $l=1$ and $\gamma=g$; a
cycle with $n+1$ arcs has $n+1\ge g$. The fibres of $o$ partition $J$, so the session terms add up to
$\card J/g$, and multiplying by $g$ gives $(g-1)\card J\le\sum_e\load_C(e)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:cycle-packing}]
(b) Suppose the inequality of (a) holds for every cover, and let $l,\gamma$ be positive and satisfy
the cycle condition of \cref{thm:weighted}. Then $w=l/\gamma$ is a cover: $w\ge0$, and for a cycle
$(c,v)$ with $n+1$ arcs, $\gamma(c_k)\le\sum_jl(c_j)$ gives
$1=\sum_kl(c_k)/\sum_jl(c_j)\le\sum_kl(c_k)/\gamma(c_k)$. The inequality of (a) for this $w$ is
that of \cref{thm:weighted}. Conversely, assume that the inequality of \cref{thm:weighted} holds for
the given list $C$ and owner map $o$ for all positive $l,\gamma$ that satisfy the cycle condition.
Let $w$ be a cover and $\delta>0$. The functions $l=w+\delta$ and $\gamma=1$ are positive and satisfy
the cycle condition, so the assumed inequality gives
\[
\card J\le R+\delta\Bigl(\sum_{e\in E}\load_C(e)+\card J\Bigr),
\]
where $R$ is the right side of (a). Letting $\delta$ tend to $0$ proves the inequality of (a).

(a) By \cref{thm:weighted} and (b).
\end{proof}

We end with the capacity forms of the two bounds. Let $N$ be a network and $K$ a field of
characteristic zero. If $g\in\N$ and every cycle of $\aug N$ has at least $g$ arcs, then every rate $(k,n)$ that $N$ achieves over $K$ satisfies
$(g\tm1)\,\card S\,k\le n\sum_{e\in E}\cp(e)$, and if moreover $g\ge2$ and $S\ne\emptyset$, then
$\lcc KN\le\sum_{e\in E}\cp(e)\big/\bigl((g-1)\card S\bigr)$.
If $l,\gamma\colon E\sqcup S\to\R$ satisfy $l(a)>0$ and $\gamma(a)>0$ for every $a$, $(l,\gamma)$
satisfies the cycle condition for $\augends$ and $\theta=\sum_{s\in S}\bigl(1-l(s)/\gamma(s)\bigr)>0$,
then $\lcc KN\le\theta^{-1}\sum_{e\in E}l(e)\cp(e)/\gamma(e)$.
Indeed, a rate $(k,n)$ is achieved by a linear code $C$ with $J=S\times\nset k$, the first
projection as owner map and $\load_C(e)\le\cp(e)\,n$ for every $e$; every $s\in S$ owns exactly $k$
indices. So \cref{thm:girth} gives $(g\tm1)\card S\,k\le n\sum_e\cp(e)$, and \cref{thm:weighted}
gives $\theta k\le n\sum_el(e)\cp(e)/\gamma(e)$. For the capacity assertions take $n>0$, divide
by $(g-1)\card S\,n>0$, respectively by $\theta n>0$, and take the supremum.

\section{The network of Braverman and He}\label{sec:bh}

This section proves \cref{thm:bh}. Braverman and He build their network from the point and line
incidence graph of the projective plane $\mathrm{PG}(2,9)$, which has $182$ vertices and $910$
incidences: they delete a set $R$ of $175$ incidences, turn $157$ of the deleted incidences into
sessions between a point and a line, keep the other $735$ incidences as edges, and fix an order
$\pi$ of the $182$ vertices; the set $R$ and the order $\pi$ are listed in their Appendix~A
\cite[Section~4 and Appendix~A]{BravermanHe2026}. In \cref{def:bh} (\cref{app:bh}) the vertices
$0,\dots,90$ are the points and the vertices $91,\dots,181$ the lines, each given by the triple of
$\pts$ whose first non-zero coordinate is $1$, the list $\dels$ lists the deleted incidences, the
list $\nses$ those of them that are not sessions, and the list $\topo$ is the order of the vertices.
The upper bound in characteristic zero is \cref{thm:girth} with $g=6$ (\cref{lem:bh-girth}), and
the code over $\Fp9$ is checked from its coding vectors and from a certificate
(\cref{prop:bh-code}).

\subsection{Girth and counts}

\begin{lemma}[Girth and counts of $\NBH$]\label{lem:bh-girth}
\begin{enumerate}[label=(\alph*)]
\item $\card V=182$, $\card E=735$ and $\card S=157$; every edge $e$ has $\cp(e)=1$, so
$\sum_{e\in E}\cp(e)=735$.
\item Every cycle of $\aug\NBH$ has at least $6$ arcs, and $\aug\NBH$ has a cycle with exactly $6$
arcs.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $V=\nset{182}$ and $\cp(e)=1$ by \cref{def:bh}; the counts of $E$ and $S$ are finite
computations over the $910$ incidences.

(b) By \cref{def:bh} the arcs of $\aug\NBH$, the edges and the sessions, are distinct indices
$q<910$, and the arc $q$ joins the two vertices of the incidence $\incs_q=(a,91+j)$, where
$a,j<91$ and $\dotn(\pts_a,\pts_j)=0$. A finite computation shows that the $910$ incidences are
pairwise distinct. Hence every arc joins a point vertex, below $91$, to a line vertex, and two
distinct arcs never join the same two vertices. A second finite computation, over the list of the
neighbours of each point vertex, shows that two distinct point vertices have at most one common
neighbour: two distinct points of $\mathrm{PG}(2,9)$ lie on at most one common line.

Let a cycle of $\aug\NBH$ have $m$ arcs. Its vertices alternate between point and line vertices,
so $m$ is even. A cycle with $m=2$ has two distinct arcs that join the same two vertices, and a
cycle with $m=4$, begun at a point vertex $v_0$, has distinct point vertices $v_0,v_2$ with the
two distinct common neighbours $v_1,v_3$. Both are excluded, so $m\ge6$. The incidences with the
indices $0,101,100,10,11,1$ are $(0,92)$, $(10,92)$, $(10,91)$, $(1,91)$, $(1,101)$, $(0,101)$;
none of these indices lies in $\dels$, and the six edges form a cycle through the distinct
vertices $0,92,10,91,1,101$.
\end{proof}

\subsection{The code over \texorpdfstring{$\Fp9$}{F9}}

In the code of Braverman and He a vertex with triple $z$ takes as a basis $u,w$ the first two
normalised triples orthogonal to $z$ and writes each neighbouring normalised triple $y$ in the
local coordinates $y=\lambda u+\mu w$; the values on the incidences at a point vertex are the
evaluations of a quartic form $Q(\lambda,\mu)$, those at a line vertex the evaluations of
$Q(\lambda^3,\mu^3)$, and every vertex interpolates the five coefficients from five values it
already knows and sends one evaluation along each outgoing edge \cite[Section~4]{BravermanHe2026}.

The code $C_{\mathrm{BH}}$ of \cref{def:bh-code} (\cref{app:bh}) is given instead by its coding
vectors: for every incidence $q$ a vector $x_q\in\Fp9^J$ with $J=S\times\nset1$, stored as a list of
digits in base $9$, and it sends every edge once, from its tail to its head, in the order of
the positions of the tails in $\topo$. The sender of an edge is its tail and the sender of a
session its sink. A certificate lists for every incidence $q$ coefficients $\gamma(c)\in\Fp9$ and indices
$i$, each the index of an edge whose head is the sender of $q$ or of a session whose source is the
sender of $q$. The checks behind \cref{prop:bh-code} are finite
computations on these lists: for every edge $q$ the vector $x_q$, and for every session $q$ the
unit vector of its message, is the combination that the certificate gives of the vectors of these
edges and of the unit vectors of the messages of these sessions; every edge goes from an earlier to
a later vertex of $\topo$; and the sessions are the entries of a fixed list of $157$ indices. The
lists are those of \path{B0073/BravermanHe/Table.lean}.

\begin{proposition}[The code over $\Fp9$]\label{prop:bh-code}
The list $C_{\mathrm{BH}}$ is a linear code over $\Fp9$ for the owner map $J\to S$,
$(s,a)\mapsto s$, and $\load_{C_{\mathrm{BH}}}(e)\le\cp(e)\cdot1$ for every edge $e$. In
particular $\NBH$ achieves the rate $(1,1)$ over $\Fp9$.
\end{proposition}

The proof of \cref{prop:bh-code} is given in \cref{app:bh}, after \cref{def:bh-code}.

\subsection{Capacities and fractional flow}

Braverman and He state that every fractional multicommodity flow on their network has common rate
at most $735/785=147/157$, since the two terminals of every session are at distance at least $5$
\cite[Section~4]{BravermanHe2026}. The proof below obtains the bound on $\flow(\NBH)$ from the
bound in characteristic zero.

\begin{proof}[Proof of \cref{thm:bh}]
Let $K$ be a field of characteristic $3$ and $L$ a field of characteristic zero.

Rates over $\Fp9$ and in characteristic three. The network $\NBH$ achieves the rate $(1,1)$ over
$\Fp9$ by \cref{prop:bh-code}. The field $\Fp9$ is a $\Z/3$-algebra with a basis of two elements,
so \cref{prop:change-field}(c) with $p=3$ and $m=2$ gives the rate $(2,2)$ over $K$, whence
$1\le\lcc K\NBH$ by \cref{def:code}.

Characteristic zero. By \cref{def:code} it suffices to show $k/n\le147/157$ whenever $n>0$ and $C$
is a linear code over $L$ for the owner map $S\times\nset k\to S$, $(i,a)\mapsto i$, with
$\load_C(e)\le\cp(e)\,n=n$ for every edge $e$. By \cref{lem:bh-girth}, \cref{thm:girth} with
$J=S\times\nset k$ and $g=6$ gives $5\cdot\card S\cdot k\le\sum_{e\in E}\load_C(e)\le\card E\cdot n$,
that is $785k\le735n$. Hence $\lcc L\NBH\le147/157$, and $147/157<1\le\lcc K\NBH$.

Fractional flow. By \cref{prop:flow-capacity} with $F=\Q$ and the bound in characteristic zero,
$\flow(\NBH)\le\lcc{\Q}\NBH\le147/157$.

The source cut. A finite computation shows that the vertex $23$ is the source and not the sink of
the five sessions with the indices $231,234,236,237,238$, and that the edges with an end at $23$ are
those with the indices $230,232,233,235,239$. Let $F$ be a field and $C$ a linear code over $F$
that witnesses the rate $(k,n)$, and let $W$ be the span of the unit vectors of the messages of the
sessions whose source is not $23$ and of the coding vectors of the transmissions on these five
edges. By induction along $C$, every vector known at a vertex other than $23$ lies in $W$. The
sinks of the five sessions are such vertices, so $W$ contains the unit vectors of their $5k$
messages, which are independent modulo the unit vectors of the messages of the other sessions.
Hence $5k$ is at most the number of transmissions on the five edges, which is at most $5n$, so
$k\le n$. By \cref{def:code}, $\lcc F\NBH\le1$ for every field $F$, and with the bound in
characteristic three, $\lcc K\NBH=1$.
\end{proof}

\section{Graphs of Lazebnik and Ustimenko}\label{sec:lu}

This section defines the bipartite graphs $\LU Fk$ of Lazebnik and Ustimenko on which the
networks of \cref{sec:construction} are built, describes the neighbours of a vertex by an explicit
recurrence in its coordinates (\cref{lem:lu-neighbours,lem:lu-affine}), which the code of
\cref{sec:achievability} uses, and states the lower bound $2\fl{(k+1)/2}+4$ on the length of their
cycles for $k\ge2$ (\cref{thm:lu-girth}).

Throughout, $F$ is a field and $k\in\N$. Sequences are maps $\N\to F$, written $l=(l_t)_{t\in\N}$;
sums and scalar multiples of sequences are taken entrywise. Arithmetic on natural-number indices
follows the convention of \cref{sec:defs}. The identities involving a predecessor are used only in
the indicated ranges.

\subsection{The graph}

\begin{definition}[The graph $\LU Fk$]\label{def:lu}
For $v\in F^{\nset{k+1}}$ let $\bar v\colon\N\to F$ be the sequence with $\bar v_i=v_i$ for $i\le k$
and $\bar v_i=0$ for $i>k$. Sequences $l$, $r$ are \emph{incident}, written $\cn{Inc}_k(l,r)$, if for
every $i$ with $2\le i\le k$
\[
l_i+r_i=\begin{cases}r_0\,l_{i-2}&\text{if }i\bmod4\in\{2,3\},\\ l_0\,r_{i-2}&\text{if }i\bmod4\in\{0,1\}.\end{cases}
\]
The vertex set of $\LU Fk$ is $L\sqcup R$ with the \emph{left vertices}
$L=\{l\in F^{\nset{k+1}}:\bar l_1=\bar l_2\}$ and the \emph{right vertices}
$R=\{r\in F^{\nset{k+1}}:\bar r_1=0\}$. A left vertex $l$ and a right vertex $r$ are adjacent if
$\cn{Inc}_k(\bar l,\bar r)$; there are no other edges. The \emph{field colour} of a vertex $v$ is
$\fcol{v}=\bar v_0$.
\end{definition}

\subsection{Neighbours of a given field colour}

\begin{definition}[Neighbour maps]\label{def:lu-neighbours}
For sequences $l$, $r$ and $x,y\in F$ define sequences $\cn{R}(l,y)$ and $\Lambda(r,x)$ by
\begin{align*}
\cn{R}(l,y)_0&=y,\quad \cn{R}(l,y)_1=0,\quad
\cn{R}(l,y)_{t+2}=-l_{t+2}+\begin{cases}y\,l_t&\text{if }(t+2)\bmod4\in\{2,3\},\\ l_0\,\cn{R}(l,y)_t&\text{otherwise,}\end{cases}\\
\Lambda(r,x)_0&=x,\quad \Lambda(r,x)_1=-r_2+r_0x,\quad
\Lambda(r,x)_{t+2}=-r_{t+2}+\begin{cases}r_0\,\Lambda(r,x)_t&\text{if }(t+2)\bmod4\in\{2,3\},\\ x\,r_t&\text{otherwise.}\end{cases}
\end{align*}
For $l\in F^{\nset{k+1}}$ and $y\in F$, $\cn{RV}(l,y)\in R$ is the vector
$(\cn{R}(\bar l,y)_i)_{i\le k}$. For $r\in F^{\nset{k+1}}$ and $x\in F$ let
$\Lambda_k(r,x)_t=0$ if $t=1$ and $k<2$, and $\Lambda_k(r,x)_t=\Lambda(r,x)_t$ otherwise, and let
$\cn{LV}(r,x)\in L$ be the vector $(\Lambda_k(\bar r,x)_i)_{i\le k}$.
\end{definition}

That $\cn{RV}(l,y)\in R$ and $\cn{LV}(r,x)\in L$ follows from $\cn{R}(l,y)_1=0$ and
$\Lambda(r,x)_1=\Lambda(r,x)_2$ (\cref{lem:lu-neighbours}(d)), and for $k<2$ from the definition of
$\Lambda_k$.

\begin{lemma}[Neighbours]\label{lem:lu-neighbours}
\begin{enumerate}[label=(\alph*)]
\item For $v,w\in F^{\nset{k+1}}$, $\bar v_i=v_i$ for $i\le k$, and $v=w$ if $\bar v_t=\bar w_t$ for
every $t\le k$. For $l\in L$ and $r\in R$, $l$ and $r$ are adjacent in $\LU Fk$ if and only if
$\cn{Inc}_k(\bar l,\bar r)$.
\item Let $l,r,r'$ be sequences with $r_1=r'_1=0$, $\cn{Inc}_k(l,r)$, $\cn{Inc}_k(l,r')$ and
$r_0=r'_0$. Then $r_t=r'_t$ for every $t\le k$.
\item Let $k\ge2$ and let $l,l',r$ be sequences with $l_1=l_2$, $l'_1=l'_2$, $\cn{Inc}_k(l,r)$,
$\cn{Inc}_k(l',r)$ and $l_0=l'_0$. Then $l_t=l'_t$ for every $t\le k$.
\item For all sequences $l$, $r$ and $x,y\in F$: $\cn{Inc}_k(l,\cn{R}(l,y))$ and
$\cn{Inc}_k(\Lambda(r,x),r)$; $\cn{R}(l,y)_0=y$, $\cn{R}(l,y)_1=0$, $\Lambda(r,x)_0=x$ and
$\Lambda(r,x)_1=\Lambda(r,x)_2$.
\item For a sequence $f$ and $t\in\N$, the sequence of the vector $(f_i)_{i\le k}$ has the entry $f_t$
at $t$ if $t\le k$ and $0$ otherwise. For $t\le k$, $\overline{\cn{RV}(l,y)}_t=\cn{R}(\bar l,y)_t$,
and if $k\ge2$, $\overline{\cn{LV}(r,x)}_t=\Lambda(\bar r,x)_t$. If $\cn{Inc}_k(l,r)$, $l_t=l'_t$ and
$r_t=r'_t$ for every $t\le k$, then $\cn{Inc}_k(l',r')$.
\item For $l,r\in F^{\nset{k+1}}$ and $x,y\in F$, $\fcol{\cn{RV}(l,y)}=y$ and $\fcol{\cn{LV}(r,x)}=x$.
Every $l\in L$ is adjacent to $\cn{RV}(l,y)$ for every $y\in F$, and if $k\ge2$, every $r\in R$ is
adjacent to $\cn{LV}(r,x)$ for every $x\in F$.
\item If $l\in L$ and $r\in R$ are adjacent, then $r=\cn{RV}(l,\fcol{r})$, and if moreover $k\ge2$,
then $l=\cn{LV}(r,\fcol{l})$.
\item Let $k\ge2$. For $r\in R$ and $x\in F$, $\cn{RV}(\cn{LV}(r,x),\fcol{r})=r$, and for $l\in L$ and
$y\in F$, $\cn{LV}(\cn{RV}(l,y),\fcol{l})=l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (e) are immediate from \cref{def:lu,def:lu-neighbours}; the claim on $\cn{LV}$ in (e) uses
$\Lambda_k=\Lambda$ for $k\ge2$, and the last claim of (e) holds because the incidence equations at
$2\le i\le k$ involve only the indices $0$, $i-2$ and $i$, all at most $k$.

(b) and (c) In both cases the two incidence equations at $i=t+2\le k$ have equal right sides as soon
as the two sequences that vary agree at the indices $0$ and $t$: these sides are $r_0l_t$ and
$r'_0l_t$, or $l_0r_t$ and $l_0r'_t$, in (b), and $r_0l_t$ and $r_0l'_t$, or $l_0r_t$ and $l'_0r_t$,
in (c). Subtracting the equations then gives agreement at $t+2$, and strong induction on $t\le k$
proves the claims. The start is the hypothesis at $0$ and $1$ in (b); in (c) it is the hypothesis at
$0$ together with $l_1=l_2=l'_2=l'_1$, where $l_2=l'_2$ is the step at $i=2$ (here $k\ge2$ is used).

(d) The recursions at the index $t+2$ are the incidence equations at $i=t+2$, read with
$\cn{R}(l,y)_0=y$ and $\Lambda(r,x)_0=x$; the values at $0$ and $1$ are the definitions, and
$\Lambda(r,x)_2=-r_2+r_0x=\Lambda(r,x)_1$.

(f) follows from (a), (d) and (e). (g) Both $r$ and $\cn{RV}(l,\fcol{r})$ are right neighbours of
$l$ of field colour $\fcol{r}$ by (f), so they are equal by (b) and (a); the second claim follows in
the same way from (c). (h) Apply (g) to the adjacent pairs $(\cn{LV}(r,x),r)$ and
$(l,\cn{RV}(l,y))$ of (f).
\end{proof}

\begin{lemma}[Affinity in the field colour]\label{lem:lu-affine}
Let $l$, $r$ be sequences.
\begin{enumerate}[label=(\alph*)]
\item For every $y\in F$ and $m\in\N$: if $l_i=l'_i$ for every $i\le m$, then
$\cn{R}(l,y)_m=\cn{R}(l',y)_m$. For every $t$,
$\cn{R}(l,y)_{t+2}+l_{t+2}=y\,l_t$ if $(t+2)\bmod4\in\{2,3\}$ and $l_0\,\cn{R}(l,y)_t$ otherwise.
\item For every $m$ there are $\alpha,\beta\in F$ with $\cn{R}(l,y)_m=\alpha+\beta y$ for every
$y\in F$.
\item For every $x\in F$ and $m\in\N$: if $r_i=r'_i$ for every $i\le\max(m,2)$, then
$\Lambda(r,x)_m=\Lambda(r',x)_m$. For every $t$, $\Lambda(r,x)_{t+2}+r_{t+2}=r_0\Lambda(r,x)_t$ if
$(t+2)\bmod4\in\{2,3\}$ and $x\,r_t$ otherwise.
\item Let $\varphi$ be a ring endomorphism of $F$ with $\varphi(\varphi(\xi))=\xi$ for every $\xi$.
For every $m$ there are $\alpha,\beta\in F$ with $\varphi(\Lambda(r,\varphi(\xi))_m)=\alpha+\beta\xi$
for every $\xi\in F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (c): the first claims by induction on $m$, since the recursion for the index $t+2$ uses only
the indices $0$, $t$, $t+2$ (and the index $2$ for $\Lambda_1$); the identities are the recursions.

(b) and (d) By induction on $m$: the entries at $0$ and $1$ are affine in the field colour, and the
recursion at $t+2$ adds a constant to either the field colour times a constant or a constant times the
entry at $t$. In (d) the induction runs on $\varphi(\Lambda(r,\varphi(\xi))_m)$: as $\varphi$ is a ring
endomorphism with $\varphi(\varphi(\xi))=\xi$, the entries at $0$ and $1$ become $\xi$ and
$-\varphi(r_2)+\varphi(r_0)\xi$, and the step is the same.
\end{proof}

\subsection{The girth}

\begin{theorem}[Girth]\label{thm:lu-girth}
Let $k\ge2$.
\begin{enumerate}[label=(\alph*)]
\item Let $n>0$ and let $(v_t)_{t\in\N}$ be vertices of $\LU Fk$ such that $v_t$ and $v_{t+1}$ are
adjacent, $v_{t+n}=v_t$ and $v_t\ne v_{t+2}$ for every $t$. Then $2\fl{(k+1)/2}+4\le n$.
\item $2\fl{(k+1)/2}+4\le\egirth(\LU Fk)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
(a) Shifting the index by one, we may assume that $v_0$ is a right vertex; then $n$ is even, since
edges join left and right vertices only. For $0<j<n$ the distinct vertices $v_{j-1}$ and $v_{j+1}$
are neighbours of $v_j$ on the same side, so they have distinct field colours by
\cref{lem:lu-neighbours}(a),(b),(c). The proof applies to the closed walk a pair of maps on left and right
sequences that preserves incidence and keeps distinct field colours distinct, composed of
translations of the field colour and of translations of the coordinates $2,\dots,k$ along solutions
of the linearised incidence equations, chosen so that the image of $v_0$ vanishes at $0,\dots,k$.
Along the image walk the projection $v\mapsto(v_0,v_2,v_3,v_5,v_7,\dots)$, with $v_{2m-1}$ at place
$m\ge2$, behaves in layers: with $N=\fl{(k+1)/2}$, after $j$ steps the entries at places $j,\dots,N$
are still $0$ and the entry at place $j-2$ is nonzero for $2\le j\le N+2$. This holds because, by
the incidence equations, the difference of the entries at place $m$ of the two neighbours of a vertex
is either the difference of their field colours, which is nonzero, times the entry of the vertex at
place $m-1$, or the field colour of the vertex times the difference of the entries of the neighbours
at place $m-1$. Running this from both ends of the closed walk, which also starts
and ends at the image of $v_0$, gives a contradiction at its midpoint unless $n\ge2N+4$.

(b) A cycle with $L\ge3$ vertices, read periodically, satisfies the hypotheses of (a) with $n=L$,
as $v_t=v_{t+2}$ would force $L\mid2$.
\end{proof}

\section{The networks of the characteristic-\texorpdfstring{$p$}{p} construction}\label{sec:construction}

This section builds, for a prime $p$ and $k\in\N$, the network $\Nk k$ of \cref{thm:sep}. Its
vertices are the vertices of a graph $\LU Fk$ of Lazebnik and Ustimenko over a field $F$ with
$q=s^2$ elements, $s$ a power of $p$ close to $k^3$, together with a hub, interior vertices of paths
from the vertices of middle colour to the hub, and two leaves for every session. The sessions are
the edges of $\LU Fk$ between an early and a late colour class that lie in a triangular region of
the colour square; they are removed from the graph and replaced by a pair of leaves. The code of
\cref{sec:achievability} lives on $\Nk k$, and the bounds of \cref{sec:separation} use the girth
of the contracted network $\Ncore k$ (\cref{prop:core-girth}) and the counts of \cref{prop:size}.

For a field $F$ and $k\in\N$ we use the graph $\LU Fk$ of \cref{def:lu}, and we write
$V_{\mathrm L}=\{l\in F^{k+1}:l_1=l_2\}$ and $V_{\mathrm R}=\{r\in F^{k+1}:r_1=0\}$ for its sets of
left and right vertices; a vector $v\in F^{k+1}$ is read as the sequence $(v_i)_{i\in\N}$ with
$v_i=0$ for $i>k$. For $l\in V_{\mathrm L}$, $r\in V_{\mathrm R}$ and $x,y\in F$ we write
$R(l,y)=\cn{RV}(l,y)\in V_{\mathrm R}$ and $\Lambda(r,x)=\cn{LV}(r,x)\in V_{\mathrm L}$ for the vertices
of \cref{def:lu-neighbours}. By \cref{lem:lu-neighbours}(f), $R(l,y)$ and $\Lambda(r,x)$ have $0$-th coordinates $y$ and $x$,
$l\sim R(l,y)$, and, if $k\ge2$, $\Lambda(r,x)\sim r$.

\subsection{Parameters}

\begin{lemma}[Parameters]\label{lem:parameters}
For $p,n\in\N$ let $\cn{clog}_p(n)$ be the least $m\in\N$ with $n\le p^m$ if $p>1$, and $0$ if
$p\le1$. For $p,k\in\N$ let
\begin{gather*}
e=\max\bigl(1,\cn{clog}_p(k^3)\bigr),\qquad s=p^e,\qquad q=s^2,\qquad D=(k\tm1)(s\tm1),\\
A=\fl{q/2}\tm D,\qquad B=q\tm A,\qquad M=B\tm A,\qquad L=\fl{(k+5)/2}.
\end{gather*}
\begin{enumerate}[label=(\alph*)]
\item $e\ge1$, $q=s\cdot s$, $A\le q$, $B+A=q$ and $k+4\le 2L$.
\item If $k\ge2$, then $3\le L$.
\item If $p>1$, then $k^3\le s$.
\item If $p>1$ and $k\ge2$, then $s<pk^3$, $D+1\le ks$, $64\le q$, $q+8\le 8A$, $M\le 2D+1$ and
$A<B$.
\item If $p$ is prime and $k\ge2$, then $2A+2D\le q$, $B+A=q$, $1\le D$ and $8\le A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) and (c) are immediate: $\fl{q/2}\le q$, $2\fl{(k+5)/2}\ge k+4$, $\fl{7/2}=3$, and
$k^3\le p^{\cn{clog}_p(k^3)}\le p^e$. (d) As $k^3\ge8>1$, $e=\cn{clog}_p(k^3)$ and minimality gives
$p^{e-1}<k^3$, so $s<pk^3$; by (c) and $k^2\ge4$, $4k\le s$, so $q\ge64$. With $k=a+1$, $s=b+1$ we
have $D=ab\ge1$ and $D+1\le ks$, so $4D+4\le q$ and $A+D=\fl{q/2}$; the remaining inequalities follow
from $q-1\le2\fl{q/2}\le q$ and $q\ge64$. (e) Primes exceed $1$, so this applies: $2A+2D=2\fl{q/2}\le q$,
$D\ge1$ and $8A\ge q+8\ge72$.
\end{proof}

These numbers depend on $p$ and $k$, which will always be clear from the context. The colours
$t<A$ are called early, the colours $A\le t<B$ middle and the colours $B\le t<q$ late; $D$ is the
degree bound of the interpolation of \cref{sec:achievability} and $L$ the length of the paths to
the hub.

\subsection{The network \texorpdfstring{$\Nk k$}{N\_k}}

\begin{definition}[The network $\Nk k$]\label{def:network-k}
Let $p$ be a prime and $k\in\N$, with the parameters of \cref{lem:parameters}. Let $F=\GF p{2e}$,
a field with $q$ elements (\cref{lem:counting}), and let $\lambda\colon\nset q\to F$ be a bijection,
fixed once and for all. Let $\Gamma=\LU Fk$; its vertices are the \emph{base vertices}.
\begin{enumerate}[label=(\alph*)]
\item The \emph{colour} of a base vertex is $\col(l)=\lambda^{-1}(l_0^{\,s})$ for $l\in V_{\mathrm L}$
and $\col(r)=\lambda^{-1}(r_0)$ for $r\in V_{\mathrm R}$; it lies in $\nset q$.
\item A \emph{base edge} is a pair $(l,j)\in V_{\mathrm L}\times\nset q$; it joins $l$ and
$\br(l,j)=R(l,\lambda(j))\in V_{\mathrm R}$.
\item A pair $(i,j)\in\N\times\N$ is a \emph{deleted cell} if
\[
\bigl(i<A,\ B\le j,\ i+((q\tm1)\tm j)+2\le A\bigr)\quad\text{or}\quad
\bigl(j<A,\ B\le i,\ j+((q\tm1)\tm i)+2\le A\bigr).
\]
A base edge $(l,j)$ is \emph{deleted} if $(\col(l),j)$ is a deleted cell. The deleted base edges
form the set $\Dem$ of \emph{demands}, the others the set $\CBE$ of \emph{core base edges}.
\item A colour $t$ is \emph{middle} if $A\le t<B$, and a base vertex is middle if its colour is.
The set of \emph{path indices} is $\PIdx=\{\text{middle base vertices}\}\times\{\tru,\fls\}\times\nset A$.
\item For a demand $d=(l,j)$ let $\early d=l$ and $\late d=\br(l,j)$ if $\col(l)<A$, and
$\early d=\br(l,j)$ and $\late d=l$ otherwise.
\end{enumerate}
The network $\Nk k$ has the vertex set
\[
V=\{\text{base vertices}\}\sqcup\{\hub\}\sqcup\bigl(\PIdx\times\nset{L\tm1}\bigr)\sqcup\bigl(\Dem\times\{\tru,\fls\}\bigr)
\]
and the edge set $E=\CBE\sqcup(\PIdx\times\nset L)\sqcup(\Dem\times\{\tru,\fls\})$. The vertex $\hub$
is the \emph{hub}, the vertices $(\pi,t)\in\PIdx\times\nset{L\tm1}$ are \emph{interior}, and the
vertices $(d,b)$ are \emph{leaves}, written $\cn{leaf}(d,b)$. For $\pi=(v,b,a)\in\PIdx$ and $t\in\N$ let
$\pi(0)=v$, $\pi(t)=(\pi,t-1)$ for $0<t<L$, and $\pi(t)=\hub$ for $t\ge L$. The ends are
\begin{align*}
\Ends(l,j)&=(l,\br(l,j))&&\text{for }(l,j)\in\CBE,\\
\Ends(\pi,t)&=(\pi(t),\pi(t+1))&&\text{for }(\pi,t)\in\PIdx\times\nset L,\\
\Ends(d,\tru)&=(\cn{leaf}(d,\tru),\early d),\quad \Ends(d,\fls)=(\late d,\cn{leaf}(d,\fls))&&\text{for }d\in\Dem.
\end{align*}
Every capacity is $1$, the session set is $\Dem$, and $\src(d)=\cn{leaf}(d,\tru)$,
$\snk(d)=\cn{leaf}(d,\fls)$.
\end{definition}

Thus every base edge $(l,j)$ is the edge $l\sim\br(l,j)$ of $\Gamma$, and every edge $l\sim r$ of
$\Gamma$ is the base edge $(l,\col(r))$ (\cref{lem:lu-neighbours}(f),(g) and \cref{lem:counting}(b)).
Each middle vertex carries $2A$ paths of length $L$ to the hub. Which base edges are demands depends
on $\lambda$; every statement below holds for the fixed $\lambda$.

The first picture shows the colour square $\nset q\times\nset q$, with the colour $\col(l)$ of the
left end of a base edge $(l,j)$ horizontally and the colour $j$ of its right end vertically, and the
two triangular regions of deleted cells, which are exchanged by swapping the two coordinates. The
second shows the paths $\pi(0),\pi(1),\dots,\pi(L)$ of two path indices $\pi=(x,\fls,a)$ and
$\pi'=(x,\tru,a)$ at a middle base vertex $x$; the interior vertex $\pi(t)$ has height $t$.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(62,62)(-8,-8)
\put(0,0){\line(1,0){50}}\put(0,50){\line(1,0){50}}
\put(0,0){\line(0,1){50}}\put(50,0){\line(0,1){50}}
\put(0,35){\line(1,1){15}}\put(35,0){\line(1,1){15}}
\put(15,0){\line(0,-1){1.5}}\put(35,0){\line(0,-1){1.5}}
\put(0,15){\line(-1,0){1.5}}\put(0,35){\line(-1,0){1.5}}
\put(15,-4){\makebox(0,0){$A$}}\put(35,-4){\makebox(0,0){$B$}}
\put(0,-4){\makebox(0,0){$0$}}\put(50,-4){\makebox(0,0){$q$}}
\put(-4,15){\makebox(0,0){$A$}}\put(-4,35){\makebox(0,0){$B$}}
\put(-4,50){\makebox(0,0){$q$}}
\put(25,-7.5){\makebox(0,0){$\col(l)$}}\put(-7.5,25){\makebox(0,0){$j$}}
\put(4,46){\makebox(0,0){$\Dem$}}\put(46,4){\makebox(0,0){$\Dem$}}
\end{picture}
\qquad\qquad
\begin{picture}(50,62)(-5,-8)
\put(20,0){\circle*{1.5}}\put(20,48){\circle*{1.5}}
\put(20,0){\line(-1,1){12}}\put(20,0){\line(1,1){12}}
\put(8,12){\circle*{1.5}}\put(32,12){\circle*{1.5}}
\put(8,12){\line(0,1){8}}\put(32,12){\line(0,1){8}}
\put(8,20){\circle*{1.5}}\put(32,20){\circle*{1.5}}
\multiput(8,23)(0,2){3}{\circle*{0.5}}\multiput(32,23)(0,2){3}{\circle*{0.5}}
\put(8,30){\circle*{1.5}}\put(32,30){\circle*{1.5}}
\put(8,30){\line(2,3){12}}\put(32,30){\line(-2,3){12}}
\put(20,-4){\makebox(0,0){$x=\pi(0)$}}\put(20,52){\makebox(0,0){$\hub=\pi(L)$}}
\put(3,12){\makebox(0,0){$\pi(1)$}}\put(3,20){\makebox(0,0){$\pi(2)$}}
\put(1.5,30){\makebox(0,0){$\pi(L\tm1)$}}
\put(37,12){\makebox(0,0){$\pi'(1)$}}\put(37,20){\makebox(0,0){$\pi'(2)$}}
\put(38.5,30){\makebox(0,0){$\pi'(L\tm1)$}}
\end{picture}
\end{center}

\subsection{Counting}

\begin{lemma}[Counting]\label{lem:counting}
Let $p$ be a prime and $k\in\N$, and let $h$ be the number of right vertices of colour $0$.
\begin{enumerate}[label=(\alph*)]
\item $\card F=q$, $q>0$, and $(x^s)^s=x$ for every $x\in F$.
\item For $l\in V_{\mathrm L}$ and $i,j\in\nset q$: $\col(\br(l,j))=j$ and
$\col\bigl(\Lambda(r,\lambda(i)^s)\bigr)=i$ for $r\in V_{\mathrm R}$. If $\col(l)=i$ then
$l_0=\lambda(i)^s$, and if $\col(r)=j$ then $r_0=\lambda(j)$.
\item If $k\ge2$, then for all $i,j\in\nset q$ the map $l\mapsto\br(l,j)$ is a bijection from the
left vertices of colour $i$ to the right vertices of colour $j$, with inverse
$r\mapsto\Lambda(r,\lambda(i)^s)$.
\item If $k\ge2$, then every set of left vertices of one colour and every set of right vertices of
one colour has $h$ elements, $\card{V_{\mathrm L}}=qh$, every colour $i$ has $2h$ base vertices, and
\begin{gather*}
\card{\{(i,j)\in\nset q\times\nset q:(i,j)\text{ is a deleted cell}\}}=A(A\tm1),\qquad
\card\Dem=A(A\tm1)h,\\
\card\CBE=q(qh)\tm\card\Dem,\qquad
\card{\{\text{middle base vertices}\}}=M\cdot2h,\qquad
\card\PIdx=M\cdot2h\cdot2\cdot A.
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\GF p{2e}$ has $p^{2e}=q$ elements, and $(x^s)^s=x^q=x$ in a field with $q$ elements.
(b) follows from the $0$-th coordinates of $R(l,y)$ and $\Lambda(r,x)$ and from (a). (c) By (b) both
maps go between the stated sets, and they are mutually inverse by \cref{lem:lu-neighbours}(h), since
$l_0=\lambda(i)^s$ and $r_0=\lambda(j)$.

(d) By (c) every colour class of left vertices is in bijection with the right vertices of colour $0$,
and every colour class of right vertices with the left vertices of colour $0$; so every colour class has $h$ elements, summing over the $q$ colours gives $\card{V_{\mathrm L}}=qh$, and every colour has $h+h=2h$ base vertices. The counts of $\Dem$, middle vertices and $\PIdx$ follow by counting along the
maps $(l,j)\mapsto(\col(l),j)$ and $\col$, whose fibres have $h$ and $2h$ elements, with $B-A=M$, and
$\CBE$ is the complement of $\Dem$ in $V_{\mathrm L}\times\nset q$. The deleted cells form two disjoint triangular regions, exchanged by swapping coordinates
(disjoint as $A<B$); the first is in bijection with $\{(a,t)\in\nset A^2:a+t+2\le A\}$ by
$(i,j)\mapsto(i,q-1-j)$, and $2\sum_{a<A}(A-1-a)=A(A\tm1)$.
\end{proof}

\begin{lemma}[Sessions exist]\label{lem:demand-pos}
Let $p$ be a prime and $k\ge2$. Then $\card\Dem>0$.
\end{lemma}

\begin{proof}
$\card\Dem=A(A\tm1)h$ by \cref{lem:counting}(d), and $A\ge9$ because $8A\ge q+8\ge72$
(\cref{lem:parameters}(d)). The vectors $(\lambda(0),0,z_0,\dots,z_{k-2})$, $z\in F^{k-1}$, are
distinct right vertices of colour $0$, so $h\ge q^{k-1}>0$.
\end{proof}

\subsection{Structure}

For a vertex $x$ of $\Nk k$ let its \emph{height} be $\hgt(x)=0$ if $x$ is a base vertex or a leaf,
$\hgt(\hub)=L$, and $\hgt((\pi,t))=t+1$ for an interior vertex $(\pi,t)$.

\begin{lemma}[Structure of $\Nk k$]\label{lem:structure}
Let $p$ be a prime and $k\in\N$, $\pi\in\PIdx$ and $t\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $t\le L$ then $\hgt(\pi(t))=t$; $\pi(L)=\hub$; $\pi(t)$ is not a leaf; and if $0<t\le L$
then $\pi(t)$ is not a base vertex.
\item Every edge of $\Nk k$ has two distinct ends, and they are adjacent in $\ug{\Nk k}$.
\item $\Nk k$ has leaf terminals.
\item If $k\ge2$, then $\Nk k$ is simple and $\ug{\Nk k}$ is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) unwind the definitions of $\pi(t)$, $\hgt$ and $\Ends$; the ends of a path edge
$(\pi,t)$ have heights $t$ and $t+1$. (c) $\cn{leaf}(d,b)$ determines $(d,b)$, and by (a) the only
edge with end $\cn{leaf}(d,b)$ is $(d,b)$.

(d) Here $L\ge3$ (\cref{lem:parameters}(b)). Two edges with the same unordered pair of ends are equal,
by cases on their kinds: a right end $\br(l,j)$ determines $j$ (\cref{lem:counting}(b)), a path edge
has an end that is not a base vertex and none that is a leaf (by (a)), a leaf edge has a leaf end,
and two path edges with the same ends have the same heights, hence the same $t$, and the same
interior end, hence the same $\pi$. For connectivity, every vertex reaches $\hub$: interior vertices
along their paths, a middle vertex $v$ as $\pi(0)$ for $\pi=(v,\tru,0)$ (as $A\ge1$), and every
base vertex is adjacent to a middle vertex of colour $A$, because no cell $(i,A)$ or $(A,j)$ is
deleted: $l\sim\br(l,A)$, and $r=\br(l',\col(r))$ for $l'=\Lambda(r,\lambda(A)^s)$
(\cref{lem:counting}(b),(c)). Leaves are adjacent to base vertices.
\end{proof}

\subsection{The core network and its girth}

\begin{proposition}[The core network]\label{prop:core-girth}
Let $p$ be a prime and $k\in\N$. Let $\Ncore k$ be the network with the vertex set $V$ of $\Nk k$,
the edge set $\CBE\sqcup(\PIdx\times\nset L)$ with the ends of \cref{def:network-k}, every capacity
$1$, the session set $\Dem$, and $\src(d)=\early d$, $\snk(d)=\late d$. Let $\iota$ be the inclusion
of $E(\Ncore k)$ into $E(\Nk k)$, let $\phi\colon E(\Nk k)\to E(\Ncore k)\sqcup\{\bot\}$ be the
identity on core base edges and path edges and $\bot$ on leaf edges, and let $\psi\colon V\to V$
fix every base, hub and interior vertex and map $\cn{leaf}(d,\tru)\mapsto\early d$ and
$\cn{leaf}(d,\fls)\mapsto\late d$.
\begin{enumerate}[label=(\alph*)]
\item $\psi(\pi(t))=\pi(t)$ for every $\pi\in\PIdx$ and $t\in\N$, and $\phi(e)=e'$ if and only if
$e=\iota(e')$, for $e\in E(\Nk k)$ and $e'\in E(\Ncore k)$.
\item For every field $K$ and all $m,n\in\N$: if $\Nk k$ achieves the rate $(m,n)$ over $K$, then
$\Ncore k$ achieves the rate $(m,n)$ over $K$.
\item $\card{E(\Ncore k)}=\card\CBE+\card\PIdx\cdot L$.
\item If $k\ge2$, then every cycle of $\aug{(\Ncore k)}$ has at least $2L$ arcs, and
$\aug{(\Ncore k)}$ has a cycle with exactly $2L$ arcs.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (c) hold by definition. (b) Apply \cref{prop:contraction} to a code of $\Nk k$ with $\phi$,
$\psi$ and the same owner map: $\psi$ maps the ends of a leaf edge $(d,b)$ to the single vertex
$\early d$ or $\late d$, the ends of the other edges are preserved by (a), and $\psi$ maps the
terminals of $\Nk k$ to those of $\Ncore k$; by (a) and \cref{prop:contraction}(c) the load on $e'$
is the load on $\iota(e')$.

(d) Let $(c,v)$ be a cycle of $\aug{(\Ncore k)}$ with $n+1$ arcs, read periodically as
$\bar v(t)=v_{t\bmod(n+1)}$ for $t\in\N$; the cyclic predecessor of $\bar v(t)$ is $\bar v(t+n)$.
Recall $L\ge3$ (\cref{lem:parameters}(b)).

\emph{Step 1.} For a demand $d=(l,j)$, $\{\early d,\late d\}=\{l,\br(l,j)\}$, and these two
vertices are adjacent in $\Gamma$ (\cref{lem:lu-neighbours}(f)).

\emph{Step 2.} The ends of every arc are adjacent base vertices of $\Gamma$ (core base edges and,
by Step 1, session arcs) or the ends $\pi(u)$, $\pi(u+1)$ of a path edge, whose heights are $u$ and
$u+1$ (\cref{lem:structure}(a)). So the height changes by at most $1$ along an arc, and an interior
vertex $(\pi,u)=\pi(u+1)$ is joined only to $\pi(u)$ and $\pi(u+2)$.

\emph{Step 3.} $n+1\ge3$. No arc is a loop: by Step 2 its ends are a left and a right vertex of
$\Gamma$, or have heights $u$ and $u+1$. No two distinct arcs have the same pair of ends: two edges of
$\Ncore k$ are edges of the simple network $\Nk k$ (\cref{lem:structure}(d)); a path edge has an end
of positive height, while session arcs have base ends; and a base edge $(l,j)$ is determined by its
ends $l$ and $\br(l,j)$ (\cref{lem:counting}(b)), so by Step 1 two session arcs with the same ends
are the same demand, and a session arc and a core base edge cannot have the same ends, as one is
deleted and the other is not. Hence $\bar v(t)\ne\bar v(t+2)$ for
every $t$.

\emph{Step 4.} If every vertex of the cycle has height $0$, the cycle is a closed walk in $\Gamma$
with $\bar v(t)\ne\bar v(t+2)$, and \cref{thm:lu-girth}(a) gives $n+1\ge2\fl{(k+1)/2}+4=2L$.

\emph{Step 5.} Otherwise, by Steps 2 and 3, the two cycle neighbours of an interior vertex
$(\pi,u)$ are $\pi(u)$ and $\pi(u+2)$, one below and one above it. So a position of maximal height
is not interior and has height $L$ (the hub), and a position of minimal height is not interior and
is not the hub, since $\bar v(0)\ne\bar v(1)$, so it has height $0$. The cycle splits into two
walks between these two positions; along each the height changes by $L$, by at most $1$ per arc, so
each has at least $L$ arcs, and $n+1\ge2L$.

\emph{Step 6: a cycle with $2L$ arcs.} There is a middle base vertex $x$: by \cref{lem:counting}(d)
there are $M\cdot2h$ of them, $M\ge1$ as $A<B$ (\cref{lem:parameters}(d)), and $h>0$ as in the proof
of \cref{lem:demand-pos}. Let $\pi=(x,\fls,0)$ and $\pi'=(x,\tru,0)$. The path edges of $\pi$ lead
from $x$ up to $\hub$ and those of $\pi'$ lead back down to $x$; the two paths share only $x$ and
$\hub$, so these $2L$ arcs form a cycle.
\end{proof}

In $\Ncore k$ the leaves are still vertices, but no edge has a leaf as an end.

\subsection{Size and the edge ratio}

\begin{proposition}[Size and the edge ratio]\label{prop:size}
Let $p$ be a prime, $k\ge2$, and let $h$ be as in \cref{lem:counting}. Then
\begin{enumerate}[label=(\alph*)]
\item $h=q^{k-1}$, so $\card\Dem=A(A\tm1)q^{k-1}$ and $\card\PIdx=4MAq^{k-1}$;
\item $\card{V(\Nk k)}=2q\cdot q^{k-1}+1+4MAq^{k-1}(L\tm1)+2A(A\tm1)q^{k-1}$;
\item $q^k\le\card{V(\Nk k)}\le10k\,q^{k+2}$;
\item $q\le p^2k^6$;
\item in $\R$,
\[
\card\CBE+\card\PIdx\cdot L\le\Bigl(3+\frac{21}{k}\Bigr)\card\Dem;
\]
\item $6\,k\log k\le\log\card{V(\Nk k)}\le\Bigl(15+\dfrac{4\log p}{\log2}\Bigr)k\log k$, with the
natural logarithm.
\end{enumerate}
Moreover $k^6\le q$ for all $p,k\in\N$ with $p>1$.
\end{proposition}

\begin{proof}
We use \cref{lem:parameters,lem:counting} throughout; the last claim is $q=s^2\ge k^6$. (a) A right
vertex $r$ of colour $0$ has $r_0=\lambda(0)$ (\cref{lem:counting}(b)) and $r_1=0$, so $h\le q^{k-1}$;
conversely the vectors $(\lambda(0),0,z_0,\dots,z_{k-2})$, $z\in F^{k-1}$, are right vertices of
colour $0$. The counts of $\Dem$ and $\PIdx$ follow by \cref{lem:counting}(d). (b) $V(\Nk k)$ is a
disjoint union of $V_{\mathrm L}$, $V_{\mathrm R}$ ($qh$ elements each), $\{\hub\}$,
$\PIdx\times\nset{L\tm1}$ and $\Dem\times\{\tru,\fls\}$; insert (a). (c) The lower bound is
$q\cdot q^{k-1}\le\card{V(\Nk k)}$; for the upper bound use (b), $A,M\le q$, $L\tm1\le k+2$ and
$q\ge64$, which give $\card{V(\Nk k)}\le(4k+11)q^{k+2}\le10k\,q^{k+2}$, as $k\ge2$. (d) $q=s^2\le(pk^3)^2$.

(e) Write $a=A$, $m=M$, $l=L$. By (a) and \cref{lem:counting}(d) the left side is
$(q^2-a(a-1)+4mal)h$ and $\card\Dem=a(a-1)h$, so it suffices to show
$k(q^2+4mal)\le(4k+21)a(a-1)$, that is, as $q=m+2a$,
\[
4kam(1+l)+km^2+(4k+21)a\le21a^2.
\]
If $k=2$ and $s=8$, then $a=25$, $m=14$, $l=3$, and this is a computation. Otherwise $k\ge3$ and
$s\ge k^3$, or $k=2$ and $s\ge9$. Let $a'=(s^2-1)/2-(k-1)(s-1)$, $m'=2(k-1)(s-1)+1$ and
$l'=(k+5)/2$; then $a'\le a$, $m\le m'$ and $l\le l'$ by the definitions and $M\le2D+1$. Put
$c=21a'-(4k+21)-4km'(1+l')$. The inequalities $c\ge0$ and $km'^2\le a'c$ are polynomial
inequalities in $k$ and $s$; they hold because, after the substitution $k=j+3$, $s=k^3+u$ (or $k=2$,
$s=9+u$), all their coefficients in $j,u\ge0$ are nonnegative. Hence
$21a^2-(4k+21)a-4kam(1+l)-km^2\ge a\bigl(21a'-(4k+21)-4km'(1+l')\bigr)-km'^2\ge a'c-km'^2\ge0$.

(f) The lower bound is $(k^6)^k\le\card{V(\Nk k)}$, by (c) and the last claim. By (c) and (d),
$\log\card{V(\Nk k)}\le\log10+\log k+(k+2)(2\log p+6\log k)$, and with $\log2\le\log k$ and
$k+2\le2k$ the four terms are at most $2k\log k$, $k\log k$, $\frac{4\log p}{\log2}k\log k$ and
$12k\log k$.
\end{proof}

\section{A scalar code in characteristic \texorpdfstring{$p$}{p}}\label{sec:achievability}

This section proves that $\Nk k$ achieves the rate $(1,1)$ over its own field $F=\GF p{2e}$
(\cref{thm:scalar-code}) by giving every base vertex $v$ a map $f_v\colon F\to\Msg$ of degree less
than $B$ (\cref{lem:polynomial-maps}) on which the two ends of every base edge agree, with
$f_{\early d}$ equal to $\unit d$ at the colour of $\late d$. A core base edge sends the common value
of its ends unless both ends are middle, when it sends zero; an early vertex interpolates from its
earlier neighbours, a prescribed zero at its own colour and its own source leaves, a late vertex from
its $B$ values at the colours just below its own, and the hub recovers the values of the middle
vertices at late colours from their values at early colours. The maps $f_v$ rest on an explicit
inverse of a matrix of twisted monomials
(\cref{prop:gram}), which exists because $\card F=s^2$ with $s$ a power of the characteristic of $F$.

\subsection{Power sums}

\begin{lemma}[Power sums]\label{lem:power-sums}
For a field $F$ and $s,u,v\in\N$ let $\ps_s(u,v)=-1\in F$ if $u=v=s\tm1$ or $u=v=2s\tm2$, and
$\ps_s(u,v)=0$ otherwise, the \emph{pairing sum}. Let $F$ be a finite field and let $s=\rho^e$ for some
$e>0$, where $\rho$ is the characteristic of $F$. Then $s\ge2$, and if $\card F=s^2$, then for all
$u,v\le2s-2$ and every $c\in F$
\[
\sum_{z\in F}(z^s)^u(c-z)^v=\ps_s(u,v).
\]
\end{lemma}

\begin{proof}
As $\rho\ge2$ and $e>0$, $s\ge2$. Four facts enter. (i) For every $n\in\N$, $\sum_{z\in F}z^n=-1$ if
$n>0$ and $\card F-1$ divides $n$, and $0$ otherwise: for $n=0$ the sum is $\card F\cdot1=0$, and for
$n>0$ the term $z=0$ vanishes and the sum over the units is the classical one (Mathlib,
\texttt{FiniteField.sum\_pow\_units}). (ii) In every commutative ring of characteristic $\rho$,
$(x-y)^s=x^s-y^s$ (the Frobenius identity); with $x=0$, $y=1$ this gives $(-1)^s=-1$, hence
$(-1)^{s-1}=1$ in $F$. (iii) $\binom v{s-1}=0$ in $F$ for $s\le v\le2s-2$: by (ii),
$(X+1)^v=X^s(X+1)^{v-s}+(X+1)^{v-s}$ in $F[X]$, and the coefficient of $X^{s-1}$ is $\binom v{s-1}$ on
the left and $0$ in both summands on the right, as $v-s<s-1$. (iv) For $u,m\le2s-2$: $su+m>0$ and
$s^2-1$ divides $su+m$ if and only if $u=m=s-1$ or $u=m=2s-2$. Indeed the two listed pairs give
$s^2-1$ and $2(s^2-1)$; conversely $0<su+m\le2(s^2-1)$ leaves these two multiples, and comparing
$su\le su+m\le su+2s-2$ with them forces $u=s-1$, respectively $u=2s-2$, and then $m=u$.

Now let $\card F=s^2$. By the binomial theorem,
\[
\sum_{z\in F}(z^s)^u(c-z)^v=\sum_{m=0}^v(-1)^mc^{v-m}\binom vm\sum_{z\in F}z^{su+m}.
\]
By (i) with $\card F-1=s^2-1$, and by (iv) (note $m\le v\le2s-2$), the inner sum is $-1$ if
$u=m=s-1$ or $u=m=2s-2$, and $0$ otherwise. If $u=s-1$ only $m=s-1$ can contribute: for $v<s-1$ there
is no such term and $\ps_s(u,v)=0$; for $s\le v\le2s-2$ the term is
$-(-1)^{s-1}c^{v-s+1}\binom v{s-1}=0$ by (iii), and $\ps_s(u,v)=0$ because $u\ne2s-2$; for $v=s-1$ it
is $-(-1)^{s-1}=-1$ by (ii). If $u=2s-2$ (which differs from $s-1$ as $s\ge2$) only $m=2s-2$ can
contribute, which requires $v=2s-2$, and then the term is $-(-1)^{2(s-1)}=-1$. For other $u$ every
term vanishes.
\end{proof}

\subsection{The Gram identity}

\begin{definition}[Twisted monomials and pairing matrices]\label{def:gram}
Let $F$ be a field and $s,d\in\N$, and let $\Omega=(\nset s\times\nset s)^d$; we write
$\alpha\in\Omega$ as $\alpha_i=(a_i,b_i)$. For $c=(c_i)_{i<d}$ with $c_i\colon F^d\to F$ the
\emph{twisted monomial matrix} $T(c)$ has rows indexed by $F^d$, columns indexed by $\Omega$, and
entries
\[
T(c)_{z,\alpha}=\prod_{i<d}(z_i^{\,s})^{a_i}\bigl(c_i(z)-z_i\bigr)^{b_i}.
\]
The matrix $K$ on $\Omega\times\Omega$ has entries
$K_{\alpha,\alpha'}=\prod_{i<d}\ps_s(a_i+a'_i,b_i+b'_i)$. For $x,b\in\nset s\times\nset s$ let
$\varpi_s(x,b)=\ind{x=(0,0)\text{ and }b=(0,0)}-\ind{b=(s-1-x_1,s-1-x_2)}\in F$, and let $P$ be the matrix
on $\Omega\times\Omega$ with entries $P_{\alpha,\gamma}=\prod_{i<d}\varpi_s(\alpha_i,\gamma_i)$. The
family $c$ is \emph{triangular} if $c_i(z)=c_i(z')$ whenever $z_j=z'_j$ for all $j<i$.
\end{definition}

\begin{proposition}[Gram identity]\label{prop:gram}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $R$ be a finite commutative ring, $d\in\N$, $c=(c_i)_{i<d}$ a triangular family of maps
$R^d\to R$, $g_i\colon R\times R\to R$ and $P_i\in R$ for $i<d$ such that $\sum_{t\in R}g_i(t,w)=P_i$
for all $i$ and $w$. Then $\sum_{z\in R^d}\prod_{i<d}g_i(z_i,c_i(z))=\prod_{i<d}P_i$.
\item Let $F$ be a finite field, $s=\rho^e$ with $e>0$ and $\rho$ the characteristic of $F$, and
$\card F=s^2$. For every $d$ and every triangular $c$: $\tp{T(c)}\,T(c)=K$.
\item Let $F$ be a field and $s\ge2$. For all $x,y\in\nset s\times\nset s$:
$\sum_{b}\varpi_s(x,b)\,\ps_s(b_1+y_1,b_2+y_2)=\ind{x=y}$, and $PK=1$ for every $d$.
\item Let $p$ be a prime, $k\in\N$ and $F=\GF p{2e}$ with the parameters of \cref{lem:parameters}, and
let $d=k\tm1$. For every triangular $c$: $\bigl(P\,\tp{T(c)}\bigr)T(c)=1$ and
$T(c)\bigl(P\,\tp{T(c)}\bigr)=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $d$; for $d=0$ both sides are $1$. For $d+1$ write $z=(t,z')$ with $t\in R$ and
$z'\in R^d$. By triangularity $c_0$ is constant, say $c_0(z)=w_0$. For fixed $t$ the family
$z'\mapsto c_{i+1}(t,z')$, $i<d$, is triangular, so by induction
$\sum_{z'}\prod_{i<d}g_{i+1}(z'_i,c_{i+1}(t,z'))=\prod_{i<d}P_{i+1}$ for every $t$. Hence the sum is
$\sum_tg_0(t,w_0)\prod_{i<d}P_{i+1}=P_0\prod_{i<d}P_{i+1}$.

(b) The entry $(\alpha,\gamma)$ of $\tp{T(c)}T(c)$ is $\sum_{z}\prod_ig_i(z_i,c_i(z))$ with
$g_i(t,w)=(t^s)^{a_i+a'_i}(w-t)^{b_i+b'_i}$, where $\alpha_i=(a_i,b_i)$, $\gamma_i=(a'_i,b'_i)$. Since
$a_i+a'_i,\,b_i+b'_i\le2s-2$, \cref{lem:power-sums} gives $\sum_tg_i(t,w)=\ps_s(a_i+a'_i,b_i+b'_i)$
for every $w$; apply (a). So the Gram matrix of $T(c)$ does not depend on $c$: triangularity keeps
the shift $c_i(z)$ fixed while $z_i$ is summed out, one coordinate at a time from the last, and the single
power sum of \cref{lem:power-sums} is the same for every value of the shift.

(c) The one-coordinate factor $(\ps_s(b_1+y_1,b_2+y_2))_{b,y}$ of $K$ has the entry $-1$ where
$b+y=(s-1,s-1)$, one further entry $-1$ at $b=y=(s-1,s-1)$, and $0$ elsewhere, a reversal matrix
corrected in one corner; $\varpi_s$ is its inverse. By the definition of $\varpi_s$, the sum is
$\ind{x=(0,0)}\ps_s(y_1,y_2)-\ps_s(s-1-x_1+y_1,\,s-1-x_2+y_2)$. As $y_i\le s-1<2s-2$, the first term
is $-\ind{x=(0,0)\text{ and }y=(s-1,s-1)}$. In the second, $s-1-x_i+y_i=s-1$ for both $i$ means
$x=y$, and $s-1-x_i+y_i=2s-2$ for both $i$ means $x=(0,0)$ and $y=(s-1,s-1)$; these two cases
exclude each other. So the sum is $\ind{x=y}$. For $PK$, the entry $(\alpha,\gamma)$ is a sum over
$\beta\in\Omega$ of a product over $i$, which factors as
$\prod_i\sum_b\varpi_s(\alpha_i,b)\ps_s(b_1+(\gamma_i)_1,b_2+(\gamma_i)_2)=\prod_i\ind{\alpha_i=\gamma_i}=\ind{\alpha=\gamma}$.

(d) Here $s$ is a positive power of $p$, the characteristic of $F$, and $\card F=s^2$
(\cref{lem:counting}(a)); by \cref{lem:power-sums}, $s\ge2$. By (b) and (c),
$(P\tp{T(c)})T(c)=P(\tp{T(c)}T(c))=PK=1$. The rows of $T(c)$ are indexed by $F^d$ and its columns
by $\Omega$, two sets with $(s^2)^d$ elements, so the left inverse $P\tp{T(c)}$ is also a right
inverse.
\end{proof}

\subsection{Polynomial maps and interpolation}

\begin{lemma}[Polynomial maps and Lagrange interpolation]\label{lem:polynomial-maps}
Let $F$ be a field, $W,W'$ vector spaces over $F$ and $n\in\N$. Let $\Pol Wn$ be the $F$-linear span, in
the space of all maps $F\to W$, of the maps $y\mapsto y^mw$ with $m\le n$ and $w\in W$. For a finite set
$S\subseteq F$ and $\sigma\in S$ let $\ell_{S,\sigma}(y)$ be the value at $y$ of the Lagrange basis
polynomial $\prod_{\tau\in S,\,\tau\ne\sigma}(X-\tau)/(\sigma-\tau)$, and for $w\colon F\to W$ let
$\cn{interp}_S(w)(y)=\sum_{\sigma\in S}\ell_{S,\sigma}(y)\,w(\sigma)$.
\begin{enumerate}[label=(\alph*)]
\item $\Pol Wm\subseteq\Pol Wn$ for $m\le n$, and $\Pol Wn$ contains the maps $y\mapsto y^mw$ with
$m\le n$ and the constant maps. If $\varphi\colon W\to W'$ is linear and $g\in\Pol Wn$, then
$\varphi\circ g\in\Pol{W'}n$. If $\alpha\in\Pol Fa$ and $g\in\Pol Wb$, then $y\mapsto\alpha(y)g(y)$
lies in $\Pol W{a+b}$. Finite sums of elements of $\Pol Wn$ lie in $\Pol Wn$, and if $f_i\in\Pol F{n_i}$
for $i$ in a finite set $I$, then $y\mapsto\prod_{i\in I}f_i(y)$ lies in $\Pol F{\sum_in_i}$. For
$\alpha,\beta\in F$ and $b\in\N$, $y\mapsto\alpha+\beta y$ lies in $\Pol F1$ and $y\mapsto(\alpha+\beta y)^b$
in $\Pol Fb$; if $f\in F[X]$ has degree at most $n$, then $y\mapsto f(y)$ lies in $\Pol Fn$. For a finite
set $\iota$, a map $g\colon F\to W^\iota$ lies in $\Pol{W^\iota}n$ if and only if every coordinate
$y\mapsto g(y)_i$ lies in $\Pol Wn$.
\item For $\tau\in S$, $\ell_{S,\tau}(\tau)=1$, and $\ell_{S,\sigma}(\tau)=0$ for $\sigma\ne\tau$ in
$S$. Let $\card S=n+1$. Then $\ell_{S,\sigma}\in\Pol Fn$ for $\sigma\in S$;
$\sum_{\sigma\in S}\ell_{S,\sigma}(y)\sigma^m=y^m$ for $m\le n$ and $y\in F$; and
$g(y)=\sum_{\sigma\in S}\ell_{S,\sigma}(y)g(\sigma)$ for $g\in\Pol Wn$ and $y\in F$. Consequently, if
$U\subseteq W$ is a subspace, $g\in\Pol Wn$ and $g(\sigma)\in U$ for every $\sigma\in S$, then
$g(y)\in U$ for every $y\in F$.
\item For every $w\colon F\to W$ and every $\tau\in S$, $\cn{interp}_S(w)(\tau)=w(\tau)$. If
$\card S=n+1$, then $\cn{interp}_S(w)\in\Pol Wn$ for every $w\colon F\to W$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is standard vector-valued Lagrange interpolation. Every claim of (a) is linear or bilinear and
is checked on the generators $y^mw$ (finite products and powers by induction, coordinates through the
inclusions and projections of $W^\iota$). In (b) the Lagrange basis polynomials have degree $n$ and
every polynomial of degree at most $n$ equals its Lagrange interpolant on $S$ (Mathlib,
\texttt{Lagrange.natDegree\_basis}, \texttt{Lagrange.eq\_interpolate}); applied to $X^m$ this gives the
second identity, and the third follows for the generators and hence by linearity. (c) follows from (b)
and (a).
\end{proof}

\subsection{Coordinates and transforms}

From now on $p$ is a prime and $k\in\N$, with the notation of \cref{sec:construction}; in particular
$F=\GF p{2e}$, $\card F=s^2$, and $\varphi\colon F\to F$, $\varphi(x)=x^s$. The matrices $T(c)$, $K$,
$P$ of \cref{def:gram} are taken with this $s$ and with $d=k\tm1$, and $\Omega=(\nset s\times\nset s)^{k\tm1}$
is the set of \emph{columns}.

\begin{lemma}[Transforms]\label{lem:transforms}
For $d,s'\in\N$, $\alpha\in(\nset{s'}\times\nset{s'})^d$ and sequences $l,r\colon\N\to F$ let
$\mu_\alpha(l,r)=\prod_{t<d}(l_{t+2}^{\,s'})^{a_t}r_{t+2}^{\,b_t}$, the \emph{edge monomial}. For
$z\in F^d$ let $\bar z\colon\N\to F$ be $\bar z_n=z_n$ for $n<d$ and $\bar z_n=0$ otherwise. For
$c_0\in F$ and $z\in F^{k\tm1}$ let $\cn{ls}(c_0,z)$ be the sequence with $c_0$ at $0$, $\bar z_0$ at
$1$ and $\bar z_{m-2}$ at $m\ge2$, and $\cn{rs}(c_0,z)$ the sequence with $c_0$ at $0$, $0$ at $1$ and
$\varphi(\bar z_{m-2})$ at $m\ge2$. For $i,j\in\nset q$ let $\Phi^{\mathrm L}_i(z)$ be the vector of the
first $k+1$ terms of $\cn{ls}(\lambda(i)^s,z)$ and $\Phi^{\mathrm R}_j(z)$ that of $\cn{rs}(\lambda(j),z)$.
For $y,\xi\in F$, a left vertex $l$ of colour $i$, a right vertex $r$ of colour $j$ and $\alpha\in\Omega$
let
\[
T^{\mathrm L}_i(y)_{l,\alpha}=\mu_\alpha\bigl(l,R(l,y)\bigr),\qquad
T^{\mathrm R}_j(\xi)_{r,\alpha}=\mu_\alpha\bigl(\Lambda(r,\varphi(\xi)),r\bigr),
\]
the edge monomials of the edge from $l$ to its neighbour of first coordinate $y$ and of the edge from
the neighbour $\Lambda(r,\varphi(\xi))$ of $r$ to $r$. For $k\ge2$, $t<k-1$ and $z\in F^{k-1}$ let
$c^{\mathrm L}_{i,y,t}(z)=R(\Phi^{\mathrm L}_i(z),y)_{t+2}+z_t$ and
$c^{\mathrm R}_{j,\xi,t}(z)=\varphi\bigl(\Lambda(\Phi^{\mathrm R}_j(z),\varphi(\xi))_{t+2}\bigr)+z_t$. Let
$\varsigma\colon\Omega\to\Omega$ exchange the two entries of every pair, let $P^\varsigma$ be $P$ with rows
and columns reindexed by $\varsigma$, and let $U^{\mathrm L}_i(y)=P\,\tp{T^{\mathrm L}_i(y)}$ and
$U^{\mathrm R}_j(\xi)=P^\varsigma\,\tp{T^{\mathrm R}_j(\xi)}$.
\begin{enumerate}[label=(\alph*)]
\item If $k\ge2$, the families $c^{\mathrm L}_{i,y}$ and $c^{\mathrm R}_{j,\xi}$ are triangular.
\item If $k\ge2$, then $U^{\mathrm L}_i(y)T^{\mathrm L}_i(y)=1$, $T^{\mathrm L}_i(y)U^{\mathrm L}_i(y)=1$,
$U^{\mathrm R}_j(\xi)T^{\mathrm R}_j(\xi)=1$ and $T^{\mathrm R}_j(\xi)U^{\mathrm R}_j(\xi)=1$.
\item The maps $y\mapsto T^{\mathrm L}_i(y)_{l,\alpha}$, $\xi\mapsto T^{\mathrm R}_j(\xi)_{r,\alpha}$,
$y\mapsto U^{\mathrm L}_i(y)_{\alpha,l}$ and $\xi\mapsto U^{\mathrm R}_j(\xi)_{\alpha,r}$ lie in $\Pol FD$.
\item If $k\ge2$, then $T^{\mathrm L}_i(\lambda(j))_{l,\alpha}=T^{\mathrm R}_j(\lambda(i))_{\br(l,j),\alpha}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The map $\varphi$ is the $e$-fold iterate of the Frobenius endomorphism, so it is a ring endomorphism
of $F$, and $\varphi\circ\varphi=\mathrm{id}$ as $\card F=s^2$ (\cref{lem:counting}(a),
\cref{lem:parameters}(a)). The sequences $\cn{ls}$ and $\cn{rs}$ vanish beyond $k$; reading off the vertex
conditions ($l_1=l_2$, $r_1=0$) and the colours (\cref{lem:counting}(a),(b)), $\Phi^{\mathrm L}_i(z)$ is
a left vertex of colour $i$ with coordinate sequence $\cn{ls}(\lambda(i)^s,z)$, and $\Phi^{\mathrm R}_j(z)$
a right vertex of colour $j$ with coordinate sequence $\cn{rs}(\lambda(j),z)$. For $k\ge2$, both
composites with $l\mapsto(l_{t+2})_{t<k-1}$, respectively $r\mapsto(\varphi(r_{t+2}))_{t<k-1}$, are
the identity coordinatewise, so $\Phi^{\mathrm L}_i$ and $\Phi^{\mathrm R}_j$ are bijections from
$F^{k-1}$ onto the left vertices of colour $i$ and the right vertices of colour $j$, with these inverses.

(a) Write $l=\Phi^{\mathrm L}_i(z)$, so $z_t=l_{t+2}$; by \cref{lem:lu-affine},
$c^{\mathrm L}_{i,y,t}(z)=R(l,y)_{t+2}+l_{t+2}$ is $y\,l_t$ or $l_0R(l,y)_t$, and $R(l,y)_t$ depends only on
$l_0,\dots,l_t$. These coordinates depend only on $z_0,\dots,z_{t-1}$, since $l_0=\lambda(i)^s$ is
constant, $l_1=z_0$ occurs only for $t\ge1$, and $l_m=z_{m-2}$ for $m\ge2$. For the right
side write $r=\Phi^{\mathrm R}_j(z)$, so that $z_t=\varphi(r_{t+2})$ and
$c^{\mathrm R}_{j,\xi,t}(z)=\varphi\bigl(\Lambda(r,\varphi\xi)_{t+2}+r_{t+2}\bigr)$, which by
\cref{lem:lu-affine} is $\varphi(r_0\Lambda(r,\varphi\xi)_t)$ or $\varphi(\varphi(\xi)r_t)$. The
coordinates $r_0=\lambda(j)$ and $r_1=0$ are independent of $z$, and $r_m=\varphi(z_{m-2})$ for $m\ge2$;
so $r_t$ depends only on the $z_a$ with $a<t$. At $t=0$ the left-neighbour coordinate is
$\Lambda(r,\varphi\xi)_0=\varphi(\xi)$. For $t\ge1$, $\Lambda(r,\varphi\xi)_t$ depends only on
$r_0,\dots,r_{\max(t,2)}$ (\cref{lem:lu-affine}), whose variable coordinates have indices at most
$\max(t,2)-2<t$.

(b) Under the inverses above, $z_t^{\,s}$ and $c_t(z)-z_t$ are the two bases of the factors of the
edge monomial, on the right in the opposite order. Hence
$T^{\mathrm L}_i(y)_{l,\alpha}=T(c^{\mathrm L}_{i,y})_{(\Phi^{\mathrm L}_i)^{-1}(l),\alpha}$ and
$T^{\mathrm R}_j(\xi)_{r,\alpha}=T(c^{\mathrm R}_{j,\xi})_{(\Phi^{\mathrm R}_j)^{-1}(r),\varsigma(\alpha)}$, so
$T^{\mathrm L}_i(y)$ and $U^{\mathrm L}_i(y)$ are $T(c^{\mathrm L}_{i,y})$ and $P\tp{T(c^{\mathrm L}_{i,y})}$ with the
vertex index read through $(\Phi^{\mathrm L}_i)^{-1}$; on the right the monomial index is moreover read
through $\varsigma$, so $U^{\mathrm R}_j(\xi)=P^\varsigma\tp{T^{\mathrm R}_j(\xi)}$ is
$P\tp{T(c^{\mathrm R}_{j,\xi})}$ reindexed in the same way. By (a) and \cref{prop:gram}(d) the matrices
$T(c)$ and $P\tp{T(c)}$ are mutually inverse for both families, and reindexing rows and columns of two
mutually inverse matrices along bijections keeps them mutually inverse.

(c) Each of the $k\tm1$ entries $a_t$, and each $b_t$, of $\alpha\in\Omega$ is at most $s-1$, so
$\sum_ta_t\le(k\tm1)(s\tm1)=D$ and $\sum_tb_t\le D$. By \cref{lem:lu-affine}, $R(l,y)_{t+2}$ and
$\varphi(\Lambda(r,\varphi\xi)_{t+2})$ are affine in $y$, respectively $\xi$, so the entries of the
transforms lie in $\Pol FD$ by \cref{lem:polynomial-maps}(a); the entries of $U^{\mathrm L}_i(y)$ and
$U^{\mathrm R}_j(\xi)$ are combinations of them with constant coefficients.

(d) With $r=\br(l,j)$, \cref{lem:counting}(c) gives $\Lambda(r,\varphi(\lambda(i)))=l$, so both entries
equal $\prod_t(l_{t+2}^{\,s})^{a_t}R(l,\lambda(j))_{t+2}^{\,b_t}$.
\end{proof}

\subsection{Early functions}

Let $\Msg=F^{\Dem\times\nset1}$ and, for $d\in\Dem$, let $\unit d\in\Msg$ be the unit vector at $(d,0)$.
The early function of a base vertex $v$ of early colour is obtained by interpolation through $A$ nodes:
the colours below its own, where the values come from neighbours of smaller colour, its own colour,
with the value $0$, and the colours $t$ for which the edge to the neighbour of colour $t$ is a demand,
with the value $\unit d$.

\begin{proposition}[Early functions]\label{prop:early}
Let $p$ be a prime and $k\in\N$. For a base vertex $v$ and $t\in\nset q$ let
$\nb(v,t)=\br(l,t)$ and $\cn{edgeAt}(v,t)=(l,t)$ if $v=l$ is a left vertex, and
$\nb(v,t)=\Lambda(r,\lambda(t)^s)$ and $\cn{edgeAt}(v,t)=(\Lambda(r,\lambda(t)^s),\col(r))$ if $v=r$ is a
right vertex. Then $\col(\nb(v,t))=t$, $\cn{edgeAt}(v,t)$ is a demand if and only if $(\col(v),t)$ is a
deleted cell, $(i,j)$ is a deleted cell if and only if $(j,i)$ is, for all $i,j\in\N$, and if $k\ge2$,
then $\nb(\nb(v,t),\col(v))=v$. For $n\in\N$ let $\cn{nodes}_n=\{t\in\nset q:t\le n\text{ or }(n,t)\text{ is a deleted cell}\}$, and
let $\lambda^\N(n)=\lambda(n)$ for $n<q$ and $\lambda^\N(n)=0$ for $n\ge q$. For $n\in\N$ and a base vertex
$v$ define $\eta_n(v)\colon F\to\Msg$ by recursion on $n$: $\eta_n(v)=\cn{interp}_{\lambda(\cn{nodes}_n)}(w)$, where
for $x\in F$ with $t=\lambda^{-1}(x)$
\[
w(x)=\begin{cases}
\eta_t(\nb(v,t))\bigl(\lambda^\N(n)\bigr)&\text{if }t<n,\\
\unit d&\text{if }t\ge n\text{ and }d=\cn{edgeAt}(v,t)\text{ is a demand},\\
0&\text{otherwise.}
\end{cases}
\]
The \emph{early function} of $v$ is $\eta(v)=\eta_{\col(v)}(v)$. Let $n\in\N$, $v,u$ base vertices and
$t\in\nset q$.
\begin{enumerate}[label=(\alph*)]
\item If $t\in \cn{nodes}_n$, then $\eta_n(v)(\lambda(t))=w(\lambda(t))$ with $w$ as above; if $t<n$, then
$\eta_n(v)(\lambda(t))=\eta_t(\nb(v,t))(\lambda^\N(n))$. Moreover $\lambda^\N(t)=\lambda(t)$.
\end{enumerate}
Let moreover $k\ge2$.
\begin{enumerate}[label=(\alph*),resume]
\item If $n<A$, then $\card{\cn{nodes}_n}=A$ and $\eta_n(v)\in\Pol\Msg{A\tm1}$.
\item If $\col(v)<A$, then $\eta(v)(\lambda(\col v))=0$, and $\eta(v)(\lambda(t))=\unit d$ whenever
$d=\cn{edgeAt}(v,t)$ is a demand.
\item If $\col(u)<A$ and $t<A$, then $\eta(u)(\lambda(t))=\eta_t(\nb(u,t))\bigl(\lambda(\col u)\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The facts on $\nb$, $\cn{edgeAt}$ and deleted cells follow from \cref{lem:counting}(b) and the symmetry of
the definition of a deleted cell, and $\nb(\nb(v,t),\col(v))=v$ from \cref{lem:counting}(b) and
\cref{lem:lu-neighbours}, as $R$ and $\Lambda$ are mutually inverse neighbour maps. (a) follows from
\cref{lem:polynomial-maps}(c).

(b) Let $n<A$. By \cref{lem:parameters}(e), $B=q-A$, and $2A<2A+2D\le q$ as $D\ge1$, so $A<B$. Since
$n<A<B$, the second alternative for the cell $(n,t)$ fails, and as $t\le q-1$ the first is equivalent to
$q+n+1\le A+t$, which implies $t\ge B$. Hence
\[
\cn{nodes}_n=[0,n+1)\cup[q+n+1-A,q).
\]
The two intervals are disjoint, as $q+n+1-A=B+n+1>n+1$, and have lengths $n+1$ and $A-n-1$; the
second is empty when $n=A-1$. So $\card{\cn{nodes}_n}=A$, and $\eta_n(v)\in\Pol\Msg{A\tm1}$ by
\cref{lem:polynomial-maps}(c), as $A\ge8$ gives $A=(A\tm1)+1$.

(c) Let $c=\col(v)<A$. The cell $(c,c)$ is not deleted, so $\cn{edgeAt}(v,c)$ is not a demand and (a)
gives the value $0$ at $\lambda(c)$. If $d=\cn{edgeAt}(v,t)$ is a demand, $(c,t)$ is deleted, and as
$c<A$ this forces $t\ge B>c$, so (a) gives $\unit d$.

(d) Let $c=\col(u)$. For $t<c$ this is (a); for $t=c$ both sides vanish by (c), applied to $u$ and to
$\nb(u,c)$, of colour $c$. For $t>c$, (a) with $n=t$ at the point $\lambda(c)$ and then
$\nb(\nb(u,t),c)=u$ turn the right side into
$\eta_c(u)(\lambda(t))$: by the recursion, a vertex takes, at the colour of a neighbour of smaller colour, that neighbour's
value at the vertex's own colour.
\end{proof}

\subsection{The bivariate extension}

Let $I=(A\tm1)+D$, let $S_I=\lambda(\{t\in\nset q:t<A+D\})$, and let $\Msg^\Omega$ be the space of maps
$\Omega\to\Msg$.

\begin{proposition}[Bivariate extension]\label{prop:extension}
Let $p$ be a prime and $k\in\N$. For $i,j\in\nset q$, $y,\xi\in F$ and $\alpha\in\Omega$ let
\[
g^{\mathrm L}_i(y)(\alpha)=\sum_{l:\,\col(l)=i}U^{\mathrm L}_i(y)_{\alpha,l}\,\eta(l)(y),\qquad
g^{\mathrm R}_j(\xi)(\alpha)=\sum_{r:\,\col(r)=j}U^{\mathrm R}_j(\xi)_{\alpha,r}\,\eta(r)(\xi),
\]
sums over left, respectively right, vertices. For $x,y\in F$ let
$\theta(x,y)=g^{\mathrm L}_{\lambda^{-1}x}(y)$ if $\lambda^{-1}(x)<A$, $\theta(x,y)=g^{\mathrm R}_{\lambda^{-1}y}(x)$
if $\lambda^{-1}(x)\ge A$ and $\lambda^{-1}(y)<A$, and $\theta(x,y)=0$ otherwise, and let
\[
\mathcal X(x,y)=\sum_{\alpha'\in S_I}\ell_{S_I,\alpha'}(x)\sum_{\beta'\in S_I}\ell_{S_I,\beta'}(y)\,\theta(\alpha',\beta')\in\Msg^\Omega,
\]
the \emph{extension}. Let $i,j\in\nset q$ and $x,y,\xi\in F$.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal X(x,y)=\sum_{\beta'\in S_I}\ell_{S_I,\beta'}(y)\sum_{\alpha'\in S_I}\ell_{S_I,\alpha'}(x)\,\theta(\alpha',\beta')$;
and $\lambda(t)\in S_I$ for $t<A+D$.
\item If $a,b\in\nset q$ satisfy $A\le a,b<A+D$, then $\mathcal X(\lambda(a),\lambda(b))=0$.
\end{enumerate}
Let moreover $k\ge2$.
\begin{enumerate}[label=(\alph*),resume]
\item If $i<A$ then $g^{\mathrm L}_i\in\Pol{\Msg^\Omega}I$, and if $j<A$ then $g^{\mathrm R}_j\in\Pol{\Msg^\Omega}I$.
\item For $l$ of colour $i$ and $r$ of colour $j$:
$\sum_\alpha T^{\mathrm L}_i(y)_{l,\alpha}g^{\mathrm L}_i(y)(\alpha)=\eta(l)(y)$ and
$\sum_\alpha T^{\mathrm R}_j(\xi)_{r,\alpha}g^{\mathrm R}_j(\xi)(\alpha)=\eta(r)(\xi)$.
\item If $c,c'\in\Msg^\Omega$ satisfy
$\sum_\alpha T^{\mathrm L}_i(y)_{l,\alpha}c(\alpha)=\sum_\alpha T^{\mathrm L}_i(y)_{l,\alpha}c'(\alpha)$ for every
left vertex $l$ of colour $i$, then $c=c'$.
\item If $i,j<A$, then $g^{\mathrm L}_i(\lambda(j))=g^{\mathrm R}_j(\lambda(i))$.
\item $\card{S_I}=I+1$, and the maps $y\mapsto\mathcal X(x,y)$ and $x\mapsto\mathcal X(x,y)$ lie in
$\Pol{\Msg^\Omega}I$.
\item If $i<A$ then $\mathcal X(\lambda(i),y)=g^{\mathrm L}_i(y)$, and if $j<A$ then
$\mathcal X(x,\lambda(j))=g^{\mathrm R}_j(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) exchanges finite sums, and (b) is $\theta(\lambda a,\lambda b)=0$ after two applications of
\cref{lem:polynomial-maps}(c). (c) follows from \cref{lem:transforms}(c), \cref{prop:early}(b) and
\cref{lem:polynomial-maps}(a), as $D+(A\tm1)=I$. (d) and (e) are $T^{\mathrm L}_i(y)U^{\mathrm L}_i(y)=1$,
$U^{\mathrm L}_i(y)T^{\mathrm L}_i(y)=1$ and their right analogues (\cref{lem:transforms}(b)), after exchanging
sums.

(f) By (e) with $y=\lambda(j)$ it suffices to compare the transforms of both sides at each left $l$ of
colour $i$. The left side gives $\eta(l)(\lambda j)$ by (d). On the right, \cref{lem:transforms}(d)
turns the left transform at $l$ into the right transform at $\br(l,j)$, of colour $j$, so (d) gives
$\eta(\br(l,j))(\lambda i)$, which equals $\eta(l)(\lambda j)$ by \cref{prop:early}(d).

(g) $\card{S_I}=A+D=I+1$ as $A\ge1$, and each term of $\mathcal X$ is a constant times a Lagrange basis map in $y$,
respectively in $x$ by (a); apply \cref{lem:polynomial-maps}(b). (h) Since $\lambda(i)\in S_I$,
\cref{lem:polynomial-maps}(c) gives $\mathcal X(\lambda i,y)=\cn{interp}_{S_I}(g^{\mathrm L}_i)(y)$, which is
$g^{\mathrm L}_i(y)$ by (c) and \cref{lem:polynomial-maps}(b). For the column the same argument applies,
since $\theta(\alpha',\lambda j)=g^{\mathrm R}_j(\alpha')$ for every $\alpha'$, by (f) if
$\lambda^{-1}(\alpha')<A$ and by the definition of $\theta$ otherwise.
\end{proof}

\subsection{Vertex functions}

\begin{proposition}[Vertex functions]\label{prop:vertex-functions}
Let $p$ be a prime and $k\in\N$. For a left vertex $l$, a right vertex $r$ and $y,\xi\in F$ let
\[
f_l(y)=\sum_{\alpha\in\Omega}\mu_\alpha\bigl(l,R(l,y)\bigr)\,\mathcal X\bigl(\lambda(\col l),y\bigr)(\alpha),\qquad
f_r(\xi)=\sum_{\alpha\in\Omega}\mu_\alpha\bigl(\Lambda(r,\varphi\xi),r\bigr)\,\mathcal X\bigl(\xi,\lambda(\col r)\bigr)(\alpha).
\]
Let $H\subseteq\Msg$ be the span of the vectors $f_u(\lambda(t))$ with $u$ a middle base vertex and
$t<A$, the \emph{hub span}. Let $v$ be a base vertex and $t\in\nset q$.
\begin{enumerate}[label=(\alph*)]
\item $f_l(y)=\sum_\alpha T^{\mathrm L}_{\col l}(y)_{l,\alpha}\mathcal X(\lambda(\col l),y)(\alpha)$ and
$f_r(\xi)=\sum_\alpha T^{\mathrm R}_{\col r}(\xi)_{r,\alpha}\mathcal X(\xi,\lambda(\col r))(\alpha)$.
\end{enumerate}
Let moreover $k\ge2$.
\begin{enumerate}[label=(\alph*),resume]
\item $f_{\nb(v,t)}(\lambda(\col v))=f_v(\lambda(t))$.
\item $f_v\in\Pol\Msg{B\tm1}$.
\item If $\col(v)<A$, then $f_v=\eta(v)$. For every demand $d$,
$f_{\early d}(\lambda(\col(\late d)))=\unit d$.
\item Let $a\in\nset q$ and $\alpha\in\Omega$. If $A\le a<B$ and $t<A$, then
$\mathcal X(\lambda a,\lambda t)(\alpha)\in H$ and $\mathcal X(\lambda t,\lambda a)(\alpha)\in H$. If
$g\in\Pol\Msg I$ and $g(\lambda t')\in H$ for every $t'<A+D$, then $g(y)\in H$ for every $y$. If
$A\le a<A+D$, then $\mathcal X(\lambda a,y)(\alpha)\in H$ and $\mathcal X(y,\lambda a)(\alpha)\in H$ for every $y$.
If $A\le a<B$, then $\mathcal X(\lambda a,y)(\alpha)\in H$ and $\mathcal X(y,\lambda a)(\alpha)\in H$ for every $y$.
\item If $v$ is middle, then $f_v(y)\in H$ for every $y\in F$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is the definition of $T^{\mathrm L}_i$ and $T^{\mathrm R}_j$ in \cref{lem:transforms}. Below we use $B=q-A$, $2A+2D\le q$ and $D\ge1$
(\cref{lem:parameters}(e)); in particular $A+D\le B$.

(b) For a left $l$ of colour $i$ and $r=\br(l,t)$, (a) and \cref{lem:transforms}(d) give
$f_r(\lambda i)=f_l(\lambda t)$, both being the transform at $l$ of $\mathcal X(\lambda i,\lambda t)$; the
right case is the left case for $\nb(r,t)$ together with \cref{prop:early}. (c) The terms lie in
$\Pol\Msg{D+I}$ by \cref{lem:transforms}(c), \cref{prop:extension}(g) and \cref{lem:polynomial-maps}(a),
and $D+I=A+2D-1\le B-1$.

(d) The first claim is \cref{prop:extension}(h),(d). For a demand $d=(l,j)$, $\early d$ has colour less
than $A$ and $\cn{edgeAt}(\early d,\col(\late d))=d$: either $\col(l)<A$ and $\early d=l$, or the
deletion is of the second kind, $\early d=\br(l,j)$ has colour $j<A$, and \cref{lem:counting}(b),(c)
identify the edge. Then \cref{prop:early}(c) gives $\unit d$.

(e) This is the hub reconstruction. The function $\mathcal X$ has degree at most $I$ in each variable,
and on the $I+1$ nodes $S_I$ its entries in a row or column $a$ with $A\le a<A+D$ are either linear
combinations of values of middle vertices at early colours, and so lie in $H$, or zero, by the corner condition
\cref{prop:extension}(b). One interpolation therefore puts these rows and columns into $H$, and a second
one, whose nodes now all carry values in $H$, every middle row and column.

Let $A\le a<B$ and $t<A$. By \cref{prop:extension}(h), $\mathcal X(\lambda a,\lambda t)(\alpha)=g^{\mathrm R}_t(\lambda a)(\alpha)$,
a linear combination of the values $\eta(r)(\lambda a)$ over right vertices $r$ of colour $t$. For such
$r$, $\eta(r)=f_r$ by (d), and $f_r(\lambda a)=f_{\nb(r,a)}(\lambda t)$ by (b), where $\nb(r,a)$ has the
middle colour $a$; so this is a generator of $H$. The row case is the same with
$g^{\mathrm L}_t(\lambda a)$ and left vertices of colour $t$. The second claim is
\cref{lem:polynomial-maps}(b) with the $I+1$ nodes $S_I$ (\cref{prop:extension}(g)). For the corner,
let $A\le a<A+D$; the map $y\mapsto\mathcal X(\lambda a,y)(\alpha)$ lies in $\Pol\Msg I$
(\cref{prop:extension}(g), \cref{lem:polynomial-maps}(a)), and at a node $\lambda t'$, $t'<A+D$, its
value is in $H$ by the first claim if $t'<A$ (note $a<A+D\le B$) and is $0$ by \cref{prop:extension}(b)
otherwise; apply the second claim. The map $y\mapsto\mathcal X(y,\lambda a)(\alpha)$ is treated in the same
way. Finally let $A\le a<B$: the node values of $y\mapsto\mathcal X(\lambda a,y)(\alpha)$ at $\lambda t'$,
$t'<A+D$, lie in $H$ by the first claim if $t'<A$ and by the corner claim (for the point $t'$ in the
second variable) if $A\le t'<A+D$; apply the second claim, and symmetrically for
$y\mapsto\mathcal X(y,\lambda a)(\alpha)$.

(f) By (a), $f_v(y)$ is a linear combination of the vectors $\mathcal X(\lambda(\col v),y)(\alpha)$ or
$\mathcal X(y,\lambda(\col v))(\alpha)$, which lie in $H$ by the last claim of (e).
\end{proof}

\subsection{The scalar code}

\needspace{16\baselineskip}
\begin{definition}[Schedule on $\Nk k$]\label{def:schedule-k}
Let $p$ be a prime and $k\in\N$. For $g\in\N$ let $\sigma(g)=g+1$ if $g<A$, $\sigma(g)=A+2L+1$ if
$A\le g<B$, and $\sigma(g)=A+2L+2+g$ if $g\ge B$. For $a\in\nset A$ let the early colour of $a$ be $a$
and the late colour of $a$ be $B+a$. Every edge of $\Nk k$ gets a direction, a vector in $\Msg$ and a
stage as follows:
\begin{center}
\begin{tabular}{llll}
edge & direction & vector & stage\\
core base edge $(l,j)$ & $\tru$ if $\col(l)\le j$, else $\fls$ & $0$ or $f_l(\lambda j)$ & $\sigma(\min(\col l,j))$\\
path edge $((v,\tru,a),t)$ & $\tru$ & $f_v(\lambda a)$ & $A+1+t$\\
path edge $((v,\fls,a),t)$ & $\fls$ & $f_v(\lambda(B+a))$ & $(A+2L)\tm t$\\
leaf edge $(d,\tru)$ & $\tru$ & $\unit d$ & $0$\\
leaf edge $(d,\fls)$ & $\tru$ & $\unit d$ & $A+2L+2+q$
\end{tabular}
\end{center}
The vector of a core base edge $(l,j)$ is $0$ if $\col(l)$ and $j$ are both middle and $f_l(\lambda j)$
otherwise. The \emph{sender} of an edge is its tail if its direction is $\tru$ and its head otherwise; the other end
is its \emph{receiver}. For a vertex $x$ of $\Nk k$ and $\mu\in\N$ let $K_x(\mu)$ be the span of the unit
vectors $\unit d$ with $\src(d)=x$ and of the vectors of the edges of stage less than $\mu$ whose
receiver is $x$.
\end{definition}

\begin{theorem}[A scalar code on $\Nk k$]\label{thm:scalar-code}
Let $p$ be a prime and $k\ge2$, and let $F=\GF p{2e}$.
\begin{enumerate}[label=(\alph*)]
\item For every edge $e$ of $\Nk k$, the vector of $e$ lies in $K_x(\mu)$, where $x$ is the sender of
$e$ and $\mu$ the stage of $e$.
\item $\Nk k$ achieves the rate $(1,1)$ over $F$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use \cref{lem:parameters}(b),(e): $L\ge3$, $B=q-A$, $2A+2D\le q$, $D\ge1$, $A\ge8$; in
particular $A<B$. A middle colour $c$ and any $t$ never form a deleted cell, because both alternatives
need $c<A$ or $c\ge B$.

\emph{Preliminaries.} (i) With $J=\Dem\times\nset1$, $o(d,0)=d$ and the direction, vector and stage of \cref{def:schedule-k}, $\Nk k$ carries an edge schedule in the sense of \cref{lem:edge-schedule}, whose senders, receivers and spaces $K_x(\mu)$ are those of \cref{def:schedule-k}; let $C$ be its list, to which \cref{lem:edge-schedule}(a) to (e) apply.

(ii) Let $v$ be a base vertex and $t<\col(v)$ such that $(\col v,t)$ is not a deleted cell and
$\col(v)$, $t$ are not both middle. Then $f_v(\lambda t)\in K_v(\mu)$ for every $\mu>\sigma(t)$. Indeed,
$e=\cn{edgeAt}(v,t)$ is a core base edge (\cref{prop:early}) with stage $\sigma(t)$, whose end of
smaller colour is $\nb(v,t)$, so it is sent towards $v$. If $v=l$ is left, $e=(l,t)$ has direction $\fls$
and vector $f_l(\lambda t)$. If $v=r$ is right, $e=(\nb(r,t),\col r)$ has direction $\tru$, receiver
$\br(\nb(r,t),\col r)=\nb(\nb(r,t),\col r)=r$ (\cref{prop:early}), and vector
$f_{\nb(r,t)}(\lambda(\col r))=f_r(\lambda t)$ by \cref{prop:vertex-functions}(b). Apply (i).

(iii) Let $(l,j)$ be a core base edge with nonzero vector. Its sender $u$ is the endpoint of smaller
colour, choosing the left endpoint in a tie: $l$ if $\col(l)\le j$, and $\br(l,j)=\nb(l,j)$, of colour $j$, otherwise. Its stage is $\sigma(\col u)$,
and its vector is $f_u(\lambda t)$, where $t\ge\col(u)$ is the colour of the other end, by
\cref{prop:vertex-functions}(b) in the second case; $\col(u)$ and $t$ are not both middle.

\emph{Case 1: early vertices.} If $c=\col(v)<A$, then $f_v(y)\in K_v(c+1)$ for every $y$. First,
$\unit d\in K_{\early d}(1)$ by the source leaf edge $(d,\tru)$, of stage $0$; and if $\cn{edgeAt}(v,t)$
is a demand $d$, then $\early d=v$: for a left $v$ by definition, and for a right $v=r$ because the cell
$(c,t)$ is deleted with $c<A$, so the left end $\nb(r,t)$ has colour $t\ge B$ and $\early d$ is the right
end $r$. By \cref{prop:vertex-functions}(d) and \cref{prop:early}(b), $f_v=\eta(v)\in\Pol\Msg{A\tm1}$ and
$\lambda(\cn{nodes}_c)$ has $A$ elements; by \cref{lem:polynomial-maps}(b) it suffices to treat the nodes
$\lambda t$, $t\in \cn{nodes}_c$. For $t<c$, (ii) applies: $(c,t)$ is not deleted as both are less than $A$,
neither is middle, and $\sigma(t)=t+1<c+1$. For $t=c$ the value is $0$ (\cref{prop:early}(c)). For $t>c$,
$(c,t)$ is a deleted cell, the value is $\unit d$ with $d=\cn{edgeAt}(v,t)$ (the definition of $\eta_c(v)$ in \cref{prop:early}, and \cref{prop:early}(c)),
and $\unit d\in K_v(1)\subseteq K_v(c+1)$. By (iii), every core base edge with an early sender $u$ is
causal, as $\sigma(\col u)=\col(u)+1$; the source leaf edges are causal by (i).

\emph{Case 2: middle vertices and the hub.} If $v$ is middle and $t$ is not middle, then
$f_v(\lambda t)\in K_v(A+2L+1)$. If $t<A$, use (ii) with $\sigma(t)=t+1<A+2L+1$. If $t\ge B$, let
$\pi=(v,\fls,t-B)$; the path edge $(\pi,0)$ has stage $A+2L$, direction $\fls$, receiver $\pi(0)=v$ and
vector $f_v(\lambda t)$; apply (i). By (iii) every core base edge with a middle sender is causal. The hub
span satisfies $H\subseteq K_\hub(A+L+1)$: for a generator $f_u(\lambda t)$, $u$ middle and $t<A$, let
$\pi=(u,\tru,t)$; the path edge $(\pi,L-1)$ has stage $A+L$, direction $\tru$, receiver $\pi(L)=\hub$ and
vector $f_u(\lambda t)$. For a path edge $(\pi,t)$ with $\pi=(v,\tru,a)$, the sender is $\pi(t)$ and the
stage $A+1+t$. If $t=0$, the sender is $v$, and (ii) applies with the colour $a<A\le\col(v)$: the cell is
not deleted as $\col(v)$ is middle, $a$ is not middle, and $\sigma(a)=a+1<A+1$. If $t=m+1$, the edge
$(\pi,m)$ has the same vector, the stage $A+1+m$ and the receiver $\pi(m+1)$; apply (i). For a path edge
$(\pi,t)$ with $\pi=(v,\fls,a)$, the sender is $\pi(t+1)$ and the stage $A+2L-t$. If $t+1=L$, the sender is
$\hub$, the vector $f_v(\lambda(B+a))$ lies in $H$ (\cref{prop:vertex-functions}(f)), and
$H\subseteq K_\hub(A+L+1)=K_\hub(A+2L-t)$. If $t+1<L$, the edge $(\pi,t+1)$ has the same vector, the
smaller stage $A+2L-t-1$ and the receiver $\pi(t+1)$; apply (i).

\emph{Case 3: late vertices.} If $c=\col(v)\ge B$, then $f_v(y)\in K_v(\sigma(c))$ for every $y$. The set
$\{t:c-B\le t<c\}$ has $B$ elements and $f_v\in\Pol\Msg{B\tm1}$ (\cref{prop:vertex-functions}(c)), so by
\cref{lem:polynomial-maps}(b) it suffices to show $f_v(\lambda t)\in K_v(\sigma(c))$ for these $t$. We
apply (ii). First $t<c$. A deleted cell $(c,t)$ would require $t+(q-1-c)+2\le A$, as $c\ge B$ leaves
only the second alternative, equivalently $t+B+1\le c$ since $q=A+B$; but $t+B\ge c$. Thus the cell is
retained; this is the place where the triangular shape of the deleted cells is used. Further $c$ is not
middle, and $\sigma(t)<\sigma(c)$ because $t<c$ and $\sigma(c)=A+2L+2+c$. By (iii) every core base edge
with a late sender is causal.

\emph{Case 4: decoding.} Let $d$ be a demand. Then $\col(\late d)\ge B$, since the deleted cell has one
coordinate at least $B$ and that coordinate is the colour of the late end. As
$\late d=\nb(\early d,\col(\late d))$, \cref{prop:early} gives $\nb(\late d,\col(\early d))=\early d$;
hence $\unit d=f_{\early d}(\lambda(\col\late d))=f_{\late d}(\lambda(\col\early d))$ by
\cref{prop:vertex-functions}(d),(b). By Case 3, $\unit d\in K_{\late d}(\sigma(\col\late d))$, and
$\sigma(\col\late d)=A+2L+2+\col(\late d)\le A+2L+2+q$, the stage of the sink leaf edge $(d,\fls)$, whose
sender is $\late d$. With Cases 1 to 3, and since a zero vector lies in every $K_x(\mu)$, every edge
satisfies (a). The edge $(d,\fls)$ has receiver $\snk(d)$ and vector $\unit d$, so by (i) the list $C$ is
a linear code, and every edge has load $1=\cp(e)\cdot1$. This proves (b).
\end{proof}

\section{The proof of the separation for one prime}\label{sec:separation}

In the proof of \cref{thm:sep} the scalar code of \cref{thm:scalar-code} is carried to every field of
characteristic $p$ by restriction of scalars. In characteristic zero \cref{thm:girth}, applied to the
core network, bounds the linear coding capacity by the ratio of the number of edges of the core network
to the number of demands, and \cref{prop:flow-capacity} carries this bound to the fractional flow rate.

\begin{proof}[Proof of \cref{thm:sep}]
Let $p$ be a prime. Take $N_k$ to be the network $\Nk k$ of \cref{def:network-k} for every
$k\in\N$, $\varepsilon_k=21/k$ for $k\ge1$ and $\varepsilon_0=0$, $c_1=6$ and
$c_2=15+4\log p/\log2$. Then $c_1>0$ and $\varepsilon_k\to0$. Let $k\ge2$.

(1) and (2) are \cref{lem:structure}(c),(d), the unit capacities of \cref{def:network-k} and
\cref{prop:size}(f).

(3) Let $K$ be a field of characteristic $p$. By \cref{lem:parameters}(a), $e\ge1$, so $\GF p{2e}$
has a basis of $2e>0$ elements over $\Z/p$. By \cref{thm:scalar-code}(b), $\Nk k$ achieves the rate
$(1,1)$ over $\GF p{2e}$, and \cref{prop:change-field}(c) gives the rate $(2e,2e)$ over $K$. As
$\Nk k$ has leaf terminals, unit capacities and a session (\cref{lem:demand-pos}),
\cref{prop:leaf-cut}(c) with $n=2e$ gives $\lcc K{\Nk k}=1$, and the rate $(n,n)$ is achieved.

(4) Let $K$ be a field of characteristic zero, and let $\Nk k$ achieve the rate $(m,n)$ over $K$ with
$n>0$. By \cref{prop:core-girth}(b), $\Ncore k$ achieves the rate $(m,n)$ over $K$, that is, it has a
linear code $C$ over $K$ for the owner map $\Dem\times\nset m\to\Dem$ with $\load_C(e)\le n$ for every
edge. By \cref{prop:core-girth}(d) and \cref{lem:parameters}(a) every cycle of $\aug{(\Ncore k)}$ has
at least $2L\ge k+4$ arcs, so \cref{thm:girth} with $g=k+4$ and $J=\Dem\times\nset m$, together with
\cref{prop:core-girth}(c) and \cref{prop:size}(e), gives
\[
(k+3)\,\card\Dem\,m\le\sum_{e\in E(\Ncore k)}\load_C(e)\le\bigl(\card\CBE+\card\PIdx\cdot L\bigr)n
\le\Bigl(3+\frac{21}k\Bigr)\card\Dem\,n.
\]
As $\card\Dem>0$ (\cref{lem:demand-pos}), $m/n\le(3+21/k)/(k+3)$, and the supremum over these $(m,n)$
gives $\lcc K{\Nk k}\le\ofr{(3+\varepsilon_k)/(k+3)}$.

(5) By \cref{prop:flow-capacity} with $F=\Q$ and by (4) for $K=\Q$,
$\flow(\Nk k)\le\lcc{\Q}{\Nk k}\le\ofr{(3+\varepsilon_k)/(k+3)}$.
\end{proof}

\begin{corollary}[The bounds for $\Nk k$]\label{cor:sep-vertices}
Let $p$ be a prime.
\begin{enumerate}[label=(\alph*)]
\item For every $k\ge2$, $\lcc{K}{\Nk k}\le\ofr{(3+21/k)/(k+3)}$ for every field $K$ of characteristic zero, and $\flow(\Nk k)\le\ofr{(3+21/k)/(k+3)}$.
\item There is $\eta\colon\N\to\R$ with $\eta(k)\to0$ such that for every $k\ge2$, with
$\nu_k=\log\card{V(\Nk k)}$ (natural logarithm), $\lcc{K}{\Nk k}\le\ofr{(18+\eta(k))\log\nu_k/\nu_k}$
for every field $K$ of characteristic zero and $\flow(\Nk k)\le\ofr{(18+\eta(k))\log\nu_k/\nu_k}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is parts (4) and (5) of the proof of \cref{thm:sep}, where $\varepsilon_k=21/k$.

(b) Let $\eta(k)=72/(k+3)+(3+12/(k+3))(15+4\log p)/\log k$ for $k\ge2$, and $\eta(0)=24$ and
$\eta(1)=18$, the values of the same expression with $\log0=\log1=0$ and $x/0=0$. Then $\eta(k)\to0$,
as $1/(k+3)\to0$ and $1/\log k\to0$. Let $k\ge2$. By \cref{prop:size}(c), (d), $\log10\le9$,
$\log k\le k-1$ and $k+2\le2k$,
\[
\nu_k\le\log10+\log k+(k+2)(2\log p+6\log k)\le6k\log k+(15+4\log p)k,
\]
and $\nu_k\ge6k\log k\ge k$ by \cref{prop:size}(f) and $6\log2\ge1$, so $\nu_k>0$ and
$\log k\le\log\nu_k$. As $k(3+21/k)/(k+3)=3+12/(k+3)$,
\[
\frac{3+21/k}{k+3}\,\nu_k\le\Bigl(3+\frac{12}{k+3}\Bigr)\bigl(6\log k+15+4\log p\bigr)
=(18+\eta(k))\log k\le(18+\eta(k))\log\nu_k,
\]
where $18+\eta(k)\ge0$. Divide by $\nu_k$ and apply (a).
\end{proof}

\section{A smaller field and the limit 12}\label{sec:smallfield}

The construction of \cref{sec:construction} is repeated here with $s$ the least power of $p$ that is at
least $k^2(\fl{\log_2k}+2)$, in place of the least power that is at least $k^3$. The code and the girth
bound need only $4k\le s$, and the bound for the ratio of edges to demands becomes
$3+88/\log k$, while $\log\card V/(k\log k)$ tends to $4$.

\needspace{16\baselineskip}
\begin{theorem}[The log ratio]\label{thm:log-ratio}
For every prime $p$ there are networks $N'_k$, $k\in\N$, such that, as $k\to\infty$ in $\N$,
\[
\frac{\log\card{V(N'_k)}}{k\log k}\to4
\qquad\text{and}\qquad
\frac{3+88/\log k}{k+3}\cdot\frac{\log\card{V(N'_k)}}{\log\log\card{V(N'_k)}}\to12,
\]
and for every $k\ge2$:
\begin{enumerate}[label=(\arabic*)]
\item $N'_k$ is simple, $\ug{N'_k}$ is connected, $\cp(e)=1$ for every edge $e$ of $N'_k$, and $N'_k$
has leaf terminals;
\item $4\,k\log k\le\log\card{V(N'_k)}$;
\item for every field $K$ of characteristic $p$, $\lcc K{N'_k}=1$, and there is $n\in\N$ with $n>0$
such that $N'_k$ achieves the rate $(n,n)$ over $K$;
\item for every field $K$ of characteristic zero, $\lcc K{N'_k}\le\ofr{(3+88/\log k)/(k+3)}$;
\item $\flow(N'_k)\le\ofr{(3+88/\log k)/(k+3)}$.
\end{enumerate}
\end{theorem}

Here and below $\log$ is the natural logarithm, extended to $\R$ by $\log0=0$ and $\log x=\log\abs x$
for $x<0$. In the proof $N'_k$ is the network of \cref{def:network-k} built with the parameters of
\cref{def:small-parameters}; the coefficient $18+\eta(k)$ of \cref{cor:sep-vertices}(b) for $\Nk k$ is
replaced by one that tends to $12$.

\begin{definition}[The parameters of the smaller field]\label{def:small-parameters}
For $p,k\in\N$ let $w_k=\fl{\log_2k}$ if $k\ge1$ and $w_0=0$, let
\[
e=\max\bigl(1,\cn{clog}_p(k^2(w_k+2))\bigr),
\]
and let $s=p^e$, $q=s^2$, $D=(k\tm1)(s\tm1)$, $A=\fl{q/2}\tm D$, $B=q\tm A$, $M=B\tm A$ and
$L=\fl{(k+5)/2}$, as in \cref{lem:parameters}. For a prime $p$ let $N'_k$ be the network of
\cref{def:network-k} with these parameters, built over the field $\GF p{2e}$.
\end{definition}

In the rest of this section $e,s,q,D,A,B,M,L$ are these parameters, and $\Dem$, $\CBE$, $\PIdx$ and the
number $h$ of right vertices of colour $0$ are those of $N'_k$.

\begin{lemma}[Parameters]\label{lem:small-parameters}
Let $p,k\in\N$, with the parameters of \cref{def:small-parameters}.
\begin{enumerate}[label=(\alph*)]
\item $e\ge1$, $q=s\cdot s$, $A\le q$, $B+A=q$ and $k+4\le2L$.
\item If $k\ge2$, then $3\le L$ and $8\le k^2(w_k+2)$.
\item If $p>1$, then $k^2(w_k+2)\le s$ and $k^4\le q$.
\item If $p>1$ and $k\ge2$, then $e=\cn{clog}_p(k^2(w_k+2))$, $s<p\,k^2(w_k+2)$, $4k\le s$, $D+1\le ks$,
$4D\le q$, $A+D=\fl{q/2}$, $64\le q$, $q+8\le8A$, $1\le D$, $M\le2D+1$ and $A<B$.
\item If $p$ is prime and $k\ge2$, then $2A+2D\le q$, $B+A=q$, $1\le D$ and $8\le A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (e) and the first claim of (b) are proved as in \cref{lem:parameters}, and $8=2^2\cdot2\le k^2(w_k+2)$ for
$k\ge2$. (c) The first claim is $n\le p^{\cn{clog}_p(n)}$; it gives $k^2\le s$, so $k^4\le s^2=q$.
(d) As $k^2(w_k+2)\ge8>1$, the maximum in the definition of $e$ is its second entry, and minimality
gives $p^{e-1}<k^2(w_k+2)$, so $s<p\,k^2(w_k+2)$. Moreover $4k\le2k^2\le k^2(w_k+2)\le s$. The other
claims follow from $4k\le s$ as in the proof of \cref{lem:parameters}(d).
\end{proof}

So \cref{lem:parameters} holds for the new parameters, except that $k^3\le s$ is replaced by
$k^2(w_k+2)\le s$ and $s<pk^3$ by $s<p\,k^2(w_k+2)$.

\begin{proposition}[What carries over]\label{prop:small-carry}
Let $p$ be a prime and $k\in\N$. With the parameters of \cref{def:small-parameters} in place of those
of \cref{lem:parameters}, and $N'_k$ in place of $\Nk k$, the following statements hold, each under the
conditions on $k$ that it contains.
\begin{enumerate}[label=(\alph*)]
\item \Cref{lem:counting} and \cref{lem:structure}.
\item \Cref{prop:core-girth}(a), (b), (c), for the core network defined from $N'_k$ as there; and if
$k\ge2$, then every cycle of the augmented multigraph of this core network has at least $k+4$ arcs.
\item \Cref{prop:gram}(d), \cref{lem:transforms}, \cref{prop:early}, \cref{prop:extension},
\cref{prop:vertex-functions} and \cref{thm:scalar-code}, with \cref{def:schedule-k} read for $N'_k$. In particular, if $k\ge2$, then
$N'_k$ achieves the rate $(1,1)$ over $\GF p{2e}$.
\item \Cref{lem:demand-pos}.
\item \Cref{prop:size}(c): if $k\ge2$, then $q^k\le\card{V(N'_k)}\le10k\,q^{k+2}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) to (d) The proofs of these statements use neither $k^3\le s$ nor $s<pk^3$. Every other fact of
\cref{lem:parameters} that they use holds for the new parameters by \cref{lem:small-parameters}, so
they apply word for word; for the cycles in (b), use the proof of
\cref{prop:core-girth}(d) and $2L\ge k+4$.

(e) The vectors $(\lambda(0),0,z_0,\dots,z_{k-2})$ with $z\in F^{k-1}$, $F=\GF p{2e}$, are right
vertices of colour $0$, so $q^{k-1}\le h$; and $qh=\card{V_{\mathrm L}}\le q^{k+1}$, so $h\le q^k$. By (a),
$V(N'_k)$ has $2qh+1+4MAh(L\tm1)+2A(A\tm1)h$ elements. This is at least $q\cdot q^{k-1}$, and with
$A,M\le q$, $L\tm1\le k+2$ and $q\ge64$ it is at most $(4k+11)q^{k+2}\le10k\,q^{k+2}$.
\end{proof}

\begin{lemma}[Two estimates]\label{lem:small-estimates}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\log k\le w_k+2$ for every $k\in\N$ with $k\ge1$.
\item $\frac12\le\log2$, and $\log2\le\log k$ and $w_k+2\le6\log k$ for every $k\in\N$ with $k\ge2$.
\item Let $s,\kappa,t\in\R$ with $\kappa\ge2$, $\log\kappa\le t+2$, $t\ge0$ and $\kappa^2(t+2)\le s$. Then
\[
16\kappa^2+144\kappa\le\frac{88}{\log\kappa}\,s.
\]
\item Let $q,a,m,l,s,\kappa\in\R$ with $\kappa\ge2$, $4\kappa\le s$, $q=s\cdot s$, $m+2a=q$,
$m+2\le2\kappa s$, $2l\le\kappa+5$ and $l\ge0$. Then
\[
s\,(q^2+4mal)\le(4s+16\kappa^2+144\kappa)\,a(a-1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $k<2^{w_k+1}$ and $\log2\le1$ give $\log k<w_k+1$. (b) $1-1/x\le\log x$ at $x=2$ gives the first
claim, and $\log$ is increasing. From $2^{w_k}\le k$ we get $w_k\log2\le\log k$, so $w_k\le2\log k$, and
$2\le4\log2\le4\log k$. (c) As $144\kappa\le72\kappa^2$,
$(16\kappa^2+144\kappa)\log\kappa\le88\kappa^2(t+2)\le88s$; divide by $\log\kappa>0$.

(d) From $m=q-2a$ and $m+2\le2\kappa s$ we get $s^2-2\kappa s\le2(a-1)$, where the left side is
nonnegative, and with $4\kappa s\le s^2$ this gives $s^2\le4(a-1)$. So $a\ge1$ and $(a-1)^2\le a(a-1)$. The
identity
\[
(s+16\kappa)(s^2-2\kappa s)^2-s^5=4\kappa s^2\bigl(3(s-4\kappa)^2+9\kappa(s-4\kappa)+4\kappa^2\bigr)
\]
has a nonnegative right side, so
\[
sq^2=s^5\le(s+16\kappa)(s^2-2\kappa s)^2\le4(s+16\kappa)(a-1)^2\le(4s+64\kappa)\,a(a-1).
\]
For the other term, $m\le2\kappa s$, $s^2\le4(a-1)$ and $2l\le\kappa+5$ give
\[
s\cdot4mal\le8\kappa s^2al\le32\kappa(a-1)al=16\kappa(2l)\,a(a-1)\le(16\kappa^2+80\kappa)\,a(a-1).
\]
Add the two bounds.
\end{proof}

\begin{proposition}[Size and the edge ratio of $N'_k$]\label{prop:small-size}
Let $p$ be a prime and $k\ge2$. Then
\begin{enumerate}[label=(\alph*)]
\item $q\le\bigl(p\,k^2(w_k+2)\bigr)^2$;
\item in $\R$,
\[
\card\CBE+\card\PIdx\cdot L\le\Bigl(3+\frac{88}{\log k}\Bigr)\card\Dem;
\]
\item $\card{V(N'_k)}>0$ and
\[
4\,k\log k\le\log\card{V(N'_k)}\le\log(10k)+(k+2)\cdot2\bigl(\log p+2\log k+\log(w_k+2)\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Square the bound for $s$ in \cref{lem:small-parameters}(d). (b) Write $a=A$, $m=M$ and $l=L$. By
\cref{lem:counting}(d) for $N'_k$ (\cref{prop:small-carry}(a)), $\card\Dem=a(a-1)h$,
$\card\CBE=q^2h-a(a-1)h$ and $\card\PIdx=4mah$, so the left side is $(q^2+4mal)h-a(a-1)h$. We apply
\cref{lem:small-estimates}(d) with $\kappa=k$. Its hypotheses hold by \cref{lem:small-parameters}; for
$m+2\le2ks$ use $M\le2D+1$ and $2D+3=2(k-1)(s-1)+3\le2ks$. By
\cref{lem:small-estimates}(a) and $k^2(w_k+2)\le s$, part (c) of that lemma applies with $\kappa=k$ and
$t=w_k$ and gives $16k^2+144k\le(88/\log k)s$. Together,
\[
s\,(q^2+4mal)\le s\Bigl(4+\frac{88}{\log k}\Bigr)a(a-1).
\]
Divide by $s>0$, multiply by $h$ and subtract $a(a-1)h$.

(c) By \cref{prop:small-carry}(e) and $k^4\le q$, $0<(k^4)^k\le q^k\le\card{V(N'_k)}$; taking logarithms gives the
lower bound. For the upper bound insert (a) into $\card{V(N'_k)}\le10k\,q^{k+2}$ and take logarithms.
\end{proof}

These bounds take the place of \cref{prop:size}(d), (e) and (f).

\begin{proposition}[Capacities of $N'_k$]\label{prop:small-capacity}
Let $p$ be a prime and $k\ge2$.
\begin{enumerate}[label=(\alph*)]
\item $\flow(N'_k)\le\ofr{(3+88/\log k)/(k+3)}$.
\item For every field $K$ of characteristic $p$, $N'_k$ achieves the rate $(2e,2e)$ over $K$, where
$2e>0$, and $\lcc K{N'_k}=1$.
\item For every field $K$ of characteristic zero, $\lcc K{N'_k}\le\ofr{(3+88/\log k)/(k+3)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proofs of (b) and (c) are those of parts (3) and (4) of the proof of \cref{thm:sep}, with
\cref{prop:small-size}(b) in place of \cref{prop:size}(e). (b) By \cref{prop:small-carry}(c), $N'_k$ achieves the rate $(1,1)$ over $\GF p{2e}$, which has a basis of $2e>0$ elements
over $\Z/p$, so \cref{prop:change-field}(c) gives the rate $(2e,2e)$ over $K$. As $N'_k$ has leaf
terminals, unit capacities and a session (\cref{prop:small-carry}(d)), \cref{prop:leaf-cut}(c) gives $\lcc K{N'_k}=1$.

(c) Let $N'_k$ achieve the rate $(m,n)$ over $K$ with $n>0$. By \cref{prop:small-carry}(b) the core network
has a linear code for the owner map $\Dem\times\nset m\to\Dem$ with load at most $n$ on every edge, it has
$\card\CBE+\card\PIdx\cdot L$ edges, and every cycle of its augmented multigraph has at least $k+4$
arcs. So \cref{thm:girth} with $g=k+4$ gives
\[
(k+3)\,\card\Dem\,m\le\bigl(\card\CBE+\card\PIdx\cdot L\bigr)n\le\Bigl(3+\frac{88}{\log k}\Bigr)\card\Dem\,n.
\]
Divide by $(k+3)\card\Dem\,n>0$ (\cref{prop:small-carry}(d)) and take the supremum over $(m,n)$.

(a) By \cref{prop:flow-capacity} with $F=\Q$ and by (c) for $K=\Q$,
$\flow(N'_k)\le\lcc{\Q}{N'_k}\le\ofr{(3+88/\log k)/(k+3)}$.
\end{proof}

\begin{lemma}[Two limits]\label{lem:small-limits}
All limits are along $k\to\infty$ in $\N$.
\begin{enumerate}[label=(\alph*)]
\item $\log k\to\infty$, $1/k\to0$, $c/\log k\to0$ for every $c\in\R$, and $\log\log k/\log k\to0$.
\item Let $p\in\R$ and $\nu\colon\N\to\R$ be such that, for every $k\ge2$,
\[
4\,k\log k\le\nu_k\le\log(10k)+(k+2)\cdot2\bigl(\log p+2\log k+\log(w_k+2)\bigr).
\]
Then $\nu_k/(k\log k)\to4$.
\item Let $\nu\colon\N\to\R$ be such that $4\,k\log k\le\nu_k$ for every $k\ge2$ and
$\nu_k/(k\log k)\to4$. Then
\[
\frac{3+88/\log k}{k+3}\cdot\frac{\nu_k}{\log\nu_k}\to12.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The last limit is $(\log x)/x\to0$ for $x\to\infty$ along $x=\log k$; the others are clear. (b) Let $k\ge2$. By
\cref{lem:small-estimates}(b), $\log(w_k+2)\le\log6+\log\log k$. Insert this into the upper bound and
divide by $k\log k>0$:
\[
4\le\frac{\nu_k}{k\log k}\le\frac{\log10}{k\log k}+\frac1k+2\Bigl(1+\frac2k\Bigr)
\Bigl(\frac{\log p}{\log k}+2+\frac{\log6}{\log k}+\frac{\log\log k}{\log k}\Bigr),
\]
and the right side tends to $4$ by (a). (c) Let $u_k=\nu_k/(k\log k)$, which is positive for $k\ge2$ and
tends to $4$. For $k\ge2$,
\[
\frac{\log\nu_k}{\log k}=\frac{\log u_k}{\log k}+1+\frac{\log\log k}{\log k}\to1.
\]
As $\nu_k\ge8\log2>1$ for $k\ge2$, $\log\nu_k>0$, and
\[
\frac{3+88/\log k}{k+3}\cdot\frac{\nu_k}{\log\nu_k}=\Bigl(3+\frac{88}{\log k}\Bigr)\cdot\frac k{k+3}\cdot
u_k\cdot\Bigl(\frac{\log\nu_k}{\log k}\Bigr)^{-1}\to3\cdot1\cdot4\cdot1=12.
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:log-ratio}]
Let $p$ be a prime, let $N'_k$ be the network of \cref{def:small-parameters} and let
$\nu_k=\log\card{V(N'_k)}$. By \cref{prop:small-size}(c), \cref{lem:small-limits}(b) applies to $\nu$ and
gives the first limit, and then \cref{lem:small-limits}(c) gives the second. Let $k\ge2$. (1) is
\cref{lem:structure}(c), (d) for $N'_k$ (\cref{prop:small-carry}(a)) and the unit capacities of
\cref{def:network-k}. (2) is \cref{prop:small-size}(c), (3) is \cref{prop:small-capacity}(b), (4) is
\cref{prop:small-capacity}(c) and (5) is \cref{prop:small-capacity}(a).
\end{proof}

Let $\nu_k=\log\card{V(N'_k)}$ and let $12+\eta_k$ be the left side of the second limit of
\cref{thm:log-ratio}. Then $\eta_k\to0$, and for every $k\ge2$,
$\lcc K{N'_k}\le\ofr{(12+\eta_k)\log\nu_k/\nu_k}$ for every field $K$ of characteristic zero and
$\flow(N'_k)\le\ofr{(12+\eta_k)\log\nu_k/\nu_k}$, while $\lcc K{N'_k}=1$ for every field $K$ of
characteristic $p$.

\section{Reduction to maximum degree three}\label{sec:degree}

The reduction leaves the terminals unchanged and replaces every other vertex by ports joined by paths
and links (\cref{def:degree-reduction}). If the terminals are leaves, every vertex of the reduced
network lies on at most three edges (\cref{prop:dr-structure}(c)). If every capacity of the
original network is at least $1$, contraction sends linear codes and flows of the reduced network to
linear codes and flows of the original network with the same rate (\cref{cor:degree-reduction}).
Conversely, edge schedules with one transmission per edge can be implemented on the reduced network
(\cref{prop:dr-code}); for the networks $\Nk k$ this gives \cref{cor:sep-degree}.

\subsection{The reduction}\label{sec:degree-reduction}

\needspace{16\baselineskip}
\begin{definition}[Degree reduction]\label{def:degree-reduction}
Let $N$ be a network.
\begin{enumerate}[label=(\alph*)]
\item A vertex $v$ is a \emph{terminal} if $v=\src(i)$ or $v=\snk(i)$ for some session $i$, and
$T(N)\subseteq V$ is the set of terminals. A \emph{dart} is an element $\pi=(\pi_1,\pi_2)$ of
$\Dart(N)=E\times\{\tru,\fls\}$, with \emph{tail} $\tail(e,\tru)=\tail e$ and $\tail(e,\fls)=\head e$; the \emph{nonterminal darts} form
the set $\Dart^\circ(N)$ of darts $\pi$ with $\tail\pi\notin T(N)$. Let $\Delta=\card{\Dart(N)}$, and let
$\rk\colon\Dart(N)\to\nset\Delta$ be a bijection fixed once and for all; if $E\ne\emptyset$, then
$\Delta>0$. A \emph{dart pair} is a pair $(\pi,\sigma)$ with $\pi\in\Dart^\circ(N)$, $\sigma\in\Dart(N)$,
$\tail\sigma=\tail\pi$ and $\sigma\ne\pi$, and $P(N)$ is the set of dart pairs; then
$\sigma\in\Dart^\circ(N)$.
\item The network $\Dr N$ has the vertex set
$T(N)\sqcup\Dart^\circ(N)\sqcup\bigl(\Dart^\circ(N)\times\nset\Delta\times\{\tru,\fls\}\bigr)$, in which
we write $\hat\pi$ for the \emph{port} $\pi\in\Dart^\circ(N)$ and $(\pi,i,b)$ for a \emph{path vertex},
and the edge set $E\sqcup P(N)\sqcup\bigl(\Dart^\circ(N)\times\nset\Delta\times\{\tru,\fls\}\bigr)$ of
\emph{original edges} $e$, \emph{links} $[\pi,\sigma]$ and \emph{path edges} $[\pi,i,b]$. For
$\pi\in\Dart(N)$ let $\cn{im}(\pi)=\tail\pi$ if $\tail\pi\in T(N)$ and $\cn{im}(\pi)=\hat\pi$ otherwise;
for $\pi\in\Dart^\circ(N)$, $i\in\nset\Delta$ and $b\in\{\tru,\fls\}$ let $\cn{pred}(\pi,0,b)=\hat\pi$
and $\cn{pred}(\pi,i,b)=(\pi,i-1,b)$ for $i\ge1$. The ends are
\begin{gather*}
\Ends(e)=\bigl(\cn{im}(e,\tru),\cn{im}(e,\fls)\bigr),\qquad
\Ends[\pi,\sigma]=\bigl((\pi,\rk\sigma,\tru),(\sigma,\rk\pi,\fls)\bigr),\\
\Ends[\pi,i,b]=\bigl(\cn{pred}(\pi,i,b),(\pi,i,b)\bigr),
\end{gather*}
every capacity is $1$, the session set is $S$, and $\src_{\Dr N}(i)=\src(i)$ and
$\snk_{\Dr N}(i)=\snk(i)$ in the summand $T(N)$.
\item The \emph{contraction maps} are $\psi\colon V(\Dr N)\to V$ with $\psi(v)=v$ for $v\in T(N)$ and
$\psi(\hat\pi)=\psi(\pi,i,b)=\tail\pi$, and $\phi\colon E(\Dr N)\to E\sqcup\{\bot\}$ with $\phi(e)=e$
for original edges and $\phi(x)=\bot$ for links and path edges.
\end{enumerate}
\end{definition}

Terminals and original edges stay, and a vertex $v\notin T(N)$ becomes one port for each dart with
tail $v$. From the port $\hat\pi$ hang the $\tru$-path $\hat\pi,(\pi,0,\tru),\dots,(\pi,\Delta-1,\tru)$ and
the $\fls$-path, and for distinct darts $\pi$, $\sigma$ with tail $v$ the link $[\pi,\sigma]$ joins position
$\rk\sigma$ of the $\tru$-path of $\pi$ to position $\rk\pi$ of the $\fls$-path of $\sigma$; so
position $i$ of a path is reserved for the one dart $\rk^{-1}(i)$. A vertex that is not a terminal and is
an end of no edge is the tail of no dart, so no vertex of $\Dr N$ lies over it under $\psi$; a terminal
stays, whatever its degree.

For the path $N$ with the vertices $s,v,t$, the edges $e_1$ and $e_2$ with $\Ends(e_1)=(s,v)$ and
$\Ends(e_2)=(v,t)$, one session from $s$ to $t$, and $\rk(e_1,\tru)=0$, $\rk(e_1,\fls)=1$,
$\rk(e_2,\tru)=2$, $\rk(e_2,\fls)=3$, we have $\Delta=4$, the nonterminal darts are $\pi=(e_1,\fls)$ and
$\sigma=(e_2,\tru)$, and $\Dr N$ is drawn below: the $\tru$-paths in the upper row, the $\fls$-paths in
the lower row, positions $0$ to $3$ counted from the port, and the links $[\pi,\sigma]$ from
$(\pi,2,\tru)$ to $(\sigma,1,\fls)$ and $[\sigma,\pi]$ from $(\sigma,1,\tru)$ to $(\pi,2,\fls)$.
\begin{center}
\setlength{\unitlength}{0.6cm}
\begin{picture}(15,4.2)(0,0.2)
\put(0,2){\line(1,0){2}}\put(13,2){\line(1,0){2}}
\put(2,2){\line(1,1){1}}\put(2,2){\line(1,-1){1}}
\put(13,2){\line(-1,1){1}}\put(13,2){\line(-1,-1){1}}
\put(3,3){\line(1,0){3}}\put(3,1){\line(1,0){3}}
\put(9,3){\line(1,0){3}}\put(9,1){\line(1,0){3}}
\qbezier(5,3)(8,2)(11,1)\qbezier(11,3)(8,2)(5,1)
\multiput(3,3)(1,0){4}{\circle*{0.2}}\multiput(3,1)(1,0){4}{\circle*{0.2}}
\multiput(9,3)(1,0){4}{\circle*{0.2}}\multiput(9,1)(1,0){4}{\circle*{0.2}}
\put(0,2){\circle*{0.2}}\put(2,2){\circle*{0.2}}\put(13,2){\circle*{0.2}}\put(15,2){\circle*{0.2}}
\put(0,2.3){\makebox(0,0)[b]{$s$}}\put(15,2.3){\makebox(0,0)[b]{$t$}}
\put(2,2.35){\makebox(0,0)[b]{$\hat\pi$}}\put(13,2.35){\makebox(0,0)[b]{$\hat\sigma$}}
\put(1,1.8){\makebox(0,0)[t]{$e_1$}}\put(14,1.8){\makebox(0,0)[t]{$e_2$}}
\put(4.5,3.3){\makebox(0,0)[b]{$\tru$-path of $\pi$}}\put(10.5,3.3){\makebox(0,0)[b]{$\tru$-path of $\sigma$}}
\put(4.5,0.7){\makebox(0,0)[t]{$\fls$-path of $\pi$}}\put(10.5,0.7){\makebox(0,0)[t]{$\fls$-path of $\sigma$}}
\end{picture}
\end{center}

\begin{proposition}[Structure of $\Dr N$]\label{prop:dr-structure}
Let $N$ be a network.
\begin{enumerate}[label=(\alph*)]
\item If $N$ is simple, then $\Dr N$ is simple.
\item For $v\in T(N)$, the edges of $\Dr N$ with an end at $v$ are the original edges $e$ with
$\tail e=v$ or $\head e=v$. If moreover $v$ is a leaf of $N$, then $v$ is a leaf of $\Dr N$.
\item If $N$ has leaf terminals, then $\Dr N$ has leaf terminals, and for every vertex $x$ of $\Dr N$
at most three edges of $\Dr N$ have $x$ as an end.
\item If $\ug N$ is connected and $V$ has two distinct elements, then every vertex of $N$ is an end of
some edge.
\item If $N$ is simple, $N$ has leaf terminals, $\ug N$ is connected and $S\ne\emptyset$, then
$\ug{\Dr N}$ is connected.
\item If $N$ is simple, then $\card E\le\card V^2$ and $\card{V(\Dr N)}\le11\card V^4$.
\item If every vertex of $N$ is an end of some edge, then $\card V\le\card{V(\Dr N)}$.
\item If $\tail e\ne\head e$ for every $e\in E$ and $N$ has leaf terminals, then $\card S\le\card E$ and
$\card{V(\Dr N)}=2\card S+(1+4\card E)(2\card E-2\card S)$.
\item Let $\pi\in\Dart(N)$, $\rho,\sigma\in\Dart^\circ(N)$, $i,j\in\nset\Delta$, $b,b'\in\{\tru,\fls\}$
and $v\in T(N)$. Then $\psi(\cn{im}(\pi))=\tail\pi$; $\cn{im}(\sigma)=\hat\sigma$; if $\tail\pi\in T(N)$,
then $\cn{im}(\pi)=\tail\pi$; $\cn{im}(\pi)=v$ if and only if $\tail\pi=v$; $\cn{im}(\pi)=\hat\sigma$ if
and only if $\pi=\sigma$; $\cn{im}(\pi)$ is not a path vertex; $\cn{pred}(\rho,i,b)\notin T(N)$;
$\cn{pred}(\rho,i,b)=\hat\sigma$ if and only if $i=0$ and $\sigma=\rho$; $\cn{pred}(\rho,i,b)=(\sigma,j,b')$
if and only if $\sigma=\rho$, $j+1=i$ and $b'=b$; and $\psi(\cn{pred}(\rho,i,b))=\tail\rho$.
\item For $e'\in E$ and $x\in E(\Dr N)$: $\bigl(\psi(\tail_{\Dr N}e'),\psi(\head_{\Dr N}e')\bigr)=\Ends_N(e')$
for the original edge $e'$; $\psi(\tail_{\Dr N}x)=\psi(\head_{\Dr N}x)$ if $\phi(x)=\bot$, that is, if $x$
is not an original edge; and
$\phi(x)=e'$ if and only if $x$ is the original edge $e'$.
\end{enumerate}
\end{proposition}

\begin{proof}
Parts (i) and (j) follow from the definitions, with the cases $\tail\pi\in T(N)$ or not for $\cn{im}$ and
$i=0$ or not for $\cn{pred}$; in (j), both ends of a link $[\pi',\sigma]$ map to $\tail\pi'=\tail\sigma$,
and both ends of $[\rho,i,b]$ map to $\tail\rho$. (a) By (j), the ends of an original edge map under
$\psi$ to the distinct ends of an edge of $N$; the ends of a link carry the flags $\tru$ and $\fls$; and
$\cn{pred}(\rho,i,b)\ne(\rho,i,b)$ by (i). Comparing the kinds of their ends by (i), two edges with equal or
swapped ends are two original edges, equal by the simplicity of $N$, two links, equal as $\rk$ is
injective, or two path edges, equal by the flag and the relation $j+1=i$. (b), (c) A link joins
two path vertices and a path edge joins a path vertex to a port or to a path vertex (by (i)), so the edges at a
terminal $v$ are the original edges at $v$, and leaf terminals carry over. A port $\hat\rho$ has its
original edge $\rho_1$ and its two initial path edges $[\rho,0,\tru]$ and $[\rho,0,\fls]$. A path vertex
$(\rho,i,b)$ has its predecessor edge $[\rho,i,b]$, its successor edge $[\rho,i+1,b]$ if $i+1<\Delta$, and
possibly one link. Such a link exists only when the dart $\rk^{-1}(i)$ is distinct from $\rho$ and has
the same tail, and it is $[\rho,\rk^{-1}(i)]$ if $b=\tru$ and $[\rk^{-1}(i),\rho]$ if $b=\fls$. (d) The
first step of a walk from $v$ to a vertex $x\ne v$ in $\ug N$ is an edge at $v$. (e) Every path vertex is
joined to its port along path edges, the ports of two distinct darts with the same tail are joined
through a link, and so a walk in $\ug N$ lifts, along the original edges, to walks between the images of
darts; every vertex of $\Dr N$ is joined to the image of a dart, since a terminal is a leaf, and $\src(i)$
is a vertex for a session $i$. (f) to (h) The vertices are counted by
\[
\card{V(\Dr N)}=\card{T(N)}+(1+2\Delta)\card{\Dart^\circ(N)},\qquad\Delta=2\card E.
\]
If $N$ is simple, $\Ends\colon E\to V\times V$ is injective, so $\card E\le a^2$ with $a=\card V$ and
$\card{V(\Dr N)}\le a+2a^2+8a^4\le11a^4$. If every vertex is an end of an edge, $\psi$ is onto: a
terminal $v$ is $\psi(v)$, and another end $v$ of $e$ is $\psi$ of the port of $(e,\tru)$ or of
$(e,\fls)$. Under the hypotheses of (h), the $2\card S$ terminals are pairwise distinct leaves, each the
tail of exactly one dart, so $\card{T(N)}=2\card S\le\card{\Dart(N)}=2\card E$ and $\card{\Dart^\circ(N)}=2\card E-2\card S$.
\end{proof}

\subsection{Upper bounds}\label{sec:degree-bounds}

\begin{corollary}[Reduction to maximum degree three]\label{cor:degree-reduction}
Let $N$ be a network.
\begin{enumerate}[label=(\alph*)]
\item If $1\le\cp(e)$ for every edge $e$, then for every field $K$ and all $m,n\in\N$, if $\Dr N$ achieves
the rate $(m,n)$ over $K$, then $N$ achieves the rate $(m,n)$ over $K$; moreover $\lcc K{\Dr N}\le\lcc KN$
for every field $K$, and $\flow(\Dr N)\le\flow(N)$.
\item If $N$ is simple, $\ug N$ is connected, $N$ has leaf terminals, $\cp(e)=1$ for every edge $e$ and
$S\ne\emptyset$, then $\Dr N$ is simple, $\ug{\Dr N}$ is connected, every edge of $\Dr N$ has capacity
$1$, $\Dr N$ has leaf terminals, for every vertex $x$ of $\Dr N$ at most three edges of $\Dr N$ have $x$
as an end,
\[
\card V\le\card{V(\Dr N)}\le11\card V^4,
\]
$\lcc K{\Dr N}\le\lcc KN$ for every field $K$, and $\flow(\Dr N)\le\flow(N)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $C$ be a linear code of $\Dr N$ for the owner map $o\colon S\times\nset m\to S$, $(i,a)\mapsto i$,
with load at most $n$ on every edge. By \cref{prop:dr-structure}(j), the maps $\phi$ and $\psi$ satisfy
(H1) and (H2) of \cref{prop:contraction}, and (H3) and (H4) with $o'=o$ hold because $\psi$ fixes the
terminals. So $C^\phi$ is a linear code of $N$ for $o$ (\cref{prop:contraction}(b)), and by
\cref{prop:contraction}(c) with the inclusion $\iota$ of the original edges,
$\load_{C^\phi}(e)=\load_C(e)\le n\le\cp(e)\,n$. Every value $m/n$ with $n>0$ in the supremum that
defines $\lcc K{\Dr N}$ is therefore one in the supremum that defines $\lcc KN$. For flows apply
\cref{prop:contraction}(d) with $\psi$, $\iota$ and the identity of $S$: (F1) and (F2) are
\cref{prop:dr-structure}(j), (F3) is $1\le\cp(e)$, and (F4) holds as $\psi$ fixes the terminals;
so every rate of a multicommodity flow in $\Dr N$ is the rate of one in $N$.

(b) The properties of $\Dr N$ are \cref{prop:dr-structure}(a), (e) and (c) and the capacities of
\cref{def:degree-reduction}; the inequalities between capacities and flow rates are (a). As $\src(i)\ne\snk(i)$
by leaf terminals, every vertex of $N$ is an end of an edge (\cref{prop:dr-structure}(d)), and
\cref{prop:dr-structure}(g), (f) give the two bounds on $\card{V(\Dr N)}$.
\end{proof}

\subsection{Edge schedules on the reduced network}\label{sec:degree-codes}

Edge schedules and their lists are defined in \cref{lem:edge-schedule}. In the applications below
their decoding condition holds because the leaf edge at the sink carries the unit vector.

The reduced network carries an edge schedule as follows: at a vertex $u\notin T(N)$, every incoming
vector runs along the $\tru$-path of its dart and is copied by the links to the $\fls$-paths of the
other darts at $u$, where the $\fls$-path of the outgoing dart accumulates the required linear
combination as partial sums, in decreasing rank, towards its port.

\begin{proposition}[Edge schedules pass to $\Dr N$]\label{prop:dr-code}
Let $N$ be a network, $F$ a field and $m\in\N$, and let $(\cn{dir},w,\cn{st})$ be an edge schedule of $N$
over $F$ with $m$ messages per session that is causal and decoding. Then $\Dr N$ achieves the rate
$(m,1)$ over $F$.
\end{proposition}

\begin{proof}
Let $J=S\times\nset m$ and $o(i,a)=i$. A dart $\tau$ is \emph{incoming} if $\tau_2\ne\cn{dir}(\tau_1)$
and \emph{outgoing} otherwise; so $\rcv e$ is the tail of the incoming dart $(e,\lnot\cn{dir}(e))$ and
$\snd e$ that of the outgoing dart $(e,\cn{dir}(e))$ (\cref{lem:edge-schedule}(a)).

\emph{Step 1 (coefficients).} If $u=\snd e\notin T(N)$, no unit vector generates $K_u(\cn{st}(e))$, as
$u$ would be a terminal, so causality gives $c_e\colon E\to F$ with
\[
w(e)=\sum_{e'\in E}c_e(e')\,w(e'),\qquad c_e(e')\ne0\ \Rightarrow\ \cn{st}(e')<\cn{st}(e)\text{ and }
\tail(e',\lnot\cn{dir}(e'))=u;
\]
if $\snd e\in T(N)$, let $c_e=0$.

\emph{Step 2 (the lifted edge schedule).} For $c\colon E\to F$, $u\in V$ and $n\in\N$ let
$\cn{sm}_{c,u}(n)=c(\tau_1)\,w(\tau_1)$ if $n<\Delta$, $\tau=\rk^{-1}(n)$ is incoming and $\tail\tau=u$,
and $\cn{sm}_{c,u}(n)=0$ otherwise, and let
\[
\Sigma_{c,u}(n)=\sum_{n\le r<\Delta}\cn{sm}_{c,u}(r),\qquad\cn{blk}(e)=(2\Delta+4)\,\cn{st}(e)\quad(e\in E).
\]
The lifted edge schedule $(\cn{dir}',w',\cn{st}')$ of $\Dr N$ is
\begin{center}
\begin{tabular}{llll}
edge & $\cn{dir}'$ & $w'$ & $\cn{st}'$\\
original edge $e$ & $\cn{dir}(e)$ & $w(e)$ & $\cn{blk}(e)+\Delta+1$\\
link $[\pi,\sigma]$ & $\tru$ & $0$ if $\pi$ is outgoing, else $w(\pi_1)$ & $\cn{blk}(\pi_1)+\Delta+3+\rk\sigma$\\
path edge $[\pi,i,\tru]$ & $\tru$ & $0$ if $\pi$ is outgoing, else $w(\pi_1)$ & $\cn{blk}(\pi_1)+\Delta+2+i$\\
path edge $[\pi,i,\fls]$ & $\fls$ & $\Sigma_{c_{\pi_1},\tail\pi}(i)$ if $\pi$ is outgoing, else $0$ & $\cn{blk}(\pi_1)+\Delta-i$
\end{tabular}
\end{center}
Thus a link is sent from $(\pi,\rk\sigma,\tru)$ to $(\sigma,\rk\pi,\fls)$, a $\tru$-path edge away from
the port and a $\fls$-path edge towards it. We write $\snd'$, $\rcv'$ and $K'_x(\mu)$ for senders,
receivers and the spaces of \cref{lem:edge-schedule} in $\Dr N$, with the same $J$ and $o$, as
$S(\Dr N)=S$.

\emph{Step 3 (partial sums).} $\Sigma_{c,u}(n)=\cn{sm}_{c,u}(n)+\Sigma_{c,u}(n+1)$ for $n<\Delta$ and
$\Sigma_{c,u}(n)=0$ for $n\ge\Delta$; and since only the incoming one of the two darts of an edge
contributes, $\Sigma_{c_e,\snd e}(0)=\sum_{e'}c_e(e')\,w(e')=w(e)$ if $\snd e\notin T(N)$, by Step 1.

\emph{Step 4 (blocks).} If $\cn{st}(e')<\cn{st}(e)$, then $\cn{blk}(e')+2\Delta+4\le\cn{blk}(e)$. In
$\Dr N$ the original edge $e$ has the sender $\cn{im}(e,\cn{dir}(e))$ and the receiver
$\cn{im}(e,\lnot\cn{dir}(e))$, by \cref{def:code} and the ends of $e$ in \cref{def:degree-reduction}.

\emph{Step 5 (causality).} We show $w'(x)\in K'_{\snd'x}(\cn{st}'(x))$ for every edge $x$ of $\Dr N$.
A zero vector lies in every such space, so only the nonzero entries of the table need an argument;
each case ends with \cref{lem:edge-schedule}(b) in $\Dr N$.
\begin{enumerate}[label=(\roman*)]
\item An original edge $e$ with $u=\snd e\in T(N)$. By Step 4 and \cref{prop:dr-structure}(i), $\snd'e=u$.
Every generator of $K_u(\cn{st}(e))$ lies in $K'_u(\cn{st}'(e))$: a unit vector $\unit j$ with
$\src(o(j))=u$ by \cref{lem:edge-schedule}(c), as $\src_{\Dr N}(o(j))=u$; and a vector $w(e')$ with
$\cn{st}(e')<\cn{st}(e)$ and $\rcv e'=u$ because $\rcv'e'=\cn{im}(e',\lnot\cn{dir}(e'))=u$ (Step 4 and
\cref{prop:dr-structure}(i), as $u$ is a terminal), $w'(e')=w(e')$, and
$\cn{st}'(e')=\cn{blk}(e')+\Delta+1<\cn{blk}(e)+\Delta+1=\cn{st}'(e)$ by Step 4. Causality of the edge
schedule gives the claim.
\item An original edge $e$ with $\snd e\notin T(N)$. Let $\pi=(e,\cn{dir}(e))\in\Dart^\circ(N)$, so
$\snd'e=\hat\pi$ and $\pi$ is outgoing. The path edge $[\pi,0,\fls]$ has direction $\fls$, so its
receiver is $\cn{pred}(\pi,0,\fls)=\hat\pi$; its stage is $\cn{blk}(e)+\Delta<\cn{st}'(e)$; and its
vector is $\Sigma_{c_e,\tail\pi}(0)=\sum_{e'}c_e(e')\,w(e')=w(e)$ by Steps 3 and 1.
\item A link $[\pi,\sigma]$ with $\pi$ incoming. Its sender $(\pi,\rk\sigma,\tru)$ is the receiver of
the path edge $[\pi,\rk\sigma,\tru]$, which carries $w(\pi_1)$ at the stage
$\cn{blk}(\pi_1)+\Delta+2+\rk\sigma<\cn{blk}(\pi_1)+\Delta+3+\rk\sigma$.
\item A path edge $[\pi,i,\tru]$ with $\pi$ incoming, with sender $\cn{pred}(\pi,i,\tru)$. If $i=0$,
the sender is $\hat\pi=\cn{im}(\pi_1,\lnot\cn{dir}(\pi_1))$, the receiver of the original edge $\pi_1$
(Step 4), which carries $w(\pi_1)$ at the stage $\cn{blk}(\pi_1)+\Delta+1<\cn{blk}(\pi_1)+\Delta+2$. If
$i\ge1$, the sender $(\pi,i-1,\tru)$ is the receiver of $[\pi,i-1,\tru]$, which carries $w(\pi_1)$ at
the stage $\cn{blk}(\pi_1)+\Delta+1+i<\cn{blk}(\pi_1)+\Delta+2+i$.
\item A path edge $[\pi,i,\fls]$ with $\pi=(e,\cn{dir}(e))$ outgoing, $u=\tail\pi\notin T(N)$. Its sender
is $(\pi,i,\fls)$, its stage is $\mu=\cn{blk}(e)+\Delta-i$, and its vector is
$\cn{sm}_{c_e,u}(i)+\Sigma_{c_e,u}(i+1)$ by Step 3; we show that both summands lie in
$K'_{(\pi,i,\fls)}(\mu)$. Let $\tau=\rk^{-1}(i)$. The first summand is $0$ unless $\tau$ is incoming,
$\tail\tau=u$ and $c_e(\tau_1)\ne0$. Then $\tau\ne\pi$, $\tau\in\Dart^\circ(N)$ and $(\tau,\pi)\in P(N)$,
and the link $[\tau,\pi]$ has receiver $(\pi,\rk\tau,\fls)=(\pi,i,\fls)$, vector $w(\tau_1)$ and stage
$\cn{blk}(\tau_1)+\Delta+3+\rk\pi$. By Step 1, $\cn{st}(\tau_1)<\cn{st}(e)$, so by Step 4 and
$\rk\pi,i\le\Delta-1$,
\[
\cn{blk}(\tau_1)+3+\rk\pi+i\le\cn{blk}(\tau_1)+2\Delta+1<\cn{blk}(e),
\]
that is, the stage of the link is less than $\mu$; so $w(\tau_1)$, and with it $c_e(\tau_1)\,w(\tau_1)$,
lies in $K'_{(\pi,i,\fls)}(\mu)$. If $i+1=\Delta$, the second summand is $0$ (Step 3). Otherwise it is the
vector of $[\pi,i+1,\fls]$, whose receiver is $\cn{pred}(\pi,i+1,\fls)=(\pi,i,\fls)$ and whose stage is
$\mu-1$.
\end{enumerate}

\emph{Step 6 (decoding).} Let $j\in J$ and let $e$ have $\rcv e=\snk(o(j))$ and $w(e)=\unit j$. Then
$\rcv'e=\cn{im}(e,\lnot\cn{dir}(e))$ by Step 4, and $\tail(e,\lnot\cn{dir}(e))=\snk(o(j))$ is a terminal,
so $\rcv'e=\snk_{\Dr N}(o(j))$ by \cref{prop:dr-structure}(i); and $w'(e)=w(e)=\unit j$.

\emph{Step 7.} By Steps 5 and 6 and \cref{lem:edge-schedule}(d),(e) applied to $\Dr N$, the list of the
lifted edge schedule is a linear code of $\Dr N$ for $o$ in which every edge $x$ has load
$1=\cp_{\Dr N}(x)\cdot1$. So $\Dr N$ achieves the rate $(m,1)$ over $F$.
\end{proof}

\subsection{The separation for one prime in maximum degree three}\label{sec:degree-proof}

\needspace{8\baselineskip}
\begin{corollary}[Separation for one prime in maximum degree three]\label{cor:sep-degree}
Let $p$ be a prime and $M_k=\Dr{\Nk k}$ for $k\in\N$. For every $k\ge2$, with $e$ and $F=\GF p{2e}$ as in
\cref{lem:parameters,def:network-k}:
\begin{enumerate}[label=(\alph*)]
\item $M_k$ is simple, $\ug{M_k}$ is connected, every capacity of $M_k$ is $1$, $M_k$ has leaf
terminals, and for every vertex $v$ of $M_k$ at most three edges $x$ of $M_k$ have $\tail x=v$ or
$\head x=v$;
\item $M_k$ achieves the rate $(1,1)$ over $F$; for every field $K$ of characteristic $p$, $M_k$ achieves
the rate $(2e,2e)$ over $K$, $\lcc K{M_k}=1$, and $M_k$ achieves the rate $(n,n)$ over $K$ for some
$n\in\N$ with $n>0$;
\item $0<\card{V(\Nk k)}\le\card{V(M_k)}$; with $d=\card\Dem$, $m=\card{E(\Nk k)}$, $A,M,L,q$ as in
\cref{lem:parameters} and $h$ as in \cref{lem:counting},
\begin{gather*}
m=\card\CBE+\card\PIdx\cdot L+2d=q^2h+4MAhL+d,\qquad d\le q^2h,\\
\card{V(M_k)}=2d+(1+4m)(2m-2d)\le2^{11}d^2,\\
12\,k\log k\le\log\card{V(M_k)}\le12\,k\log k+(35+8\log p)\,k;
\end{gather*}
\item $\lcc K{M_k}\le\ofr{(3+21/k)/(k+3)}$ for every field $K$ of characteristic zero, and
$\flow(M_k)\le\ofr{(3+21/k)/(k+3)}$.
\end{enumerate}
Moreover $\log\card{V(M_k)}/(k\log k)\to12$ as $k\to\infty$, and there is $\eta\colon\N\to\R$ with
$\eta(k)\to0$ such that for every $k\ge2$, with $\nu_k=\log\card{V(M_k)}$,
$\lcc K{M_k}\le\ofr{(36+\eta(k))\log\nu_k/\nu_k}$ for every field $K$ of characteristic zero and
$\flow(M_k)\le\ofr{(36+\eta(k))\log\nu_k/\nu_k}$.
\end{corollary}

\begin{proof}
Let $k\ge2$. The network $\Nk k$ is simple, $\ug{\Nk k}$ is connected, $\Nk k$ has leaf terminals
(\cref{lem:structure}(c),(d)), its capacities are $1$ (\cref{def:network-k}), and it has a session
(\cref{lem:demand-pos}).

(a) This is \cref{cor:degree-reduction}(b) for $N=\Nk k$.

(b) For $J=\Dem\times\nset1$, $o(d,a)=d$ and the direction, vector and stage of
\cref{def:schedule-k}, the spaces $K_x(\mu)$ of \cref{lem:edge-schedule} are those of
\cref{def:schedule-k}, and the senders agree; so this edge schedule of $\Nk k$ is causal by
\cref{thm:scalar-code}(a). It is decoding, since for $j=(d,0)$ the leaf edge $(d,\fls)$ has direction
$\tru$, receiver $\snk(d)$ and vector $\unit d=\unit{(d,0)}$ (\cref{def:network-k,def:schedule-k}).
\Cref{prop:dr-code} with $m=1$ gives the rate $(1,1)$ over $F$. Let $K$ be a field of characteristic
$p$. As $e\ge1$ (\cref{lem:parameters}(a)), $F$ has a basis of $2e$ elements over $\Z/p$, and
\cref{prop:change-field}(c) gives the rate $(2e,2e)$ over $K$. With (a), the unit capacities and a session, \cref{prop:leaf-cut}(c) gives $\lcc K{M_k}=1$,
and $n=2e$.

(c) A session $d$ gives the vertex $\src(d)$ of $\Nk k$, and \cref{cor:degree-reduction}(b) gives
$\card{V(\Nk k)}\le\card{V(M_k)}$. The formulas for $m$ are \cref{def:network-k} and
\cref{lem:counting}(d), and $d=A(A\tm1)h\le q^2h$ as $A\le q$. The formula for $\card{V(M_k)}$ is
\cref{prop:dr-structure}(h). As $m\ge m-d\ge q^2h\ge q^k\ge k^{6k}$ (\cref{prop:size}(a) and
$k^6\le q$) and $2m-2d\ge m-d$, we get $\card{V(M_k)}\ge(m-d)^2\ge k^{12k}$. For the upper bounds,
$m-2d=\card\CBE+\card\PIdx\cdot L\le(3+21/k)\,d\le14d$ (\cref{prop:size}(e)), so
$\card{V(M_k)}\le2d+(1+64d)\,30d\le2^{11}d^2$. Since $d\le q^2h\le q^{k+2}\le(p^2k^6)^{k+2}$
(\cref{prop:size}(d)),
\[
\log\card{V(M_k)}\le11\log2+2(k+2)(2\log p+6\log k),
\]
and $\log2\le1$, $\log k\le k-1$ and $k\ge2$ give the upper bound. The limit follows on dividing by
$k\log k$.

(d) By \cref{cor:degree-reduction}(a), $\lcc K{M_k}\le\lcc K{\Nk k}$, and $\lcc K{\Nk k}\le
\ofr{(3+21/k)/(k+3)}$ in characteristic zero (\cref{cor:sep-vertices}(a)). By \cref{prop:flow-capacity},
$\flow(M_k)\le\lcc\Q{M_k}$, which gives the bound on the flow rate.

For the last claim let $\eta(k)=144/(k+3)+(3+12/(k+3))(35+8\log p)/\log k$ for $k\ge2$, and
$\eta(0)=48$ and $\eta(1)=36$, the values of the same expression with $\log0=\log1=0$ and $x/0=0$;
then $\eta(k)\to0$. By (c), $\nu_k\ge12k\log k\ge k$, so $\log k\le\log\nu_k$. As $k(3+21/k)/(k+3)=3+12/(k+3)$,
(c) gives
\[
\frac{3+21/k}{k+3}\,\nu_k\le\Bigl(3+\frac{12}{k+3}\Bigr)(12\log k+35+8\log p)=(36+\eta(k))\log k
\le(36+\eta(k))\log\nu_k,
\]
and (d) gives the claim.
\end{proof}

\section{Scalar solutions in maximum degree three}\label{sec:scalar}

A vector code with at most $n$ transmissions per edge is spread out in space: every edge becomes $n$
parallel paths of length two, every session becomes $k$ sessions with private leaves, and each
transmission receives a path of its own (\cref{prop:split-code}). The reduction of \cref{sec:degree}
turns the resulting edge schedule into a scalar linear solution in maximum degree three. Contracting the paths
maps codes and flows of the new network back to the old one, with the factors $k$ and $n$
(\cref{prop:split-upper}), and this carries the upper bounds over.

\subsection{The split network}\label{sec:scalar-split}

\begin{definition}[The split network]\label{def:split}
Let $N$ be a network and $k,n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item The network $\Sp knN$ has the vertex set
$V\sqcup(E\times\nset n)\sqcup(S\times\nset k\times\{\tru,\fls\})$, whose elements are the \emph{old
vertices} $v$, the \emph{middle vertices} $m_{e,j}$ and the \emph{session leaves} $s_{i,a}=(i,a,\tru)$ and
$t_{i,a}=(i,a,\fls)$, and the edge set
$(E\times\nset n\times\{\tru,\fls\})\sqcup(S\times\nset k\times\{\tru,\fls\})$, whose elements are the
\emph{halves} $[e,j,b]$ and the \emph{session edges} $[i,a,b]$. The ends are
\begin{align*}
\Ends[e,j,\tru]&=(\tail e,m_{e,j}),&\Ends[e,j,\fls]&=(m_{e,j},\head e),\\
\Ends[i,a,\tru]&=(s_{i,a},\src(i)),&\Ends[i,a,\fls]&=(\snk(i),t_{i,a}),
\end{align*}
every capacity is $1$, the session set is $S\times\nset k$, and $\src(i,a)=s_{i,a}$, $\snk(i,a)=t_{i,a}$.
\item The \emph{contraction maps} are $\psi\colon V(\Sp knN)\to V$ with $\psi(v)=v$,
$\psi(m_{e,j})=\tail e$, $\psi(s_{i,a})=\src(i)$ and $\psi(t_{i,a})=\snk(i)$, and
$\phi\colon E(\Sp knN)\to E\sqcup\{\bot\}$ with $\phi[e,j,\fls]=e$ and $\phi(x)=\bot$ for every other
edge $x$.
\item Let $C=\langle t_0,\dots,t_{L-1}\rangle$ be a list of transmissions of $N$ with coding vectors in
$K^{S\times\nset k}$, $K$ a field. For $e\in E$ and $j\in\N$, the \emph{position} $\cn{pos}_C(e,j)$ is
the $\ell\in\nset L$ with $\edge t_\ell=e$ and $\cn{occ}_C(\ell)=j$ (\cref{def:occurrence}), which is
unique by \cref{lem:lists}(e), and $\cn{pos}_C(e,j)=\bot$ if there is none.
\end{enumerate}
\end{definition}

So every edge $e$ becomes $n$ parallel paths from $\tail e$ over $m_{e,j}$ to $\head e$, and every session
$i$ becomes $k$ sessions with pendant leaves at $\src(i)$ and $\snk(i)$. Under $\phi$ the second half of
each path stands for $e$, and all other edges are contracted.

\begin{proposition}[Structure of the split network]\label{prop:split-structure}
Let $N$ be a network, $k,n\in\N$ and $X_0=\Sp knN$.
\begin{enumerate}[label=(\alph*)]
\item If $\tail e\ne\head e$ for every $e\in E$, then $X_0$ is simple.
\item $X_0$ has leaf terminals.
\item $\card{V(X_0)}=\card V+n\card E+2k\card S$, $\card{S(X_0)}=k\card S$ and $\card V\le\card{V(X_0)}$.
\item If $n>0$ and every vertex of $N$ is an end of some edge, then every vertex of $X_0$ is an end of
some edge.
\item If $n>0$ and $\ug N$ is connected, then $\ug{X_0}$ is connected.
\end{enumerate}
\end{proposition}

\begin{proof}
Every edge of $X_0$ has exactly one end that is a middle vertex or a session leaf, and this end
determines the edge up to the flag of a half; the two halves of one path are not parallel because
$\tail e\ne\head e$. This gives (a), and (b) follows as $s_{i,a}$ and $t_{i,a}$ lie only on $[i,a,\tru]$
and $[i,a,\fls]$. Parts (c) and (d) are read off from the definition, with $j=0$ in (d). For (e), a walk
in $\ug N$ lifts to $\ug{X_0}$ along the paths with $j=0$, and every middle vertex and every session leaf
is adjacent to an old vertex.
\end{proof}

\begin{proposition}[Codes with at most $n$ uses per edge]\label{prop:split-code}
Let $N$ be a network, $k,n\in\N$, $X_0=\Sp knN$, $K$ a field, and let $C=\langle t_0,\dots,t_{L-1}\rangle$
be a list of transmissions of $N$ with coding vectors in $K^{S\times\nset k}$. For
$x\in K^{S\times\nset k}$ let $x^*\in K^{(S\times\nset k)\times\nset1}$ be given by $x^*((i,a),0)=x(i,a)$.
Define an edge schedule $(\cn{dir},w,\cn{st})$ of $X_0$ over $K$ with one message per session
(\cref{lem:edge-schedule}) by
\begin{center}
\begin{tabular}{llll}
edge & $\cn{dir}$ & $w$ & $\cn{st}$\\
half $[e,j,b]$, $\cn{pos}_C(e,j)=\ell$ & $\fwd t_\ell$ & $(\vect t_\ell)^*$ & $2\ell+1$ if $b=\fwd t_\ell$, else $2\ell+2$\\
half $[e,j,b]$, $\cn{pos}_C(e,j)=\bot$ & $\tru$ & $0$ & $0$\\
session edge $[i,a,\tru]$ & $\tru$ & $\unit{((i,a),0)}$ & $0$\\
session edge $[i,a,\fls]$ & $\tru$ & $\unit{((i,a),0)}$ & $2L+1$
\end{tabular}
\end{center}
and let $K_v(\mu)$ be the spaces of \cref{lem:edge-schedule} for it.
\begin{enumerate}[label=(\alph*)]
\item If $\load_C(e)\le n$ for every $e\in E$, then $x^*\in K_v(2\ell+1)$ for all $\ell\in\N$, $v\in V$ and
$x\in\Kn{}{\take_\ell C}v$, where the knowledge is that of $N$ for the owner map $(i,a)\mapsto i$.
\item The edge schedule is decoding, and it is causal if $C$ is a linear code and $\load_C(e)\le n$ for
every $e\in E$.
\item If $C$ is a linear code and $\load_C(e)\le n$ for every $e\in E$, then $X_0$ and $\Dr{X_0}$ achieve the
rate $(1,1)$ over $K$.
\end{enumerate}
\end{proposition}

Thus $t_\ell$ runs along the path of its edge with the number $\cn{occ}_C(\ell)$, over the half at its
sender at stage $2\ell+1$ and over the half at its receiver at stage $2\ell+2$; the message $((i,a),0)$
enters from $s_{i,a}$ at stage $0$ and leaves to $t_{i,a}$ at stage $2L+1$.

\begin{proof}
\emph{Senders and receivers.} Suppose that $\load_C(e)\le n$ for every $e$, and let $\ell\in\nset L$. By
\cref{lem:lists}(d), $\cn{occ}_C(\ell)<\load_C(\edge t_\ell)\le n$, so $t_\ell$ has the two halves
$[\edge t_\ell,\cn{occ}_C(\ell),b]$ and the middle vertex $m_\ell=m_{\edge t_\ell,\cn{occ}_C(\ell)}$, and by
\cref{def:split}(c) the position of these halves is $\ell$. By the ends in \cref{def:split}(a), the
half with $b=\fwd t_\ell$ is sent from the old vertex $\snd t_\ell$ to $m_\ell$, and the half with
$b\ne\fwd t_\ell$ from $m_\ell$ to the old vertex $\rcv t_\ell$.

(a) The map $x\mapsto x^*$ is linear with $\unit{(i,a)}^*=\unit{((i,a),0)}$, so by
\cref{lem:validity}(d) it suffices to consider the generators of $\Kn{}{\take_\ell C}v$. If $\src(i)=v$,
then $\unit{(i,a)}^*$ is the vector of $[i,a,\tru]$, which is received at $v$ at stage $0<2\ell+1$. An entry
of $\take_\ell C$ received at $v$ is $t_{\ell'}$ with $\ell'<\ell$ (\cref{lem:lists}(f)), and
$(\vect t_{\ell'})^*$ is the vector of its second half, which is received at $v$ at stage
$2\ell'+2<2\ell+1$.

(b) The edge $[i,a,\fls]$ has the receiver $t_{i,a}=\snk(i,a)$ and the vector $\unit{((i,a),0)}$, so the
edge schedule is decoding. Let $C$ be a linear code with loads at most $n$. An unused half has the vector
$0$. The first half of $t_\ell$ has the sender $\snd t_\ell$ and the stage $2\ell+1$; causality of $C$
gives $\vect t_\ell\in\Kn{}{\take_\ell C}{\snd t_\ell}$, and (a) gives the claim. The second half has the
sender $m_\ell$ and the stage $2\ell+2$, and its vector is that of the first half, received at $m_\ell$ at
stage $2\ell+1$. The edge $[i,a,\fls]$ has the sender $\snk(i)$ and the stage $2L+1$; decoding of $C$ gives
$\unit{(i,a)}\in\Kn{}{C}{\snk(i)}$, and (a) with $\ell=L$ gives the claim. The edge $[i,a,\tru]$ has the
sender $s_{i,a}=\src(i,a)$, and \cref{lem:edge-schedule}(c) applies.

(c) By (b) and \cref{lem:edge-schedule}(d),(e), the list of the edge schedule is a linear code of $X_0$
with load $1$ on every edge, and by (b), \cref{prop:dr-code} applies to $X_0$ with $m=1$.
\end{proof}

\subsection{Upper bounds}\label{sec:scalar-bounds}

The contraction $\phi$ has $n$ preimages for every edge, so \cref{prop:contraction}(c),(d), in which
every edge has one preimage, are extended first.

\begin{lemma}[Contraction with several preimages per edge]\label{lem:split-fibres}
\begin{enumerate}[label=(\alph*)]
\item Let $M$, $M'$ be networks, $\phi'\colon E(M)\to E(M')\sqcup\{\bot\}$ a map, $C$ a list of
transmissions of $M$, and $C^{\phi'}$ as in \cref{prop:contraction}. Then
$\load_{C^{\phi'}}(e')=\sum_{x\in E(M),\,\phi'(x)=e'}\load_C(x)$ for every $e'\in E(M')$.
\item Let $N$ be a network, $k,n\in\N$, $X_0=\Sp knN$ and $x\in E(X_0)$. If $\phi(x)=e\in E$, then
$\Ends_N(e)=(\psi(\tail x),\psi(\head x))$; if $\phi(x)=\bot$, then $\psi(\tail x)=\psi(\head x)$. If
$n>0$, then for every $e\in E$ at most $n$ edges $x$ of $X_0$ have $\phi(x)=e$.
\item In the setting of (b), let $h\colon E(X_0)\times\{\tru,\fls\}\to\R$ and
$\bar h(e,b)=\sum_{j\in\nset n}h([e,j,\fls],b)$ for $e\in E$ and $b\in\{\tru,\fls\}$. Then for every
$v\in V$
\[
\sum_{w\in V(X_0),\,\psi(w)=v}\netout_{X_0}(h,w)=\netout_N(\bar h,v).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Load is additive under concatenation, and for a single transmission $t$ both sides are
$\ind{\phi'(\edge t)=e'}$. (b) This is read off from \cref{def:split}; the edges $x$ with $\phi(x)=e$ are
the halves $[e,j,\fls]$, $j\in\nset n$. (c) Exchanging the sums over $w$ and over the edges as in the
proof of \cref{prop:contraction}(d), the left side is
\[
\sum_{x\in E(X_0)}\bigl(h(x,\tru)-h(x,\fls)\bigr)\bigl(\ind{\psi(\tail x)=v}-\ind{\psi(\head x)=v}\bigr).
\]
By (b), the terms with $\phi(x)=\bot$ vanish, and in the term of $[e,j,\fls]$ the last factor is
$\ind{\tail e=v}-\ind{\head e=v}$; the sum over $j$ gives the right side.
\end{proof}

\begin{proposition}[Codes and flows of the split network contract]\label{prop:split-upper}
Let $N$ be a network with $\cp(e)=1$ for every edge $e$, let $k,n\in\N$ with $n>0$, and $X_0=\Sp knN$.
\begin{enumerate}[label=(\alph*)]
\item If $K$ is a field, $m,m'\in\N$ and $X_0$ achieves the rate $(m,m')$ over $K$, then $N$ achieves the
rate $(km,nm')$ over $K$.
\item $k\,\lcc K{X_0}\le n\,\lcc KN$ in $\Ri$ for every field $K$.
\item If $r\in\R$ and $(f_{(i,a)})$ is a multicommodity flow of rate $r$ in $X_0$, then the maps
\[
g_i(e,b)=\frac1n\sum_{a\in\nset k}\sum_{j\in\nset n}f_{(i,a)}([e,j,\fls],b),\qquad i\in S,
\]
form a multicommodity flow of rate $kr/n$ in $N$.
\item $k\flow(X_0)\le n\flow(N)$ in $\Ri$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $C$ be a linear code of $X_0$ for the owner map $((i,a),c)\mapsto(i,a)$ on
$(S\times\nset k)\times\nset m$ with $\load_C(x)\le m'$ for every edge $x$. Apply
\cref{prop:contraction}(b) to $C$ with $\phi$, $\psi$ and the owner map $((i,a),c)\mapsto i$ in $N$: (H1)
and (H2) are \cref{lem:split-fibres}(b), and (H3) and (H4) hold because $\psi(s_{i,a})=\src(i)$ and
$\psi(t_{i,a})=\snk(i)$. So $C^\phi$ is a linear code of $N$ for this owner map, and its $k$ groups of $m$
messages now belong to the one session $i$. Relabelling the messages along the bijection
$((i,a),c)\mapsto(i,\beta_{k,m}(a,c))$ gives a linear code for $S\times\nset{km}$ with the same loads
(\cref{lem:lists}(g)). By \cref{lem:split-fibres}(a),(b), its load on $e$ is a sum of at most $n$ loads of
$C$, hence at most $nm'=\cp(e)\,nm'$.

(b) If $X_0$ achieves the rate $(m,m')$ over $K$ with $m'>0$, then
$k\cdot\frac m{m'}=n\cdot\frac{km}{nm'}\le n\,\lcc KN$ by (a), as $0<n<\infty$. Take the supremum over
$(m,m')$, with which multiplication by $k$ commutes in $\Ri$.

(c) The maps $g_i$ are nonnegative. For each $j$ the capacity of $[e,j,\fls]$ bounds
$\sum_{(i,a)}\bigl(f_{(i,a)}([e,j,\fls],\tru)+f_{(i,a)}([e,j,\fls],\fls)\bigr)$ by $1$; summing over $j$ and
dividing by $n$ gives at most $1=\cp(e)$ for $(g_i)$. For the conservation equations let $v\in V$ and
$(i,a)\in S\times\nset k$. By \cref{lem:split-fibres}(c), the conservation equations of $f_{(i,a)}$ at the
vertices $w$ with $\psi(w)=v$ add up to
\[
\netout_N\bigl(\bar f_{(i,a)},v\bigr)=r\,\ind{v=\psi(s_{i,a})}-r\,\ind{v=\psi(t_{i,a})}
=r\,\ind{v=\src(i)}-r\,\ind{v=\snk(i)}.
\]
Since $g_i=\frac1n\sum_a\bar f_{(i,a)}$ and $\netout_N$ is linear, summing over the $k$ values of $a$ and
dividing by $n$ gives the conservation equations of rate $kr/n$.

(d) For $r\ge0$ and a multicommodity flow of rate $r$ in $X_0$, (c) gives
$k\cdot r=n\cdot\frac{kr}n\le n\flow(N)$; take the supremum over $r$ as in (b).
\end{proof}

\begin{proposition}[Split, then reduce the degree]\label{prop:split-reduce}
Let $N$ be a network with $\cp(e)=1$ for every edge $e$, $k,n\in\N$ and $X=\Dr{\Sp knN}$.
\begin{enumerate}[label=(\alph*)]
\item If $K$ is a field and $N$ achieves the rate $(k,n)$ over $K$, then $X$ achieves the rate $(1,1)$
over $K$.
\item If $n>0$, then $k\,\lcc KX\le n\,\lcc KN$ in $\Ri$ for every field $K$.
\item If $n>0$, then $k\flow(X)\le n\flow(N)$ in $\Ri$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) A linear code of rate $(k,n)$ has load at most $\cp(e)\,n=n$ on every edge $e$, so
\cref{prop:split-code}(c) applies. (b) and (c) The capacities of $\Sp knN$ are $1$, so
\cref{cor:degree-reduction}(a) bounds $\lcc KX$ and $\flow(X)$ by $\lcc K{\Sp knN}$ and $\flow(\Sp knN)$;
multiply by $k$ and use \cref{prop:split-upper}(b),(d).
\end{proof}

\begin{proof}[Proof of \cref{thm:scalar}]
Let $X_0=\Sp knN$ and $X=\Dr{X_0}$, a network that depends only on $N$, $k$ and $n$. As $N$ has no loops,
$X_0$ is simple, and it has leaf terminals (\cref{prop:split-structure}(a),(b)).

(1) follows from \cref{prop:dr-structure}(a),(c) for $X_0$ and the capacities in
\cref{def:degree-reduction}. (2) As $S(X)=S(X_0)$, this is \cref{prop:split-structure}(c) with
\cref{prop:dr-structure}(f) for $X_0$. (3) If every vertex of $N$ is an end of some edge, then so is every
vertex of $X_0$ (\cref{prop:split-structure}(d), as $n>0$), and
$\card V\le\card{V(X_0)}\le\card{V(X)}$ by \cref{prop:split-structure}(c) and \cref{prop:dr-structure}(g).
(4) If $\ug N$ is connected and $i\in S$, then $\ug{X_0}$ is connected (\cref{prop:split-structure}(e)) and
$X_0$ has the session $(i,0)$, as $k>0$; so $\ug X$ is connected by \cref{prop:dr-structure}(e). (5) and (6)
are \cref{prop:split-reduce}.
\end{proof}

\subsection{Separations by scalar linear solutions}\label{sec:scalar-sep}

Let $p$ be a prime, $k\in\N$, $e=\max(1,\cn{clog}_p(k^3))$ the exponent of \cref{lem:parameters} and
$\Nk k$ the network of \cref{def:network-k}, which achieves the rate $(2e,2e)$ over $\Z/p$ if $k\ge2$. We
apply \cref{prop:split-reduce} to this rate and put
\[
X_k=\Dr{\Sp{2e}{2e}{\Nk k}}.
\]

\begin{proposition}[The networks of the separation by scalar linear solutions]\label{prop:scalar-nk}
Let $p$ be a prime, $k\ge2$ and $v=\card{V(\Nk k)}$.
\begin{enumerate}[label=(\alph*)]
\item $X_k$ is simple, $\ug{X_k}$ is connected and $X_k$ has leaf terminals.
\item $2e<v$ and $v\le\card{V(X_k)}\le2816\,v^{12}$.
\item $6\,k\log k\le\log\card{V(X_k)}\le\bigl(186+48\log p/\log2\bigr)\,k\log k$, with the natural
logarithm.
\item $X_k$ achieves the rate $(1,1)$ over $\Z/p$, and for every field $K$ of characteristic $p$, $X_k$
achieves the rate $(1,1)$ over $K$ and $\lcc K{X_k}=1$.
\item $\lcc K{X_k}\le\ofr{(3+21/k)/(k+3)}$ for every field $K$ of characteristic zero, and
$\flow(X_k)\le\ofr{(3+21/k)/(k+3)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \cref{lem:parameters}(a), $2e>0$. The network $\Nk k$ is simple, $\ug{\Nk k}$ is connected, and $\Nk k$
has leaf terminals, unit capacities and a session $d$ (\cref{lem:structure}(c),(d), \cref{def:network-k},
\cref{lem:demand-pos}). Let $X_0=\Sp{2e}{2e}{\Nk k}$.

(a) By \cref{prop:split-structure}(a),(b),(e), $X_0$ is simple, has leaf terminals and $\ug{X_0}$ is
connected, and $(d,0)$ is a session of $X_0$; apply \cref{prop:dr-structure}(a),(c),(e).

(b) By \cref{prop:size}(c), $2e<2^{2e}\le p^{2e}=q\le q^k\le v$. Since
$\card{E(\Nk k)}\le v^2$ (\cref{prop:dr-structure}(f)) and $\card{S(\Nk k)}\le v$, as $\src$ is injective,
\cref{prop:split-structure}(c) gives $\card{V(X_0)}\le v+v\cdot v^2+2v\cdot v\le4v^3$, and
\cref{prop:dr-structure}(f) gives $\card{V(X_k)}\le11(4v^3)^4=2816\,v^{12}$. As $\src(d)\ne\snk(d)$, every
vertex of $\Nk k$ is an end of some edge (\cref{prop:dr-structure}(d)), so
$v\le\card{V(X_0)}\le\card{V(X_k)}$ by \cref{prop:split-structure}(c),(d) and \cref{prop:dr-structure}(g).

(c) Insert \cref{prop:size}(f) into (b) and use $\log2816\le12\log2\le6\,k\log k$; the constants are
$6+12\cdot15=186$ and $12\cdot4=48$.

(d) By part (3) of the proof of \cref{thm:sep}, $\Nk k$ achieves the rate $(2e,2e)$ over $\Z/p$, so
$X_k$ achieves the rate $(1,1)$ over $\Z/p$ by \cref{prop:split-reduce}(a), and over $K$ by
\cref{prop:change-field}(a) along $\Z/p\to K$. By (a), the unit capacities of $X_k$ and the session
$(d,0)$, \cref{prop:leaf-cut}(c) gives $\lcc K{X_k}=1$.

(e) By \cref{prop:split-reduce}(b), $2e\,\lcc K{X_k}\le2e\,\lcc K{\Nk k}$, and the factor $2e$ cancels,
since $mx\le my$ implies $x\le y$ for $m\in\N$ with $m>0$ and $x,y\in\Ri$. By
\cref{cor:sep-vertices}(a), $\lcc K{\Nk k}\le\ofr{(3+21/k)/(k+3)}$. By
\cref{prop:flow-capacity}, $\flow(X_k)\le\lcc\Q{X_k}$, which gives the bound on the flow rate.
\end{proof}

\begin{proof}[Proof of \cref{thm:sep-scalar}]
Take the networks $X_k$ above, and let $k\ge2$. (1) is \cref{prop:scalar-nk}(a) and the capacities in
\cref{def:degree-reduction}. (2) is \cref{prop:dr-structure}(c) for $\Sp{2e}{2e}{\Nk k}$, which has leaf
terminals. (3) is \cref{prop:scalar-nk}(c), (4) and (5) are \cref{prop:scalar-nk}(d), and (6) and (7) follow
from \cref{prop:scalar-nk}(e), as $21/k\le1152/k$.
\end{proof}

\begin{proof}[Proof of \cref{thm:first-primes-scalar}]
Let $n\ge1$, and let $N$ be the network for the first $n$ primes stated after \cref{thm:finite-primes}: it
is simple, has unit capacities and leaf terminals, for every field $K$ of characteristic $\pr i$ with
$i<n$ it has $\lcc KN=1$ and achieves a rate $(m,m)$ with $m>0$ over $K$, and $\lcc KN\le(2^n)^{-1}$ for
every field $K$ of characteristic zero. As $\lcc KN=1$ for a field $K$ of characteristic $\pr0$, $N$ has a
session $s$ (the statement after \cref{thm:finite-primes}).

\emph{A common rate.} For $i<n$ there is $m_i>0$ such that $N$ achieves the rate $(m_i,m_i)$ over
$\Z/\pr i$: the property holds for a copy of this field in the fixed universe of fields, and
\cref{prop:change-field}(a) along the isomorphism moves the code to $\Z/\pr i$. Let
$M=\prod_{i<n}m_i>0$. Repeating the code in $M/m_i$ blocks (\cref{lem:lists}(h)), $N$ achieves the rate
$(M,M)$ over $\Z/\pr i$ for every $i<n$. So one split network serves all $n$ primes; let $X=\Dr{\Sp MMN}$.

\emph{Structure and flow.} As in the proof of \cref{thm:scalar}, $X$ is simple, has unit capacities and leaf
terminals, and every vertex is an end of at most three edges. By \cref{prop:split-reduce}(c),
$M\flow(X)\le M\flow(N)$, so $\flow(X)\le\flow(N)$ after cancelling $M$. By \cref{prop:flow-capacity} for
a field $K_0$ of characteristic zero in the fixed universe, $\flow(N)\le\lcc{K_0}N\le(2^n)^{-1}$.

(a) Let $K$ have characteristic $\pr i$ with $i<n$. By \cref{prop:split-reduce}(a), $X$ achieves the rate
$(1,1)$ over $\Z/\pr i$, hence over $K$ (\cref{prop:change-field}(a)), and $\lcc KX=1$ by
\cref{prop:leaf-cut}(c) with the session $(s,0)$ of $X$.

(b) Let $K$ have characteristic zero. By \cref{prop:split-reduce}(b), $M\,\lcc KX\le M\,\lcc KN$, so
$\lcc KX\le\lcc KN\le(2^n)^{-1}$.
\end{proof}

\section{The grouped rank inequality and the flow bound}\label{sec:grouped}

The grouped rank inequality (\cref{thm:grouped}), on which the flow bounds of
\cref{sec:amplification} rest, runs the determinant contraction of the proof of
\cref{thm:rank-inequality} with the rank of the session matrices replaced by the non-commutative rank
of an arbitrary family and with the arcs of several copies of one multigraph collected into groups.
The determinant lower bound and the range projections of that proof are replaced by a lower bound
obtained by compactness (\cref{prop:positivity}) and by feasible pairs of small trace built from a
minimiser of the non-commutative rank (\cref{prop:small-trace}), and the general case is reduced to a
square family of full non-commutative rank (\cref{lem:nc-split,lem:nc-square}). The section ends with
the girth form of the inequality and the flow bound with its consequence for the capacity
(\cref{cor:girth-rank,prop:flowbound-capacity,cor:girth-flowbound}).

\subsection{Non-commutative rank and the flow bound}

\begin{definition}[Image sum, non-commutative rank]\label{def:ncrank}
Let $K$ be a field, $X$ and $Y$ vector spaces over $K$, $I$ a set and $M=(M_a)_{a\in I}$ a family of
$K$-linear maps $X\to Y$. For a subspace $U\subseteq X$ let $\imsum MU=\sum_{a\in I}M_a(U)$, the
smallest subspace of $Y$ containing $M_a(U)$ for every $a$. Write $\dim$ for the dimension of a
finite-dimensional space and set $\dim Z=0$ for an infinite-dimensional space $Z$. The
\emph{non-commutative rank} of $M$ is the least value of
\[
(\dim X\tm\dim U)+\dim\imsum MU
\]
over all subspaces $U\subseteq X$; we denote it by $\nu(M)$.
\end{definition}

\begin{definition}[Flow bound]\label{def:flowbound}
Let $N$ be a network and $\rho\in\R$. The network $N$ satisfies the \emph{flow bound} $\FB N\rho$ if
for all finite-dimensional complex vector spaces $X$ and $Y$, every $b\in\N$ and every family
$M=(M_a)_{a\in E\sqcup S}$ of $\C$-linear maps $X\to Y$ that is a circulation on $\aug N$ (with
values in the abelian group $\Hom_\C(X,Y)$) and satisfies $\dim\range M_a\le b$ for every $a$,
\[
\nu\bigl((M_i)_{i\in S}\bigr)\le\rho\,b\,\card S.
\]
\end{definition}

For a family $M=(M_a)_{a\in I}$ of $K$-linear maps $X\to Y$, a map $f\colon I'\to I$ and linear maps
$\alpha\colon Z\to X$ and $\beta\colon Y\to Y'$ we write $M\circ f=(M_{f(b)})_{b\in I'}$ and
$\beta M\alpha=(\beta\circ M_a\circ\alpha)_{a\in I}$, and $M\alpha$, $\beta M$ when one of the two maps
is the identity. For a subspace $W$ of $Y$, $\pi_W\colon Y\to Y/W$ is the quotient map. The elementary
properties of $\nu$ used below are collected in \cref{sec:ncrank}.

\begin{definition}[Restricted and quotient families]\label{def:nc-split}
Let $M=(M_a)_{a\in I}$ be a family of linear maps $X\to Y$ and let $U\subseteq X$ and $V\subseteq Y$
be subspaces with $M_a(x)\in V$ for all $a\in I$ and $x\in U$. The \emph{restricted family}
$M|_U^V=(M_a|_U^V)_{a\in I}$ consists of the maps $U\to V$, $x\mapsto M_a(x)$, and the
\emph{quotient family} $M_{X/U}^{Y/V}=(\bar M_a)_{a\in I}$ consists of the induced maps
$\bar M_a\colon X/U\to Y/V$, $x+U\mapsto M_a(x)+V$.
\end{definition}

\begin{lemma}[Splitting at a minimiser]\label{lem:nc-split}
Let $X$ and $Y$ be finite-dimensional and $M=(M_a)_{a\in I}$ a family of linear maps $X\to Y$.
\begin{enumerate}[label=(\alph*)]
\item Let $U\subseteq X$ attain $\nu(M)$, that is, $(\dim X-\dim U)+\dim\imsum MU=\nu(M)$, and
$V=\imsum MU$. Then $\nu(M|_U^V)=\dim V$ and $\nu(M_{X/U}^{Y/V})=\dim(X/U)$.
\item Let $U\subseteq X$, $V\subseteq Y$ be subspaces with $M_a(x)\in V$ for all $a\in I$ and
$x\in U$, and let $f\colon I'\to I$. Then
\[
\nu(M|_U^V\circ f)+\nu(M_{X/U}^{Y/V}\circ f)\le\nu(M\circ f).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Three facts are used. For a linear map $\alpha\colon Z\to X$ and a subspace $U\subseteq Z$,
$(M\alpha)(U)=\imsum M{\alpha(U)}$, by definition. In the situation of \cref{def:nc-split},
$\iota_V\circ M_a|_U^V=M_a\circ\iota_U$ and $\bar M_a\circ\pi_U=\pi_V\circ M_a$ for every $a$, where
$\iota_U$, $\iota_V$ are the inclusions. For subspaces $S$ and $W$ of a finite-dimensional space,
$\dim\pi_W(S)+\dim W=\dim(S+W)$, by rank and nullity for $\pi_W$ on $S+W$
(\cref{lem:nc-composition}\,(a)).

(a) Write $r=M|_U^V$ and $q=M_{X/U}^{Y/V}$; \cref{lem:nc-basic}\,(c) gives $\nu(r)\le\dim V$ and
$\nu(q)\le\dim(X/U)$. For $U'\subseteq U$ the image sum of $r$ at $U'$ is that of $M$ at $U'$,
regarded in $V$ (by the first two facts and \cref{lem:nc-basic}\,(a)), so the minimality of $U$ for
$M$ gives $\dim V\le(\dim U-\dim U')+\dim\imsum r{U'}$, hence $\nu(r)\ge\dim V$ by
\cref{lem:nc-basic}\,(b). For $U'\subseteq X/U$ let $U''=\pi_U^{-1}(U')\supseteq U$; then
$\imsum q{U'}=\pi_V(\imsum M{U''})$ with $V\subseteq\imsum M{U''}$, so by the third fact
$\dim\imsum q{U'}=\dim\imsum M{U''}-\dim V$ and $\dim U'=\dim U''-\dim U$, and the minimality of $U$
compared with $U''$ gives $\dim(X/U)\le(\dim(X/U)-\dim U')+\dim\imsum q{U'}$, hence
$\nu(q)\ge\dim(X/U)$.

(b) Let $U_G$ attain $\nu(M\circ f)$ and $V_G=(M\circ f)(U_G)$. The restricted family composed with
$f$ maps $U\cap U_G$ into $V\cap V_G$, and the quotient family composed with $f$ maps $\pi_U(U_G)$
into $\pi_V(V_G)$. By \cref{lem:nc-basic}\,(c) the left-hand side is at most
$(\dim U-\dim(U\cap U_G)+\dim(V\cap V_G))+(\dim(X/U)-\dim\pi_U(U_G)+\dim\pi_V(V_G))$, and rank and
nullity of $\pi_U$ on $U_G$ and of $\pi_V$ on $V_G$ show that this equals
$(\dim X-\dim U_G)+\dim V_G=\nu(M\circ f)$.
\end{proof}

\begin{lemma}[Square quotient]\label{lem:nc-square}
Let $X$ and $Y$ be finite-dimensional and $M=(M_a)_{a\in I}$ a family of linear maps $X\to Y$ with
$\nu(M)=\dim X$. Then there is a subspace $W\subseteq Y$ with $\dim(Y/W)=\dim X$ and
$\nu(\pi_WM)=\dim X$.
\end{lemma}

\begin{proof}
For a subspace $W\subseteq Y$ say that $M$ satisfies \emph{Hall's condition modulo $W$} if
$\dim U+\dim W\le\dim(\imsum MU+W)$ for every subspace $U\subseteq X$, and that $U$ is \emph{tight}
if equality holds at $U$. Note $\imsum M0+W=W$ and $\imsum M{U+U'}=\imsum MU+\imsum M{U'}$.

Step 1: $\nu(\pi_WM)=\dim X$ if and only if Hall's condition modulo $W$ holds. Indeed
$(\pi_WM)(U)=\pi_W(\imsum MU)$ has dimension $\dim(\imsum MU+W)-\dim W$ by rank and nullity for
$\pi_W$ on $\imsum MU+W$ (\cref{lem:nc-composition}\,(a)), so Hall's condition modulo $W$ at $U$
reads $\dim U\le\dim(\pi_WM)(U)$, and \cref{lem:nc-basic}\,(g) applies.

Step 2: under Hall's condition modulo $W$, the sum of two tight subspaces is tight. This is
submodularity: with $P=\imsum MU+W$ and $P'=\imsum M{U'}+W$, $\imsum M{U+U'}+W=P+P'$ and
$\imsum M{U\cap U'}+W\subseteq P\cap P'$. Grassmann's formula for $P,P'$ and for $U,U'$, tightness of
$U$ and $U'$ and Hall's condition at $U\cap U'$ give $\dim(P+P')\le\dim(U+U')+\dim W$, and Hall's
condition at $U+U'$ gives the reverse inequality.

Step 3: let Hall's condition modulo $W$ hold and $\dim U+\dim W<\dim Y$ for every $U\subseteq X$.
Then Hall's condition holds modulo $W+Ky$ for some $y\in Y\setminus W$; note
$\dim(W+Ky)=\dim W+1$ for $y\notin W$, by Grassmann's formula. Suppose not, and let
$b_1,\dots,b_m$ be a basis of $Y$. For each $k$ there is a tight $U_k$ with
$b_k\in\imsum M{U_k}+W$: take $U_k=0$ if $b_k\in W$; otherwise Hall's condition modulo $W+Kb_k$ fails
at some $U$, and since $\dim(W+Kb_k)=\dim W+1$, Hall's condition modulo $W$ at $U$ forces
$b_k\in\imsum MU+W$ and $U$ tight. By Step 2, $U_0=\sum_kU_k$ is tight, and $\imsum M{U_0}+W=Y$, so
$\dim U_0+\dim W=\dim Y$, against the hypothesis.

Step 4: by strong induction on $\dim Y-\dim W$, every $W$ modulo which Hall's condition holds yields a
subspace with the two properties; apply this to $W=0$, modulo which Hall's condition holds by
\cref{lem:nc-basic}\,(g). If $\dim X+\dim W<\dim Y$, Step 3 gives a larger $W+Ky$ with Hall's
condition. Otherwise Hall's condition at $U=X$ gives $\dim X+\dim W=\dim Y$, that is,
$\dim(Y/W)=\dim X$, and Step 1 gives $\nu(\pi_WM)=\dim X$.
\end{proof}

\subsection{Two matrix estimates}

In this subsection and in the proof of \cref{thm:grouped}, $n$ is a finite set with decidable
equality and matrices are indexed by $n$. For $x\in\C^n$, $\nrm x^2=\ct xx=\hf1x$. For a family
$A=(A_a)_{a\in I}$ of matrices in $\C^{n\times n}$, $\nu(A)$ is the non-commutative rank of the family
of linear maps $\C^n\to\C^n$, $x\mapsto A_ax$. For a matrix $Z$, $\re\tr Z$ is the real part of its
trace.

\begin{proposition}[Positivity]\label{prop:positivity}
Let $I$ and $G$ be finite sets, $A=(A_a)_{a\in I}$ a family of matrices in $\C^{n\times n}$ with
$\nu(A)=\card n$, and $\grp\colon I\to G$. Then there is a real number $\kappa>0$ such that for all
families $(R_w)_{w\in G}$ and $(L_w)_{w\in G}$ of matrices in $\C^{n\times n}$ with $R_w\psd0$ and
$L_w\psd0$ for every $w$ and with $(A_a,R_{\grp(a)},L_{\grp(a)})$ feasible for every $a\in I$,
\[
\kappa\le\re\det\Bigl(\sum_{w\in G}R_w\Bigr)\cdot\re\det\Bigl(\sum_{w\in G}L_w\Bigr).
\]
\end{proposition}

\begin{proof}
Step 1: a permutation in the support. Let $B=(B_a)_{a\in I}$ be a family with
$\nu(B)=\card n$. We show that there is a permutation $\sigma$ of $n$ such that for every $i\in n$
there is $a$ with $B_a(i,\sigma(i))\ne0$. For $s\subseteq n$ let
$N(s)=\{j\in n : B_a(i,j)\ne0\text{ for some }i\in s,\ a\in I\}$, and for $t\subseteq n$ let
$Z_t=\{x\in\C^n : x_j=0\text{ for }j\in t\}$, of dimension $\card n-\card t$. Every $B_a$ maps
$Z_{N(s)}$ into $Z_s$, since $(B_ax)_i=\sum_jB_a(i,j)x_j$ and $B_a(i,j)\ne0$ with $i\in s$ forces
$j\in N(s)$. By \cref{lem:nc-basic}\,(c), $\card n\le\card{N(s)}+\card n-\card s$, that is,
$\card s\le\card{N(s)}$, and Hall's marriage theorem gives an injective, hence bijective,
$\sigma\colon n\to n$ with $\sigma(i)\in N(\{i\})$ for every $i$.

Step 2: unitary rotations. If $U\ct U=1$ and $V\ct V=1$, then $\nu\bigl((\ct UA_aV)_a\bigr)=\card n$
by \cref{lem:nc-basic}\,(c) and \cref{lem:nc-composition}\,(b), since $A_a=U(\ct UA_aV)\ct V$.

Step 3: a minimum by compactness. The set $\mathcal U=\{U\in\C^{n\times n} : \ct UU=1\}$ is closed and
its entries have modulus at most $1$, so it is compact. Let
\[
f(U,V)=\sum_{\sigma\in\Perm(n)}\prod_{i\in n}\sum_{a\in I}\abs{(\ct UA_aV)_{i,\sigma(i)}}^2,
\]
a continuous function on $\C^{n\times n}\times\C^{n\times n}$. For $(U,V)\in\mathcal U^2$ also
$U\ct U=1$ and $V\ct V=1$, so by Steps 2 and 1 there is $\sigma$ with
$(\ct UA_aV)_{i,\sigma(i)}\ne0$ for some $a$, for every $i$; the term of $\sigma$ is then positive and
all terms are nonnegative, so $f(U,V)>0$. The set $\mathcal U^2$ is nonempty and compact, so $f$
attains a minimum $\delta=f(U_0,V_0)>0$ on it. Put
$\kappa=\delta/\bigl(\card{\Perm(n)}\,(\card I+1)^{\card n}\bigr)>0$.

Step 4: the bound. Let $(R_w)$, $(L_w)$ be as in the statement, $R=\sum_wR_w$ and
$L=\sum_wL_w$; then $\hf{R_w}x\le\hf Rx$ and $\hf{L_w}x\le\hf Lx$ for all $w$ and $x$, since every
term is nonnegative. Let $U$ and $V$ be unitary matrices whose columns $u_i$ and $v_j$ are orthonormal eigenvectors of
$R$ and $L$, with eigenvalues $\rho_i=\hf R{u_i}$ and $\mu_j=\hf L{v_j}$, so that
$\re\det R=\prod_i\rho_i$ and $\re\det L=\prod_j\mu_j$, and $\ct UU=\ct VV=1$. Since
$(\ct UA_aV)_{ij}=\ct{u_i}A_av_j$, feasibility of $(A_a,R_{\grp(a)},L_{\grp(a)})$ gives
\[
\abs{(\ct UA_aV)_{ij}}^2\le\hf{R_{\grp(a)}}{u_i}\,\hf{L_{\grp(a)}}{v_j}\le\rho_i\mu_j,
\]
hence $\sum_a\abs{(\ct UA_aV)_{ij}}^2\le(\card I+1)\rho_i\mu_j$. Taking the product over $i$ with
$j=\sigma(i)$,
\[
\prod_i\sum_a\abs{(\ct UA_aV)_{i,\sigma(i)}}^2\le(\card I+1)^{\card n}\,\re\det R\,\re\det L
\]
for every permutation $\sigma$. Summing over $\sigma$ and using minimality of $\delta$,
$\delta\le f(U,V)\le\card{\Perm(n)}\,(\card I+1)^{\card n}\,\re\det R\,\re\det L$, which is the claim.
\end{proof}

For a matrix $Z\in\C^{n\times n}$ let $\cn{frobenius}(Z)=\sum_{i\in n}\hf1{Z\unit i}$, the sum of the squared
norms of the columns of $Z$.

\begin{proposition}[Feasible pairs of small trace]\label{prop:small-trace}
Let $\iota$ be a finite set, $G=(G_b)_{b\in\iota}$ a family of matrices in $\C^{n\times n}$ and $t>0$
a real number such that
\[
\sum_{b\in\iota}\nrm{\ct{G_b}x}^2\le t^2\nrm x^2\quad\text{and}\quad
\sum_{b\in\iota}\nrm{G_by}^2\le t^2\nrm y^2\qquad\text{for all }x,y\in\C^n.
\]
Then there are $R,L\in\C^{n\times n}$ with $R\psd0$, $L\psd0$, $(G_a,R,L)$ feasible for every
$a\in\iota$, $\re\tr R\le t\,\nu(G)$ and $\re\tr L\le t\,\nu(G)$.
\end{proposition}

\begin{proof}
A \emph{projection} below is a matrix $P$ with $P\psd0$ and $P^2=P$.

Steps 1 to 3: elementary facts. $\cn{frobenius}(Z)=\sum_{i,j}\abs{Z_{ji}}^2=\cn{frobenius}(\ct Z)=\re\tr(\ct ZZ)$.
For a projection $P$, $1-P$ is a projection and $\nrm{Px}^2=\hf Px\le\nrm x^2$
(\cref{lem:feasible-pairs}), so $\cn{frobenius}(PZ)\le\cn{frobenius}(Z)$ and $\cn{frobenius}(P)=\re\tr P$. If $(X,R,L)$
is feasible, so is $(\ct X,L,R)$, and feasible triples may be added componentwise, by the triangle
inequality and the Cauchy--Schwarz inequality in $\R^2$.

Step 4: a feasible triple from a projection. Let $P$ be a projection, $Q\in\C^{n\times n}$
arbitrary and $a\in\iota$. Then
\[
\Bigl(PG_aQ,\ tP,\ t^{-1}\sum_{b\in\iota}\ct{(PG_bQ)}(PG_bQ)\Bigr)\text{ is feasible.}
\]
Both matrices are positive semidefinite, and $\hf{\ct ZZ}y=\nrm{Zy}^2$. Since
$\ct x(PG_aQy)=\ct{(Px)}(PG_aQy)$, the Cauchy--Schwarz inequality gives
\[
\abs{\ct x(PG_aQ)y}^2\le\hf Px\,\nrm{PG_aQy}^2\le\hf Px\sum_b\nrm{PG_bQy}^2
=\bigl(t\,\hf Px\bigr)\Bigl(t^{-1}\sum_b\nrm{PG_bQy}^2\Bigr).
\]

Step 5: the trace of that triple. Let $P$ and $Q$ be projections and assume only the first
inequality of the statement. Then
$\re\tr\bigl(t^{-1}\sum_b\ct{(PG_bQ)}(PG_bQ)\bigr)\le t\re\tr P$. Indeed the left-hand side is
$t^{-1}\sum_b\cn{frobenius}(PG_bQ)$, and $\cn{frobenius}(PG_bQ)=\cn{frobenius}(Q\ct{G_b}P)\le\cn{frobenius}(\ct{G_b}P)$ by
Steps 1 to 3. The $i$-th column of $\ct{G_b}P$ is $\ct{G_b}(P\unit i)$, so the first inequality gives
$\sum_b\cn{frobenius}(\ct{G_b}P)=\sum_i\sum_b\nrm{\ct{G_b}(P\unit i)}^2\le t^2\cn{frobenius}(P)=t^2\re\tr P$.

Step 6: orthogonal projections. For every subspace $W\subseteq\C^n$ there is a projection
$P$ with $Px\in W$ for all $x$, $Px=x$ for $x\in W$ and $\re\tr P=\dim W$: the range projection of
\cref{lem:feasible-pairs} for a matrix whose columns form a basis of $W$.

Step 7: the pair. Let $U$ attain $\nu(G)$ (\cref{lem:nc-basic}\,(b)) and $V=\imsum GU$, so that
$\nu(G)=\card n-\dim U+\dim V$. Let $D$ and $E$ be the projections of Step 6 onto $V$ and $U$. For
every $y$, $G_aEy\in V$, so $DG_aEy=G_aEy$ and $(1-D)G_aE=0$; hence
\[
G_a=DG_a\cdot1+(1-D)G_a(1-E).
\]
This is why the traces are at most $t\,\nu(G)$: the first part has range in $V$ and is charged to the left form
$tD$, of trace $t\dim V$, the second vanishes on $U$ and is charged to the right form $t(1-E)$, of
trace $t(\card n-\dim U)$, and by Step 5 each complementary form costs no more than the form it is
paired with. By Step 4 with $P=D$, $Q=1$, the triple $(DG_a,tD,L_1)$ is feasible, where
$L_1=t^{-1}\sum_b\ct{(DG_b)}(DG_b)$. By Step 4 applied to the family $(\ct{G_b})_b$ with $P=1-E$ and
$Q=1-D$, and by conjugate transposition, the triple $((1-D)G_a(1-E),R_2,t(1-E))$ is feasible, where
$R_2=t^{-1}\sum_b\ct{((1-E)\ct{G_b}(1-D))}((1-E)\ct{G_b}(1-D))$; here we used
$\ct{((1-E)\ct{G_a}(1-D))}=(1-D)G_a(1-E)$. Adding, the triple $(G_a,R,L)$ with $R=tD+R_2$ and
$L=L_1+t(1-E)$ is feasible for every $a$, and $R$, $L$ are positive semidefinite. Now
$\re\tr(tD)=t\dim V$ and $\re\tr(t(1-E))=t(\card n-\dim U)$. Step 5 for the family $(\ct{G_b})_b$, whose
first inequality is the second inequality of the statement, gives
$\re\tr R_2\le t\re\tr(1-E)=t(\card n-\dim U)$, and Step 5 for $G$ with $P=D$ and $Q=1$ gives
$\re\tr L_1\le t\re\tr D=t\dim V$. Hence $\re\tr R$ and $\re\tr L$ are at most
$t(\card n-\dim U+\dim V)=t\,\nu(G)$.
\end{proof}

\subsection{The grouped inequality}

\begin{definition}[Potential property]\label{def:potential-property}
Let $V'$ and $A$ be sets, $\varepsilon\colon A\to V'\times V'$ and $d\in\R$, and write
$\varepsilon(a)=(\varepsilon(a)_1,\varepsilon(a)_2)$. The map $\varepsilon$ has the \emph{potential
property} with constant $d$ if for every $e\in A$ there is $\pi\colon V'\to\R$ with
$\pi(\varepsilon(e)_1)-\pi(\varepsilon(e)_2)=d-1$ and
$\abs{\pi(\varepsilon(a)_2)-\pi(\varepsilon(a)_1)}\le1$ for every $a\in A$ with $a\ne e$.
\end{definition}

\begin{theorem}[Grouped inequality]\label{thm:grouped}
\begin{enumerate}[label=(\alph*)]
\item Let $V'$ and $A$ be sets, $\varepsilon\colon A\to V'\times V'$ and $g\in\N$ with $g\ge2$, and
let every cycle of $\varepsilon$ have at least $g$ arcs. Then $\varepsilon$ has the potential
property with constant $g$.
\item Let $V_g$, $\Sigma$, $\Lambda$ and $\Gamma$ be finite sets with decidable equality, the vertices, the
arcs, the copies and the groups. Let $\varepsilon\colon\Sigma\to V_g\times V_g$ have the potential
property with constant $d\in\R$, $d>1$, and let $\grp\colon\Lambda\times\Sigma\to\Gamma$ satisfy
\begin{enumerate}[label=(G\arabic*)]
\item $\sigma\mapsto\grp(u,\sigma)$ is injective for every $u\in\Lambda$, and
\item for all $u\ne u'$ in $\Lambda$ and $\sigma,\sigma',\tau,\tau'\in\Sigma$ with
$\grp(u,\sigma)=\grp(u',\sigma')$ and $\grp(u,\tau)=\grp(u',\tau')$, $\grp(u,\sigma)=\grp(u,\tau)$.
\end{enumerate}
Let $X$ and $Y$ be finite-dimensional complex vector spaces and
$M=(M_{u,\sigma})_{(u,\sigma)\in\Lambda\times\Sigma}$ linear maps $X\to Y$ such that
$(M_{u,\sigma})_{\sigma\in\Sigma}$ is a circulation of $\varepsilon$, with values in $\Hom_\C(X,Y)$, for
every $u\in\Lambda$. For $w\in\Gamma$ let
$M|_w=(M_{u,\sigma})_{(u,\sigma)\in\Lambda\times\Sigma,\ \grp(u,\sigma)=w}$ be the members in the group
$w$. Then
\[
(d-1)\,\nu(M)\le\sum_{w\in\Gamma}\nu(M|_w)\qquad\text{in }\R.
\]
\end{enumerate}
\end{theorem}

By (G1), two arcs of one copy never lie in the same group; by (G2), two distinct copies have at most
one group in common.

\begin{proof}
(a) \Cref{prop:potential} with $l\equiv1$ and $\gamma\equiv g$; its cycle condition is the hypothesis
on cycles, and $l<\gamma$ since $g\ge2$.

(b) Step 1: a norm estimate for one copy. Let $(B_\sigma)_{\sigma\in\Sigma}$ be a circulation of
$\varepsilon$ with values in $\C^{n\times n}$, $h\colon\Sigma\to\Gamma$ injective, and
$(R_w)_{w\in\Gamma}$, $(L_w)_{w\in\Gamma}$ matrices with $L_w\psd0$ for every $w$, $\sum_wL_w=1$ and
$(B_\sigma,R_{h(\sigma)},L_{h(\sigma)})$ feasible for every $\sigma$. We show that for every
$\sigma\in\Sigma$ and $x\in\C^n$
\[
\nrm{\ct{B_\sigma}x}^2\le(d-1)^{-2}\sum_{\tau\in\Sigma,\ \tau\ne\sigma}\hf{R_{h(\tau)}}x.
\]
The idea is to test the circulation against the vector $y=\ct{B_\sigma}x$, which makes the scalar
on $\sigma$ equal to $\nrm y^2$, and to let the potential bound it by the other arcs. Let
$s=\nrm y^2$ and $\rho=\sum_{\tau\ne\sigma}\hf{R_{h(\tau)}}x\ge0$. Since $\varphi(Z)=\ct x(Zy)$ is
additive, $(\varphi(B_\tau))_\tau$ is a scalar circulation of $\varepsilon$, and the norm bound of
\cref{prop:potential}, with $l\equiv1$ and the potential of \cref{def:potential-property} at
$\sigma$, gives
$(d-1)\abs{\varphi(B_\sigma)}\le\sum_{\tau\ne\sigma}\abs{\varphi(B_\tau)}$. By feasibility and the
inequality $\sum_k\sqrt{\alpha_k}\sqrt{\beta_k}\le\sqrt{\sum\alpha_k}\sqrt{\sum\beta_k}$,
\[
\sum_{\tau\ne\sigma}\abs{\varphi(B_\tau)}\le\sum_{\tau\ne\sigma}\sqrt{\hf{R_{h(\tau)}}x}\sqrt{\hf{L_{h(\tau)}}y}
\le\sqrt\rho\,\sqrt{\textstyle\sum_{\tau\ne\sigma}\hf{L_{h(\tau)}}y}\le\sqrt\rho\sqrt s,
\]
where the last step uses that $h$ is injective, that every $\hf{L_w}y$ is nonnegative, and
$\sum_w\hf{L_w}y=\hf1y=s$. Since $\varphi(B_\sigma)=\ct{(\ct{B_\sigma}x)}y=s$, this gives
$(d-1)s\le\sqrt\rho\sqrt s$, hence $(d-1)^2s\le\rho$.

Step 2: the sum over a group. Let $B=(B_{u,\sigma})$ be matrices in $\C^{n\times n}$ such that
$(B_{u,\sigma})_{\sigma\in\Sigma}$ is a circulation of $\varepsilon$ for every $u\in\Lambda$, and let
$(R_w)_{w\in\Gamma}$, $(L_w)_{w\in\Gamma}$ be positive semidefinite with $\sum_wR_w=\sum_wL_w=1$ and
$(B_{u,\sigma},R_{\grp(u,\sigma)},L_{\grp(u,\sigma)})$ feasible for all $u,\sigma$. We show that for
every $w\in\Gamma$ and $x\in\C^n$
\[
\sum_{(u,\sigma)\in\Lambda\times\Sigma,\ \grp(u,\sigma)=w}\nrm{\ct{B_{u,\sigma}}x}^2\le(d-1)^{-2}\nrm x^2.
\]
Summing Step 1 over the group charges each member to the forms $R_{w'}$ of the other arcs of its
copy; the grouping conditions (G1) and (G2) ensure that no form is charged twice, so the total is at most
$\sum_{w'}\hf{R_{w'}}x=\nrm x^2$. In detail, let $S_w=\{(u,\sigma) : \grp(u,\sigma)=w\}$. Step 1 with
$h=\grp(u,\cdot)$, injective by
(G1), bounds each term by $(d-1)^{-2}\sum_{\tau\ne\sigma}\hf{R_{\grp(u,\tau)}}x$, so the left-hand side is
at most $(d-1)^{-2}$ times the sum of $\hf{R_{\grp(u,\tau)}}x$ over the triples $((u,\sigma),\tau)$ with
$(u,\sigma)\in S_w$ and $\tau\ne\sigma$. The map $((u,\sigma),\tau)\mapsto\grp(u,\tau)$ is injective on
this set: let $\grp(u,\tau)=\grp(u',\tau')$. If $u=u'$, then $\grp(u,\sigma)=w=\grp(u,\sigma')$ gives
$\sigma=\sigma'$ and $\tau=\tau'$ by (G1). If $u\ne u'$, then $\grp(u,\sigma)=\grp(u',\sigma')$ and
$\grp(u,\tau)=\grp(u',\tau')$, so (G2) gives $\grp(u,\sigma)=\grp(u,\tau)$ and (G1) gives $\sigma=\tau$,
which is excluded. As all terms are nonnegative, the double sum is at most $\nrm x^2$.

Step 3: a contraction step. Let $m=\card n>0$, let $A=(A_{u,\sigma})$ be matrices in
$\C^{n\times n}$ such that $(A_{u,\sigma})_\sigma$ is a circulation of $\varepsilon$ for every $u$, and
let $(R_w)_{w\in\Gamma}$, $(L_w)_{w\in\Gamma}$ be positive semidefinite with
$(A_{u,\sigma},R_{\grp(u,\sigma)},L_{\grp(u,\sigma)})$ feasible for all $u,\sigma$, $\det\sum_wR_w\ne0$
and $\det\sum_wL_w\ne0$. Put $t=(d-1)^{-1}>0$ and $q=\bigl(t\sum_{w\in\Gamma}\nu(A|_w)/m\bigr)^m$. We
show that there are positive semidefinite $(R'_w)_{w\in\Gamma}$, $(L'_w)_{w\in\Gamma}$ with
$(A_{u,\sigma},R'_{\grp(u,\sigma)},L'_{\grp(u,\sigma)})$ feasible for all $u,\sigma$,
\[
\re\det\sum_wR'_w\le q\,\re\det\sum_wR_w\qquad\text{and}\qquad\re\det\sum_wL'_w\le q\,\re\det\sum_wL_w.
\]
By \cref{lem:feasible-pairs} there are $G$ and $H$ with $\sum_wR_w=G\ct G$,
$\sum_wL_w=H\ct H$, $\det G\ne0$ and $\det H\ne0$. Put $B_{u,\sigma}=G^{-1}A_{u,\sigma}\ct{(H^{-1})}$,
$R^1_w=G^{-1}R_w\ct{(G^{-1})}$ and $L^1_w=H^{-1}L_w\ct{(H^{-1})}$. The matrices $R^1_w$, $L^1_w$ are
positive semidefinite, and their respective sums are the identity. The normalised matrices
$B_{u,\sigma}$, together with the corresponding $R^1_{\grp(u,\sigma)}$, $L^1_{\grp(u,\sigma)}$, form
feasible triples by \cref{lem:feasible-pairs}. Since $Z\mapsto G^{-1}Z\ct{(H^{-1})}$ and
$Z\mapsto\ct Z$ are additive, $(B_{u,\sigma})_\sigma$ and $(\ct{B_{u,\sigma}})_\sigma$ are
circulations of $\varepsilon$, and Step 2, applied to $B$ and, with the roles of $R^1$ and $L^1$
exchanged (conjugate transposition of feasible triples), to $\ct B$, gives for every $w$
$\sum_{\grp(u,\sigma)=w}\nrm{\ct{B_{u,\sigma}}x}^2\le t^2\nrm x^2$ and
$\sum_{\grp(u,\sigma)=w}\nrm{B_{u,\sigma}y}^2\le t^2\nrm y^2$. \Cref{prop:small-trace} applied to the family
$B|_w$ gives positive semidefinite $R^2_w$, $L^2_w$ with $(B_{u,\sigma},R^2_w,L^2_w)$ feasible whenever
$\grp(u,\sigma)=w$ and with $\re\tr R^2_w$, $\re\tr L^2_w$ at most $t\,\nu(B|_w)$. Since
$B_{u,\sigma}$ is $A_{u,\sigma}$ composed on both sides with fixed linear maps,
$\nu(B|_w)\le\nu(A|_w)$ by \cref{lem:nc-composition}\,(b).

Let $R'_w=GR^2_w\ct G$ and $L'_w=HL^2_w\ct H$. They are positive semidefinite, and since
$GB_{u,\sigma}\ct H=A_{u,\sigma}$, \cref{lem:feasible-pairs} gives feasibility of
$(A_{u,\sigma},R'_{\grp(u,\sigma)},L'_{\grp(u,\sigma)})$. Finally
$\det\sum_wR'_w=\det\bigl(\sum_wR^2_w\bigr)\det(G\ct G)$, a product of two nonnegative reals, and by
the inequality between determinant and trace of \cref{lem:feasible-pairs},
$\re\det\sum_wR^2_w\le\bigl(\re\tr\sum_wR^2_w/m\bigr)^m\le q$. Hence
$\re\det\sum_wR'_w\le q\,\re\det\sum_wR_w$, and likewise for $L'$.

Step 4: the square case. Let $A=(A_{u,\sigma})_{(u,\sigma)\in\Lambda\times\Sigma}$ be matrices in
$\C^{n\times n}$ such that $(A_{u,\sigma})_\sigma$ is a circulation of $\varepsilon$ for every $u$ and
$\nu(A)=\card n$. We show that $(d-1)\card n\le\sum_{w\in\Gamma}\nu(A|_w)$ in $\R$.
Let $m=\card n$, $\Omega=\sum_w\nu(A|_w)\ge0$ and $t=(d-1)^{-1}$. It suffices to show
$m\le t\Omega$. Suppose $t\Omega<m$. Then $m>0$, and $q=(t\Omega/m)^m$ satisfies $0\le q<1$, so
$q^2<1$. \Cref{prop:positivity}, applied to the family $(A_p)_{p\in\Lambda\times\Sigma}$ with the map
$p\mapsto\grp(p)$, gives $\kappa>0$ with $\kappa\le\operatorname{val}(R,L)=\re\det\sum_wR_w\cdot\re\det\sum_wL_w$ for
every admissible pair, that is, every pair of families of positive semidefinite matrices with
$(A_{u,\sigma},R_{\grp(u,\sigma)},L_{\grp(u,\sigma)})$ feasible for all $u,\sigma$. The pair
$R^0_w=\sum_{\grp(p)=w}A_p\ct{A_p}$, $L^0_w=1$ is admissible, by the Cauchy--Schwarz inequality
$\abs{\ct xA_py}^2\le\nrm{\ct{A_p}x}^2\nrm y^2=\hf{A_p\ct{A_p}}x\,\hf1y\le\hf{R^0_w}x\,\hf1y$. We
iterate Step 3 from $(R^0,L^0)$: as long as $\operatorname{val}\ge\kappa>0$ the determinants are
nonzero, and each step multiplies $\operatorname{val}$ by at most $q^2$, the determinants being nonnegative
(\cref{lem:feasible-pairs}). Since $q^2<1$, after finitely many steps $\operatorname{val}<\kappa$, a
contradiction.

Step 5: transfer of circulations. An additive map of the group of values carries circulations to
circulations, and an injective one reflects them. Hence if $(M_\sigma)$ is a circulation of maps
$X\to Y$ and $(N_\sigma)$ maps $X'\to Y'$ satisfy $\beta N_\sigma\alpha=\beta'M_\sigma\alpha'$ for
linear $\alpha'$, $\beta'$, a surjective $\alpha\colon X''\to X'$ and an injective
$\beta\colon Y'\to Y''$, then $(N_\sigma)$ is a circulation, since $f\mapsto\beta f\alpha$ is
additive and injective.

Step 6: the case $\nu(M)=\dim X$. Let $m=\dim X$, take $W$ from \cref{lem:nc-square}, and let
$A_{u,\sigma}\in\C^{\nset m\times\nset m}$ be the matrix of $e_Y\circ\pi_W\circ M_{u,\sigma}\circ e_X^{-1}$
for linear isomorphisms $e_X\colon X\to\C^m$ and $e_Y\colon Y/W\to\C^m$. Then $(A_{u,\sigma})_\sigma$
is a circulation, $\nu(A)=\nu(\pi_WM)=m$ by \cref{lem:nc-composition}\,(c), and Step 4 with
$\nu(A|_w)\le\nu(M|_w)$ (\cref{lem:nc-composition}\,(b)) gives the claim.

Step 7: the general case. Splitting at a minimiser gives one family of full rank on its source and
one of full rank on its target, and duality turns the second into the first kind. Let $U\subseteq X$
attain $\nu(M)$ and $V=\imsum MU$, so that $\nu(M)=\dim(X/U)+\dim V$, and let $\bar M=M_{X/U}^{Y/V}$
and $M^\dagger=\bigl((M_{u,\sigma}|_U^V)^*\bigr)$, the dual maps $V^*\to U^*$ (\cref{lem:nc-dual}). By the
identities $\bar M_a\circ\pi_U=\pi_V\circ M_a$ and $\iota_V\circ M_a|_U^V=M_a\circ\iota_U$, which hold by
\cref{def:nc-split}, and Step 5 (with $\alpha=\pi_U$, $\beta'=\pi_V$ for $\bar M$ and
$\beta=\iota_V$, $\alpha'=\iota_U$ for $M|_U^V$, the other maps identities), $\bar M$ and $M|_U^V$
are circulations in each copy, and so is $M^\dagger$, since $f\mapsto f^*$ is additive. By
\cref{lem:nc-split}\,(a),
$\nu(\bar M)=\dim(X/U)$ and $\nu(M|_U^V)=\dim V$, and by \cref{lem:nc-dual},
$\nu(M^\dagger)=\dim V=\dim V^*$. Step 6 applies to $\bar M$ and to $M^\dagger$:
\[
(d-1)\dim(X/U)\le\sum_w\nu(\bar M|_w),\qquad(d-1)\dim V\le\sum_w\nu(M^\dagger|_w).
\]
For every $w$, $\nu(M^\dagger|_w)=\nu(M|_U^V|_w)$ by \cref{lem:nc-dual}, and
$\nu(M|_U^V|_w)+\nu(\bar M|_w)\le\nu(M|_w)$ by \cref{lem:nc-split}\,(b) applied with the inclusion of
the group $w$ into $\Lambda\times\Sigma$. Adding the two inequalities gives
$(d-1)\nu(M)=(d-1)(\dim(X/U)+\dim V)\le\sum_w\nu(M|_w)$.
\end{proof}

With one copy and singleton groups, \cref{thm:grouped} gives the following inequality.

\begin{corollary}[Girth rank inequality]\label{cor:girth-rank}
Let $V'$ and $A$ be finite sets of the universe of the vertex sets of networks (\cref{sec:defs}),
$V'$ with decidable equality, $\varepsilon\colon A\to V'\times V'$
and $g\in\N$ such that every cycle of $\varepsilon$ has at least $g$ arcs. Let $X$ and $Y$ be
finite-dimensional complex vector spaces of that universe and $M=(M_a)_{a\in A}$ a circulation of
$\varepsilon$ with values in $\Hom_\C(X,Y)$. Then
\[
(g\tm1)\,\nu(M)\le\sum_{a\in A}\dim\range M_a.
\]
\end{corollary}

\begin{proof}
For $g<2$ the left-hand side is $0$. For $g\ge2$ apply \cref{thm:grouped}\,(b), with the potential
property of \cref{thm:grouped}\,(a) and $d=g$, to one copy, $\Gamma=A$ and $\grp(*,\sigma)=\sigma$, for which (G1) holds and
(G2) is vacuous; the group of $a$ consists of $M_a$ alone, and $\nu((M_a))\le\dim\range M_a$
by \cref{lem:nc-basic}\,(d).
\end{proof}

\subsection{The flow bound}

\begin{proposition}[A flow bound bounds the capacity]\label{prop:flowbound-capacity}
Let $N$ be a network.
\begin{enumerate}[label=(\alph*)]
\item Let $J$ be a finite set with decidable equality, $o\colon J\to S$, $T\in\N$,
$\eta\colon\nset T\to E$, $\sigma\colon\nset T\to\C$ and $Y,X\in\C^{\nset T\times J}$. Then the matrices
$m(s)$, $s\in S$, of the flow family $m_{\eta,\sigma}(Y,X)$ of \cref{thm:code-circulation} over $\C$
satisfy $\sum_{s\in S}m(s)=1$.
\item Let $\cp(e)=1$ for every edge $e$, $\card S>0$, and let $\rho<1$ be a real number such that $N$
satisfies $\FB N\rho$. For every field $K$ of characteristic zero and all $k,n\in\N$ such that $N$
achieves the rate $(k,n)$ over $K$, $k\le\rho\,n$.
\item Under the hypotheses of (b), if moreover $\rho\ge0$, then $\lcc KN\le\rho$ for every field
$K$ of characteristic zero.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $m(s)$ is the diagonal indicator of the messages owned by $s$, and every $j$ has one owner.

(b) Let $C$ be a linear code for $o\colon J=S\times\nset k\to S$ with $\load_C(e)\le n$ for every
$e$. By \cref{thm:code-circulation}\,(a) and \cref{lem:complex}\,(c) there are $Y',X'\in\C^{\nset T\times J}$
such that the flow family $m=m_{\eta_C,\sigma^\C_{\varphi_C}}(Y',X')$ over $\C$ is a circulation on
$\aug N$, and by \cref{thm:code-circulation}\,(b), $\rank m(e)\le\load_C(e)\le n$ and
$\rank m(s)=k$; the maps $M_a=m(a)$ on
$\C^J$ form a circulation with values in $\Hom_\C(\C^J,\C^J)$, all of rank at most $b=\max(n,k)$.
By (a) and \cref{lem:nc-basic}\,(f), $\nu((M_s)_{s\in S})=\card S\,k$, and the flow bound gives
$k\le\rho\,b$. If $k\le n$ this is $k\le\rho n$; if $n<k$ it reads $k\le\rho k$, which with $\rho<1$
forces $k=0$, against $n<k$.

(c) Divide by $n>0$ and take the supremum.
\end{proof}

\begin{corollary}[Girth gives a flow bound]\label{cor:girth-flowbound}
Let $N$ be a network with $\card S>0$ and let $g\in\N$, $g\ge2$, be such that every cycle of $\aug N$
has at least $g$ arcs. Then $N$ satisfies $\FB N\rho$ with
$\rho=(\card E+\card S)/\bigl((g-1)\card S\bigr)$.
\end{corollary}

\begin{proof}
For $M$ and $b$ as in \cref{def:flowbound}, \cref{lem:nc-basic}\,(e) and \cref{cor:girth-rank} give
$(g-1)\,\nu((M_i)_{i\in S})\le(g-1)\,\nu(M)\le(\card E+\card S)\,b$, since each of the
$\card E+\card S$ members has rank at most $b$. Hence
\[
\nu\bigl((M_i)_{i\in S}\bigr)\le\frac{(\card E+\card S)\,b}{g-1}
=\frac{\card E+\card S}{(g-1)\card S}\,b\,\card S.
\]
\end{proof}

\section{The separation for finite sets of primes}\label{sec:amplification}

This section proves \cref{thm:finite-primes}. An outer network is subdivided, every segment of every
copy of the subdivision is replaced by a detour through a session of a copy of an inner network, and
the copies are glued along labels in a finite group. The flow bound of the result is a fixed fraction
of that of the inner network plus a term that is small when the graph recording the gluing has large
girth (\cref{thm:flow-recursion}). Iterating this step on a base network that carries a scalar code in
characteristic $p$ (\cref{thm:base-network}) gives, for each prime $p$, networks with an arbitrarily
small flow bound that keep a scheduled code in characteristic $p$ (\cref{thm:amplification}). For a
finite set of primes, one such network for each prime is glued into a single network, the join, whose
flow bound is controlled by the girth of its gluing graph (\cref{thm:join-flow}) and which keeps the
code of every part (\cref{prop:join-code}).

\subsection{The amplification step}

For a set $X$ let $\Free X$ be the free group on $X$. A \emph{word} over $X$ is a list of
\emph{letters} $(x,\epsilon)\in X\times\{\tru,\fls\}$; its \emph{length} $\abs w$ is the number of
its letters, and $[w]\in\Free X$ is the product of its letters in order, where $(x,\tru)$ stands for
$x$ and $(x,\fls)$ for $x^{-1}$. A word is \emph{reduced} if no two consecutive letters have the
form $(x,\epsilon),(x,\epsilon')$ with $\epsilon\ne\epsilon'$. Every $y\in\Free X$ is $[w]$ for
exactly one reduced word $w$, the \emph{reduced word} of $y$. For a group $Q$ and a map $f\colon
X\to Q$ we write $\hat f\colon\Free X\to Q$ for the homomorphism with $\hat f(x)=f(x)$ for $x\in X$.
Cycles of a map $\varepsilon\colon A\to V\times V$ are those of \cref{def:network}.

\begin{definition}[Gluing graph]\label{def:gluing-graph}
Let $I$ and $S$ be sets, $Q$ a group and $g\colon I\times S\to Q$. The \emph{gluing graph} of $g$ is
the map
\[
\cn{gluingEnds}_g\colon(I\times Q)\times S\to(I\times Q\sqcup S\times Q)\times(I\times Q\sqcup S\times Q),\qquad
((i,q),s)\mapsto\bigl((i,q),\,(s,\,q\,g(i,s))\bigr).
\]
Its vertices $(i,q)$ are the \emph{left} vertices and its vertices $(s,q)$ the \emph{right}
vertices.
\end{definition}

\begin{definition}[Word ball and its action]\label{def:word-ball}
Let $X$ be a finite set of the universe of the vertex sets of networks (\cref{sec:defs}), with
decidable equality, and $g\in\N$. The \emph{word ball}
$\Ball(X,g)$ is the set of the $y\in\Free X$ whose reduced word has length at most $g$; it is
finite, and it contains the identity, denoted $1$. For $x\in X$ the map $y\mapsto xy$ is a
bijection, $\cn{leftMulEquiv}(x)$, from $\{y\in\Ball(X,g):xy\in\Ball(X,g)\}$ onto
$\{z\in\Ball(X,g):x^{-1}z\in\Ball(X,g)\}$, with inverse $z\mapsto x^{-1}z$. Since $\Ball(X,g)$ is
finite, the complements of these two sets in $\Ball(X,g)$ have the same number of elements; we fix a
bijection between them and let $\cn{leftMul}(x)$ be the permutation of $\Ball(X,g)$ that agrees with
$\cn{leftMulEquiv}(x)$ on its domain and with the fixed bijection on the complement. The homomorphism
\[
\act\colon\Free X\to\Perm(\Ball(X,g)),\qquad x\mapsto\cn{leftMul}(x),
\]
is the \emph{ball action}; here $\Perm$ is the group of permutations under composition,
$(\pi\pi')(y)=\pi(\pi'(y))$.
\end{definition}

\begin{proposition}[The ball action moves the identity]\label{prop:word-ball}
Let $X$ be a finite set of the universe of the vertex sets of networks (\cref{sec:defs}), with
decidable equality, and $g\in\N$. For every nonempty reduced word $w$ over $X$ with $\abs w\le g$,
$\act([w])\ne1$.
\end{proposition}

\begin{proof}
By induction on the reduced word of $y\in\Free X$, $\act(y)(1)=y$ whenever this word has length at
most $g$: each letter acts on an element of the ball whose product with it stays in the ball, where
$\cn{leftMul}$ is left multiplication. For $y=[w]$ the element $\act([w])(1)=[w]$ is not $1$, since
its reduced word $w$ is nonempty.
\end{proof}

\begin{definition}[Subdivision]\label{def:subdivision}
Let $N$ be a network and $L\in\N$. The \emph{arcs} of $N$ form the set $A(N)=E\sqcup S$. The
\emph{subdivision vertices} form the set
\[
V_L(N)=V\sqcup\bigl(A(N)\times\nset L\bigr)\sqcup S;
\]
we write $z_{b,j}$ for the element $(b,j)$ of the middle summand (an \emph{interior} vertex) and
$\ell_i$ for the element $i$ of the last summand (the \emph{leaf} of the session $i$). The
\emph{segments} form the set $\Sigma_L(N)=A(N)\times\nset{L+1}$. For $e\in E$ let
$\cn{start}(e)=\tail e$ and $\cn{finish}(e)=\head e$, and for $i\in S$ let $\cn{start}(i)=\ell_i$
and $\cn{finish}(i)=\src(i)$. For a segment $\sigma=(b,r)$ let
\[
\cn{segTail}(\sigma)=\begin{cases}\cn{start}(b)&\text{if }r=0,\\ z_{b,r-1}&\text{if }r\ge1,\end{cases}
\qquad
\cn{segHead}(\sigma)=\begin{cases}z_{b,r}&\text{if }r<L,\\ \cn{finish}(b)&\text{if }r=L.\end{cases}
\]
Let $\cn{collapse}\colon V_L(N)\to V_L(N)$ map $\ell_i$ to $\snk(i)$ for every $i\in S$ and fix every
other vertex. Finally let
\[
\cn{gammaEnds}_{N,L}(\sigma)=\bigl(\cn{collapse}(\cn{segTail}(\sigma)),\,\cn{collapse}(\cn{segHead}(\sigma))\bigr)\qquad(\sigma\in\Sigma_L(N)),
\]
and let $\cn{baseEnds}_N\colon A(N)\to V\times V$ be given by $\cn{baseEnds}_N(e)=\Ends(e)$ for
$e\in E$ and $\cn{baseEnds}_N(i)=(\snk(i),\src(i))$ for $i\in S$.
\end{definition}

Thus the segments $(b,0),\dots,(b,L)$ form a walk, with distinct interior vertices, from
$\cn{start}(b)$ to $\cn{finish}(b)$ through $z_{b,0},\dots,z_{b,L-1}$, and $\cn{gammaEnds}_{N,L}$ is
the subdivision of $\cn{baseEnds}_N$ in which every arc is replaced by such a walk of $L+1$ arcs; the
first segment of a session $i$ starts at $\ell_i$, which $\cn{collapse}$ identifies with $\snk(i)$.
The map $\cn{baseEnds}_N$ differs from $\augends$ only in the orientation of the session arcs, so every
cycle of $\cn{baseEnds}_N$ is a cycle of $\aug N$. The set $\Sigma_L(N)$ has $(\card E+\card S)(L+1)$ elements.

\begin{definition}[Amplified network]\label{def:amplified}
Let $N_0$ and $N_{\mathrm{in}}$ be networks, with vertex, edge and session sets $V_0,E_0,S_0$ and
$V_{\mathrm{in}},E_{\mathrm{in}},S_{\mathrm{in}}$, let $L\in\N$, let $Q$ be a finite group with
decidable equality whose underlying set lies in the universe of the vertex sets of networks
(\cref{sec:defs}) and write $\Sigma=\Sigma_L(N_0)$. Let $g\colon S_{\mathrm{in}}\times\Sigma\to Q$.
Let
\[
\Lambda=S_{\mathrm{in}}\times Q,\qquad\Theta=\Sigma\times Q,\qquad\Omega=\Lambda\times\Sigma,
\]
the \emph{left copies}, the \emph{right copies} and the \emph{joints}. For a joint
$\omega=(u,\sigma)$ with $u=(\iota,q)$ we write $\iota(\omega)=\iota$ and
\[
\cn{jointRight}(\omega)=\bigl(\sigma,\,q\,g(\iota,\sigma)\bigr)\in\Theta .
\]
The \emph{amplified network} $\mathcal N_g$ has the vertex set
$(\Lambda\times V_L(N_0))\sqcup(\Theta\times V_{\mathrm{in}})$, the edge set
$(\Theta\times E_{\mathrm{in}})\sqcup(\Omega\times\{\tru,\fls\})$, the session set $\Lambda\times
S_0$, all capacities equal to $1$, $\src(u,i)=(u,\ell_i)$ and $\snk(u,i)=(u,\snk_0(i))$ for $(u,i)\in\Lambda\times S_0$,
and the ends
\begin{align*}
\Ends(w,f)&=\bigl((w,\tail f),\,(w,\head f)\bigr)&&(w\in\Theta,\ f\in E_{\mathrm{in}}),\\
\Ends(\omega,\tru)&=\bigl((u,\cn{segTail}(\sigma)),\,(\cn{jointRight}(\omega),\src_{\mathrm{in}}(\iota))\bigr)&&(\omega=(u,\sigma),\ u=(\iota,q)),\\
\Ends(\omega,\fls)&=\bigl((\cn{jointRight}(\omega),\snk_{\mathrm{in}}(\iota)),\,(u,\cn{segHead}(\sigma))\bigr)&&(\omega=(u,\sigma),\ u=(\iota,q)).
\end{align*}
The edges $(\omega,\tru)$ are the \emph{entry} edges and the edges $(\omega,\fls)$ the \emph{exit}
edges of the joint $\omega$.
\end{definition}

So $\mathcal N_g$ consists of one copy of the vertices of the subdivision of $N_0$, with the sessions
of $N_0$, for every left copy $u$ and one copy of $N_{\mathrm{in}}$ for every right copy $w$. In the
left copy $u=(\iota,q)$ the segment $\sigma$ is replaced by the detour that enters the right copy
$\cn{jointRight}(u,\sigma)$ at the source of its session $\iota$ and leaves it at the sink of that
session. The joints, with their left and right copies, form the gluing graph of $g$
(\cref{def:gluing-graph}) with $I=S_{\mathrm{in}}$ and $S=\Sigma$: the arc $\omega=(u,\sigma)$ of
$\cn{gluingEnds}_g$ runs from $u\in\Lambda$ to $\cn{jointRight}(\omega)\in\Theta$.

\begin{theorem}[Flow recursion]\label{thm:flow-recursion}
In the situation of \cref{def:amplified}, assume that
\begin{enumerate}[label=(\roman*)]
\item $\cn{baseEnds}_{N_0}$ has the potential property with constant $6$ (\cref{def:potential-property}),
\item $G\in\N$ satisfies $G\ge5$, and $\hat g([w])\ne1$ for every nonempty reduced word $w$ over
$S_{\mathrm{in}}\times\Sigma$ with $\abs w<G$,
\item $\rho\in\R$ and $\FB{N_{\mathrm{in}}}\rho$ holds,
\item $\card{S_0}>0$.
\end{enumerate}
Then
\[
\FB{\mathcal N_g}{\frac{\card\Sigma\,\rho}{\card{S_0}\,\bigl(6(L+1)-1\bigr)}+\frac{2\card\Sigma}{\card{S_0}\,(G-1)}}.
\]
\end{theorem}

\begin{proof}[Idea of the proof]
Let $M$ be a circulation on $\aug{\mathcal N_g}$ of linear maps $X\to Y$ with $\dim\range M_a\le b$
for every arc $a$. The differences $T_\omega=M_{(\omega,\tru)}-M_{(\omega,\fls)}$ on the joints form a
circulation of $\cn{gluingEnds}_g$, because the divergences of $M$ at the vertices of one left or
right copy add up to the divergence of $T$ at that copy; and $\dim\range T_\omega\le2b$. A cycle of
$\cn{gluingEnds}_g$ with $m$ arcs spells a nonempty reduced word of length $m$ over
$S_{\mathrm{in}}\times\Sigma$ that $\hat g$ maps to $1$, so by (ii) it has at least $G$ arcs, and
\cref{thm:grouped}, (a) and then (b) with one copy and one group for each joint, gives
$(G-1)\,\nu(T)\le2b\card\Omega$. Choose $U\subseteq X$ with $(\dim X-\dim U)+\dim V=\nu(T)$, where
$V=\imsum TU$, and pass to the circulation $\bar M_a=\pi_V\circ M_a\circ\iota_U$ of maps $U\to Y/V$;
the non-commutative rank of the family of the sessions drops by at most $\nu(T)$, and $\bar M$ takes
the same value on the entry and on the exit edge of every joint. Hence $\bar M$ restricts, on every
right copy $w$, to a circulation on $\aug{N_{\mathrm{in}}}$ whose session $\iota$ carries minus the
value on the entry edge of the joint $\omega$ with $\cn{jointRight}(\omega)=w$ and $\iota(\omega)=\iota$,
and, on every left copy $u$, to the circulation $\sigma\mapsto\bar M_{((u,\sigma),\tru)}$ of
$\cn{gammaEnds}_{N_0,L}$, whose session $(u,i)$ carries minus the value on the entry edge of
$(u,(i,0))$. For a segment $(a_0,r_0)$, the potential of (i) for the arc $a_0$, multiplied by $L+1$,
interpolated linearly along every subdivided arc other than $a_0$ and raised by $1$ along each segment
of $a_0$ other than $(a_0,r_0)$, gives $\cn{gammaEnds}_{N_0,L}$ the potential property with constant
$6(L+1)$: the tail value minus the head value of $(a_0,r_0)$ is $5(L+1)+L=6(L+1)-1$. \Cref{thm:grouped}(b)
with the left copies $\Lambda$, the groups $\Theta$ and the grouping
$(u,\sigma)\mapsto\cn{jointRight}(u,\sigma)$ applies: (G1) holds since $\sigma$ is the first
coordinate of $\cn{jointRight}(u,\sigma)$, and (G2) holds since two distinct left vertices with two
distinct common right neighbours would give a reduced word of length $4<G$ that $\hat g$ maps to $1$.
With (iii) on each right copy it gives
$(6(L+1)-1)\,\nu((\bar M_{((u,\sigma),\tru)})_{(u,\sigma)\in\Omega})\le\card\Theta\,\rho\,b\,\card{S_{\mathrm{in}}}$.
Adding the two bounds and dividing by the number $\card{S_{\mathrm{in}}}\card Q\card{S_0}$ of sessions,
with $\card\Theta=\card\Sigma\card Q$ and $\card\Omega=\card{S_{\mathrm{in}}}\card Q\card\Sigma$,
gives the constant.
\end{proof}

\subsection{The base network and the chain}

\begin{definition}[Underlying graph network and list codes]\label{def:lists-schedules}
For a network $D$, $\gn D$ is the graph network with the vertex set $V(D)$, the underlying graph
$\ug D$ of \cref{def:network}, the session set $S(D)$, the source map $\src$ and the sink map
$\snk$. Let $F$ be a field, $b,h\in\N$ and $C=(I,\sigma,\rho,\tau,\kappa)\in\SC F{\gn D}bh$. For
$t\in I$, $\cn{codeEdge}(t)$ is a chosen edge $e$ of $D$ with $\Ends(e)=(\sigma(t),\rho(t))$ or
$\Ends(e)=(\rho(t),\sigma(t))$, which exists because $\sigma(t)$ and $\rho(t)$ are adjacent. The
transmission $\cn{listT}(t)$ of $D$ has the edge $\cn{codeEdge}(t)$, the direction $\tru$ if
$\tail(\cn{codeEdge}(t))=\sigma(t)$ and $\fls$ otherwise, and the coding vector $\kappa(t)$. The list
$\cn{listCode}(C)$ consists of the $\cn{listT}(t)$, with $t$ running through $I$ in an order of
non-decreasing time $\tau(t)$.
\end{definition}

\begin{proposition}[Lists from schedules]\label{prop:lists-schedules}
Let $D$ be a network with $\cp(e)=1$ for every edge $e$, $F$ a field, $b,h\in\N$ and
$C\in\SC F{\gn D}bh$. Then $D$ achieves the rate $(h,b)$ over $F$.
\end{proposition}

\begin{proof}
The list $\cn{listCode}(C)$ is a linear code for the first projection $S\times\nset h\to S$: every
coefficient $\kappa(t)$ is known at its sender from the messages there and from coefficients received
at strictly earlier times, which come earlier in the list, and conditions (b) and (c) of a scheduled
code (\cref{def:code}) give causality and decoding. The entries on an edge $e$ come from indices $t$
with $\cn{codeEdge}(t)=e$, which share the unordered pair of ends of $e$, so by condition (d) the load
of $e$ is at most $b=\cp(e)\,b$; the count is taken over the indices, before $\cn{listT}$ is applied.
\end{proof}

\begin{theorem}[The base network]\label{thm:base-network}
For every prime $p$ there is a network $D$ that is simple, has $\cp(e)=1$ for every edge $e$ and
$\card{E(D)}<4\card{S(D)}$, every cycle of whose augmented multigraph $\aug D$ has at least $6$
arcs, and that carries a linear code $C$ over $\GF p{14}$ for the owner map $S(D)\times\nset1\to S(D)$,
$(i,a)\mapsto i$, such that the edges $\edge t$ of the entries $t$ of $C$ are pairwise distinct and
$\fwd t=\tru$ for every entry $t$ of $C$.
\end{theorem}

\begin{proof}[Idea of the proof]
Let $K=\GF p{14}$ and $s=p^7$, so that $\card K=s^2$, $s=0$ in $K$ and $x\mapsto x^s$ is additive
and inverse to itself. Fix a bijection $\ell\colon\nset{s^2}\to K$ and put $\ell_\tru=\ell$,
$\ell_\fls=\ell^s$. The base vertices are $\langle\tau,i,c\rangle$ with $\tau\in\{\tru,\fls\}$,
$i\in\nset{s^2}$ and $c\in K$; $\langle\tau,i,c\rangle$ and $\langle\bar\tau,j,c'\rangle$ are
adjacent if $c+c'=\ell_\tau(i)\ell_{\bar\tau}(j)$ and $(i,j)$ lies outside two triangular demand
regions; the source and the sink of every session are base vertices on opposite sides whose pair of
indices lies in a demand region, and paths of three edges join the base vertices of middle indices to
one hub. Two base vertices on one side have at most one common neighbour, since the four incidence
equations give
$(\ell_\tau(i)-\ell_\tau(i_2))(\ell_{\bar\tau}(j)-\ell_{\bar\tau}(j'))=0$; with the paths through the
hub this gives at least $6$ arcs on every cycle of $\aug D$. The code is built from interpolation in two variables
along the lines of the incidence structure, with values relayed through the hub, and from a change of
basis that is invertible because $s=0$ in $K$; it is a scheduled code with total usage at most $1$
per edge, and orienting every edge that carries a transmission in the direction of that transmission,
and every other edge in either direction, gives $D$ and $C$. There are $A(A-1)s^2$ sessions, with
$A=\fl{(s^2\tm2(s\tm1))/2}$, against at most $s^6$ minus that number incidence edges and
$12s^2A(s^2-2A)$ path edges, which gives $\card{E(D)}<4\card{S(D)}$ as $s\ge128$.
\end{proof}

For networks $N_0$ and $N_{\mathrm{in}}$ let $\Sigma=\Sigma_1(N_0)=(E(N_0)\sqcup S(N_0))\times\nset2$ be
the set of segments of \cref{def:subdivision} for the subdivision parameter $L=1$, hence two segments
per arc. For a finite group $Q$ and a map $g\colon S(N_{\mathrm{in}})\times\Sigma\to Q$ we write
$\mathcal N_g$ for the amplified network of \cref{def:amplified} with outer network $N_0$, $L=1$,
inner network $N_{\mathrm{in}}$, group $Q$ and labels $g$.

\begin{definition}[Steps and chains]\label{def:chain}
Let $N_0$ and $N_{\mathrm{in}}$ be networks and $G\in\N$. Let $X=S(N_{\mathrm{in}})\times\Sigma$,
let $\act\colon\Free X\to\Perm(\Ball(X,G))$ be the homomorphism of \cref{def:word-ball}, and for $x\in
X$ let $g_G(x)=\act(x)$, the image of the generator $x$. The \emph{step} is
\[
\cn{step}(N_0,N_{\mathrm{in}},G)=\mathcal N_{g_G}\qquad\text{with }Q=\Perm(\Ball(X,G)).
\]
For a map $G\colon\N\to\N$ the \emph{chain} is the sequence of networks with
$\cn{chain}(N_0,G)(0)=N_0$ and
$\cn{chain}(N_0,G)(j+1)=\cn{step}\bigl(N_0,\cn{chain}(N_0,G)(j),G(j)\bigr)$.
\end{definition}

The outer network of every step is $N_0$; the inner network is the previous member of the chain.

\begin{theorem}[Amplification]\label{thm:amplification}
\begin{enumerate}[label=(\alph*)]
\item Let $N_0$ be a network, $F$ a field, and $C_0$ a linear code over $F$ on $N_0$ for the owner map
$S(N_0)\times\nset1\to S(N_0)$, $(i,a)\mapsto i$, all of whose transmissions $t$ have $\fwd t=\tru$ and
whose edges are pairwise distinct. Then for every $G\colon\N\to\N$ and every $j\in\N$ there is a
linear code over $F$ on $\cn{chain}(N_0,G)(j)$ for the owner map $S\times\nset1\to S$,
$(i,a)\mapsto i$, with $S=S(\cn{chain}(N_0,G)(j))$, whose edges are pairwise distinct.
\item For every prime $p$ and every real $\varepsilon>0$ there is a network $D$ that is simple, has
$\cp(e)=1$ for every edge $e$ and a nonempty session set, satisfies $\FB D\varepsilon$, and such
that for every field $F$ of characteristic $p$ there are $b\in\N$ with $b>0$ and a scheduled code in
$\SC F{\gn D}bb$.
\end{enumerate}
\end{theorem}

\begin{proof}[Idea of the proof]
(a) Induction on $j$. On the subdivision of $N_0$ with $L=1$, the code $C_0$ becomes a code whose
transmissions are relayed along the two segments of their edges, after each session message has been
sent along the two segments from its new leaf to its old source; it is forward with pairwise distinct
edges. On the step, the code is the concatenation, over the transmissions $t$ of this code in order,
of blocks: the entry edges of all left copies carry the vector of $t$ into the right copies, in every
right copy $(\edge t,h)$ the code on the previous member of the chain runs with its message $\iota$
replaced linearly by the vector of $t$ of the left copy whose joint enters at the source of $\iota$,
and the exit edges carry the decoded vectors back. Every edge of the step belongs to the block of the
unique $t$ on the segment it lies on, and inside a block the edges differ by the left copy, the right
copy or the edge of the inner code, so the edges stay pairwise distinct.

(b) Take $N_0$ and $C_0$ from \cref{thm:base-network}. Then $\card\Sigma=2(\card{E(N_0)}+\card{S(N_0)})
<10\card{S(N_0)}$, so $\theta=\card\Sigma/(11\card{S(N_0)})<1$; let $\mu=(1+\theta)/2<1$. Every cycle
of $\cn{baseEnds}_{N_0}$ is a cycle of $\aug{N_0}$ and has at least $6$ arcs, so
$\cn{baseEnds}_{N_0}$ has the potential property with constant $6$ (\cref{thm:grouped}(a)). For $L=1$
the constant $6(L+1)-1$ of \cref{thm:flow-recursion} is $11$, and the labels $g_G$ satisfy its
hypothesis (ii) by \cref{prop:word-ball}, since $\widehat{g_G}=\act$. Choosing $G(j)\ge6$ with
$2\card\Sigma/(\card{S(N_0)}(G(j)-1))\le(\mu-\theta)\mu^j$, induction on $j$, starting from
$\FB{N_0}1$, which every network satisfies, gives $\FB{\cn{chain}(N_0,G)(j)}{\mu^j}$, as the flow
bound is monotone in its constant. Take $D=\cn{chain}(N_0,G)(j)$ with $\mu^j<\varepsilon$; by induction it is simple with unit
capacities and a session. By (a), $D$ carries a code over $\GF p{14}$ with pairwise distinct edges,
hence of load at most $1$; as $D$ is simple, indexing its transmissions by their positions in the
list gives a scheduled code in $\SC{\GF p{14}}{\gn D}11$, restriction of scalars along a basis of $14$ elements of $\GF p{14}$ over
$\Fp p$ gives one in $\SC{\Fp p}{\gn D}{14}{14}$, and the coefficients map along $\Fp p\to F$. Take
$b=14$.
\end{proof}

\subsection{The join}

\begin{definition}[Gluing, join]\label{def:join}
Let $n\in\N$ and let $N_0,\dots,N_{n-1}$ be networks; write $V_t$, $E_t$, $S_t$, $\src_t$, $\snk_t$
for the data of $N_t$. A \emph{gluing} $W$ of $(N_t)_{t\in\nset n}$ consists of a finite set $L$ of
\emph{gadgets}, finite sets $R_t$ of \emph{copies} for $t\in\nset n$, and bijections
$\omega_t\colon L\to R_t\times S_t$; we write $\omega_t(u)=(r_t(u),i_t(u))$. The \emph{join}
$\cn{join}(W)$ is the network with
\begin{itemize}
\item vertices $(u,0),(u,1),(u,2),(u,3)$ for $u\in L$, and $(t,r,x)$ for $t\in\nset n$, $r\in R_t$,
$x\in V_t$;
\item edges: for every $u\in L$ the edge $(u,\fls)$ with ends $((u,0),(u,1))$ and the edge $(u,\tru)$
with ends $((u,2),(u,3))$; for every $t$, $r\in R_t$ and $e\in E_t$ the \emph{inner} edge $(t,r,e)$
with ends $((t,r,\tail e),(t,r,\head e))$; for every $u\in L$ and $t\in\nset n$ the \emph{entry}
edge $(u,t,\tru)$ with ends $\bigl((u,1),(t,r_t(u),\src_t(i_t(u)))\bigr)$ and the \emph{exit} edge
$(u,t,\fls)$ with ends $\bigl((t,r_t(u),\snk_t(i_t(u))),(u,2)\bigr)$;
\item all capacities $1$, the session set $L$, and $\src(u)=(u,0)$, $\snk(u)=(u,3)$.
\end{itemize}
\end{definition}

So the gadget $u$ is a session whose messages enter, for each $t$, the copy $r_t(u)$ of $N_t$ at the
source of its session $i_t(u)$, and leave it at the sink of that session.

\begin{lemma}[The join is simple]\label{lem:join-simple}
Let $W$ be a gluing of $(N_t)_{t\in\nset n}$.
\begin{enumerate}[label=(\alph*)]
\item If every $N_t$ is simple, then two inner edges $(t,r,e)$ and $(t',r',e')$ of $\cn{join}(W)$
whose ends are equal or reversed are equal, and $\cn{join}(W)$ is simple.
\item $\cn{join}(W)$ has leaf terminals.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first end of $(t,r,e)$ determines $t$ and $r$, and then $e=e'$ as $N_t$ is simple. No edge
has equal ends, as $\tail e\ne\head e$ in $N_t$ and every other edge joins two distinct gadget
vertices or a gadget vertex to a copy vertex. Edges of different kinds have ends of different shapes, a gadget edge is determined by $u$ and its pair of
second coordinates, and an entry or exit edge by its gadget end and the index $t$ of its copy end.
(b) $\src$ and $\snk$ are injective with disjoint images, and $(u,\fls)$ and $(u,\tru)$ are the only
edges at $(u,0)$ and $(u,3)$.
\end{proof}

\begin{definition}[Gluing graph, covers]\label{def:cover}
Let $W$ be a gluing of $(N_t)_{t\in\nset n}$. Its \emph{gluing graph} is the map $\varepsilon_W$ on the
arc set $L\times\nset n$ with values in pairs of elements of
$L\sqcup\{(t,r):t\in\nset n,\ r\in R_t\}$, given by $\varepsilon_W(u,t)=\bigl(u,(t,r_t(u))\bigr)$. Let
$\mathcal X=\prod_{t\in\nset n}S_t$, let $Q$ be a finite group and
$\varphi\colon\Free{\mathcal X\times\nset n}\to Q$ a homomorphism, and write $\varphi(x,t)$ for the
image of the generator $(x,t)$. The \emph{cover} $\cn{cover}(Q,\varphi)$ is the gluing with
$L=\mathcal X\times Q$, $R_t=\bigl(\prod_{j\in\nset n,\,j\ne t}S_j\bigr)\times Q$ and
\[
\omega_t(x,a)=\Bigl(\bigl((x_j)_{j\ne t},\ a\,\varphi(x,t)\bigr),\ x_t\Bigr),
\]
whose inverse sends $((y,b),i)$ to $(x,b\,\varphi(x,t)^{-1})$, where $x_t=i$ and $x_j=y_j$ for $j\ne t$.
The \emph{label} of a vertex of the gluing graph of $\cn{cover}(Q,\varphi)$ is $a$ for a gadget
$(x,a)$ and $b$ for a copy $(t,(y,b))$.
\end{definition}

\begin{lemma}[Cycles of the cover]\label{lem:cover-cycles}
Let $Q$ be a finite group, $\varphi\colon\Free{\mathcal X\times\nset n}\to Q$ a homomorphism and
$g\in\N$. If $\varphi([w])\ne1$ for every nonempty reduced word $w$ over $\mathcal X\times\nset n$
with $\abs w<g$, then every cycle of the gluing graph of $\cn{cover}(Q,\varphi)$ has at least $g$
arcs.
\end{lemma}

\begin{proof}
The head of the arc $((x,a),t)$ has the label $a\,\varphi(x,t)$, so along a cycle the label changes
by $\varphi$ of the generator $(x,t)$ of each arc, or of its inverse; an arc is determined by its
generator and either end. Hence a cycle with $m$ arcs spells a nonempty reduced word of length $m$
that $\varphi$ maps to $1$, and $m\ge g$.
\end{proof}

\begin{theorem}[Flow bound of the join]\label{thm:join-flow}
Let $W$ be a gluing of $(N_t)_{t\in\nset n}$, let $g\in\N$ with $g\ge2$ be such that every cycle of its
gluing graph has at least $g$ arcs, and let $\rho\in\R$ be such that $\FB{N_t}\rho$ for every $t\in\nset n$. Then
\[
\FB{\cn{join}(W)}{n\rho+\frac{2n}{g-1}}.
\]
\end{theorem}

\begin{proof}[Idea of the proof]
Let $m$ be a circulation on $\aug{\cn{join}(W)}$ of linear maps $X\to Y$ with ranges of dimension at
most $b$. The differences $\Delta(u,t)$ of the values on the entry edge $(u,t,\tru)$ and the exit edge
$(u,t,\fls)$ form a circulation of the gluing graph, as the divergences of $m$ on the vertices of a
gadget or of a copy add up to the divergence of $\Delta$ there; their ranges have dimension at most
$2b$, so \cref{cor:girth-rank} gives $(g-1)\,\nu(\Delta)\le2bn\card L$. As in the proof of
\cref{thm:flow-recursion}, the quotient by a subspace that attains $\nu(\Delta)$ costs at most
$\nu(\Delta)$ and makes the values on the entry and the exit edge of every arc equal. Then every copy
$r\in R_t$ carries a circulation on $\aug{N_t}$ whose session $j$ carries minus the value on the entry
edge of the gadget $\omega_t^{-1}(r,j)$, and the session $u$ of the join carries minus the sum of the
values on its $n$ entry edges. Splitting the family of the entry values by copies, the flow bound of
each $N_t$ bounds it by $\sum_t\sum_{r\in R_t}\rho\,b\card{S_t}=\rho\,bn\card L$, since
$\card{R_t}\card{S_t}=\card L$, and $\card L$ is the number of sessions of the join.
\end{proof}

\begin{proposition}[Codes pass to the join]\label{prop:join-code}
Let $W$ be a gluing of $(N_t)_{t\in\nset n}$ in which every $N_t$ is simple, let $F$ be a field,
$k\le m$ natural numbers, $t\in\nset n$, and let $\SC F{\gn{N_t}}mk$ be nonempty. Then $\SC F{\gn{\cn{join}(W)}}mk$ is nonempty.
\end{proposition}

\begin{proof}[Idea of the proof]
Let $C\in\SC F{\gn{N_t}}mk$ and let $H$ exceed all its times. For $r\in R_t$ let $\eta_r$ be the
linear substitution of message indices with $\eta_r(\unit{(i,a)})=\unit{(\omega_t^{-1}(r,i),a)}$.
Every gadget $u$ sends each of its $k$ messages along $(u,\fls)$ at time $0$ and along the entry edge
$(u,t,\tru)$ at time $1$, into the copy $r_t(u)$ of $N_t$ at the source of its session $i_t(u)$; in
every copy $r$ the code $C$ runs two steps later with its coefficients mapped by $\eta_r$, so that the
copy decodes the messages of its gadgets before time $H+2$; at time $H+2$ the exit edges and at time
$H+3$ the edges $(u,\tru)$ carry them to the sinks. Every edge of the join joins sender and receiver
of its transmissions, an outer edge is used by at most $k\le m$ of them, and an inner edge of a copy
by at most $m$, as in $C$; the copies of the other $N_{t'}$ stay unused.
\end{proof}

\subsection{Proof of the separation for finite sets of primes}

\begin{proof}[Proof of \cref{thm:finite-primes}]
Let $n\ge1$, let $q_0,\dots,q_{n-1}$ be primes, let $\varepsilon>0$ and let $g\in\N$ with $g\ge2$. For
each $t\in\nset n$, \cref{thm:amplification}(b) with the prime $q_t$ and $\varepsilon$ gives a
network $D_t$ that is simple, has unit capacities and a nonempty session set, satisfies
$\FB{D_t}\varepsilon$, and has, for every field $F$ of characteristic $q_t$, some $b>0$ and a
scheduled code in $\SC F{\gn{D_t}}bb$. Let $\mathcal X=\prod_{t\in\nset n}S(D_t)$,
$Z=\mathcal X\times\nset n$, $Q=\Perm(\Ball(Z,g))$ and $\varphi=\act\colon\Free Z\to Q$
(\cref{def:word-ball}), and let $W=\cn{cover}(Q,\varphi)$ and $N=\cn{join}(W)$. By
\cref{prop:word-ball}, $\varphi([w])\ne1$ for every nonempty reduced word $w$ over $Z$ with
$\abs w\le g$, so every cycle of the gluing graph of $W$ has at least $g$ arcs
(\cref{lem:cover-cycles}). The network $N$ is simple and has leaf terminals (\cref{lem:join-simple}),
its capacities are $1$, and choosing $x_t\in S(D_t)$ for every $t$, the gadget $(x,1)$ is a session.

Characteristic $q_t$. Let $K$ have characteristic $q_t$. There are $b>0$ and a scheduled code in
$\SC K{\gn{D_t}}bb$; by \cref{prop:join-code} with $k=m=b$ there is one in $\SC K{\gn N}bb$, so $N$
achieves the rate $(b,b)$ over $K$ (\cref{prop:lists-schedules}), and $\lcc KN=1$ by
\cref{prop:leaf-cut}(c).

Characteristic zero. By \cref{thm:join-flow}, $N$ satisfies the flow bound with the constant
$n\varepsilon+2n/(g-1)$. If this constant is at most some $\delta'$ with $0\le\delta'<1$, then
$\FB N{\delta'}$, as the flow bound is monotone in its constant, and \cref{prop:flowbound-capacity}(c)
gives $\lcc KN\le\delta'$ for every field $K$ of characteristic zero.

Now let $P$ be a nonempty finite set of primes and $\delta>0$. Let $n=\card P\ge1$, let
$q_0,\dots,q_{n-1}$ be the elements of $P$, let $\delta'=\min(\delta,1/2)$, so that $0<\delta'<1$ and
$\delta'\le\delta$, and take $\varepsilon=\delta'/(2n)$ and $g=c+1$ with $c=\ce{4n/\delta'}$. Then
\[
n\varepsilon+\frac{2n}{g-1}=\frac{\delta'}2+\frac{2n}c\le\delta',
\]
so $\lcc KN\le\delta'\le\delta$ in characteristic zero, while in every characteristic in $P$,
$\lcc KN=1$ and $N$ achieves a rate $(b,b)$ with $b>0$. This proves \cref{thm:finite-primes}.

For the first $n$ primes, substitute $q_t=\pr t$, $\varepsilon=1/(2^{n+1}n)$ and $g=2^{n+2}n+1$:
\[
n\cdot\frac1{2^{n+1}n}+\frac{2n}{(2^{n+2}n+1)-1}=\frac1{2^{n+1}}+\frac1{2^{n+1}}=\frac1{2^n},
\]
so $\lcc{K'}N\le2^{-n}=(2^n)^{-1}$ for every field $K'$ of characteristic zero, while in every
characteristic $\pr i$ with $i<n$, $\lcc KN=1$ and $N$ achieves a rate $(b,b)$ with $b>0$. This is the statement for the first $n$ primes
that follows \cref{thm:finite-primes}.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Let $p$ be a prime and $k\ge2$. Does the network $\Nk k$ of the construction for $p$, built
with the bijection $\lambda$ that \cref{def:network-k} fixes, achieve the rate $(1,1)$ over the prime
field $\Fp p$? Does the network built in the same way with some other bijection $\lambda$ achieve it?
\item Is there, for every prime $p$, a constant $C_p$ and a sequence of connected simple networks
$N_j$ with unit capacities and leaf terminals and with $\card{V(N_j)}\to\infty$ such that
$\lcc K{N_j}=1$ for every field $K$ of characteristic $p$ and $\lcc K{N_j}\le C_p/\log\card{V(N_j)}$
for every field $K$ of characteristic zero? Can the networks $N_j$ be chosen with maximum degree at
most three? Cao states that his networks have linear coding capacity $1$ over $\Fp{4096}$
\cite[Theorem~2.1]{Cao2026}; their linear coding capacity in characteristic zero is not stated
there. For the linear locally verifiable certificates of batch \texttt{B0082} of
\cite{clarelab2026math}, the result \texttt{R0185} states, for every prime $p$, connected simple networks with unit capacities and
leaf terminals on which a field of characteristic $p$ certifies one symbol per session and per edge,
while in characteristic zero their certificate rate is at most $C_p/\log\card V$.
\item Let $n\ge1$. Is there a network $N$ with unit capacities and leaf terminals such that
$\lcc KN=1$ for every field $K$ whose characteristic is one of $\pr0,\dots,\pr{n-1}$, and
$\lcc KN<1$ for every field $K$ whose characteristic is zero or a prime other than
$\pr0,\dots,\pr{n-1}$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{clareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0073 at commit e562506e, batch B0079 at commit 25547bd7, batch B0083 at commit 528e112e, batch B0126 at commit 0c8c7d36},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@inproceedings{LiLi2004,
  author       = {Li, Zongpeng and Li, Baochun},
  title        = {Network Coding: The Case of Multiple Unicast Sessions},
  booktitle    = {Proceedings of the 42nd Annual Allerton Conference on Communication, Control, and Computing},
  date         = {2004},
  url          = {https://iqua.ece.toronto.edu/papers/allerton04.pdf},
  note         = {Page numbers refer to the authors' version at the given URL},
}

@techreport{HarveyKleinbergLehman2004,
  author       = {Harvey, Nicholas J. A. and Kleinberg, Robert D. and Lehman, April Rasala},
  title        = {Comparing Network Coding with Multicommodity Flow for the $k$-pairs Communication Problem},
  institution  = {MIT Laboratory for Computer Science},
  type         = {Technical Report},
  number       = {MIT-LCS-TR-964},
  date         = {2004-11-24},
  url          = {https://hdl.handle.net/1721.1/30508},
}

@online{BravermanHe2026,
  author       = {Braverman, Mark and He, Zhongtian},
  title        = {The Multiple Unicast Conjecture is False},
  date         = {2026-10-07},
  eprint       = {2610.10108v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2610.10108},
}

@online{ZhangLiLi2026,
  author       = {Zhang, Xindan and Li, Baochun and Li, Zongpeng},
  title        = {Network Coding Can Beat Routing in Undirected Multiple-Unicast Networks},
  date         = {2026-12-12},
  eprint       = {2610.09367v2},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2610.09367},
}

@online{LiLiLiu2026,
  author       = {Li, Baochun and Li, Zongpeng and Liu, Sirui},
  title        = {Undirected Multiple-Unicast Network Coding and Faster External-Memory Integer Sorting},
  date         = {2026-11-25},
  eprint       = {2610.20079v4},
  eprinttype   = {arxiv},
  eprintclass  = {cs.DS},
  doi          = {10.48550/arXiv.2610.20079},
}

@online{LiuLiLi2026,
  author       = {Liu, Sirui and Li, Zongpeng and Li, Baochun},
  title        = {A Transcript Inequality and a Contraction Bound for Undirected Multiple-Unicast Networks},
  date         = {2026-12-18},
  eprint       = {2612.30597v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2612.30597},
}

@inproceedings{BravermanGargSchvartzman2017,
  author       = {Braverman, Mark and Garg, Sumegha and Schvartzman, Ariel},
  title        = {Coding in Undirected Graphs Is Either Very Helpful or Not Helpful at All},
  booktitle    = {8th Innovations in Theoretical Computer Science Conference (ITCS 2017)},
  series       = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume       = {67},
  pages        = {18:1--18:18},
  publisher    = {Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik},
  date         = {2017},
  doi          = {10.4230/LIPIcs.ITCS.2017.18},
  eprint       = {1608.06545v1},
  eprinttype   = {arxiv},
  note         = {Page numbers refer to arXiv version~1},
}

@article{ConnellyZeger2017,
  author       = {Connelly, Joseph and Zeger, Kenneth},
  title        = {A Class of Non-Linearly Solvable Networks},
  journaltitle = {IEEE Transactions on Information Theory},
  volume       = {63},
  number       = {1},
  pages        = {201--229},
  date         = {2017-01},
  doi          = {10.1109/TIT.2016.2618379},
  eprint       = {1601.03803v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  note         = {Page numbers refer to arXiv version~1},
}

@article{ConnellyZeger2019,
  author       = {Connelly, Joseph and Zeger, Kenneth},
  title        = {Capacity and Achievable Rate Regions for Linear Network Coding over Ring Alphabets},
  journaltitle = {IEEE Transactions on Information Theory},
  volume       = {65},
  number       = {1},
  pages        = {220--234},
  date         = {2019-01},
  doi          = {10.1109/TIT.2018.2866244},
  eprint       = {1706.01152v2},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  note         = {Page numbers refer to arXiv version~2},
}

@inproceedings{DasRai2017,
  author       = {Das, Niladri and Rai, Brijesh Kumar},
  title        = {On Fractional Linear Network Coding Solution of Multiple-Unicast Networks},
  booktitle    = {2017 Twenty-third National Conference on Communications (NCC)},
  pages        = {1--6},
  date         = {2017},
  doi          = {10.1109/NCC.2017.8077035},
  eprint       = {1610.08004v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  note         = {Page numbers refer to arXiv version~1},
}

@online{NetworkV01,
  author       = {{ChatGPT 6.3 Astra}},
  title        = {Near-logarithmic coding advantage with binary messages},
  version      = {0.1},
  date         = {2026-12-13},
  url          = {https://github.com/breadslightlystale/network-coding-gap/blob/32f544e219a5266a8fbdbbbe90fe4b0a62ff3dcf/Network.pdf},
}

@online{Callens2026,
  author       = {Callens, Xavier},
  title        = {An independent exact recheck of the {PG(2,9)} multiple-unicast counterexample (a recheck of a result by others)},
  version      = {1},
  date         = {2026-11-02},
  publisher    = {Zenodo},
  doi          = {10.5281/zenodo.23879683},
  url          = {https://zenodo.org/records/23879683},
}

@online{Nunley2026,
  author       = {Nunley, Joshua},
  title        = {All-pairs network coding from exact Fourier circuits},
  version      = {2},
  date         = {2026-12-20},
  url          = {https://hexagonmath.org/2612.04518v2},
  note         = {hexagon:2612.04518v2},
}

@article{LazebnikUstimenkoWoldar1995,
  author       = {Lazebnik, Felix and Ustimenko, Vasiliy A. and Woldar, Andrew J.},
  title        = {A new series of dense graphs of high girth},
  journaltitle = {Bulletin of the American Mathematical Society (N.S.)},
  volume       = {32},
  number       = {1},
  pages        = {73--79},
  date         = {1995-01},
  doi          = {10.1090/S0273-0979-1995-00569-0},
  eprint       = {math/9501231v1},
  eprinttype   = {arxiv},
}

@online{XuChengTang2022,
  author       = {Xu, Ming and Cheng, Xiaoyan and Tang, Yuansheng},
  title        = {Girth of the algebraic bipartite graph {$D(k,q)$}},
  date         = {2022-09-05},
  eprint       = {2209.01896v1},
  eprinttype   = {arxiv},
  eprintclass  = {math.CO},
  doi          = {10.48550/arXiv.2209.01896},
}

@article{ChengChenTang2014,
  author       = {Cheng, Xiaoyan and Chen, Wenbing and Tang, Yuansheng},
  title        = {On the girth of the bipartite graph {$D(k,q)$}},
  journaltitle = {Discrete Mathematics},
  volume       = {335},
  pages        = {25--34},
  date         = {2014-11},
  doi          = {10.1016/j.disc.2014.07.004},
}

@article{LazebnikUstimenko1995,
  author       = {Lazebnik, Felix and Ustimenko, Vasiliy A.},
  title        = {Explicit construction of graphs with an arbitrary large girth and of large size},
  journaltitle = {Discrete Applied Mathematics},
  volume       = {60},
  number       = {1--3},
  pages        = {275--284},
  date         = {1995-06},
  doi          = {10.1016/0166-218X(94)00058-L},
}

@article{FortinReutenauer2004,
  author       = {Fortin, Marc and Reutenauer, Christophe},
  title        = {Commutative/noncommutative rank of linear matrices and subspaces of matrices of low rank},
  journaltitle = {S{\'e}minaire Lotharingien de Combinatoire},
  volume       = {52},
  eid          = {B52f},
  date         = {2004},
  url          = {https://www.mat.univie.ac.at/~slc/s/s52reut.html},
}

@article{GargGurvitsOliveiraWigderson2020,
  author       = {Garg, Ankit and Gurvits, Leonid and Oliveira, Rafael and Wigderson, Avi},
  title        = {Operator scaling: theory and applications},
  journaltitle = {Foundations of Computational Mathematics},
  volume       = {20},
  number       = {2},
  pages        = {223--290},
  date         = {2020},
  doi          = {10.1007/s10208-019-09417-z},
  eprint       = {1511.03730v4},
  eprinttype   = {arxiv},
  note         = {Theorem and page numbers refer to arXiv version~4},
}

@online{Cao2026,
  author       = {Cao, Charles},
  title        = {A {$\Theta(\log k)$} Worst-Case Gap Between Network Coding and Fractional Routing in Undirected Multiple-Unicast Networks},
  date         = {2026-12-24},
  eprint       = {2612.40124v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2612.40124},
}

@online{ZhangLiLi2026small,
  author       = {Zhang, Xindan and Li, Baochun and Li, Zongpeng},
  title        = {Small Counterexamples to the {Li-Li} Conjecture: Fifteen Vertices and Six Terminals},
  date         = {2026-12-19},
  eprint       = {2612.32008v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2612.32008},
}

@online{ZhangLiLi2026planar,
  author       = {Zhang, Xindan and Li, Baochun and Li, Zongpeng},
  title        = {Planar Counterexamples to the {Li-Li} Conjecture},
  date         = {2026-12-19},
  eprint       = {2612.32026v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2612.32026},
}

@online{LiuLiLi2026minor,
  author       = {Liu, Sirui and Li, Zongpeng and Li, Baochun},
  title        = {A Graph Minor Characterization of Coding Advantage in Undirected Multiple-Unicast Networks},
  date         = {2026-12-20},
  eprint       = {2612.33547v1},
  eprinttype   = {arxiv},
  eprintclass  = {cs.IT},
  doi          = {10.48550/arXiv.2612.33547},
}

@online{OpenAI2026fourier,
  author       = {{OpenAI}},
  title        = {The logarithmic exponent of finite Fourier transforms},
  date         = {2026-11-24},
  url          = {https://github.com/openai/math/blob/main/preprints/The-logarithmic-exponent-of-finite-Fourier-transforms-November-24-2026/paper.pdf},
  note         = {OpenAI Math Release preprint},
}

@online{Poole2026,
  author       = {Poole, Chris},
  title        = {A Lean certificate that the {Li--Li} network coding conjecture is false},
  date         = {2026-10-07},
  url          = {https://github.com/chris1234555/ncc-certificate},
  version      = {fb5cdba702},
}

\appendix
\crefalias{section}{appendix}

\section{The lists of the network of Braverman and He}\label{app:bh}

The network $\NBH$ is defined from a list of $91$ triples of natural numbers and three lists of
natural numbers.

\begin{definition}[The network $\NBH$]\label{def:bh}
For $x,y\in\N$ let
\begin{align*}
\addn(x,y)&=\bigl((x+y)\bmod3\bigr)+3\bigl((\fl{x/3}+\fl{y/3})\bmod3\bigr),\\
\muln(x,y)&=\bigl((xy+2\fl{x/3}\fl{y/3})\bmod3\bigr)+3\bigl((x\fl{y/3}+y\fl{x/3})\bmod3\bigr),
\end{align*}
and for triples $x=(x_1,x_2,x_3)$, $y=(y_1,y_2,y_3)$ of natural numbers let
$\dotn(x,y)=\addn\bigl(\addn(\muln(x_1,y_1),\muln(x_2,y_2)),\muln(x_3,y_3)\bigr)$.
Let $\pts$ be the list of $91$ triples consisting of $(0,0,1)$, followed by $(0,1,a)$ for
$a=0,1,\dots,8$, followed by $(1,a,b)$ for $a=0,1,\dots,8$ and, for each $a$, $b=0,1,\dots,8$; its
entries are $\pts_0,\dots,\pts_{90}$. Let $\incs$ be the list of the pairs $(i,91+j)$ with
$i,j\in\nset{91}$ and $\dotn(\pts_i,\pts_j)=0$, ordered by $i$ and, for equal $i$, by $j$; its
entries are $\incs_0,\incs_1,\dots$, and for an index $q$ beyond its end we set $\incs_q=(0,0)$.
Let $\dels$, $\nses$ and $\topo$ be the following lists of natural numbers.
{\small
\noindent The list $\dels$: 7, 8, 9, 30, 31, 38, 39, 56, 57, 60, 68, 75, 79, 84, 88, 94, 102, 103,
117, 122, 127, 128, 141, 151, 154, 155, 157, 163, 164, 166, 167, 168, 176, 179, 183, 187, 203, 207,
208, 212, 215, 221, 224, 225, 231, 234, 236, 237, 238, 242, 243, 251, 253, 266, 282, 290, 300, 309,
318, 321, 324, 325, 330, 333, 338, 341, 349, 380, 386, 387, 389, 396, 398, 400, 401, 406, 407, 409,
411, 412, 418, 425, 426, 428, 439, 444, 454, 458, 464, 465, 468, 470, 476, 480, 481, 492, 502, 503,
504, 513, 517, 521, 522, 527, 539, 541, 544, 548, 552, 557, 559, 569, 579, 583, 585, 588, 592, 593,
598, 602, 603, 606, 607, 612, 619, 620, 632, 634, 643, 646, 670, 672, 673, 674, 682, 685, 688, 694,
695, 701, 702, 703, 709, 716, 718, 737, 746, 754, 757, 759, 773, 790, 821, 835, 837, 838, 839, 841,
842, 843, 846, 850, 853, 856, 857, 861, 862, 882, 884, 885, 887, 900, 901, 904, 907.

\noindent The list $\nses$: 102, 103, 163, 164, 341, 349, 386, 406, 470, 476, 513, 517, 603, 606,
674, 716, 861, 862.

\noindent The list $\topo$: 93, 23, 16, 143, 107, 54, 88, 38, 157, 40, 171, 124, 123, 118, 90, 32,
15, 146, 114, 179, 181, 39, 128, 0, 119, 83, 21, 6, 132, 160, 17, 79, 22, 42, 41, 174, 5, 167, 26,
96, 8, 61, 168, 101, 75, 43, 102, 127, 99, 12, 30, 57, 147, 92, 138, 159, 113, 31, 172, 7, 116, 78,
28, 126, 19, 120, 89, 117, 9, 14, 122, 56, 72, 115, 153, 47, 65, 103, 74, 137, 97, 10, 110, 154,
135, 95, 4, 125, 86, 139, 34, 162, 80, 87, 129, 27, 134, 140, 36, 13, 148, 149, 82, 37, 176, 91, 73,
1, 51, 141, 105, 109, 35, 44, 130, 66, 11, 98, 121, 25, 76, 169, 49, 53, 150, 2, 104, 29, 158, 69,
180, 81, 52, 106, 112, 131, 164, 63, 71, 170, 155, 24, 64, 156, 62, 48, 46, 145, 163, 45, 77, 175,
33, 142, 18, 178, 166, 144, 152, 55, 67, 70, 177, 85, 111, 20, 136, 84, 100, 58, 151, 68, 50, 133,
165, 94, 60, 173, 3, 59, 161, 108.\par}

\noindent For $x\in\N$ let $\idx(x)$ be the position of the first entry of $\topo$ equal to $x$,
counted from $0$, and the length of $\topo$ if there is none. For $i\in\N$ let
$\vtx(i)=i\bmod182\in\nset{182}$. For $q\in\N$ with $\incs_q=(x,y)$ let
\[
\Endp(q)=\begin{cases}(\vtx(x),\vtx(y))&\text{if }\idx(x)<\idx(y),\\(\vtx(y),\vtx(x))&\text{otherwise.}\end{cases}
\]
The network $\NBH$ has the vertex set $V=\nset{182}$, the edge set
$E=\{q\in\nset{910} : q\notin\dels\}$, the session set
$S=\{q\in\nset{910} : q\in\dels,\ q\notin\nses\}$, the ends $\Ends(q)=\Endp(q)$, the capacities
$\cp(q)=1$, and $\src(q)$ and $\snk(q)$ the first and the second entry of $\Endp(q)$.
\end{definition}

The operations $\addn$ and $\muln$ encode the addition and the multiplication of $\Fp9$. There
is $\theta\in\Fp9$ with $\theta\theta=-1$; fix one such $\theta$ and let
$\gamma(x)=(x\bmod3)\cdot1+\fl{x/3}\cdot\theta\in\Fp9$ for $x\in\N$. Then
\[
\gamma(\addn(x,y))=\gamma(x)+\gamma(y)\quad\text{and}\quad\gamma(\muln(x,y))=\gamma(x)\,\gamma(y)
\qquad\text{for all }x,y\in\N.
\]

Thus the edge or session $q$ joins the two vertices of the pair $\incs_q$, in the order of their
positions in $\topo$; the vertices $0,\dots,90$ correspond to the triples $\pts_0,\dots,\pts_{90}$,
and the vertex $91+j$ corresponds to $\pts_j$ a second time.

Throughout this appendix, $V$, $E$, $S$ are the vertex, edge and session sets of $\NBH$, the index
$q$ and the incidence $q$ are \emph{deleted} if $q\in\dels$, and for $q\in\nset{910}$ the
\emph{first end} and the \emph{second end} of the incidence $q$ are the first and the second entry
of $\Endp(q)$.

\begin{definition}[The code over $\Fp9$]\label{def:bh-code}
Let $J=S\times\nset1$. Entries of a list beyond its end are $0$, and the empty list for a list of
lists.
\begin{enumerate}[label=(\alph*)]
\item Let $\theta$ and $\gamma$ be as in the paragraph after \cref{def:bh}.
\item Let $\Sigma=(\Sigma_0,\Sigma_1,\dots)$ be a fixed list of natural numbers, and for $s\in S$ let
$\mathrm{pos}(s)$ be the position of the first entry of $\Sigma$ equal to $s$, counted from $0$
(the length of $\Sigma$ if there is none).
\item Let $T=(T_0,T_1,\dots)$ be a fixed list of lists of natural numbers, and for $q,p\in\N$ let
$T_q(p)=\fl{w_{\fl{p/50}}/9^{p\bmod50}}\bmod9$ with $w=T_q$, the digit of place $p\bmod50$ in base
$9$ of the entry $w_{\fl{p/50}}$. The \emph{coding vector} of $q$ is $x_q\in\Fp9^J$,
$x_q(s,0)=\gamma(T_q(\mathrm{pos}(s)))$, and the \emph{input vector} of $i\in\N$ is $y_i=x_i$ if
$i<910$, and otherwise $y_i(s,0)=1$ if $s=i-910$ and $y_i(s,0)=0$ if not. The \emph{digit} of the
input $i$ at $p$ is $T_i(p)$ if $i<910$, and $1$ or $0$ according as $\Sigma_p=i-910$ or not if
$i\ge910$.
\item For an edge $e$ let $\kappa(e)=\idx(\tail e)$. Let $L_E$ be the list obtained from a fixed
list of all edges, each once, by merge sort with respect to $\kappa(e)\le\kappa(e')$, and let
$C_{\mathrm{BH}}$ be the list of the forward transmissions $(e,\tru,x_e)$ for $e$ running through
$L_E$ in order.
\item Let $Z=(Z_0,Z_1,\dots)$ be a fixed list of lists of pairs of natural numbers, the
\emph{certificate}. For $q<910$ the \emph{target digit} of $q$ at $p$ is $1$ or $0$ according as
$\Sigma_p=q$ or not if $q$ is deleted, and $T_q(p)$ otherwise; the \emph{sender} of $q$ is the
second end of the incidence $q$ if $q$ is deleted and its first end otherwise. An index $i$ is
\emph{available} at a vertex $v$ if either $i<910$, $i$ is an edge and its head is $v$, or
$i\ge910$, $i-910$ is an entry of $\Sigma$ and the first end of the incidence $i-910$ is $v$.
\end{enumerate}
The lists $\Sigma$, $T$ and $Z$ are those of \path{B0073/BravermanHe/Table.lean}.
\end{definition}

The pair $(i,c)\in Z_q$ stands for the term $\gamma(c)\,y_i$: the vector of the edge $i$ if $i<910$,
the message of the session $i-910$ if $i\ge910$. The certificate checks only the transmissions on
edges and the decoding of the sessions. For the $18$ deleted incidences that are not sessions the
target digits are $0$; no part of the proof uses these rows, and these zeros need not agree with the
values that the polynomial extension of Braverman and He assigns to these incidences.

\begin{proof}[Proof of \cref{prop:bh-code}]
Knowledge is taken for the owner map $(s,a)\mapsto s$. Four finite computations on the lists of
\cref{def:bh-code} are used.
\begin{enumerate}[label=(C\arabic*)]
\item $\Sigma$ has $157$ entries, all below $910$, and for $q<910$, $q$ is an entry of $\Sigma$ if and
only if $q$ is a session. Hence $\mathrm{pos}(s)<157$ and $\Sigma_{\mathrm{pos}(s)}=s$ for every
$s\in S$.
\item For every $q<910$ and $p<157$, the target digit of $q$ at $p$ equals
\[
\addn(\muln(c_1,d_1),\addn(\muln(c_2,d_2),\dots\addn(\muln(c_r,d_r),0)\dots)),
\]
where $(i_1,c_1),\dots,(i_r,c_r)$ are the entries of $Z_q$ and $d_k$ is the digit of the input
$i_k$ at $p$.
\item For every $q<910$, every $i$ with $(i,c)\in Z_q$ is available at the sender of $q$.
\item For every $q<910$, the first end $u_1$ and the second end $u_2$ of the incidence $q$ satisfy
$\idx(u_1)<\idx(u_2)$.
\end{enumerate}

Values. The map $\gamma$ carries $\addn$ and $\muln$ to the operations of $\Fp9$ (paragraph after
\cref{def:bh}), and $\gamma(0)=0$, $\gamma(1)=1$. Applying $\gamma$ to (C2) at $p=\mathrm{pos}(s)$
for every $s\in S$, and using (C1), gives for every $q<910$
\[
t_q=\sum_{(i,c)\in Z_q}\gamma(c)\,y_i.\tag{$\ast$}
\]
Here $t_q=x_q$ when $q$ is an edge, $t_q=\unit{(q,0)}$ when $q$ is a session, and $t_q=0$ for the
other eighteen incidences, which are deleted and not sessions.

Inputs. If $i$ is available at $v$, then $y_i\in\Kn{}lv$ for every list $l$ of transmissions that
contains $(i,\tru,x_i)$ when $i<910$ ($v$ is the head of the edge $i$), and for every $l$ when
$i\ge910$ ($v$ is the source of the session $i-910$ and $y_i=\unit{(i-910,0)}$).

Order. Merge sort permutes its input and sorts it by $\kappa$, so every edge occurs exactly once in
$L_E$, and if $C_{\mathrm{BH}}=l_1\langle t\rangle l_2$ and $\kappa(e')<\kappa(\edge t)$, then
$(e',\tru,x_{e'})\in l_1$.

Causality. Let $C_{\mathrm{BH}}=l_1\langle t\rangle l_2$ with $t=(e,\tru,x_e)$; its sender $\tail e$
is the sender of $q=e$. Every edge $e'$ with $\head e'=\tail e$ has $\kappa(e')<\kappa(e)$ by (C4),
so its transmission lies in $l_1$, and (C3), the inputs and $(\ast)$ give
$x_e\in\Kn{}{l_1}{\tail e}$.

Decoding and load. For $j=(s,0)$ the sender of $s$ is its second end $\snk(s)$, and
$C_{\mathrm{BH}}$ contains every edge transmission, so (C3), the inputs and $(\ast)$ give
$\unit j\in\Kn{}{C_{\mathrm{BH}}}{\snk(s)}$. Every edge occurs once in $L_E$, so
$\load_{C_{\mathrm{BH}}}(e)=1=\cp(e)\cdot1$, and $C_{\mathrm{BH}}$ witnesses the rate $(1,1)$ over
$\Fp9$ (\cref{def:code}).
\end{proof}

\section{Elementary properties of non-commutative rank}\label{sec:ncrank}

This appendix collects elementary properties of the non-commutative rank of \cref{def:ncrank}
that \cref{sec:grouped} uses: bounds and monotonicity (\cref{lem:nc-basic}), behaviour under
composition (\cref{lem:nc-composition}) and invariance under duality (\cref{lem:nc-dual}). For square matrix spaces, Fortin and Reutenauer characterise the
non-commutative rank by zero blocks after a change of bases \cite{FortinReutenauer2004},
\cite[Theorem~1.17]{GargGurvitsOliveiraWigderson2020}; on shrunk subspaces and the relation between
rank non-decreasing operators and positive capacity see
\cite[Theorem~1.4 and Section~2]{GargGurvitsOliveiraWigderson2020}.

Throughout, $K$ is a field, $X$, $Y$, $X'$, $Y'$ and $Z$ are vector spaces over $K$, and
$I$, $I'$ are sets. A family $M=(M_a)_{a\in I}$ consists of $K$-linear maps $M_a\colon X\to Y$, and
for a family $M'=(M'_b)_{b\in I'}$ of maps $X\to Y$ the image sum $\imsum{M'}U$ is formed as in
\cref{def:ncrank}. For linear maps $\alpha\colon X'\to X$ and $\beta\colon Y\to Y'$ we write
$\beta M\alpha$ for the family $(\beta\circ M_a\circ\alpha)_{a\in I}$ and $\beta M$ for the family
$(\beta\circ M_a)_{a\in I}$. Hypotheses of finite dimension are stated where they are used; elsewhere $\dim$ follows the convention of \cref{def:ncrank}.

\subsection{Basic properties}

\begin{lemma}[Basic properties]\label{lem:nc-basic}
Let $M=(M_a)_{a\in I}$ and $M'=(M'_b)_{b\in I'}$ be families of linear maps $X\to Y$.
\begin{enumerate}[label=(\alph*)]
\item For every subspace $U\subseteq X$ and every $a\in I$, $M_a(U)\subseteq\imsum MU$, and
$M_a(x)\in\imsum MU$ for every $x\in U$. For subspaces $U\subseteq X$ and $V\subseteq Y$,
$\imsum MU\subseteq V$ holds if and only if $M_a(x)\in V$ for all $a\in I$ and $x\in U$. If
$U\subseteq U'$ then $\imsum MU\subseteq\imsum M{U'}$. For a linear map $\beta\colon Y\to Y'$,
$(\beta M)(U)=\beta(\imsum MU)$. If for every $b\in I'$ there is $a\in I$ with $M'_b=M_a$ or
$M'_b=-M_a$, then $\imsum{M'}U\subseteq\imsum MU$ for every subspace $U\subseteq X$.
\item For every subspace $U\subseteq X$,
$\nu(M)\le(\dim X-\dim U)+\dim\imsum MU$; there is a subspace $U$ with
$(\dim X-\dim U)+\dim\imsum MU=\nu(M)$; and if $r\in\N$ satisfies
$r\le(\dim X-\dim U)+\dim\imsum MU$ for every subspace $U\subseteq X$, then $r\le\nu(M)$.
\item Let $Y$ be finite-dimensional. If $U\subseteq X$ and $V\subseteq Y$ are subspaces with
$M_a(x)\in V$ for all $a\in I$ and $x\in U$, then $\nu(M)\le(\dim X-\dim U)+\dim V$. In
particular $\nu(M)\le\dim X$ and $\nu(M)\le\dim Y$.
\item Let $Y$ be finite-dimensional and $I$ finite. For every family $(P_a)_{a\in I}$ of subspaces of
$Y$, $\dim\sum_{a\in I}P_a\le\sum_{a\in I}\dim P_a$, and
$\nu(M)\le\sum_{a\in I}\dim\range M_a$.
\item Let $Y$ be finite-dimensional. If $\imsum{M'}U\subseteq\imsum MU$ for every subspace
$U\subseteq X$, then $\nu(M')\le\nu(M)$. In particular, if for every $b\in I'$ there is $a\in I$ with
$M'_b=M_a$ or $M'_b=-M_a$, then $\nu(M')\le\nu(M)$.
\item Let $X$ be finite-dimensional, $I$ finite and $M=(M_a)_{a\in I}$ a family of linear maps
$X\to X$ with $\sum_{a\in I}M_a=\mathrm{id}_X$. Then $\nu(M)=\dim X$.
\item Let $X$ be finite-dimensional. If $\nu(M)=\dim X$, then $\dim U\le\dim\imsum MU$ for every
subspace $U\subseteq X$. If moreover $Y$ is finite-dimensional, the converse holds: if
$\dim U\le\dim\imsum MU$ for every subspace $U\subseteq X$, then $\nu(M)=\dim X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\imsum MU$ is the supremum of the subspaces $M_a(U)$, and the image of a supremum under $\beta$
is the supremum of the images; the last claim follows from the characterisation, since
$-M_a(x)=M_a(-x)$.

(b) $\nu(M)$ is the minimum of a nonempty set of natural numbers.

(c) By (a), $\imsum MU\subseteq V$, so $\dim\imsum MU\le\dim V$ as $Y$ is finite-dimensional, and (b) applies; the special cases are $U=V=0$ and $U=X$, $V=Y$.

(d) Induction from $\dim(P+Q)\le\dim P+\dim Q$; for the bound on $\nu(M)$ apply (b) at $U=X$, where
$\imsum MX=\sum_a\range M_a$.

(e) Evaluate the bound of (b) for $M'$ at a subspace attaining $\nu(M)$; the second claim follows by
(a).

(f) Every $x\in U$ equals $\sum_aM_a(x)\in\imsum MU$, so $\dim U\le\dim\imsum MU$ and
$(\dim X\tm\dim U)+\dim\imsum MU\ge\dim X$ for every $U$; (b) and (c) give $\nu(M)=\dim X$.

(g) Since $\dim U\le\dim X$, the inequality $\dim X\le(\dim X\tm\dim U)+\dim\imsum MU$ is equivalent
to $\dim U\le\dim\imsum MU$; both directions follow from (b), together with (c) for the converse.
\end{proof}

\subsection{Composition}

\begin{lemma}[Composition]\label{lem:nc-composition}
Let $M=(M_a)_{a\in I}$ be a family of linear maps $X\to Y$.
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be finite-dimensional, $f\colon X\to Z$ linear and $S\subseteq X$ a subspace. Then
$\dim f(S)+\dim(S\cap\ker f)=\dim S$.
\item Let $X$, $Y$, $X'$, $Y'$ be finite-dimensional and $\alpha\colon X'\to X$,
$\beta\colon Y\to Y'$ linear. Then $\nu(\beta M\alpha)\le\nu(M)$.
\item Let $X$, $Y$, $X'$, $Y'$ be finite-dimensional and $e_1\colon X'\to X$, $e_2\colon Y\to Y'$
linear isomorphisms. Then $\nu(e_2Me_1)=\nu(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Rank and nullity for the restriction of $f$ to $S$.

(b) If $U$ attains $\nu(M)$, then $\beta M\alpha$ maps $\alpha^{-1}(U)$ into $\beta(\imsum MU)$.
Rank and nullity for the composite $X'\to X\to X/U$, whose kernel is $\alpha^{-1}(U)$, give
$\dim X'\tm\dim\alpha^{-1}(U)\le\dim X\tm\dim U$, and $\dim\beta(\imsum MU)\le\dim\imsum MU$;
\cref{lem:nc-basic}\,(c) gives the bound.

(c) Apply (b) to $M$ with $e_1,e_2$ and to $e_2Me_1$ with $e_1^{-1},e_2^{-1}$.
\end{proof}

\subsection{Duality}

\begin{lemma}[Duality]\label{lem:nc-dual}
Let $X$ and $Y$ be finite-dimensional and $M=(M_a)_{a\in I}$ a family of linear maps $X\to Y$. For
the family $M^*=(M_a^*)_{a\in I}$ of dual maps $M_a^*\colon Y^*\to X^*$, $\nu(M^*)=\nu(M)$.
\end{lemma}

\begin{proof}
For a subspace $S$ of $X$ or $Y$ let $S^\circ$ be its annihilator in the dual space, and for a
subspace $T$ of $X^*$ or $Y^*$ let $T_\circ$ be the subspace of vectors on which every element of $T$
vanishes; $\dim S+\dim S^\circ$ and $\dim T+\dim T_\circ$ equal the dimension of the ambient space, which is that of its dual.
If $U$ attains $\nu(M)$, then $(M_a^*\varphi)(u)=\varphi(M_au)=0$ shows that $M^*$ maps
$\imsum MU^\circ$ into $U^\circ$, and \cref{lem:nc-basic}\,(c) gives $\nu(M^*)\le\nu(M)$. If
$T\subseteq Y^*$ attains $\nu(M^*)$, the same identity shows that $M$ maps $(M^*(T))_\circ$ into
$T_\circ$, and \cref{lem:nc-basic}\,(c) gives $\nu(M)\le\nu(M^*)$.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists, for one numbered statement, the declarations that state it, including definitions
and auxiliary declarations where the printed statement combines several facts or a definition is
encoded in the hypotheses of the declarations, and the files that contain them. A path begins with
one of eight roots:

\medskip
\begin{tabular}{@{}lp{0.6\textwidth}l@{}}
Root & Directory & Namespace\\
\texttt{B0073/} & \path{batches/B0073/B0073/} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}} (tag \texttt{B0073}) & \texttt{B0073}\\
\texttt{B0079/} & \path{batches/B0079/B0079/} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}} (tag \texttt{B0079}) & \texttt{B0079}\\
\texttt{B0083/} & \path{batches/B0083/B0083/} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}} (tag \texttt{B0083}) & \texttt{B0083}\\
\texttt{B0126/} & \path{batches/B0126/B0126/} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}} (tag \texttt{B0126}) & \texttt{B0126}\\
\texttt{P0017/} & \path{papers/P0017/lean/P0017/} of \cite{li2026math} & \texttt{P0017}\\
\texttt{P0017Primes/} & \path{papers/P0017/lean-primes/P0017Primes/} of \cite{li2026math} & \texttt{P0017Primes}\\
\texttt{P0017Degree/} & \path{papers/P0017/lean-degree/P0017Degree/} of \cite{li2026math} & \texttt{P0017Degree}\\
\texttt{P0017Scalar/} & \path{papers/P0017/lean-scalar/P0017Scalar/} of \cite{li2026math} & \texttt{P0017Scalar}
\end{tabular}
\medskip

\noindent The names in a file are relative to the namespace of its root. Batch \texttt{B0079}
contains, in its directory \path{batches/B0079/B0073}, unchanged copies of those files of batch
\texttt{B0073} that its own files import directly or indirectly, namely \path{Statements/Main.lean},
\path{Graph/Basic.lean}, \path{Graph/Potential.lean}, \path{Matrix/Feasible.lean},
\path{Matrix/Normalization.lean}, \path{Matrix/Range.lean}, \path{Field/Embedding.lean},
\path{Code/Duality.lean}, \path{Code/LeafCut.lean} and \path{GirthBound.lean}; declarations of these
files are cited with the root \texttt{B0073/}, also where a statement of batch \texttt{B0079} uses
them, and in particular the networks, linear codes and linear coding capacities in
\cref{thm:finite-primes} are those of \texttt{B0073/Statements/Main.lean}. Batch \texttt{B0083}
contains, in its directory \path{batches/B0083/B0073}, unchanged copies of those files of batch
\texttt{B0073} that its own files import directly or indirectly; declarations of these files are
cited with the root \texttt{B0073/}, also where a statement of batch \texttt{B0083} uses them, and
the networks, linear codes, linear coding capacities and flow rates in \cref{sec:degree} are those of \texttt{B0073/Statements/Main.lean}. The project
\path{papers/P0017/lean-degree} requires batch \texttt{B0083} and no other batch, so its declarations refer to
these copies. Batch \texttt{B0126} contains, in its directories \path{batches/B0126/B0073},
\path{batches/B0126/B0079} and \path{batches/B0126/B0083}, unchanged copies of those files of batches
\texttt{B0073}, \texttt{B0079} and \texttt{B0083} that its own files import directly or indirectly;
declarations of these files are cited with the roots \texttt{B0073/}, \texttt{B0079/} and
\texttt{B0083/}, also where a statement of batch \texttt{B0126} uses them, and the networks, linear
codes, linear coding capacities and flow rates in
\cref{thm:scalar,thm:sep-scalar,thm:first-primes-scalar,thm:log-ratio} and in
\cref{sec:models,sec:smallfield,sec:scalar} are those of \texttt{B0073/Statements/Main.lean}. Its
directory \path{batches/B0126/B0126/LogRatio} contains files adapted from batch \texttt{B0073} to the
parameters of \cref{def:small-parameters}, in the namespace \texttt{B0126.LogRatio}; their
declarations are cited with the root \texttt{B0126/}. The project \path{papers/P0017/lean-scalar}
requires batch \texttt{B0126} and no other batch, so its declarations refer to these copies.

\input{leanmap}

\end{document}